\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,textwidth=6.08in,textheight=8.85in,centering,headheight=15pt,headsep=16pt,footskip=26pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,enumitem,fancyhdr,microtype,needspace}
\usepackage[hyperfootnotes=false,hypertexnames=false,hidelinks,pdfencoding=auto,bookmarksnumbered,bookmarksopen,bookmarksopenlevel=0]{hyperref}
\hypersetup{pdftitle={Arithmetic descent and automorphy of hypergeometric motives},pdfsubject={Frobenius traces, hypergeometric sums and automorphic representations over number fields}}
\hypersetup{pdfauthor={Mohit Tripathi},pdfkeywords={hypergeometric motives, Chow motives, Galois representations, automorphic representations, finite fields, base change, local compatibility, p-adic gamma functions}}
\renewcommand{\arraystretch}{1.12}
\setlist{leftmargin=2.1em,itemsep=2pt,topsep=4pt,parsep=1pt}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\PP}{\mathbb P}
\newcommand{\G}{\mathbb G}
\newcommand{\A}{\mathbb A}
\newcommand{\OO}{\mathcal O}

\newcommand{\MM}{\mathcal M}

\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Nm}{\operatorname{Nm}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\WD}{\mathrm{WD}}
\newcommand{\Fr}{\mathrm{Fr}}
\newcommand{\CH}{\mathrm{CH}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\et}{\mathrm{\acute et}}
\newcommand{\ssm}{\mathrm{ss}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\rec}{\operatorname{rec}}\newcommand{\Tw}{\operatorname{Teich}}
\newcommand{\eps}{\varepsilon}
\newcommand{\sA}{\boldsymbol\alpha}\newcommand{\sB}{\boldsymbol\beta}

\newcommand{\ee}{\mathbf e}\newcommand{\Gm}{\mathbb G_m}
\newcount\argumentstep\newcommand{\stepprefix}{}\newcommand{\nestedsteps}{\edef\stepprefix{\the\argumentstep.}}
\newcommand{\stepheading}[1]{\advance\argumentstep by 1\relax\textbf{\boldmath Step~\stepprefix\the\argumentstep. #1.}\nobreak\enspace\ignorespaces}
\newcommand{\subhead}[1]{\par\Needspace{3.25\baselineskip}\addvspace{.55\baselineskip}\noindent\stepheading{#1}}
\newcommand{\firststep}[1]{\argumentstep=0\relax\subhead{#1}}
\newcommand{\openingstep}[1]{\leavevmode\par\nobreak\smallskip\nobreak\noindent\argumentstep=0\relax\stepheading{#1}}
\newcommand{\Sat}{\operatorname{Sat}}
\newcommand{\vrep}{V_{t,\lambda}}
\hypersetup{linktoc=all}
\newcommand{\resultrow}[3]{%
  \hyperref[#1]{#2~\ref*{#1}} & \hyperref[#1]{#3} &
  \pageref{#1} & \pageref{proof:#1}\\}
\newcommand{\contentscontinuation}{%
  \clearpage\section*{Contents \textnormal{\large(continued)}}\phantomsection\label{contents:last}}
\makeatletter
\newcommand{\papercontents}{%
  \clearpage\hypertarget{contents.start}{}%
  \pdfbookmark[1]{Contents}{contents}%
  \section*{Contents}\phantomsection\label{contents:first}%
  \begingroup
  \renewcommand*\l@section[2]{%
    \addpenalty{-300}\addvspace{.58\baselineskip}%
    {\bfseries\@dottedtocline{1}{0em}{2.15em}{##1}{##2}}\nobreak}%
  \renewcommand*\l@subsection{\@dottedtocline{2}{2.15em}{2.85em}}%
  \@starttoc{toc}%
  \endgroup
  \clearpage}
\makeatother

\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Arithmetic descent and automorphy\\[3pt] of hypergeometric motives\par}
\vspace{9pt}
{\large\scshape Mohit Tripathi\par}

\end{center}
\begin{abstract}
Let $\sA$ and $\sB$ be disjoint multisets of cardinality $n\ge1$
in $\Q/\Z$. Let $K$ be the field generated by the coefficients of
the monic polynomials with roots $e^{2\pi i\alpha}$ for $\alpha\in\sA$
and $e^{2\pi i\beta}$ for $\beta\in\sB$, respectively.
We construct a Chow motive over $K(z)$ with coefficients in $K$,
determine its geometric monodromy and express its Frobenius
traces at good places as finite hypergeometric sums. The motive
has rank $n$ and weight $r-1$, where $r$ counts the zero entries
in the two rows. The trace formula applies even when the parameters
do not split over the residue field.

For every finite extension $L/K$ and every $t\in L\setminus\{0,1\}$,
we apply the Galois reciprocity theorem of \emph{The arithmetic
tensor curve} to the simple constituents of the specialization.
The resulting isobaric representation of $\GL_n(\A_L)$ is cuspidal
if and only if the specialization is absolutely irreducible.
We express the traces in McCarthy's finite-field and $p$-adic
normalizations and determine the correction for common parameters.
We give two proofs of local compatibility for the individual
constituents at every finite place and of base change to every
finite extension of $L$. The first varies the coefficient prime.
The second uses functional equations for finite twists at a fixed
prime, including the local factors above that prime.
\end{abstract}
\begingroup
\renewcommand{\thefootnote}{}
\footnotetext{\textit{Date of this version.} January 2, 2027.\par
}
\endgroup

\par\vspace{1.35\baselineskip}
\pdfbookmark[1]{Main results}{results.index}
\noindent{\large\bfseries Main results}\par
\medskip
\begingroup
\small
\renewcommand{\arraystretch}{1.4}
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llrr@{}}
\toprule
\textit{Result} & \textit{Subject} & \textit{Statement} & \textit{Proofs}\\
\midrule
\resultrow{main}{Theorem}{Descent and Frobenius traces}
\resultrow{auto}{Theorem}{Automorphy over the field of the rows}
\resultrow{ffmain}{Theorem}{Finite-field modularity}
\hyperref[labeled]{Theorem~\ref*{labeled}} &
\hyperref[labeled]{Local compatibility of each constituent} &
\pageref{labeled} & \pageref{proof:labeled}, \pageref{proof:labeledalt}\\
\hyperref[basefield]{Theorem~\ref*{basefield}} &
\hyperref[basefield]{Base change} &
\pageref{basefield} & \pageref{proof:basefield}, \pageref{proof:basefieldalt}\\
\resultrow{extsum}{Corollary}{Values over residue field extensions}
\bottomrule
\end{tabular*}
\endgroup
\par\medskip
\noindent\hyperlink{contents.start}{\textit{Contents}}\hfill
\hyperlink{contents.start}{\pageref*{contents:first}--\pageref*{contents:last}}\par
\papercontents

\section{Introduction}\label{intro}
Over which number field can one realize a finite hypergeometric
sum as a Frobenius trace? The characters occurring in the sum
suggest adjoining all roots of unity of order dividing the common
denominator of the parameters. The coefficients of the two
associated polynomials often generate a smaller field. Even in
rank two the passage from one field to the other affects which
traces we can recover.

Consider the rows
\[
 \sA=(1/3,2/3),\qquad \sB=(1/4,0).
\]
Their associated polynomials are $T^2+T+1$ and $(T-i)(T-1)$.
The coefficients generate $\Q(i)$, and the roots generate
$\Q(\zeta_{12})$. At the place $v$ of $\Q(i)$ above $5$ for
which $i\equiv2\pmod v$, the residue field admits a character of
order four but none of order three. The two upper parameters form
one Frobenius orbit. Their contribution can be computed over
$\F_{25}$, and the resulting sum gives the trace over $\F_5$.
For $t=2$ we obtain $(2+i)/5$ as the trace, hence $-(2+i)/5$
as the linear coefficient of the Euler polynomial
(Section~\ref{nonsplitexample}).

Indeed, at a place of relative residue degree $f$, passage to the
splitting field replaces $\Fr_v$ by $\Fr_v^f$. Its characteristic
polynomial need not determine that of $\Fr_v$. We seek a motive over
the smaller field and a single automorphic representation over that
field accounting for its traces at all good places.

Theorem~\ref{main} constructs the motive over $K(z)$, where $K$
is generated by the coefficients of the two row polynomials.
It applies to disjoint rows of any common length and allows
repetitions within either row. For each finite extension $L/K$
and each $t\in L\setminus\{0,1\}$, Theorem~\ref{auto} applies
Galois reciprocity to the specialization over $L$.
In particular, for rational $t$ we obtain automorphy over $K$
itself. The coefficient field extensions used in the proof leave
the Galois group of $L$ unchanged. Theorem~\ref{ffmain} then
expresses the finite-field values as power traces of the local
Satake parameters.

Even a geometrically irreducible family may have reducible
specializations. Which local Weil--Deligne pair belongs to a given
cuspidal constituent? How does that constituent decompose on
extension of the ground field? Theorem~\ref{labeled} answers
the first question at every finite place, including those above
the coefficient prime. Theorem~\ref{basefield} answers the second
for every finite extension. For instance, at $t=6$ the rows
$(1/6,1/2,5/6)$ and $(0,1/3,2/3)$ give a cuspidal representation
over $\Q$. Over $\Q(\sqrt[3]{6})$ its constituents have ranks
one and two and different ramification at a place above five
(Section~\ref{cubicexample}).

\subsection{Relation to earlier work}
Katz constructs the hypergeometric local system by multiplicative
convolution and determines its local monodromy
\cite[\S8.17]{ESDE}, \cite[\S4]{Katz}. Beukers and Heckman
\cite[Thm.~3.5]{BH} give the rigidity statement that identifies
the monodromy from two characteristic polynomials and a
pseudoreflection. Beukers, Cohen and Mellit \cite[Thm.~1.5, p.~4]{BCM}
express point counts in terms of finite hypergeometric sums for
rational data. Kelly and Voight \cite[Thm.~1.2.4, p.~3]{KV} obtain a
zeta function factorization from Euler integral models. Abdelraouf
\cite[Thms.~1.4 and 1.8, pp.~4--5]{Abd} studies toric compactifications and
point counts over fields in which the parameters need not split.

Golfieri Madriaga, Pacetti and Rodriguez-Villegas
\cite[Defs.~4.3--4.4 and Conj.~4.5, pp.~12--13]{GPRV}
ask for a realization over $K(z)$, a comparison with the geometric
representation, a description of the generic trace field and a
formula for the good traces. Their rank-two construction in
\cite[Cor.~8.18, p.~35]{GPRV} is over the cyclotomic splitting field.
Under hypothesis \textup{(Irr)} they also prove descent for certain
rank-two families \cite[Thms.~9.2 and 9.7]{GPRV}. For the extension
of the specialized Galois representations, see
\cite[Thm.~9.8 and Cor.~9.12]{GPRV}.
Theorem~\ref{main} treats a version of the four assertions in
\cite[Conj.~4.5]{GPRV} that permits Tate twists. We use geometric
Frobenius and, for nonsplit parameters, the orbit sum in
\cite[(50)]{GPRV}. Genericity is understood in the sense of Hilbert
irreducibility. The thin exceptional set can be infinite, as
Section~\ref{exception} illustrates.

There is a genuine distinction between this formulation and one
requiring an effective projector $(X,p)$ with smooth projective
good reduction. In the example above the norm of $(2+i)/5$ from
$\Q(i)$ to $\Q$ is $1/5$, so the trace is not an algebraic integer.
At a place of good reduction the eigenvalues on each cohomology
group of a smooth projective variety are algebraic integers
\cite[Thm.~(1.6), p.~276]{Del}. The same holds for every stable
direct summand and hence for its trace. Thus the effective
formulation cannot give the prescribed traces in general.
The twist in \eqref{motive} accounts for this denominator.

For the rows $(m/N,-m/N)$ and $(0,0)$ with $N\ge3$ and $(m,N)=1$, the
rank-two results concern cuspidal Hilbert eigenforms of parallel
weight two over $\Q(\zeta_N)^+$. For a prime $p$ write
$D_p(t)=\max\{v_p(t),v_p(1-t)\}$ for $t\in\Q\setminus\{0,1\}$,
where $v_p(p)=1$. At prime level $p\ge5$, Tripathi and Goswami
\cite[Thms.~1.1--1.2, pp.~2--3]{TG} establish Hilbert modularity
when $D_p(t)\ge3$. For $N=p^a$, $a\ge1$, the sufficient bounds
in \cite[Thm.~1.1, p.~2]{TrPP} are $D_p(t)\ge2a+1$ for
$p\ge5$ and $D_3(t)\ge2a+2$ for $p=3$, $a\ge2$.

For odd $N\ge3$, the criterion in \cite[Thm.~5.11, p.~31]{TrOdd}
removes one prime-power factor of $N$ at a time. It requires
modularity up to finite-order twist at the terminal level and
absolute irreducibility after cyclotomic restriction of the
residual representation at each step. When $3\parallel N$ or $5\parallel N$,
it gives Hilbert modularity up to a finite-order twist outside
a thin set of rational arguments \cite[Thm.~7.3, p.~37]{TrOdd}.
For disjoint pairs $(h,-h)$ and $(c,-c)$ in $\Q/\Z$, the result of
\cite[Thms.~1.1--1.2, pp.~2--3]{TrWild}
gives Hilbert modularity of the effective system for every
rational $t\ne0,1$. We compare the normalizations in
Section~\ref{ranktwotraces}. In arbitrary rank the specialization may
split. Theorem~\ref{auto} identifies the cuspidal constituents
and their multiplicities over the field of the rows.

For local compatibility and base change there are general results
in the written account of \emph{The arithmetic tensor curve}.
Applied to each simple geometric constituent,
\cite[Thm.~18.1(i)]{ATVIII} gives the finite-place comparison of
Theorem~\ref{labeled}, including monodromy. The field operation in
\cite[Thm.~16.2 and the last paragraph of Thm.~18.1]{ATVIII}
gives the restriction of semisimple parameters. The good Euler
polynomials identify the resulting cuspidal classes with those
of Theorem~\ref{auto}. We explain the normalizations in
Section~\ref{commoninput}. In particular, for a reducible specialization we must
determine how often each class in the restricted list occurs
over the larger field.

Two arguments give the local comparison and the base change
formula of Theorems~\ref{labeled} and~\ref{basefield}. Both use
reciprocity and the comparison for finite-image representations
in Section~\ref{artin}. They differ in the treatment of places
above the coefficient prime. The first uses the functional equation
of \cite{GLN,SuthBridge} to compare local factors away from this
prime and then changes the prime. The second uses the spectral
theorem underlying reciprocity \cite{Core} to obtain a functional
equation for finite twists at a fixed prime. This argument is
independent of \cite{GLN,SuthBridge}.

\subsection{The descent and the automorphic argument}
Over the splitting field a character of the deck group selects
the required summand of cohomology. Summing its conjugate
projectors gives a projector over $K$, but the image still
contains one summand for each conjugate. To recover a single
copy we average the permutations of the coordinates in the two
rows. A permutation need not extend to the chosen resolution.
The difficulty is therefore to show that its graph closure acts
as required on the Chow motive. The error in composing two such
closures is supported on the boundary. Lemma~\ref{kill} shows
that the character projector annihilates this error.

At a good place with residue field $\F_q$, Frobenius permutes
the character spaces. To take the trace on one space we compose
Frobenius with the inverse permutation. In the resulting fixed
point calculation each orbit of length $l$ contributes one
coordinate in $\F_{q^l}$. Dividing by the Frobenius eigenvalue
on a one-dimensional Jacobi motive gives the sign and weight in
the hypergeometric sum.

The proof of Theorem~\ref{main} is geometric. The automorphy
argument uses the realization and trace formula in part~\textup{(ii)}
of that theorem. In particular, the thin exceptional set in
part~\textup{(iii)} imposes no restriction on $t$ in
Theorems~\ref{auto} and~\ref{ffmain}. For every $t\in L\setminus\{0,1\}$,
the de Rham comparison theorem for smooth proper varieties applies
at all places above the coefficient prime, even at places of bad
reduction. Since the de Rham condition passes to subquotients,
we can apply Galois reciprocity over $L$ to each simple constituent.
We take the reciprocity theorem of \cite[Thm.~18.1]{ATVIII}
as an external result. Theorem~\ref{weak} states the part needed
for the comparison at good finite places.
Appendix~\ref{formal} identifies the period spaces, the cuspidal
spectrum and the Hecke operators in the normalizations used here.

For a fixed coefficient prime, reciprocity first supplies the
Hecke comparison away from that prime. To recover a prescribed
good place we may change the coefficient prime, provided the
global list of cuspidal representations remains the same.
The power traces at the common good places determine this list,
with multiplicities, by Jacquet and Shalika
\cite[Thm.~(4.2), pp.~806--807]{JS}. This proves the required independence.

Sections~\ref{normal} and~\ref{common} compare the trace formula
with McCarthy's normalizations and treat common parameters.
For the families obtained by power maps, Section~\ref{powertrace}
gives an independent proof of agreement at almost all places
by cyclic automorphic induction, under the field hypotheses of
Theorem~\ref{family} and Corollary~\ref{strings}. The examples
in Section~\ref{examples} include a rank-three family for which
two Frobenius polynomials exclude all twisted symmetric squares.
We also prove absolute irreducibility in this family at every
coefficient prime using class field theory and the same two
polynomials, independently of reciprocity in higher rank.

At a ramified place, identifying the local parameter of a direct
sum can leave the parameter of an individual constituent
undetermined. Appendix~\ref{local} first treats the whole sum,
including its monodromy operator. Away from the coefficient prime
we test constituents against representations of finite image.
Above that prime we compare the projected cohomology with its
realization at a second prime.

To distinguish two constituents we fix a cuspidal representation
in the global decomposition. Its Euler polynomials at good places
determine the arithmetic Frobenius traces required for the exact
comparison theorem \cite{Exact}. This observation allows us to
change the coefficient prime while retaining the given constituent.
It is the key to the first proof of Theorem~\ref{labeled} in
Appendix~\ref{changes}.

For the second proof we twist a single constituent by a
representation of finite image. The spectral theorem used in
the proof of reciprocity \cite{Core} gives a functional equation
whose finite factors include those at the places above $\ell$.
A character trivial at one chosen place and sufficiently ramified
at the other exceptional places isolates the factor to be
determined. The argument requires neither the functional equation
of \cite{GLN,SuthBridge} nor a separate application of the
weight--monodromy theorem \cite{WM}. Section~\ref{spectralroute}
explains which results from the proof of reciprocity enter
this calculation.

For base change the two proofs proceed in opposite orders.
In the first we determine the multiplicities from the good
polynomials, then choose the coefficient prime separately
at each finite place. In the second we establish the local
identities at one coefficient prime, using the second proof
of Theorem~\ref{labeled} over both fields. We then recover
the independence of the multiplicities from these identities.
Section~\ref{commoninput} explains the comparison theorem
common to the reciprocity and companion arguments.
Thus the two proofs give different local arguments, with a
common dependence on global reciprocity.

\par\smallskip
\noindent\textit{References.}
When both a published article and a preprint are cited, theorem
numbers and page references refer to the preprint. The accompanying
supplement \cite{Supp} identifies the precise sources of the
reciprocity, comparison and spectral results used in the appendices.

\section{The main theorems}\label{results}

\subsection{Parameters and conventions}
Let $n\ge1$ and let $\sA=(\alpha_i)_{i=1}^n$ and
$\sB=(\beta_j)_{j=1}^n$ be multisets in $\Q/\Z$. Unless otherwise
specified we assume
\begin{equation}\tag{D}\label{D}
             \alpha_i\ne\beta_j\quad(1\le i,j\le n).
\end{equation}
Entries within either row may repeat. This is the genericity
condition on the parameters in \cite[Def.~3.5]{GPRV}. Write
$\ee(a)=\exp(2\pi i a)$ and $\zeta_m=\ee(1/m)$,
let $N$ be the least common denominator of the two rows and put
\[
 F=\Q(\zeta_N),\qquad
 H=\{u\in(\Z/N\Z)^\times:u\sA=\sA,\ u\sB=\sB\},\qquad K=F^H.
\]
Indeed $u$ fixes both polynomials $\prod_i(T-\ee(\alpha_i))$
and $\prod_j(T-\ee(\beta_j))$ precisely when it preserves both
multisets. We call $K$ the field of the two rows. Put
$U=\PP^1\setminus\{0,1,\infty\}$, with coordinate $z$.
Let $r$ be the number of zero entries in the two rows, counted
with multiplicity, and set
\[
 \delta=\sum_j\beta_j-\sum_i\alpha_i\in\Q/\Z,\qquad
 \eps=\begin{cases}1&\delta\ne0,\\0&\delta=0.\end{cases}
\]
We write $\Fr_v$ for geometric Frobenius at a finite place $v$
and $q_v$ for the size of its residue field $k_v$. The twist $(1)$
multiplies its eigenvalues by $q_v^{-1}$. Our Chow motives are
contravariant, with rational equivalence and coefficients in $K$.
For a projector whose realization is concentrated in one degree,
rank denotes the dimension of the projected space. A twist by
$(k)$ subtracts $2k$ from the cohomological weight.

For a finite extension $L/K$, let $G_L=\Gal(\bar L/L)$ and
let $\A_L$ be the ring of adeles of $L$. The letter $\lambda$
denotes a finite place of the coefficient field $K$ above a
rational prime $\ell$. For $t\in U(L)$ we call $v$ good for the datum
and the argument if
\begin{equation}\tag{G}\label{good}
                         v(N)=v(t)=v(1-t)=0.
\end{equation}
The excluded set is
\[
 S_{N,t}(L)=\{v\text{ finite in }L:
           v(N)\ne0\text{ or }v(t)\ne0\text{ or }v(1-t)\ne0\}.
\]
It is finite because it is the union of the supports of three
nonzero principal fractional ideals. For $t=a/b\in\Q$, with
$\gcd(a,b)=1$ and $b>0$, it consists precisely of the places over
the rational primes dividing $Nab(a-b)$. Indeed, if $p\nmid b$,
then $t$ and $1-t$ are units above $p$ exactly when neither $a$
nor $a-b$ is divisible by $p$. If $p\mid b$, then $v(t)<0$
for every $v\mid p$. This also proves that at every good place
the reduction of $t$ lies in $k_v\setminus\{0,1\}$.

Condition~\eqref{good} suffices for the model used here. The
representation can be unramified at further places. At a good
place, arithmetic Frobenius acts on $\mu_N$ by raising to the
$q_v$th power. It fixes $K\subset L$, so $q_v\bmod N$ belongs
to $H$. In particular, multiplication by $q_v$ permutes each row.

\subsection{The finite sum}
Fix an algebraic closure $\overline{\Q}$ containing $F$ and $L$.
At a place $v$ above $p$ choose an embedding
$\eta_v:\overline{\Q}\hookrightarrow\overline{\Q}_p$ inducing $v$
on $L$. Let $\rho_v$ be reduction on its valuation ring, with
the residue field identified with $\overline{\F}_p$. Reduction
identifies the group $\mu_{p'}(\overline{\Q})$ of roots of unity
of order prime to $p$ with $\overline{\F}_p^\times$. Write
$\Tw$ for its inverse, $\omega_Q=\Tw|_{\F_Q^\times}$ and
$\iota_v=\eta_v|_K$. Thus $\eta_v\omega_Q$ is the $p$-adic
Teichm\"uller character. For complex values extend
$\jmath:K\hookrightarrow\C$ to an embedding
$\widetilde\jmath:\overline{\Q}\hookrightarrow\C$.

Let $Q$ be a power of $p\nmid N$ such that multiplication by
$Q$ permutes each row. Decompose each row into orbits, keeping
the occurrence number of a repeated parameter fixed. For each
orbit $O$ of length $l$ choose a representative $a_O$.
Put $\sigma_O=1$ in the upper row and $\sigma_O=-1$ in the lower row,
$k=\F_Q$ and $k_O=\F_{Q^l}$. Choose a rational lift
$\widetilde a_O$ of $a_O\in\Q/\Z$ and put
\[
             \theta_O=\omega_{Q^l}^{-\sigma_O(Q^l-1)\widetilde a_O}.
\]
Since $Q^l a_O=a_O$, the exponent is integral. Replacing
$\widetilde a_O$ by $\widetilde a_O+b$ with $b\in\Z$ changes
the exponent by $-\sigma_O(Q^l-1)b$, hence leaves the character
unchanged. More generally, if $m\ge1$ kills $a\in\Q/\Z$, we
write $ma$ in an exponent modulo $m$ for the class of
$m\widetilde a$ in $\Z/m\Z$. We use this convention also
for the deck characters.
Choose a nontrivial additive character $\psi:k\to\overline{\Q}^{\times}$.
For each multiplicative character $\chi:k^\times\to\overline{\Q}^{\times}$,
define
\begin{align}
 D_Q(\chi)&=\prod_O\sum_{w\in k_O^\times}
  \theta_O(w)\,\chi(\Nm_{k_O/k} w)^{\sigma_O}
                    \psi(\sigma_O\Tr_{k_O/k} w),\label{dq}\\
 H_Q(\sA,\sB;x)&=\frac1{1-Q}\sum_{\chi\in\widehat{k^\times}}
              \frac{D_Q(\chi)}{D_Q(\mathbf1)}\,\chi(x)
                         \qquad(x\in k^\times).\label{hsum}
\end{align}
We suppress the subscript on $D_Q$ when the field is fixed.
Each factor in $D_Q(\mathbf1)$ is a Gauss sum. If $\theta_O$
is trivial, the Gauss sum is $-1$, since the sum over the entire field
vanishes and the term at zero is $1$. Otherwise the squared absolute
value of the Gauss sum is $\#k_O$. Indeed, in the product with
its complex conjugate, group the terms by the quotient $u$ of
the two nonzero arguments. The inner additive sum is $\#k_O-1$
for $u=1$ and $-1$ otherwise, and
$\sum_{u\ne1}\theta_O(u)=-1$ over $k_O^\times$.
Thus the quotient in \eqref{hsum} is defined. The formula is
the orbit expression of \cite[Thm.~6.17(1), (50), p.~25]{GPRV}.
Proposition~\ref{compatible} proves independence of the choices
compatible with the given reduction on $K$.

\par\Needspace{16\baselineskip}

\subsection{Descent and automorphy}
\Needspace{12\baselineskip}
\begin{theorem}[Descent and Frobenius traces]\label{main}
For rows satisfying \eqref{D} there is a Chow motive $\MM(z)$ over
$K(z)$ with coefficients in $K$, of rank $n$ and weight $r-1$.
It extends over $U_K$ and has the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For each $\lambda$, its realization on $\pi_1(U_{\bar K})$
is isomorphic over $K_\lambda$ to the degree-$n$ monodromy
representation of \cite[Cor.~3.17 and (18)]{GPRV}, with coefficient
field $K$ and positive local loops as in \eqref{spectra}.
\item For every finite extension $L/K$ and $t\in U(L)$, the varieties
in the construction of $\MM(t)$ have smooth projective models
at every $v$ satisfying \eqref{good}, and their projectors
specialize to those of the residue fiber. For $\lambda\mid\ell$
and such a $v\nmid\ell$, the realization is unramified and
\[
 \tr(\Fr_v^j\mid\vrep)=H_{q_v^j}(\sA,\sB;\rho_v(t))
             \quad(j\ge1),\qquad \vrep=\MM(t)_\lambda .
\]
The equality uses the inclusion $K\hookrightarrow K_\lambda$.
\item Fix a finite extension $L/K$. For each $t\in U(L)$ the
field generated over $\Q$ by the traces of geometric Frobenius
at good places is contained in $K$ and is unchanged by the
omission of finitely many such places. There is a thin subset
$T_L\subset U(L)$ such that the trace field equals $K$ for all
$t\in U(L)\setminus T_L$.
\end{enumerate}
\end{theorem}
Here a thin subset of $U(L)$ is one contained in the union of a finite set and finitely
many images of rational points under generically finite maps of degree
at least two from integral curves over $L$. The construction is
given in \eqref{motive}. Proposition~\ref{localall} also treats
additional unramified places. We make no uniqueness assertion
for a Chow motive with these realizations.

Write $\Sat(\Sigma_v)$ for the normalized Satake conjugacy class.
An unramified character $\chi$ of $L_v^\times$ has parameter
$\chi(\varpi_v)$, where $\varpi_v$ is a uniformizer and
$|\varpi_v|_v=q_v^{-1}$. We use $L$-algebraic in the sense of
Buzzard and Gee \cite[Defs.~2.3.1 and 3.1.1]{BG}. For the general linear group
the exponents of $z$ and $\bar z$ in the archimedean parameter
restricted to $\C^\times$ must be integers. The letter $L$ in this
term refers to the Langlands normalization.

For each good place $v$ choose any coefficient place
$\lambda\mid\ell$ with $v\nmid\ell$. Theorem~\ref{main}\textup{(ii)}
and Newton's identities show that the polynomial $P_{t,v}$ in
\eqref{sat} below belongs to $K[T]$ and is independent of this choice.
The next theorem uses the reciprocity statement of
Theorem~\ref{weak} and the algebraicity assertion of
Proposition~\ref{arch}.

\Needspace{12\baselineskip}
\begin{theorem}[Automorphy over the field of the rows]\label{auto}
Assume \eqref{D}. Fix a finite extension $L/K$, $t\in U(L)$ and
$\jmath:K\hookrightarrow\C$. There is a unique multiset of
$L$-algebraic cuspidal automorphic representations over $L$,
allowing twists of unitary cuspidal representations by real powers
of the determinant norm, with the following properties.
Write $\Sigma_i$ for its distinct isomorphism classes on
$\GL_{b_i}(\A_L)$ and $m_i$ for their multiplicities.
Then $\sum_i m_i b_i=n$. At every $v$ satisfying \eqref{good},
all $\Sigma_i$ are unramified and
\begin{equation}\label{sat}
\jmath P_{t,v}(T)=\prod_i \det(1-T\Sat(\Sigma_{i,v}))^{m_i},
 \qquad P_{t,v}(T)=\det(1-T\Fr_v\mid\vrep)\quad(v\nmid\ell).
\end{equation}
Each $\Sigma_i|\det|^{(r-1)/2}$ is unitary. The multiset has
length one if and only if $\vrep$ is absolutely irreducible for one,
equivalently every, coefficient place $\lambda$.
More precisely, fix $\lambda\mid\ell$, an embedding
$K_\lambda\hookrightarrow\overline{\Q}_\ell$ and a field
isomorphism $\iota:\overline{\Q}_\ell\to\C$ inducing $\jmath$
on $K$. The distinct simple factors $V_i$ of
$\vrep\otimes_{K_\lambda}\overline{\Q}_\ell$ can be indexed
by the $\Sigma_i$, with $\dim V_i=b_i$ and multiplicity $m_i$,
so that at each good $v\nmid\ell$,
\[
  \iota\det(1-T\Fr_v\mid V_i)=\det(1-T\Sat(\Sigma_{i,v})).
\]
\end{theorem}

Thus one multiset works at every good place, including those
above any previously fixed coefficient prime. Its isobaric sum
is $\boxplus_i\Sigma_i^{\boxplus m_i}$. Taking $L=K$ gives the
assertion for every rational $t\ne0,1$. The field $K$ may be
strictly larger than $\Q$. The argument requires neither
regular Hodge numbers nor self-duality, and it is independent
of the local comparisons in Appendix~\ref{local}.

\subsection{Finite-field modularity}
For a finite field $\F_Q$ with $N\mid Q-1$, let
$\mathbf A=(A_1,\ldots,A_n)$ and $\mathbf B=(B_1,\ldots,B_n)$
be the rows of characters of $\F_Q^\times$ given by
\begin{equation}\tag{C}\label{chars}
 A_i=\omega_Q^{-(Q-1)\widetilde\alpha_i},\qquad
 B_i=\omega_Q^{-(Q-1)\widetilde\beta_i}.
\end{equation}
The tildes denote arbitrary rational lifts. For singleton orbits
the upper character in \eqref{dq} is $A_i$ and the lower one
is $B_i^{-1}$. We regard the characters in \eqref{chars} as
complex via $\widetilde\jmath$ or
as $p$-adic via $\eta_v$. We use the two-row function in
\eqref{Mc}, the starred function in Section~\ref{starred},
and the $p$-adic function in \eqref{gmdef}.

\Needspace{12\baselineskip}
\begin{theorem}[Finite-field modularity]\label{ffmain}
Assume \eqref{D}. Let $L/K$ be finite, $t\in U(L)$ and
$\jmath:K\hookrightarrow\C$. Take the multiset
$(\Sigma_i,m_i)_i$ of Theorem~\ref{auto}. At a place $v$
satisfying \eqref{good}, put $p=\operatorname{char}k_v$,
$q=q_v$, $x=\rho_v(t)$ and $S_{i,v}=\Sat(\Sigma_{i,v})$.
For every $j\ge1$, with $Q=q^j$, we have
\begin{equation}\tag{F}\label{finite}
 \jmath H_Q(\sA,\sB;x)=\sum_i m_i\,\tr(S_{i,v}^j).
\end{equation}
If $N\mid Q-1$, the left side is McCarthy's two-row value
\({}_nF_n(\mathbf A;\mathbf B\mid x)_Q\). If in addition $\beta_n=0$,
then
\[
 \jmath H_Q(\sA,\sB;x)
 ={}_nF_{n-1}^{\star}(\mathbf A;B_1,\ldots,B_{n-1}\mid x)_Q .
\]
For odd $p$, without any splitting assumption,
\[
 {}_nG_n[\sA;\sB\mid x^{-1}]_Q=\iota_v H_Q(\sA,\sB;x).
\]
\end{theorem}
In \eqref{finite} one multiset works simultaneously for all good
places and every residue degree. If two rows share an entry,
cancelling it changes the sum in general. Lemma~\ref{cancel6}
evaluates the difference, and Corollary~\ref{ffoverlap} gives the
corresponding automorphic formula. The constituents in that formula
may have different weights.

\subsection{Local parameters and change of field}

Fix disjoint rows as in \eqref{D}, a finite extension $L/K$,
$t\in U(L)$ and $\jmath:K\hookrightarrow\C$. At a coefficient
place $\lambda\mid\ell$ choose the embeddings of
Theorem~\ref{auto}. Write $V_{i,\lambda}$ for the simple
$\overline{\Q}_\ell$-isomorphism class indexed by $\Sigma_i$,
with the comparison $\iota$ understood. At a good $v$ put
$S_{i,v}=\Sat(\Sigma_{i,v})$. The index is global, even if
two local parameters coincide.
Write $\rec_v$ for the classical local Langlands parameter, normalized
as in \eqref{sat}, with a uniformizer corresponding to geometric
Frobenius. At finite places we use Weil--Deligne pairs $(R,N)$.
Above $\ell$ we form $\WD_v$ from potentially semistable periods.

\Needspace{8\baselineskip}
\begin{theorem}[Local compatibility of each constituent]\label{labeled}
Let $L,t,\jmath,\lambda$ and $\iota$ be as in
Theorem~\ref{auto}. For each simple factor $V_{i,\lambda}$
and every finite place $v$ of $L$, including $v\mid\ell$,
there is an isomorphism
\begin{equation}\label{labelpair}
    \iota\WD_v(V_{i,\lambda})\simeq\rec_v(\Sigma_{i,v}).
\end{equation}
It intertwines the Weil actions and the monodromy operators
before Frobenius semisimplification.
\end{theorem}

In a reducible specialization, Theorem~\ref{full} identifies the
direct sum of the local parameters. Theorem~\ref{labeled} identifies
the summand belonging to each global isomorphism class. It makes
no choice among isomorphic copies and gives no information about
extension classes.

In the \hyperref[proof:labeled]{first proof} we apply
Proposition~\ref{away}, which uses \cite{GLN,SuthBridge} at
places away from the coefficient prime. If $v\mid\ell$, we
keep $\Sigma_i$ fixed and change that prime by
Lemma~\ref{pairtransfer}\textup{(i)}.
The \hyperref[proof:labeledalt]{second proof} uses the functional
equation for finite twists established in Section~\ref{spectralroute}.
The spectral theorem underlying \cite{Core} supplies the factors
above $\ell$ directly, independently of \cite{GLN,SuthBridge}.
Section~\ref{commoninput} explains why the reciprocity theorem
\cite{Core} and the companion theorem \cite{Comp} rely on the same
comparison.

Let $\Pi_{t,L}=\boxplus_i\Sigma_i^{\boxplus m_i}$. We regard
lists as multisets of isomorphism classes. Their local parameters
are the direct sums with multiplicities. Fix $E\subset\bar L$
finite over $L$. Use the same coefficient embedding and $\iota$
over both fields. At finite places $w\mid v$ choose compatible
prolongations. At infinity choose $\tau':E\hookrightarrow\C$
representing $w$ and use $\tau=\tau'|_L$ to represent $v$.
Write $\operatorname{Res}_{w/v}$ for restriction to the local
Weil group, retaining $N$ at finite places. For complex $w$
above a real $v$ this is restriction from $W_\R$ to $W_\C$.
For a list $\Pi$ over $L$, write $\operatorname{BC}_{E/L}(\Pi)$
for a list of cuspidal representations over $E$ whose local
parameters are these restrictions at all places, whenever it
exists and is unique.

\Needspace{12\baselineskip}
\begin{theorem}[Base change]\label{basefield}
Let $L,t,\jmath$ be as in Theorem~\ref{auto}. For every
finite extension $E/L$ the base change exists and satisfies
\[
       \operatorname{BC}_{E/L}(\Pi_{t,L})=\Pi_{t,E}.
\]
More precisely, write $\Theta_j$ for the distinct cuspidal classes
over $E$ in this list and $W_{j,\lambda}$ for the corresponding
simple factors. There are nonnegative integers $c_{ij}$ independent
of the coefficient place and the comparisons inducing $\jmath$,
such that
\begin{align}
 V_{i,\lambda}|_{G_E}&\simeq
              \bigoplus_j W_{j,\lambda}^{\oplus c_{ij}},\label{resclasses}\\
 \operatorname{Res}_{w/v}\rec_v(\Sigma_{i,v})&\simeq
       \bigoplus_j\rec_w(\Theta_{j,w})^{\oplus c_{ij}}
                         \qquad(w\mid v).\label{bcloc}
\end{align}
The base change of $\Sigma_i$ is cuspidal precisely when
$V_{i,\lambda}|_{G_E}$ is irreducible. The matrices $(c_{ij})$
multiply in towers.
\end{theorem}

At each finite place the \hyperref[proof:basefield]{first proof}
applies Proposition~\ref{away} over both fields with a coefficient
prime different from the residue characteristic. The
\hyperref[proof:basefieldalt]{second proof} applies the
\hyperref[proof:labeledalt]{alternative argument for Theorem~\ref*{labeled}}
over both fields, including at places above a fixed coefficient
prime. Only the first uses \cite{GLN,SuthBridge}.

The multiplicity of $\Theta_j$ in $\Pi_{t,E}$ is
$\sum_i m_i c_{ij}$. The entire list is cuspidal exactly when
$\vrep|_{G_E}$ is absolutely irreducible. No normality or
solvability assumption on the extension is needed. For
$t\in\Q\setminus\{0,1\}$ one may start over $K$ and pass to
$KM$ for any number field $M$. This concerns extension from $K$,
and gives no descent to $\Q$ when $K\ne\Q$.

For comparison, the cyclic towers in \cite[Lem.~5.7, pp.~27--28]{TrOdd}
preserve cuspidality in rank two under a residual absolute
irreducibility hypothesis over the top field. For the effective
systems attached to the disjoint pairs $(h,-h)$ and $(c,-c)$,
\cite[Thm.~1.2, p.~3]{TrWild} gives a cuspidal representation of parallel weight two
over every finite totally real extension of $\Q(\zeta_N)^+$,
where $N$ is the least common denominator. Theorem~\ref{basefield}
also describes the constituents when restriction destroys
irreducibility.

\Needspace{9\baselineskip}
\begin{corollary}[Values over residue field extensions]\label{extsum}
With the notation of Theorem~\ref{basefield}, let $v$
satisfy \eqref{good} and fix $w\mid v$ in $E$. Put
$p=\operatorname{char}k_v$, $q=q_v$ and $f=[k_w:k_v]$.
Use one embedding into $\overline{\Q}_p$ inducing $w$ for both
reductions and view $x=\rho_v(t)$ in $k_v\subset k_w$.
For every $h\ge1$,
\[
 \jmath H_{q^{fh}}(\sA,\sB;x)
   =\sum_i m_i\,\tr(S_{i,v}^{fh})
   =\sum_j\Big(\sum_i m_i c_{ij}\Big)
                   \tr\bigl(\Sat(\Theta_{j,w})^h\bigr).
\]
This holds also when $w/v$ is ramified.
\end{corollary}

\section{Two covers and their compactifications}\label{covers}

The quotient of Gauss sums in \eqref{hsum} suggests two covers.
The first depends on $z$ through a single equation among the
coordinates. The second is constant in $z$ and accounts for the
denominator $D_Q(\mathbf1)$. We construct both covers over
\[
 S=\operatorname{Spec}\OO_K[1/N,z,z^{-1},(1-z)^{-1}].
\]
The two schemes and their deck groups are already defined over $\Z[1/N,z,z^{-1},(1-z)^{-1}]$. We adjoin the $N$th
roots of unity when we separate the character spaces. Write $X_i$
for the upper coordinates and $Y_j$ for the lower coordinates.
With the exponent convention of Section~\ref{results}, set
\[
   f(X,Y)=\sum X_i^N-\sum Y_j^N,\qquad
   c=(-N\alpha_1,\ldots,-N\alpha_n,N\beta_1,\ldots,N\beta_n)
        \in(\Z/N\Z)^{2n}.
\]
A deck transformation multiplies the root coordinates by roots
of unity. For its pullback action on cohomology we select the
character $\chi_c(\eta)=\prod_k\eta_k^{c_k}$. The signs in $c$
agree with those of the exponents in \eqref{dq}. There are
$m=2n-r$ nonzero entries of $c$.

\firststep{The numerator}
Impose the product equation
\begin{equation}\label{prod}
                     \prod_j Y_j^N=z\prod_i X_i^N .
\end{equation}
If $\eps=1$, let $V$ be the locus in $\Gm^{2n}$ defined by
\eqref{prod} and $f=1$. If $\eps=0$, impose \eqref{prod} and $f=0$
in the projective torus $\Gm^{2n}/\Gm$, where $\Gm$ acts by
simultaneous scaling. In the latter case \eqref{D} forces $n\ge2$,
since for $n=1$ the equality $\delta=0$ would give $\alpha_1=\beta_1$.
The construction below gives relative dimension $d=2n-3+\eps$.
The group $G$ is $\mu_N^{2n}$ in the affine case, and its quotient
by the diagonal in the projective case. In the latter case
$\sum c_k=0\bmod N$, so $\chi_c$ factors through $G$.

\subhead{The normalizing cover}
For the second cover $V_J$, omit \eqref{prod} and delete the
coordinates whose labels in $c$ vanish. Use $f$ for the resulting
signed sum, with the same convention $f=1$ in the affine case and
$f=0$ in the projective case. We use the deck group of the remaining
coordinates and the restriction of $\chi_c$ to that group.
The relative dimension is $e=m-2+\eps$. If $\delta=0$, the
nonzero labels sum to zero modulo $N$, so at least two remain.
If $m=1$, then $\eps=1$ and $V_J$ consists of the $N$th roots
of a nonzero constant.
The projective compactification $J$ is the signed Fermat hypersurface
\[
                 f=W^N\quad(\eps=1),\qquad f=0\quad(\eps=0)
\]
in $\PP^m$ or $\PP^{m-1}$, respectively. The affine chart is $W=1$.
Smoothness follows from invertibility of $N$. The difference
\begin{equation}\label{dims}
                   d-e=r-1
\end{equation}
accounts simultaneously for the weight and for the sign in the trace.

\subhead{The power maps}
For either cover put $x_i=X_i^N$ and $y_j=Y_j^N$ for the retained
coordinates. We call the open scheme defined by the corresponding
equations in $x_i,y_j$ the \emph{power quotient}. The map to it is
a finite \'etale $G$-torsor, where $G$ denotes the deck group of
the cover in question. Indeed, the map is the base change of the
$N$th power isogeny on the affine or projective torus, and $N$
is invertible on $S$. In particular, defining $V$ requires no
choice of an $N$th root of $z$. Both opens are affine over $S$,
since each is closed in a split torus.

\Needspace{7\baselineskip}

\subsection{A toric compactification}

\begin{lemma}\label{fan}
Let $s$ be a unit on the base. The locus $\prod_jY_j=s\prod_iX_i$
in the projective torus admits a smooth projective toric
compactification $B_s$ with a morphism to $\PP^{2n-1}$ extending
the inclusion. For $n>1$ every toric boundary divisor corresponds
to a ray $v_{ij}$ whose one-parameter subgroup scales $X_i$ and
$Y_j$ simultaneously.
\end{lemma}
\Needspace{4.5\baselineskip}\begin{proof}
\openingstep{The restricted fan} Divide one lower coordinate by $s$ to reduce to $s=1$. For $n=1$
the torus is a point. Otherwise its cocharacter lattice is
\[
 \Lambda=\{(u,v)\in\Z^{2n}:\textstyle\sum u_i=\sum v_j\}/
                 \Z(1,\ldots,1).
\]
Restrict the fan of projective space to $\Lambda\otimes_\Z\R$ and represent
each class by the vector whose minimum coordinate is zero. A cone
is determined by the sets $I$ of upper indices and $J_0$ of lower
indices at which the entries are allowed to be positive. At least
one coordinate is omitted. For a nonzero cone the balancing
condition forces both sets to be nonempty. The slice on which
each row sums to one is
$\Delta_{I}\times\Delta_{J_0}$, with vertices
$v_{ij}=e_i+e'_j$ modulo the diagonal.

\subhead{The staircase triangulation} Fix an ordering of each row.
We give the construction of the staircase triangulation
\cite[Prop.~5.2, p.~16]{BCM} in a form that also proves projectivity.
A vector of the cone gives the row and column sums of a nonnegative
matrix $(a_{ij})$ on $I\times J_0$. Writing the vector as
$\sum a_{ij}v_{ij}$, minimize the cost $-\sum ij a_{ij}$ over
all such matrices. The feasible set is nonempty and compact.
If $i<i'$ and $j<j'$, moving mass $b>0$ from each of $(i,j')$
and $(i',j)$ to $(i,j)$ and $(i',j')$ preserves the margins and
lowers the cost by $b(i'-i)(j'-j)$. Thus a minimizer has no crossing
pair of positive entries. The intersection of the first remaining
row and column must then contain the smaller of their two margins.
Deleting each exhausted row or column and repeating determines the
minimizer uniquely. Its possible supports give the staircase cones.
Zero margins simply delete rows or columns, so the subdivisions
agree on the common faces.

\subhead{Smoothness and projectivity} View the support of a maximal
staircase as a bipartite graph on $I\amalg J_0$. It is a spanning
tree, since each step after the first edge introduces one new vertex.
At a leaf, the prescribed margin determines the coefficient of the
incident edge. Subtract this coefficient from the opposite margin
and remove the leaf. For integral balanced margins the procedure
gives unique integral coefficients, since the final two margins agree.
Thus the ray vectors form a basis of the balanced lattice on this
support. To see that this sublattice of $\Lambda$ is saturated, set
one omitted coordinate to zero to choose the representative. The
other omitted coordinates must also vanish, which cuts out the
kernel of a map to a free abelian group.
Thus the subdivision is smooth and introduces no rays. The minimum
cost is convex on each old cone, since a convex combination of
feasible matrices is feasible for the corresponding margins.
The cost is linear on each staircase cone by the leaf calculation.
Two distinct maximal staircases have a crossing pair in their
union, so a positive mixture of their interior minimizers cannot
minimize the cost. This proves that the staircase cones are exactly
the maximal cones of linearity within each old cone. Adding a
sufficiently large multiple of the convex
support function of the restricted projective fan makes it strictly
convex on the refinement. Indeed the old convex function is minus the
minimum coordinate after setting one fixed coordinate to zero. It has
a strict bend across each old wall, and there are finitely many walls.
Write $h$ for the resulting function, taking the multiple integral.
The fan is complete, and on each maximal cone $\sigma$ the function
$-h$ is given by an element $m_\sigma$ of the dual lattice
$M=\operatorname{Hom}(\Lambda,\Z)$. These linear forms give Cartier
data. In the convention of Cox, Little and Schenck the
strictly convex support function is $-h$. The lattice inclusion is
compatible with the projective fan, since the new fan refines its
restriction. These are the ampleness and morphism criteria of
\cite[Thms.~6.1.14 and 3.3.4(a), pp.~271 and 126 of the 2010 manuscript]{CLS} over $\C$.

We give the integral construction as well. Let $P_0$ be the convex
hull of the $m_\sigma$ in $M\otimes\R$. The minimum of the linear
forms $m_\sigma$ is $-h$, and the region on which $m_\sigma$ attains
the minimum is precisely $\sigma$. The cone generated by
$P_0-m_\sigma$ is therefore $\sigma^\vee$, by duality of polyhedral
cones. Replace $P_0$ and all its vertices by the same sufficiently
large integral multiple. Then $P_0-m_\sigma$ contains the dual
basis to the primitive generators of each maximal cone $\sigma$.
Indeed, each of these finitely many basis vectors belongs to a
positive multiple of the indicated translated polytope.

Take the Proj of the graded $\Z$-subalgebra of $\Z[M][T]$ generated
by the degree-one monomials $Z_m=\chi^mT$ for $m\in P_0\cap M$.
The vertex charts cover it.
In fact, expressing $m$ as a rational convex combination of vertices
and clearing denominators expresses a positive power of $Z_m$ as a
product of vertex monomials. The chart at $m_\sigma$ has ring
$\Z[\sigma^\vee\cap M]$, since the differences $m-m_\sigma$
generate the semigroup by the dual basis calculation. Two charts
meet by inverting the character of the difference of their vertices,
whose exponent vanishes on the common face and is positive
elsewhere on the first cone. These are the smooth
affine charts of the required toric scheme. On each chart the ratios
of all coordinates to an omitted one are regular characters on the
torus extending to monomials on the chart, since their exponents
are nonnegative on $\sigma$. They define compatible maps to the
charts of projective space. Base change and multiplication of the
chosen lower coordinate by $s$ give the asserted morphism.
\end{proof}

In a chart with an omitted coordinate as reference, the ratios
are monomials times units. A coordinate vanishes on a toric orbit
exactly when its entry in a relative interior vector is positive.
The subgroup of a ray fixes the dense orbit of the corresponding
divisor and hence the whole divisor pointwise.

\subsection{Transversality and the boundary}

Let $S'\to S$ be the finite \'etale cover defined by $s^N=z$.
Over $S'$ take $B_s$ as in Lemma~\ref{fan}, and let $\mathcal L$
be the pullback of $\OO(1)$ from projective space. We regard
$B_s$ as an $S$-scheme by composition. In a geometric fiber
this retains all $N$ choices of $s$, as required for the action
of the deck transformations that change $s$.

\Needspace{4\baselineskip}
\begin{lemma}\label{smooth}
The section $f$ of $\mathcal L^{\otimes N}$ cuts a smooth relative divisor on $B_s$,
transverse to all torus strata, allowing the empty divisor.
\end{lemma}
\begin{proof}
In the dense torus, use a logarithmic tangent vector $(u_i,v_j)$
with $\sum u_i=\sum v_j$, modulo simultaneous scaling. At a zero
of $f$, the differential divided by $N$ is
$\sum X_i^N u_i-\sum Y_j^N v_j$. It descends to the quotient
because $f=0$. If it vanished on the balanced tangent space, it
would be a multiple of the linear form $\sum u_i-\sum v_j$.
All $X_i^N$ and $Y_j^N$ would then be equal. Equation~\eqref{prod}
would force $z=1$, excluded on $S$. The argument is valid even
when the residue characteristic divides $n$.

On a proper toric orbit the nonvanishing homogeneous coordinates
are the complement of the positive support of an interior vector
of its cone. At least one upper and one lower coordinate vanish.
The map from this orbit to the projective torus on the surviving
coordinates is smooth. Indeed, an integral vector on the surviving
coordinates extends to a balanced vector by adjusting one vanished
coordinate. This proves surjectivity on cocharacter lattices, since
the span of the orbit cone maps to zero on the surviving coordinates.
In particular the differential is surjective in every characteristic.
On the smaller torus a signed sum of $N$th powers is smooth on its
zero set, by varying a single nonzero coordinate before quotienting.
If only one coordinate survives there are no zeros. This proves the
claim on every geometric fiber.
\end{proof}

\firststep{The smooth projective model} For $\eps=0$ put $X=(f=0)\subset B_s$. For $\eps=1$ let $X$ be the
cyclic cover in the total space of $\mathcal L$ with equation $W^N=f$. It is
finite over $B_s$ by the monic equation, and smooth by the lemma and the
Jacobian criterion. In the chart $W\ne0$ divide the homogeneous coordinates
by $W$. Restrict now to the dense torus and, when present, to $W\ne0$.
The resulting open is $V$ since $s=\prod Y_j/\prod X_i$ there.
Transversality precludes a component in the toric boundary, and the
branch locus has positive codimension when nonempty. In the projective
case choose $u_i\ne0,1$ with $\prod u_i=z$ over an algebraically closed
field. This is possible because $n\ge2$ and the finitely many
excluded equations cut out proper closed subsets of the product
torus. Put $y_i=u_i x_i$. The hyperplane
$\sum(1-u_i)x_i=0$ lies in no coordinate hyperplane and therefore
contains a point with every $x_i\ne0$. Taking $N$th roots gives a
point of $V$. In the affine case the same argument with right side
one works also for $n=1$, when $u_1=z$. Thus $X$ is smooth and
projective over $S$ of relative dimension $d$.

\subhead{Deck transformations}
Coordinate scalings move $s$ by $\prod\eta_{Y_j}/\prod\eta_{X_i}$ and
extend by the torus action after the indicated trivialization. They
preserve $f$ with its natural linearization, keeping the extra homogeneous
coordinate $W$ fixed. Over $v_{ij}$ joint scaling acts trivially also
on the fiber of $\mathcal L$, since at least one surviving homogeneous coordinate
is unchanged. Its character exponent is $N(\beta_j-\alpha_i)\ne0\bmod N$.
For $W\ne0$, taking the affine representative divides each root
coordinate by $W$, so joint scaling still has the stated action.
The remaining boundary, $W=0$ when present, is fixed by scaling all
root coordinates together, of exponent $N\delta\ne0\bmod N$.
Indeed the induced action on $B_s$ is the identity and over the
branch locus the cyclic cover has a unique geometric point in each
fiber. We use reduced boundaries throughout.

\section{Descent of the Chow projector}\label{descent}

The group $H$ acts both on the roots of unity defining the deck
transformations and on the coefficients of the character projector.
The sum of the conjugate projectors is fixed under each action.
Its image, however, contains all the conjugate character spaces.
We shall isolate one copy by taking invariants under a group of
coordinate permutations. Since a permutation of the open variety
need not extend to the compactification, we first determine the
action of correspondences supported on the boundary.

\subsection{The character projector}

Let $(Y,V_Y)$ be either $(X,V)$ or $(J,V_J)$. For $J$, the
subgroup scaling a vanished coordinate fixes the corresponding
coordinate divisor pointwise. Its character exponent is nonzero
because we deleted the zero labels. For the divisor $W=0$ we use
the diagonal subgroup as for $X$. Thus in both cases the boundary
is a finite union of deck-stable closed sets, each fixed pointwise
by a subgroup on which the selected character is nontrivial. In the
case of $X$ we take the union of the divisors of a given ray over
all values of $s$.

Take a characteristic-zero base containing $F$, or first pass to a
splitting field of $\mu_N$ in a good fiber. Identify the geometric
roots with those of $F$ using the chosen place. With $F$ coefficients set
\[
     p_c=\frac{1}{|G|}\sum_{\eta\in G}\chi_c(\eta)^{-1}\eta^*,
              \qquad P=\sum_{h\in H}p_{hc}.
\]
Here $\eta^*$ denotes the transposed graph. For $J$ we use the
shortened list of labels. If $hc=h'c$, then $h-h'$ is divisible
by the order of each nonzero parameter. Their least common multiple
is $N$, so $h=h'$ in $H$. Thus the $p_{hc}$ are pairwise orthogonal
idempotents by character orthogonality. An element $u\in H$ acting
on the base alone sends $p_c$ to $p_{u^{-1}c}$, as one sees by
substituting $\eta^u$ for $\eta$. Acting on the coefficients alone,
it sends $p_c$ to $p_{uc}$. Consequently $P$ is defined over $K$
with coefficients in $K$. More explicitly, the
coefficients of the orbit sum are in $K$ and its invariant cycle class
descends by corestriction divided by $[F:K]$. Here the generic extension is $F(z)/K(z)$.
For a specialization over $L$ one uses the finite \'etale algebra
$F\otimes_K L$, retaining every factor. Its total degree is $[F:K]$,
even when $[FL:L]$ is smaller. Restriction followed by transfer
multiplies by this total degree, and the reverse composition is the
sum of the $H$-translates. These identities justify descent and
injectivity with rational coefficients.
In the special fiber the same argument uses the pullback of
$\operatorname{Spec}\OO_F[1/N]\to\operatorname{Spec}\OO_K[1/N]$.
To distinguish the two actions, fix a geometric deck transformation
$\eta$. Its coefficient in $P$ is
\[
       |G|^{-1}\sum_{h\in H}\chi_c(\eta)^{-h}\in K.
\]
Changing the identification of the geometric roots by an element
of $H$ merely permutes this sum. This gives the same coefficients
on the residue fiber, with the coefficient field still of
characteristic zero.

\Needspace{4\baselineskip}
\begin{lemma}[Boundary annihilation]\label{kill}
If a correspondence on $Y$ is supported on the boundary in either
factor, applying $P$ on that factor kills its Chow class. The same is
true with an arbitrary other smooth projective factor. For every
geometric fiber and every $\ell$ invertible there,
\[
    P H^i_c(V_Y)\ \xrightarrow{\;\sim\;}\ P H^i(Y)
                 \ \xrightarrow{\;\sim\;}\ P H^i(V_Y).
\]
The groups vanish unless $i=\dim Y$ on that fiber.
\end{lemma}
\begin{proof}
It suffices by transfer to work over a finite splitting extension.
An irreducible cycle with the indicated support lies over a single
member of the boundary cover. Let $D_0$ be the subgroup fixing
that member pointwise. On the specified factor both pushforward
and pullback by any $\eta\in D_0$ fix the cycle. In the sum
defining $p_{hc}$, group the terms by cosets of $D_0$. The scalar
on each coset contains
$\sum_{\eta\in D_0}\chi_c(\eta)^{\pm h}=0$.
This proves the assertion on cycles and hence on their classes.
The two signs account for the transpose in the input factor.
For cohomology, resolve the constant sheaf of the boundary by the
alternating complex of sheaves on the closed intersections. At a
point of the boundary this is the augmented cochain complex of
the simplex on the members containing the point, hence is exact.
Each intersection is fixed pointwise by the subgroup attached to
any one of its members. The same character sum therefore annihilates
its cohomology. Applying the exact projector $P$ to the resulting
spectral sequence gives zero on the boundary. Localization yields
the first isomorphism. Applying this argument to the inverse
characters and taking Poincar\'e duals gives the second.
The opens are smooth and affine. Affine vanishing kills ordinary
cohomology above the dimension, and duality kills compactly
supported cohomology below it, component by component
\cite[Thms.~15.1 and 24.1(b), pp.~105, 144]{Milne}. First work
with finite coefficients, then pass to the inverse limit of the
finite groups and invert $\ell$ before applying the idempotents.
\end{proof}

\subsection{Averaging over permutations}\label{avgsec}

\firststep{The permutation action} Label repeated occurrences of
a parameter in each row by consecutive integers. For $u\in H$ let
$\tau_u$ carry a coordinate of label $a$ to that of label $ua$
in the same row with the same occurrence number. The equality
$c_{\tau_u(i)}=uc_i$ holds in $\Z/N\Z$. Let $R_u$ move the old
coordinate $i$ to the position $\tau_u(i)$. These permutations
act on $V_Y$ over the base and fix every zero label. On $V$ they
preserve $s$ but can change the staircase triangulation.
Let $C_u$ be the closure of the transposed graph of $R_u$ on $Y$.
Define
\begin{equation}\label{project}
       T_u=P C_u P,\qquad Q_Y=\frac1{|H|}\sum_{u\in H}T_u .
\end{equation}

\Needspace{4\baselineskip}
\begin{proposition}\label{avg}
The class $Q_Y$ is a Chow projector over the original field with
coefficients in $K$. On passing to $F$ and extending coefficients, its
image identifies via $p_c$ with the single $c$-summand.
\end{proposition}
\begin{proof}
Let $(\tau_u\eta)_{\tau_u(i)}=\eta_i$.
Then $R_u\eta=(\tau_u\eta)R_u$ and
\[
 \chi_c(\tau_u\eta)=\prod_i\eta_i^{c_{\tau_u(i)}}
                  =\prod_i\eta_i^{u c_i}=\chi_{uc}(\eta).
\]
Substituting $\tau_u\eta$ for the summation variable in $p_c$
and using $R_u^*(\tau_u\eta)^*=\eta^*R_u^*$ gives
$R_u^*p_c=p_{uc}R_u^*$ on the open. Composition with a deck
automorphism translates the graph closure to the closure of the
translated graph. Consequently $C_u p_{hc}=p_{uhc} C_u$ on $Y$ and
$PC_u=C_uP$. In particular $T_u=PC_u$.

The closure meets $Y\times V_Y$ in the transposed graph on
$V_Y$, since the graph of the morphism $V_Y\to Y$ is closed
there by separatedness. Applying the same argument to the inverse
permutation gives the assertion over the other endpoint. In the
relative triple product the two graph conditions over either open
endpoint force all three coordinates into $V_Y$. There the two
equations specify the two successive images of the free coordinate.
They form transverse graph conditions on a smooth triple product,
so the intersection has multiplicity one and projects isomorphically
onto the graph of the composite. The refined intersection commutes with flat restriction to
the open, and the projection is proper even after this base
change. For the composition formula over a field and the
compatibility of refined Gysin maps with restriction, see
\cite[Def.~16.1.1, pp.~305--306, and Thm.~6.2(b), p.~98]{Fulton}.
Restricting just the output to $V_Y$ therefore gives zero for
$C_u C_v-C_{uv}$. By localization
\cite[Prop.~1.8, p.~21]{Fulton}, this difference is represented
by a cycle supported on $Y\times(Y\setminus V_Y)$.
Lemma~\ref{kill} gives $P(C_u C_v-C_{uv})P=0$. As each $C_u$
commutes with $P$, this proves $T_uT_v=T_{uv}$. Also $C_1$ is
the diagonal by density, so $T_1=P$. Each element of $H$ occurs
$|H|$ times as a product $uv$, whence $Q_Y^2=Q_Y$.

To identify the image, put $I_c=\sum_u T_u p_c$. We have
$Q_Y I_c=I_c$ by reindexing the sum. Since the stabilizer of $c$
is trivial, $p_cT_up_c=0$ unless $u=1$, so $p_c I_c=p_c$.
Conversely, $T_{u^{-1}}Q_Y=Q_Y$ and
$T_u p_c T_{u^{-1}}=p_{uc}$. It follows that
$I_c Q_Y=\sum_u p_{uc}Q_Y=P Q_Y=Q_Y$. These identities in the
Chow ring of correspondences prove the assertion.
\end{proof}

\subhead{Descent of a single summand}
For the generic fiber, after extension to $F(z)$ with $F$
coefficients, the morphisms
$p_c Q_Y$ and $\sum_u T_u p_c$ exhibit the isomorphism
\[
                 (Y,Q_Y,0)_{F(z),F}\simeq (Y_{F(z)},p_c,0).
\]
This identity is in the Chow category. The proof used equality of
cycles modulo rational equivalence, before any realization functor.
In particular the averaging does not multiply the desired rank by
$|H|$. The same argument works for $J$, since deleting the coordinates
whose labels are zero leaves the least common denominator unchanged.

\subsection{Specialization of the correspondences}\label{specialization}
The fiber of the closure of a graph may differ from the closure of
the graph on that fiber. We prove that the two correspondences
induce the same endomorphism after projection by $P$.

We first work over the smooth curve $U_K$. For $Y/U_K$ smooth and
projective of relative dimension $a$, the relative endomorphism
ring is $\CH^a(Y\times_{U_K}Y)\otimes_\Z K$. Since $Y$ need not be
proper over $K$, we recall the composition law over the base.
For $i<j$, let $p_{ij}$ project a
fiber power of $Y$ over $U_K$ onto the indicated factors. Put
\[
 C'\circ C=(p_{13})_*\bigl(p_{12}^* C\cdot p_{23}^* C'\bigr).
\]
All fiber powers are smooth over $K$ and all the projections are
smooth and proper by base change. The product is the ordinary
intersection product on a smooth $K$-scheme. Its codimension is
$2a$, and proper pushforward lowers this by $a$. By flat base
change for proper pushforward and the projection formula,
both ways of composing a third class $C''$ on the left give
\[
 (p_{14})_*\bigl(p_{12}^* C\cdot p_{23}^* C'
                          \cdot p_{34}^* C''\bigr)
\]
on using the fourth fiber power. The relative diagonal is the
identity, since intersecting with either pulled-back diagonal
identifies two successive factors. On the open output the two
graph conditions are transverse in the relative directions.
Localization and the character sum in Lemma~\ref{kill} apply
unchanged to the resulting relative cycles. Thus \eqref{project}
defines an idempotent over the curve. Restricting its graph
closures to the generic point recovers the original projector.

\Needspace{4\baselineskip}
\begin{lemma}\label{spec}
Let $L/K$ be finite and $t\in U(L)$. The refined restriction of
$Q_Y$ to $t$ equals the projector obtained from the graph closures
on $Y_t$. At every $v$ satisfying \eqref{good}, specialization of
this projector gives the one constructed on the residue fiber.
\end{lemma}
\begin{proof}
In the first assertion $t$ is a Cartier divisor on the smooth
curve $U_L$. In the second, \eqref{good} makes $N,t,1-t$ units in
$\OO_{L,v}$. Hence the map $z\mapsto t$ gives a smooth projective
model by base change from $S$. In the first case we may work over
the local ring of the curve at $t$. In both cases the base is now
a discrete valuation ring, and the closed fiber is a regular
immersion of codimension one with trivial normal bundle. The
specialization of a cycle on the generic fiber is the Cartier
pullback of its closure. For a horizontal integral cycle this
is the fundamental cycle of the scheme-theoretic special fiber,
with lengths at its generic points as multiplicities
\cite[\S20.3, pp.~398--399]{Fulton}. For the cycle formula and
its compatibility with rational equivalence, see
\cite[Tags \href{https://stacks.math.columbia.edu/tag/02T8}{02T8} and \href{https://stacks.math.columbia.edu/tag/02TO}{02TO}]{Stacks}.
By localization \cite[Tag \href{https://stacks.math.columbia.edu/tag/02RX}{02RX}]{Stacks}, two closures
of representatives of the same class differ modulo rational
equivalence by a cycle supported on the special fiber. The Gysin
pullback of such a cycle vanishes by the self-intersection formula
\cite[Tag \href{https://stacks.math.columbia.edu/tag/0F95}{0F95}]{Stacks}, since the divisor of a uniformizer has
trivial normal bundle. Thus specialization is well defined. For restriction at $t$ it
also agrees with the Cartier pullback of any given extension of
the class to the curve.

We may check both equalities after
splitting the roots of unity. In the second case the extension
required is unramified since $v(N)=0$. An \'etale base change
commutes with the Cartier pullback by flatness. It also preserves
the horizontal closure, since that closure is flat over the
discrete valuation ring and its generic fiber remains schematically
dense. Restriction is injective
by the transfer identity of Section~\ref{descent}. More explicitly,
$\OO_F[1/N]$ over $\OO_K[1/N]$ is a finite \'etale $H$-torsor
since the cyclotomic extension is unramified away from $N$. Pull it
back first to the local ring and then to the residue field. In
each case the sum over the full torsor is invariant, and the transfer
identities hold after this base change. No embedding of a number
field into the residue field is being used.

A deck graph is the graph of an automorphism over the whole base.
Consequently $P$ specializes term by term, and multiplication on
either side by $P$ commutes with restriction and specialization.
Indeed it is just a sum of translates with constant coefficients.
Over the open output the closure of $C_u$ is the graph of a morphism
into the open. This graph is closed there by separatedness and is
smooth over the base. Its restriction has multiplicity one. The
difference between the restricted correspondence and the new graph
closure is therefore represented by cycles supported over the output
boundary. This reasoning applies also to specialization over the
discrete valuation ring, since the graph on the open is flat there.
Multiplication on the output by $P$ kills that difference by
Lemma~\ref{kill}. Now use $T_u=PC_u$ and average. In particular the
argument requires no composition law for arbitrary cycles on a
mixed-characteristic total space.
\end{proof}

For the product projector in \eqref{motive}, take exterior products
and transpose in the second factor. These operations commute with
the stated restrictions. Over the valuation ring this also follows from
\cite[Prop.~20.3 and Cor.~20.3, p.~399]{Fulton}, since both
projections are smooth and the product is smooth over the ring.
Indeed the two horizontal closures are flat, so their product is
flat and its special fiber has the exterior product cycle. The identity can
also be checked after projecting in both factors, using the same
open restriction as in the lemma.

\subsection{The motive and its realizations}\label{frob}

In the contravariant convention the normalized object is
\begin{equation}\label{motive}
 \begin{split}
 \MM&=(X,Q_X,0)\otimes (J,Q_J,0)^\vee\\
    &=(X\times J,\ Q_X\boxtimes{}^t Q_J,\ e).
 \end{split}
\end{equation}
For an endomorphism correspondence we take the first factor as
input and the second as output. Poincar\'e duality identifies the
image of $\,{}^t Q_J$ on $H^i(J)$ with the dual of the $Q_J$ image on
$H^{2e-i}(J)$ twisted by $(-e)$. Thus K\"unneth and Lemma~\ref{kill}
leave just degree $d+e$ before the twist. Twisting by $(e)$ gives
weight $d+e-2e=r-1$. The projected $J$-realization is a line by
Lemma~\ref{rankopen} below. This construction needs no cancellation of
a rank-one object in the Chow category.

For $\lambda\mid\ell$ fix an embedding of $K_\lambda$ in
$\overline{\Q}_\ell$. To split the deck action choose an embedding
of $F$ extending the induced embedding of $K$. We use it for the
coefficients of the projectors throughout the trace calculation. On $S[1/\ell]$ the projected cohomology
of each compactification is lisse by smooth proper base change
\cite[Tag \href{https://stacks.math.columbia.edu/tag/0GLI}{0GLI}]{Stacks} and
the deck idempotent $P$. On adjoining the roots of unity, the map
from compactly supported cohomology of the open to the cohomology
of the compactification is an isomorphism on the $P$-summands
of every geometric stalk by Lemma~\ref{kill}. Here we apply base
change for $!$ \cite[Tag \href{https://stacks.math.columbia.edu/tag/0GK0}{0GK0}]{Stacks} first with
$\Z/\ell^j$ coefficients. The finite stalk cohomology groups
satisfy the Mittag--Leffler condition. For clarity when $\ell$
divides $|G|$, work over the integers of a finite splitting
extension and use $A=|G|P$ before inverting $\ell$. The coset sum
in Lemma~\ref{kill} vanishes integrally on every boundary
intersection. Hence $A$ is zero on the graded pieces of the
boundary spectral sequence filtration at every finite coefficient
level. Its length is bounded by the number of members in the
boundary cover, so a fixed power of $A$ kills the boundary
cohomology uniformly in the coefficient level. After passage to
the limit and inversion of $\ell$, the idempotent $P$ therefore
kills it. We also average the permutations only after inverting
$\ell$. Thus no coprimality of $\ell$ with $|G|$ or $|H|$ is required.
The permutations act on compactly supported cohomology over $S$.
On the $P$-summand their action agrees with that of the graph
closures $C_u$. To see this, restrict to the open output, where
the correspondence acts by ordinary pullback under $R_u$. The
comparison from compactly supported to ordinary cohomology on
the open is equivariant for these pullbacks and is an isomorphism
on the $P$-summand. The average thus realizes \eqref{project}.

After adjoining $\mu_N$, the Galois group of the base cover
permutes the summands of $P$. It fixes their sum and commutes
with the permutations on the open, since the latter are defined
over $S$. Hence the average descends to $S[1/\ell]$. Invariance
under the separate action on coefficients, proved in
Section~\ref{descent}, gives a sheaf over $K_\lambda$.
At places \eqref{good} of residue characteristic different from $\ell$
this proves unramifiedness. The smooth projective models also exist at
places above $\ell$ satisfying \eqref{good}.

\Needspace{4\baselineskip}
\begin{lemma}[Compensating the permutation]\label{compensate}
Let $v\nmid\ell$ satisfy \eqref{good} and put $k_v=\F_q$.
Write $\Phi_q$ for geometric Frobenius on cohomology. Under
projection from the image of $Q_Y$ to the $c$-summand, the
action of $\Phi_q$ becomes
\begin{equation}\label{comp}
                     R_{q^{-1}}^*\Phi_q\quad\text{on }p_c H_c^*(V_Y).
\end{equation}
Here $q$ denotes also its class in $H$.
\end{lemma}
\begin{proof}
Arithmetic Frobenius at $v$ acts on $\mu_N$ by $q$ because $v\nmid N$.
Its restriction to $F$ fixes $K\subset L$, whence $q\bmod N\in H$. The corresponding geometric
element sends a deck transformation $\eta$ to $\eta^{q^{-1}}$ under
conjugation, keeping the coefficient scalars fixed. Thus $\Phi_q$
carries the $c$-summand to the $qc$-summand. It commutes with
the permutations on the open. For $x$ in the $c$-summand the
inverse of the projection in Proposition~\ref{avg} sends $x$ to
$\sum_{u\in H} R_u^*x$. Applying $\Phi_q$ gives
$\sum_{u\in H} R_u^*\Phi_q x$, whose $u$th term belongs to the
$uqc$-summand. Precisely one term survives projection back to
$c$, namely the one with $u=q^{-1}$.
\end{proof}
This calculation takes place on the open. There is no requirement that
$R_{q^{-1}}$ extend to a morphism of the chosen resolution.

\subsection{The ranks of the two realizations}\label{ranks}
We compute the ranks directly from the two open covers. Fix
$t\in U(L)$ and abbreviate $X_t$ to $X$. Set $a_X=d$ and $a_J=e$.
For either $Y=X$ or $Y=J$, let $E_Y$ be the $K_\lambda$-space obtained
by first applying $P$ and then taking permutation invariants on
$H_c^{a_Y}(V_{Y,\bar L},\Q_\ell)\otimes_{\Q_\ell}K_\lambda$.
For a fixed embedding $K_\lambda\hookrightarrow\overline{\Q}_\ell$
one has
\[
 E_Y\otimes_{K_\lambda}\overline{\Q}_\ell
    =\left(\bigoplus_{h\in H}p_{hc}
        H_c^{a_Y}(V_{Y,\bar L},\overline{\Q}_\ell)\right)^{R_H^*}.
\]
Here the superscript means fixed by every $R_u^*$. These operators
permute the blocks simply transitively. Projection to the $c$-block
has inverse $x\mapsto\sum_u R_u^* x$. This is a vector space
identification. The Galois action on the block requires the correction
in Lemma~\ref{compensate}. Galois permutes the blocks and commutes
with the $R_u^*$, so $E_Y$ itself is stable over $L$. The two
averages have coefficients in $K_\lambda$ by the orbit calculation
of Section~\ref{descent}.

\Needspace{4\baselineskip}
\begin{lemma}\label{rankopen}
The spaces $E_X$ and $E_J$ have dimensions $n$ and $1$,
respectively.
\end{lemma}
\begin{proof}
Embed $L$ in $\C$. Apply comparison to the extension by zero
on a compactification \cite[Thm.~21.1 and Rem.~21.2, p.~130]{Milne}.
Write $\chi_{\rm comp}$ for the compactly supported Euler
characteristic. In Betti cohomology the alternating dimension of
a character block equals $\chi_{\rm comp}$ of the power quotient.
Indeed a finite \'etale torsor gives
a rank-one local system for each character, even for a disconnected
cover. In a finite triangulation of a compactification compatible with
the quotient, each open cell of the quotient contributes its sign
to the alternating sum, independently of the character. Use a
cyclotomic field of definition when comparing the projectors.
By Lemma~\ref{kill} the only degree is $a_Y$.

Consider first the hyperplane $\sum_{i=1}^s x_i=1$ in $\Gm^s$,
where $s\ge1$. Imposing the vanishing of $k<s$ coordinates in the
ambient affine hyperplane gives an affine space, whereas imposing
all $s$ equations gives the empty set. Hence inclusion-exclusion
gives $\sum_{k=0}^{s-1}(-1)^k\binom{s}{k}=(-1)^{s-1}$.
For the homogeneous equation $\sum x_i=0$ modulo scaling, set
$x_s=-1$ and apply the calculation in $s-1$ variables. Absorbing
the signs into the variables, we obtain $(-1)^e$ for the power
quotient of $V_J$. Concentration in degree $e$ gives $\dim E_J=1$.

For $V$ put $u_i=y_i/x_i$. Then $\prod_i u_i=t$ and
$\sum_i(1-u_i)x_i=\eps$. Stratify the base by the set of indices
with $u_i=1$. Whenever this set is nonempty, one such $x_i$ gives
a free $\Gm$ factor, of Euler characteristic zero. In the projective
case we fix the scale using an index with $u_i\ne1$, which exists
because $t\ne1$. On the remaining stratum, where no $u_i$ equals
one, the substitution $x_i\mapsto(1-u_i)x_i$ identifies the family
with a product. Its fiber has Euler characteristic $(-1)^{n-2+\eps}$
by the hyperplane calculation. For the base, imposing $k<n$ of
the equations $u_i=1$ gives a torus of dimension $n-1-k$, whereas
imposing all $n$ gives the empty set. Only $k=n-1$ contributes to
inclusion-exclusion, giving $n(-1)^{n-1}$. The product is $n(-1)^d$,
also for $n=1$ in the affine case. Concentration in degree $d$ now
gives $\dim E_X=n$.
\end{proof}
These dimensions also hold on every geometric fiber of
$S[1/\ell]$. Indeed the images are lisse there by
Section~\ref{frob}, and the base is integral. This explains why
the characteristic-zero Euler characteristic suffices even
when the residue characteristic divides a permutation order.
Thus $E_X\otimes E_J^\vee$ has dimension $n$. Its construction
and rank use neither Chow graph compositions nor any generic
irreducibility assertion.

\section{Frobenius traces at nonsplit places}\label{count}

At a nonsplit place a character space need not be stable under
Frobenius. Lemma~\ref{compensate} gives the permutation with which
one must compose Frobenius to obtain an endomorphism of that
space. The fixed points of the composite have one independent
coordinate for each orbit of the permutation. The length of the
orbit determines the field over which the coordinate is summed.
Fix a good place $v\nmid\ell$, write $k=k_v=\F_q$ and
$\bar t=\rho_v(t)$, and use \eqref{dq} with $Q=q$.
An element of $\mu_N(\bar k)$ is first lifted by $\Tw$ to
$\mu_N(F)$ using $\rho_v$, then mapped to $\overline{\Q}_\ell$
by the coefficient embedding fixed in Section~\ref{frob}. This
is also the identification used in $p_c$ on the special fiber. The permutations
$\tau_q$ and $\tau_{q^{-1}}$ have the same orbits.
Choose the coordinate $i_O$ carrying the representative $a_O$ of
\eqref{dq} in each orbit $O$ of length $l_O$. Choose an
integer $\widehat c_{i_O}$ lifting $c_{i_O}$ modulo $N$. Thus
$\widehat c_{i_O}\equiv-\sigma_O N\widetilde a_O\pmod N$.
For $w\in k_O^\times$ we have
\[
          \theta_O(w)=\Tw(w)^{(q^{l_O}-1)\widehat c_{i_O}/N}.
\]
Indeed $q^{l_O}c_{i_O}=c_{i_O}$ in $\Z/N\Z$, so the exponent
is integral. Adding $Nb$ to the lift adds $(q^{l_O}-1)b$ to
the exponent. This also proves agreement with \eqref{dq} by
taking the lift $-\sigma_O N\widetilde a_O$.
If the initial coordinate is changed to $i'=\tau_{q^{-1}}^b(i_O)$,
the coordinate for the same Frobenius tuple becomes $w^{q^b}$.
The new value agrees with the old one because
$q^b c_{i'}\equiv c_{i_O}\pmod N$. At a fixed $w$ the two
characters can differ. For instance, at $q=5$ the upper labels
$1/3,2/3$ give inverse characters of order three on $\F_{25}^\times$.
For $w=(w_O)\in T=\prod_O k_O^\times$ put

\[
 \Theta(w)=\prod_O\theta_O(w_O),\quad
 f_0(w)=\sum_O\sigma_O\Tr_{k_O/k} w_O,\quad
 \pi(w)=\prod_O\Nm_{k_O/k}(w_O)^{-\sigma_O}.
\]
The prime on $T',\Theta',f'_0$ means that zero labels are omitted.
Since the permutation fixes the occurrence number, each
coordinate with label zero forms an orbit of length one.
All coordinates in the torus are nonzero. Define
\begin{equation}\label{B}
 B_t=\frac{1}{(q-1)^{1-\eps}}
   \sum_{\substack{w\in T,\ \pi(w)=\bar t\\ f_0(w)=\eps}}\Theta(w),
\quad
 B_J=\frac{1}{(q-1)^{1-\eps}}
   \sum_{\substack{w\in T'\\ f'_0(w)=\eps}}\Theta'(w).
\end{equation}

\Needspace{4\baselineskip}
\begin{proposition}\label{counting}
The traces of geometric Frobenius on the images of $Q_X$ and
$Q_J$ in the cohomology of the geometric fibers at $v$ are
$(-1)^d B_t$ and $(-1)^e B_J$, respectively.
\end{proposition}
\Needspace{4.5\baselineskip}\begin{proof}
\openingstep{The trace on a character space} Put $A=R_{q^{-1}}\circ\mathrm{Frob}_q$ on geometric points,
where $\mathrm{Frob}_q$ raises coordinates to the $q$th power.
Its pullback gives \eqref{comp}. It conjugates the finite deck group
by $\sigma(\xi)=\tau_{q^{-1}}(\xi^q)$, so
$\chi_c\circ\sigma=\chi_c$ by $qc_{\tau_{q^{-1}}(i)}=c_i$.
The alternating trace on the $c$-block is
\[
       \frac{1}{|G|}\sum_{\eta\in G}\chi_c(\eta)^{-1}
                           \#\operatorname{Fix}(\eta A).
\]
Indeed, insert $p_c$ in the alternating trace. By cyclicity and
contravariance the term indexed by $\eta$ involves the pullback by
$\eta A$. To justify the fixed-point count, write
$\eta A=d_0\mathrm{Frob}_q$ on points, where
$d_0=\eta R_{q^{-1}}$. The group generated by the deck maps
and permutations is finite, with Frobenius action of finite order.
In its semidirect product with this finite cyclic action, let
$h$ be the order of $(d_0,\mathrm{Frob}_q)$. Then
$d_0\,{}^{\mathrm{Frob}_q}d_0\cdots
{}^{\mathrm{Frob}_q^{h-1}}d_0=1$.
The $h$th power of Frobenius fixes the finite group, so all its
elements are defined over $\F_{q^h}$. The displayed identity is
the cocycle condition over $\F_{q^h}/k$. The open is affine, so
descent is effective. The twist has arithmetic Frobenius
$x\mapsto d_0(x^q)$ on geometric points. Under the resulting
identification, its $q$-power Frobenius morphism after extension
of scalars is $d_0\mathrm{Frob}_q$. Its pullback on compactly
supported cohomology is the geometric Frobenius action. Apply the zeta function formula
\cite[Thm.~29.8, p.~166]{Milne} to this twist. Comparing the
linear terms of the logarithms equates the alternating trace
with its number of $k$-points, namely $\#\operatorname{Fix}(\eta A)$.

\subhead{Fixed points on the quotient} First count fixed points on the quotient by the power map.
In affine coordinates their equations are
$w_{\tau_{q^{-1}}(i)}=w_i^q$. In the projective case choose
a vector representing a fixed projective point. If its image is
$\lambda_0 w$, rescale it by a solution of
$a^{q-1}=\lambda_0^{-1}$. The $q-1$ resulting fixed vectors
differ by $k^\times$. Their weights agree because the restriction
of $\Theta$ to common scalars is $\Tw^{(q-1)\delta}$, as computed
in Lemma~\ref{scalar}, and here $\delta=0$. This explains the
divisor $q-1$ in \eqref{B}. In either case the coordinates on a
cycle are successive $q$th powers of $w_O=w_{i_O}\in k_O^\times$.
Their sum is a trace and their product is a norm, giving exactly
the two conditions in \eqref{B} for $V$.

\subhead{The character of a lift} Next choose a lift $x$ of a fixed quotient point through the
deck torsor. There is a unique $b\in G$ with $Ax=bx$.
For the lift $\xi x$ the unique $\eta$ fixing it under $\eta A$
is $\xi b^{-1}\sigma(\xi)^{-1}$. Its weight is
$\chi_c(\eta)^{-1}=\chi_c(b)$ by $\chi_c\circ\sigma=\chi_c$.
There are $|G|$ such lifts, cancelling the averaging denominator.
For a projective torsor this calculation takes place in the
quotient deck group.

On $O$ take an $N$th root $x_O$ of $w_O$ in the coordinate $i_O$ and
put $x_O^{q^j}$ in the coordinate $\tau_{q^{-1}}^j(i_O)$ for $0<j<l_O$.
Only the first coordinate acquires a multiplier after applying $A$.
Its contribution before lifting the root of unity is
\[
       (x_O^{q^{l_O}-1})^{\widehat c_{i_O}}
                         =w_O^{(q^{l_O}-1)\widehat c_{i_O}/N}.
\]
Replacing $x_O$ by $\xi x_O$ for $\xi\in\mu_N$ multiplies this
expression by $\xi^{(q^{l_O}-1)\widehat c_{i_O}}=1$, since the orbit
closes after $l_O$ steps. Thus independence of the lift holds
even when $N\nmid q^{l_O}-1$. Multiplying the lifted values over
all $O$ gives $\Theta(w)$. For $V_J$ omit
the product condition and all coordinates with label zero. The signs now follow
from concentration in a single degree by Lemma~\ref{kill}.
\end{proof}

\subsection{The Jacobi line}\label{jacsec}

Choose a nontrivial additive character $\psi$ of $k$. Set
\[
 A_t=\sum_{\pi(w)=\bar t}\Theta(w)\psi(f_0(w)),\qquad
 D=\sum_{w\in T}\Theta(w)\psi(f_0(w)).
\]
Let $D'$ be the same unrestricted sum on $T'$. Each omitted variable
contributes $-1$, hence $D=(-1)^rD'$. Both are products of nonzero
Gauss sums.

\Needspace{4\baselineskip}
\begin{lemma}\label{scalar}
One has $A_t=C B_t$, $D'=C B_J$, where
\[
 C=C_\delta=\begin{cases}
 \displaystyle\sum_{a\in k^\times}\Tw(a)^{(q-1)\delta}\psi(a)
                                   &\delta\ne0,\\
 q                                 &\delta=0 .
 \end{cases}
\]
In particular $B_J\ne0$ and $|B_J|=q^{e/2}$.
\end{lemma}
\begin{proof}
A common scalar $a\in k^\times$ preserves $\pi$, multiplies $f_0$ by
$a$ and changes $\Theta$ by $\Tw(a)^{(q-1)\delta}$. Indeed, on restricting $\theta_O$ to $k^\times$ its
exponent is $(q-1)(1+q+\cdots+q^{l_O-1})\widehat c_{i_O}/N$.
In $\Q/\Z$ we have
\[
 (1+q+\cdots+q^{l_O-1})\widehat c_{i_O}/N
      =\sum_{i\in O} c_i/N,
\]
where $c_i/N$ denotes the image of $c_i$ under
$\Z/N\Z\to\Q/\Z$, $b\mapsto b/N$. Indeed the positive and
inverse $q$-orbits agree. Summing over the orbits gives $\delta$
modulo one. Omitting entries with label zero has no effect. Here $q\delta=\delta$ in $\Q/\Z$, so the exponent
is integral and gives a nontrivial character precisely if $\eps=1$.
In the nontrivial case the zero level cancels,
and every other scalar orbit has one representative at level one.

When $\delta=0$, the sum of $\Theta$ over $\pi^{-1}(\bar t)$ without
the additive character is zero. Otherwise $\Theta$ would be trivial
on $\ker\pi$ and factor through the surjection $\pi$. Restriction to
each coordinate would then force all upper and lower parameters to equal
a single character exponent on $k^\times$, contrary to \eqref{D}.
Indeed if the factor is $\Tw^b$ then $c_{i_O}/N\equiv
-\sigma_O b/(q-1)\pmod{\Z}$ for each representative, and this fraction
is fixed by $q$.
On $T'$ the same vanishing follows by summing any one of the
nontrivial characters. In either calculation let $S_0$ and $S_1$
be the sums of weights over scalar orbits on the zero and nonzero
levels, respectively, with one weight per orbit. The vanishing
just proved gives $(q-1)(S_0+S_1)=0$. Since
$\sum_{a\in k^\times}\psi(a b)$ equals $q-1$ for $b=0$ and $-1$
otherwise, the weighted sum with the additive character is
$(q-1)S_0-S_1=qS_0$. By \eqref{B}, $S_0$ is precisely $B_t$
or $B_J$.

Each retained factor of $D'$ is a Gauss sum of absolute value
$q^{l_O/2}$, since its multiplicative character is nontrivial.
Thus $|D'|=q^{m/2}$. As $|C_\delta|=q^{1/2}$ for $\delta\ne0$
and $|C_0|=q$, division gives $|B_J|=q^{e/2}$ in both cases.
\end{proof}

The image of $Q_J$ is a line, so the trace on its dual is the
reciprocal of its nonzero trace. By \eqref{motive}, \eqref{dims}
and Proposition~\ref{counting}, the trace on the normalized motive
is therefore $(-1)^{d-e}B_t/B_J$. Using $D=(-1)^rD'$ and
Lemma~\ref{scalar} gives
\begin{equation}\label{rat}
            (-1)^{r-1} B_t/B_J=-A_t/D .
\end{equation}

\subsection{The orbit formula}\label{finiteproof}

\firststep{Expansion in multiplicative characters} Expand the indicator of $\pi(w)=\bar t$ as
$(q-1)^{-1}\sum_{\varphi}\varphi(\bar t/\pi(w))$. For fixed
$\varphi$ the sum over $T$ factors as $D_q(\varphi)$ in \eqref{dq},
with $D_q(\mathbf1)=D$. Substitution in \eqref{rat} gives

\begin{equation}\label{orbit}
 \tr(\Fr_v\mid\MM(t)_\lambda)=
       \frac{1}{1-q}\sum_{\varphi\in\widehat{k^\times}}
                \frac{D_q(\varphi)}{D_q(\mathbf1)}\,\varphi(\bar t).
\end{equation}
Only this equality with cohomology presupposes \eqref{D} and
\eqref{good}. The sum itself is defined for any two $q$-stable rows
of equal length and any $x\in k^\times$ in place of $\bar t$.
Orbits are taken with multiplicities.

For $\varphi=\Tw^j$ the upper and lower exponents are respectively
$-(q^{l_O}-1)(\alpha_i+j/(1-q))$ and
$-(q^{l_O}-1)(-\beta_i-j/(1-q))$. This gives
\cite[(46), (50)]{GPRV} for the prime-field character pulled back by
trace. In \cite[Rem.~6.19, p.~26]{GPRV} the lower twist is
$\bar\varphi$. At a nonsplit place the notation for the Gauss
sums there must be interpreted using the orbit fields in
\cite[Thm.~6.17(1), (50), p.~25]{GPRV}. Each additive
character comes by trace and the twist $\varphi$ or $\bar\varphi$
comes by norm. This interpretation is necessary, since an
order-$N$ character on $k^\times$ need not exist.

\Needspace{4\baselineskip}
\begin{proposition}\label{compatible}
Suppose that $p\nmid N$, $q$ is a power of $p$, both rows are
$q$-stable and $x\in\F_q^\times$. The sum $H_q(\sA,\sB;x)$ belongs
to $K$ and is independent of the auxiliary choices compatible with
the given reduction on $K$. If \eqref{D} holds and $t\in U(L)$,
then at every good $v$ the Euler polynomial lies in $K[T]$ and
is independent of the coefficient place away from $v$.
\end{proposition}
\begin{proof}
Orthogonality expresses the sum as $-A_x/D$ with the torus sums
of Section~\ref{jacsec}, even for overlapping rows. The denominator is
nonzero by the Gauss product in \eqref{dq}. Replacing $\psi(u)$ by
$\psi(au)$ for $a\in k^\times$ changes both sums by the same
factor $\Theta(a)^{-1}$, where $a$ is diagonal. Indeed $\pi(a)=1$
by equality of row lengths. The quotient lies in $F(\zeta_p)$.
Every automorphism over $F$ scales the additive character in this
way, so the quotient belongs to $F$.

Replacing an orbit representative by its $q$-power multiple
makes a Frobenius substitution in the corresponding variable,
preserving its trace and norm. An automorphism of $F$ indexed by
$u$ multiplies every exponent label by $u$. We may lift it to
fix $\zeta_p$ since $p\nmid N$. Thus $H$ fixes the quotient, so
it belongs to $K$. Two reductions agreeing on $\OO_K$ differ on
$\mu_N$ by an element of $H$, by the finite \'etale torsor in
Lemma~\ref{spec}. This proves independence of that choice as well.
Under a change of residue coordinates $w\mapsto w^{p^b}$ one
changes $x$ in the same way and transports the inverse lift by
$\Tw'(w^{p^b})=\Tw(w)$. This leaves the quotient unchanged.
For disjoint rows apply \eqref{orbit} over every residue extension,
recomputing its orbits. The resulting power traces determine the
polynomial by Newton's identities.
\end{proof}

\subhead{Interpretation of good reduction}
At a place in \eqref{good}, $X_t$ and $J$ have smooth projective
models over $\OO_{L,v}$. Their projectors specialize as in
Lemma~\ref{spec}. These are the two assertions about the model
in Theorem~\ref{main}\textup{(ii)}. For $\lambda$ of residue
characteristic $p=\operatorname{char}k_v$, the $p$-adic realization
is crystalline as well. The field $L_v$ is a complete discretely
valued extension of $\Q_p$ with perfect residue field. Base change
of the two smooth projective models to $\OO_{L_v}$ therefore
satisfies the hypotheses of the rational crystalline comparison
in \cite[\S1.1, p.~2]{BMS}. Equivalently, one may complete the
models along the special fiber and use \cite[Thm.~1.1(i), p.~2]{BMS},
identifying the cohomology of the proper generic fibers with that
of their analytifications. Passing to finite coefficient extensions,
taking the projected tensor product and applying the Tate twist in
\eqref{motive} preserve crystallinity
\cite[Thm.~5.2.1(2)--(3), Prop.~9.1.6 and p.~133]{BC}. For the Euler polynomial itself
we may always choose $\ell\ne p$.

\section{Geometric monodromy and the field of traces}\label{geometric}

After extension to $F$ each parameter defines a Kummer character,
so we can compare the realization of the motive with Katz's
multiplicative convolution. Its local monodromy determines the
geometric representation over $K_\lambda$. The same calculation
distinguishes the conjugates of its trace function. To retain
this distinction upon specialization, we shall construct a single
finite quotient to which Hilbert irreducibility applies.

\subsection{Comparison with convolution}

Fix a closed point of $U_{\OO_F[1/(N\ell)]}$ with residue field
$k=\F_q$. Since $k$ contains $\mu_N$, for any $a\in\frac1N\Z/\Z$
we may write
\[
 [a](x)=\Tw(x)^{(q-1)a},\qquad
 K_i(u)=[\beta_i](u)[\alpha_i-\beta_i](1-u),\qquad
 J_i=\sum_{u\in k^\times}K_i(u).
\]
Set $K_i(1)=0$ and write
$g(\psi,\chi)=\sum_{x\ne0}\chi(x)\psi(x)$ for a nontrivial
additive character $\psi$ of $k$.

\Needspace{4\baselineskip}
\begin{lemma}\label{convolution}
The trace in \eqref{orbit} at these closed points equals
\[
     -\frac{\displaystyle\sum_{\prod u_i=\bar t}\prod_i K_i(u_i)}
                  {\prod_i J_i}.
\]
\end{lemma}
\begin{proof}
All orbits have length one. In $A_t$ put $y_i=u_i x_i$, so the
product condition becomes $\prod_i u_i=\bar t$. For fixed $u_i$
the sum over $x_i$ is
\[
 [\beta_i](u_i)\sum_{x_i\ne0}
          [\beta_i-\alpha_i](x_i)\psi((1-u_i)x_i)
       = g(\psi,[\beta_i-\alpha_i])K_i(u_i).
\]
For $u_i\ne1$ this is the substitution $x_i\mapsto(1-u_i)x_i$.
At $u_i=1$ both sides vanish because $[\beta_i-\alpha_i]$ is
nontrivial by \eqref{D}. For $D$ the variables $u_i$ range
independently over $k^\times$, giving the product of the same
Gauss factors times $\prod_iJ_i$. Since $D\ne0$, each $J_i$ is
nonzero. Cancelling the Gauss factors in $-A_t/D$ gives the formula.
\end{proof}

\Needspace{4\baselineskip}
\begin{proposition}\label{mono}
Over $U_F$ the realization of \eqref{motive} agrees, after extension of
coefficient scalars, with Katz's canonical convolution with the
$\sB$-row at zero and $\sA$-row at infinity. It has rank $n$ and is
geometrically absolutely irreducible.
\end{proposition}
\begin{proof}
Use Katz's construction
\cite[\S4, author's manuscript, p.~11]{Katz} over
$R=\OO_F[1/(N\ell)]$. On $\mu_N$ use the characters
$\chi_i(\zeta)=\zeta^{N\beta_i}$ and
$\rho_i(\zeta)=\zeta^{N\alpha_i}$, with the fixed coefficient
embedding. The corresponding characters of $k^\times$ are
$[\beta_i]$ and $[\alpha_i]$. The geometric factors are Kummer
sheaves on $u$ and $1-u$ with characters $\chi_i$ and
$\rho_i/\chi_i$, extended by zero at $1$. Disjointness makes the
latter character nontrivial. We use the pushout by the inverse
character as in \cite[8.17.4]{ESDE}, equivalently the eigenspace
for pullback by the deck group with the indicated character.

We describe explicitly the line on $\operatorname{Spec}R$ whose
geometric Frobenius trace is $-J_i$ over every finite residue
extension. If $\beta_i=0$, summing $[\alpha_i](1-u)$ over
$u\ne0,1$ gives $J_i=-1$, so the line is constant.
If $\alpha_i=0$, the substitution $v=u/(1-u)$ gives
$J_i=-[\beta_i](-1)$, and we take the Kummer line of the unit
$-1$ with character $\chi_i$. Otherwise take the summand of
$H^1$ of the relative Fermat curve
\[
                   X^N+Y^N=W^N
\]
for the two exponents $N\beta_i$ and $N(\alpha_i-\beta_i)$
on $X,Y$. They and their sum $N\alpha_i$ are nonzero modulo
$N$. The character is thus nontrivial on the subgroups
scaling $X$, $Y$ and both together. The character projector
kills the boundary contributions by Lemma~\ref{kill}. The open quotient in the chart $W=1$
is the line with $0,1$ removed, under $u=X^N$. Its compactly
supported Euler characteristic is $-1$. As in
Lemma~\ref{rankopen}, concentration in degree one, comparison
and smooth proper base change give a lisse line. Its trace is
$-J_i$ by the lift calculation of Proposition~\ref{counting},
now with coordinates $u$ and $1-u$.

In all three cases a residue extension of degree $a$ replaces
the characters by their norm lifts, since the norm exponent
is $(q^a-1)/(q-1)$. The new negative Jacobi sum is $(-J_i)^a$
because Frobenius acts on a line. Tensoring the product of the
two Kummer sheaves with the inverse of this line gives the
factor $\mathcal C_i$ with trace $-K_i/J_i$.
For the multiplication map $\mu$ the construction is
\[
        \mathcal C[1]=R\mu_!\left(\boxtimes_i(\mathcal C_i[1])\right)
\]
where $\mu(u_1,\ldots,u_n)=\prod_i u_i$. The shifts on the right
contribute $(-1)^n$, cancelling the $n$ minus signs in
$\prod_i(-K_i/J_i)$. The shift on the left contributes $-1$.
Thus the trace formula gives precisely the ratio in
Lemma~\ref{convolution}.

Here $R$ is a noetherian domain with fraction field of
characteristic zero, and $N\ell$ is invertible in $R$. Thus
\cite[8.17.4--8.17.6 and Thm.~8.17.9]{ESDE} applies to the
Kummer factors and their convolution. The disjoint-list
construction of \cite[8.17.11]{ESDE} applies because
$\beta_i\ne\alpha_j$ for every $i,j$. It allows repetitions
within each list. The resulting sheaf is lisse on the complement
of the unit section in $\Gm$, and on the complex fiber it has rank
$n$ and is irreducible. The Jacobi twists are pulled back from
the base and thus do not affect geometric irreducibility.
Comparison and invariance of the geometric fundamental group in
characteristic zero transfer this conclusion to $U_{\bar F}$.

To compare the two sheaves, we need traces at every closed point
of $U_{\OO_F[1/(N\ell)]}$, including those whose residue fields
strictly extend the residue field of the underlying prime. The proof of
Proposition~\ref{counting} starts on the residue fiber itself.
Its equations and the stalk comparison of Section~\ref{frob}
apply over any finite residue extension and at every argument
different from zero and one. Thus the two lisse sheaves on this
normal connected scheme have equal traces at all closed points.
We explain the density argument on the generic fiber $U_F$.
Given a finite quotient of its fundamental group, the kernel
defines a connected finite \'etale torsor. After shrinking the
base, a primitive element presents the cover by a monic
irreducible polynomial over $F(z)$ with invertible discriminant.
Hilbert irreducibility \cite[Prop.~3.3.5 and Thm.~3.4.1]{Serre}
gives a point of $U(F)$ in this open where the polynomial
remains irreducible. The fiber is connected, so $G_F$ acts
transitively on it by translations. Its image is therefore the
whole quotient.
Every conjugacy class of the quotient is then represented by
Frobenius at a good prime of the point, by Chebotarev over $F$.
The point extends over the local ring at such a prime after
excluding finitely many primes. The two traces agree there by
the closed-point comparison. These classes are dense as the
finite quotient varies. Continuity and Brauer--Nesbitt now give
isomorphic semisimplifications over $U_F$. Since the convolution
is geometrically absolutely irreducible, the other sheaf has
composition length one as well. This proves the isomorphism before
semisimplification.
\end{proof}

\subsection{The local spectra}\label{monodromy}

Put $\vartheta=z\,d/dz$. The differential
operator in \cite[(8)]{GPRV} is
\[
        \prod_{j=1}^n(\vartheta+\beta_j-1)
                    -z\prod_{i=1}^n(\vartheta+\alpha_i).
\]
For positive local loops with $M_0M_1M_\infty=I$, the local data are
\begin{equation}\label{spectra}
\begin{array}{ccl}
0      &\{\ee(-\beta_j)\}_j&\text{one block for each distinct eigenvalue},\\
1      &\det M_1=\ee(\delta)&\operatorname{rank}(M_1-I)=1,\\
\infty &\{\ee(\alpha_i)\}_i&\text{one block for each distinct eigenvalue}.
\end{array}
\end{equation}

\Needspace{4.5\baselineskip}\begin{proof}[Verification of the convention]
\openingstep{Local characters and exponents} For $x^N=u$, a function on the fiber on which pullback by $\zeta_N$
has eigenvalue $\zeta_N^b$ is transported around zero by the inverse
permutation of the sheets. Its eigenvalue is $\zeta_N^{-b}$.
Geometric Frobenius evaluates functions at arithmetic Frobenius
of points. This identifies the character in the trace formula
with the indicated eigenspace of pullback. At zero only the factor
$[\beta_i](u)$ contributes to the local exponent of $K_i$, giving
$-\beta_i$. At infinity both $u$ and $1-u$ have simple poles, giving
$\beta_i+(\alpha_i-\beta_i)=\alpha_i$.
By \cite[8.17.11]{ESDE} the two lists of local characters persist as
successive quotients under convolution, with a pseudoreflection at
one. The product relation gives the displayed determinant. Moreover,
\[
   \operatorname{rank}(M_0^{-1}-M_\infty)
       =\operatorname{rank}((M_1-I)M_\infty)=1.
\]
An eigenspace of either matrix of dimension at least two would meet
the kernel of the difference. That gives a common eigenvalue, contrary
to \eqref{D}. Hence each eigenvalue has one block even with repetitions.

The differential operator has indicial roots $1-\beta_j$ at zero and
$\alpha_i$ at infinity. With positive local loops, the polynomial
whose roots are $\ee(\beta_j)$ is therefore that of $M_0^{-1}$.
This inverse is essential when the lower row is not invariant under
negation. In comparing with \cite[Prop.~3.12]{GPRV}, where the
polynomial is assigned to $M_0$, we use the convention fixed by
\eqref{spectra}. For distinct lower parameters the sign can also
be read from \cite[(9)]{GPRV} with the twist in
\cite[Def.~4.7]{GPRV}.
\subhead{The companion matrices} Let $A,B$ be the companion matrices of the monic polynomials with
roots $\ee(\alpha_i),\ee(\beta_j)$ respectively. Their coefficients
are $H$-fixed algebraic integers, and the constant terms are units.
Hence
\[
                   (B^{-1},\,BA^{-1},\,A)
                      \ \in\ \GL_n(\OO_K)^3
\]
has product one, the required spectra and a rank-one difference
$B-A$. The differential equation has a pseudoreflection at one by
\cite[Props.~2.10 and 3.2, pp.~330--331]{BH}. To apply Levelt's theorem
\cite[Thm.~3.5, pp.~331--332]{BH}, put
\[
 (h_\infty,h_1,h_0)=(M_\infty,M_\infty^{-1}M_1M_\infty,M_0).
\]
Then $h_\infty h_1h_0=1$ and $h_1$ is a pseudoreflection.
The spectra of $h_\infty$ and $h_0^{-1}$ are disjoint by \eqref{D}.
For completeness, the simultaneous companion basis can be obtained
over any characteristic-zero field containing the matrix entries.
Put $A'=h_\infty$, $B'=h_0^{-1}$. Since $A'-B'$ has rank one,
choose a nonzero $w$ in
\[
       \bigcap_{j=0}^{n-2}\ker\big((A'-B')(A')^j\big).
\]
There are at most $n-1$ linear conditions. In rank one take any
nonzero $w$. If $w,A'w,\ldots,(A')^{n-1}w$ were dependent, their
initial independent segment would span a nonzero $A'$-stable
space on which $A'=B'$. Its eigenvalues over an algebraic closure
would be common to the two matrices. Disjointness rules this out.
In the resulting basis the first $n-1$ columns of both matrices
are the shift columns. Their last columns are determined by their
characteristic polynomials. Thus $A'=A$, $B'=B$ in this basis and
$h_1=A^{-1}B$, giving $M_1=BA^{-1}$.

This identifies the two triples after extension of scalars.
\subhead{Descent to the coefficient field} For the realization over $K_\lambda$ the intertwining equations
for two generators are linear over $K_\lambda$. The kernel is
nonzero after scalar extension and therefore already nonzero over
$K_\lambda$. Any nonzero solution is invertible by absolute
irreducibility.
Both companion matrices preserve $\OO_{K_\lambda}^n$.
The map from the topological fundamental group to this profinite
matrix group extends uniquely to the profinite completion.
By the Riemann existence theorem this completion is
$\pi_1(U_{\bar K})$, after a choice of geometric base point.
The comparison on the two generators therefore identifies the
continuous representations. Composing with
$G_{\bar K(z)}\twoheadrightarrow\pi_1(U_{\bar K})$ gives the
degree-$n$ representation in \cite[Cor.~3.17 and (18), p.~11]{GPRV}.
Here we take $K$ as their coefficient number field, which is
permitted by the integral companion matrices above.
\end{proof}

For $\sA=(1/3)$ and $\sB=(0)$, take the representatives
$\alpha_1=1/3$ and $\beta_1=1$ in the differential operator.
The equation $((1-z)\vartheta-z/3)y=0$ then has the solution
$y=(1-z)^{-1/3}$, with multiplier $\zeta_3^{-1}$ at one.
To compare geometric Frobenius traces with an arithmetic action on
roots as in \cite[(68)]{GPRV}, use
$\tr(\Fr_{\rm ar}\mid V^\vee)=\tr(\Fr_{\rm geom}\mid V)$.
Dualizing the geometric system would invert the local spectra.

\subsection{The field of traces}\label{field}

Fix a finite extension $L/K$ and $t\in U(L)$. Let $K_t$ be the
field generated over $\Q$ by the Frobenius traces at the places
satisfying \eqref{good}. By Proposition~\ref{compatible} we have
$K_t\subset K$. To prove equality for general $t$ it suffices to
exclude each automorphism of $F$ that acts nontrivially on $K$.
The argument permits us to omit any finite set of places.
\Needspace{4\baselineskip}
\begin{proposition}\label{hilbert}
For each finite extension $L/K$, one has $K_t=K$ outside a thin
subset of $U(L)$. For each fixed coefficient place $\lambda$,
the representation $\MM(t)_\lambda$ of $G_L$ is absolutely
irreducible outside a thin subset which may depend on $L$ and
$\lambda$.
\end{proposition}
\Needspace{4.5\baselineskip}\begin{proof}
\openingstep{Distinguishing conjugate data} Set $M=LF$. Fix the coefficient prime $\ell$. Over $U_M$ take the sheaf $\rho$ of the given datum
and the sheaves $\rho_u$ of $(u\sA,u\sB)$ for all
$u\in(\Z/N\Z)^\times\setminus H$, at the same embedding
$F\hookrightarrow\overline{\Q}_\ell$. For each such $u$ one of the
two spectra at zero and infinity changes. Newton's identities imply
that some power $g_u$ of the corresponding geometric inertia element
satisfies
\[
                     \tr\rho(g_u)\ne\tr\rho_u(g_u).
\]
Choose a finite extension of $\Q_\ell$ over which all these
representations are defined, and write $\varpi$ for a uniformizer.
Each image is compact and therefore preserves a lattice. Indeed,
the stabilizer of any lattice is open, so the sum of its translates
under a compact group is a finite sum. Choose bases of stable
lattices. By Burnside's theorem, the absolute irreducibility in
Proposition~\ref{mono} gives $n^2$ matrices of the geometric image
of $\rho$ spanning the full matrix algebra. Let $\Delta$ be the
determinant of their coordinate vectors in the matrix-unit basis.

Choose $b$ strictly larger than the $\varpi$-adic valuations of
$\Delta$ and all the nonzero trace differences above. Reduction
modulo $\varpi^b$ retains these differences. Moreover, any tuple
lifting the reduced matrices has determinant congruent to $\Delta$
modulo $\varpi^b$, hence nonzero in characteristic zero. This
argument makes no assumption of residual irreducibility.

\subhead{Specialization of the finite quotient} The product of the reductions gives a finite quotient of $\pi_1(U_M)$.
Compose the connected finite \'etale cover cut out by its kernel
with $U_M\to U_L$. This is a finite \'etale cover with integral
total space. By Hilbert irreducibility
\cite[Prop.~3.3.5 and Thm.~3.4.1]{Serre}, away from a thin set of $t\in U(L)$ its fiber
is connected. One may apply the irreducibility theorem to a
primitive element for the composite function field over $L(z)$,
excluding also the finitely many points where that description
fails. Geometric connectedness is unnecessary. The fiber as an
$M$-scheme is the same scheme by associativity of fiber products.
It is a torsor for the finite quotient. Thus the image of $G_M$
acts transitively by translations on that quotient and must equal
the whole group. In particular, the specialized image contains
lifts of all $n^2$ matrices used above. Their span is the full
matrix algebra, also after extending scalars. This proves absolute
irreducibility over $M$ and hence over $L$.

\subhead{Recovery of the trace field} For each $u$ choose, by Chebotarev over $M$, a good prime $w$ in
the conjugacy class witnessing the trace difference, avoiding $\ell$
and ramified places of $M/L$. We can impose
residue degree one over $v=w|_L$, since higher-degree primes have
Dirichlet density zero in $M$. Indeed their prime sum at exponent
$s>1$ is at most $[M:L]\sum_v(\mathrm N v)^{-2s}$, which stays
bounded as $s$ tends to one. As the residue degree is one,
geometric Frobenius upstairs acts as geometric Frobenius
downstairs on the unramified representation. Fix the same
reduction on $F$ when computing both sums at $w$. In the
quotient $-A_x/D$ one may let $u$ act on the character
values while fixing $\zeta_p$ and the indexing set of finite-field
points. The result is exactly the sum for $(u\sA,u\sB)$ at
the same argument. This acts on the coefficients of the trace,
without requiring $u$ to fix $t$ or to act on $L$.
The two traces differ modulo the selected power. Hence no
$u\notin H$ fixes all traces, and $K_t=F^H$ by Galois theory.
\end{proof}

\subsection{Additional unramified places}

A specialization can be unramified at a place excluded by
\eqref{good}. To compare with \cite[Def.~4.4]{GPRV}, we must show
that adjoining traces from these additional places does not enlarge
$K_t$. Chebotarev density for a fixed $\lambda$ controls the trace
only in a completion. We first use independence of $\ell$ to put
it in $K$ and then vary $\lambda$ to descend from $K$ to $K_t$.

\Needspace{4\baselineskip}
\begin{proposition}\label{localall}
For every $t\in U(L)$ and every finite $v$ of $L$, fix
$\sigma\in W_{L_v}$ with residue action $\Fr_v^b$, $b\in\Z$.
The trace of $\sigma$ on $\MM(t)_\lambda$, for $\lambda$ of residue
characteristic different from that of $v$, is the image of one element
of $K_t$. The same assertion holds with $K_t$ generated using any
cofinite subset of \eqref{good}.
\end{proposition}
\begin{proof}
Put $Z=X_t\times J$, $D=d+e$ and $\Gamma=Q_X\boxtimes{}^t Q_J$.
The scheme $Z_{L_v}$ is smooth proper and purely $D$-dimensional,
regardless of its reduction. Write the correspondence as a finite
$K$-linear combination of integral cycles. T.~Saito's theorem
\cite[Thm.~0.1]{Saito} applies to each cycle and to $\sigma$.
It gives a rational alternating trace independent of $\ell$. We use
the transposed cycle in his formula, since his output projection
is the first one. Write $\Gamma_*$ for the resulting action in our
convention. By Section~\ref{frob}, $\Gamma$ is an idempotent commuting with
$\sigma$ whose image vanishes outside degree $D$. Thus
\[
  x_\sigma=(-1)^D q_v^{-eb}
   \sum_j(-1)^j\tr\!\left(\Gamma_*\sigma\mid
           H^j_{\et}(Z_{\overline{L_v}},\Q_\ell)\otimes K_\lambda\right)
     \in K
\]
is independent of $\lambda$ and equals the required trace. Here
$q_v=\#k(v)$ and the tensor product is over $\Q_\ell$. In particular
the sign removes the sole cohomological parity, and $q_v^{-eb}$ is
the action of $\sigma$ on the Tate twist. We can evaluate $\sigma$
in $G_L$ by choosing an embedding at $v$. Changing that embedding
conjugates the action and leaves its trace unchanged.

Let $E$ be generated over $\Q$ by the traces in any cofinite subset
of \eqref{good}. Given $u\in\Gal(K/E)$, choose a rational prime
$\ell$ away from $v$ unramified in $K$ with Frobenius $u$ in $K/\Q$.
This is possible by Chebotarev since $K/\Q$ is abelian. For
$\lambda\mid\ell$, $u$ acts continuously on $K_\lambda$ because
it belongs to the decomposition group. The continuous functions
$\tr\rho_\lambda$ and $u\circ\tr\rho_\lambda$ on $G_L$ agree on the
dense union of good Frobenius classes away from $\ell$ in the chosen
subset, where $\rho_\lambda$ realizes $\MM(t)$. Thus $u(x_\sigma)=x_\sigma$.
Varying $u$ gives $x_\sigma\in E$. Taking the omitted good places
in turn also gives $K_t=E$.
\end{proof}
At a ramified place the trace depends in general on the lift and
may differ from the trace on inertia invariants.
The argument uses no integrality of the normalized traces.
This matters, for instance, for the example over $\Q(i)$ in
the introduction.

\Needspace{4.5\baselineskip}\begin{proof}[Proof of Theorem~\ref{main}]
\phantomsection\label{proof:main}%
\openingstep{The motive and its monodromy} The relative projector of
Section~\ref{descent} defines \eqref{motive} over $U_K$. By
Lemmas~\ref{kill} and~\ref{rankopen} its realization has dimension
$n\cdot1=n$. At a good place of residue characteristic different
from $\ell$, the two factors have pure weights $d$ and $e$
before dualizing, by smooth projective reduction and
\cite[Thm.~(1.6), p.~276]{Del}. Thus \eqref{dims} gives weight
$d-e=r-1$ for their normalized tensor product.
Proposition~\ref{mono} and the simultaneous companion basis for
\eqref{spectra} identify the geometric representation over
$K_\lambda$, proving \textup{(i)}.
\subhead{Good reduction and power traces} For \textup{(ii)}, the
models in Section~\ref{covers} are smooth and projective at every
place satisfying \eqref{good}. Their projectors specialize by
Lemma~\ref{spec}. If $v\nmid\ell$, smooth proper base change gives
unramifiedness. Over the extension of $k_v$ of degree $j$,
geometric Frobenius acts as $\Fr_v^j$. Applying \eqref{orbit}
with the orbits for $q_v^j$ gives the required power trace.
\subhead{The field of traces} Proposition~\ref{compatible} gives
$K_t\subseteq K$, and Proposition~\ref{localall} shows that omitting
finitely many good places leaves $K_t$ unchanged. For each fixed
$L$, Proposition~\ref{hilbert} gives $K_t=K$ outside a thin subset
of $U(L)$. These are the three assertions of \textup{(iii)}.
\end{proof}

\section{Automorphy of the specializations}\label{automorphy}

We first fix a coefficient prime $\ell$. Reciprocity then
identifies the Euler polynomials at good places away from $\ell$.
The uniqueness of the cuspidal decomposition will allow us to vary
$\ell$ and recover the polynomials at the remaining good places.

We use the following consequence of Galois reciprocity
\cite[Thm.~18.1]{ATVIII}. Appendix~\ref{formal} derives it from
the more restricted assertions recorded in \cite[\S2]{Supp},
with our conventions for Frobenius, the Hecke action and the
determinant twist. Fix a number field $L$, a rational prime $\ell$
and a field isomorphism $\iota:\overline{\Q}_\ell\to\C$.

\Needspace{12\baselineskip}
\begin{theorem}[Galois reciprocity for a simple representation]\label{weak}
Let $W$ be a continuous, absolutely irreducible representation of
$G_L$ of dimension $b>0$ over $\overline{\Q}_\ell$, defined over
a finite extension of $\Q_\ell$. Assume that $W$ is unramified
outside a finite set and de Rham at every $w\mid\ell$. Suppose
there is an integer $a$ such that, for almost all finite $v$,
every eigenvalue of $\Fr_v$ on $W$ has absolute value $q_v^{a/2}$
under $\iota$. Then there is a unitary cuspidal representation
$\pi$ of $\GL_b(\A_L)$, spherical at every $v\nmid\ell$ where
$W$ is unramified, such that
\[
 \iota\det(1-T\Fr_v\mid W)=
       \det(1-q_v^{a/2} T\,\Sat(\pi_v))
\]
at every such place.
\end{theorem}

Proposition~\ref{arch} proves that $\pi|\det|^{-a/2}$ is
$L$-algebraic for this same $\pi$. These two assertions suffice
for the automorphic part of Theorem~\ref{auto}. We use purity
to identify the real power of the norm in the Satake
normalization. The matching at ramified places and the converse
direction of reciprocity are unnecessary here.

\subsection{The geometric hypotheses}

Return to a finite extension $L/K$. For $t\in U(L)$ we use the two spaces $E_X,E_J$
of Section~\ref{ranks}. We first work at one coefficient prime, applying
reciprocity to each simple factor over $L$. We then compare the
resulting lists by their power traces. Both steps allow reducible
specializations.

\firststep{The coefficient embeddings} Fix $\jmath:K\hookrightarrow\C$. For each $\lambda\mid\ell$
embed $K_\lambda$ into $\overline{\Q}_\ell$ and choose a field
isomorphism $\iota:\overline{\Q}_\ell\to\C$ inducing $\jmath$.
To see that such an isomorphism exists, both algebraically closed
fields have characteristic zero and cardinality $2^{\aleph_0}$.
An algebraic extension of a rational function field over
$\overline{\Q}$ on a set $S$ has cardinality
$\max(\aleph_0,|S|)$. Thus their transcendence degrees agree.
First extend the prescribed identification of the two copies of
$K$ to their algebraic closures, then match transcendence bases
and extend across the remaining algebraic extensions. No continuity
of $\iota$ is involved.

\subhead{The realization and its weights} Set $V=E_X\otimes_{K_\lambda} E_J^\vee$ over $K_\lambda$.
We recall why this is a representation of $G_L$ and why its
polynomials are those in Section~\ref{count}. For $Y=X_t,J$ let
$f$ and $\bar f$ denote the maps to the base from the open
$V_Y$ and its smooth projective compactification $Y$. Write $P$
for the sum of the deck projectors in the orbit of the chosen
character. After adjoining $\mu_N$ to the base and choosing
a splitting field for the coefficients, extension by zero induces
\[
     P R^{a_Y}f_! \overline{\Q}_\ell
       \ \longrightarrow\ P R^{a_Y}\bar f_* \overline{\Q}_\ell .
\]
It is an isomorphism on geometric stalks by Lemma~\ref{kill}
and base change, hence an isomorphism. Here one can work over $L$
or over $\OO_{L,v}$ at any good $v\nmid\ell$. The right side is
lisse. On the left the permutations preserve the sum of the blocks.
Their average commutes with Galois, and the two projectors have
$K_\lambda$-coefficients by Section~\ref{frob}. The isomorphism
descends on the sum because it is induced by the original open
immersion. Both averages are taken after inverting $\ell$, so
this argument includes $\ell$ dividing the order of either
group. The image of their product thus
embeds $G_L$-equivariantly in $H^{a_Y}(Y_{\bar L},\Q_\ell)
\otimes_{\Q_\ell}K_\lambda$. No extension of a permutation to
the compactification is needed.

It follows from Lemma~\ref{rankopen} that $V$ has dimension $n$.
The action is continuous and can ramify only in the finite set
$S_{N,t}(L)\cup\{v:v\mid\ell\}$. The identification of stalks
commutes with averaging on the open varieties, so the traces of
this representation are those computed in Lemma~\ref{compensate}
and Proposition~\ref{compatible}.
At a good $v\nmid\ell$ the two models have smooth projective
special fibers. The ambient cohomology groups have weights $d,e$ by
smooth proper base change and
\cite[Thm.~(1.6), p.~276]{Del}. An eigenvalue on a stable subspace
is a root of the characteristic polynomial on the whole space.
Thus every eigenvalue on $V$ is a quotient of two nonzero
algebraic numbers of these respective weights. Its modulus
under every complex embedding is $q_v^{a/2}$, where
$a=d-e=r-1$. In particular the argument permits $a=-1$.

\subhead{The de Rham condition at places over $\ell$}
Fix $w\mid\ell$ and an embedding $\bar L\hookrightarrow
\overline{L_w}$ inducing $w$. For either $Y=X_t$ or $Y=J$,
proper base change gives
\[
  H^u_{\et}(Y_{\bar L},\Q_\ell)|_{G_{L_w}}
       \simeq H^u_{\et}(Y_{\overline{L_w}},\Q_\ell),
       \qquad u=a_Y.
\]
Functoriality for the chosen embedding makes this identification
$G_{L_w}$-equivariant. Both varieties are smooth and proper over
$L_w$, a finite extension of $\Q_\ell$. Put $B=B_{\rm dR}$.
Apply Beilinson's equivariant comparison
\cite[(3.5.5), Thm.~3.6 and (3.6.1), p.~14]{Bei} over
$\overline{L_w}$. Algebraic de Rham cohomology commutes with
this field extension, and its scalar extension to $B$ uses
the canonical embedding of $\overline{L_w}$ into $B$.
Taking degree $u$ gives
\[
 H^u_{\rm dR}(Y_{L_w}/L_w)\otimes_{L_w}B
 \ \simeq\
 H^u_{\et}(Y_{\overline{L_w}},\Q_\ell)\otimes_{\Q_\ell}B .
\]
The first factor on the left has trivial Galois action. Hence an
$L_w$-basis of this factor gives an invariant $B$-basis on the
right. The comparison requires smoothness and properness over
the field $L_w$ itself. It therefore applies even when the
integral model has bad reduction at $w$. For the analytic
comparison, see also \cite[Cor.~1.8, p.~4]{Sch}.

On underlying $\Q_\ell$-spaces, extension by finite coefficients
is a finite sum. The trace pairing identifies the $K_\lambda$-dual
with the rational dual by composition with $\Tr_{K_\lambda/\Q_\ell}$,
and a tensor over $K_\lambda$ is a quotient of the rational tensor.
The de Rham category is closed under these operations and subquotients
\cite[Thms.~4.4.13 and 5.2.1(2)--(3), pp.~64, 68--69]{BC}. This proves the
condition for $V$ and for each subquotient after any finite
coefficient extension, at every $w\mid\ell$.

\subhead{A second proof of compatibility}
One may check the good polynomials without a character-sum
normalization. This alternative uses the correspondence on
$Z=X_t\times J$ of Section~\ref{frob}. For $v\nmid\ell$ good and $j\ge1$,
apply \cite[Thm.~0.1]{Saito} as in the first part of
Proposition~\ref{localall} with $\sigma=\Fr_v^j$. For $D=d+e$
and $\Gamma=Q_X\boxtimes{}^tQ_J$ the power trace is
\[
 (-1)^D q_v^{-ej}\sum_u(-1)^u
 \tr\bigl(\Gamma_*\Fr_v^j\mid H^u_{\et}(Z_{\bar L},\Q_\ell)
                                  \otimes K_\lambda\bigr).
\]
Only degree $D$ survives. Saito's alternating trace is independent of
$\ell$ for each cycle defining $\Gamma$. The coefficients of
the cycles lie in $K$, so the resulting power traces lie in $K$
before passage to $K_\lambda$. The sign cancels the one surviving
cohomological parity and the factor $q_v^{-ej}$ accounts for
the twist $(e)$. Newton's identities for $1\le j\le n$ recover
the same polynomial.

\Needspace{8\baselineskip}\subsection{Applying reciprocity over the given field}
\Needspace{4.5\baselineskip}\begin{proof}[Proof of Theorem~\ref{auto}]
\phantomsection\label{proof:auto}%
\openingstep{The simple constituents} Choose a composition series of $V\otimes_{K_\lambda}\overline{\Q}_\ell$
and an adapted basis. The change of basis and its inverse have only
finitely many entries. Some finite $E/K_\lambda$ contains them all,
so the matrices of \emph{every} element of $G_L$ become block upper
triangular over this same $E$. Their diagonal blocks are continuous
representations. They are unramified at good $v\nmid\ell$ and
de Rham above $\ell$ by the preceding argument applied to the subquotients of
$V\otimes_{K_\lambda}E$. Write
\[
 (V\otimes_{K_\lambda}\overline{\Q}_\ell)^{\ssm}
       =\bigoplus_i V_i^{\oplus m_i},\qquad b_i=\dim V_i .
\]
The $V_i$ are the pairwise nonisomorphic simple factors, with
$m_i>0$. Simplicity here is over the algebraically closed field
$\overline{\Q}_\ell$, and $b_i>0$. Extension from $K_\lambda$ to
$E$ changed only the coefficients. The acting group is still $G_L$.
At a good $v\nmid\ell$ block triangularity gives
\[
   \jmath P_{t,v}(T)=\prod_i P_{i,v}(T)^{m_i},
   \qquad P_{i,v}(T)=\iota\det(1-T\Fr_v\mid V_i).
\]
In particular every ordinary characteristic root of a block is
a root of the full characteristic polynomial. Each block has weight
$a$ at all these places. Neither semisimplicity of $V$ nor a
$G_L$-equivariant splitting of the filtration over $E$ has
been assumed.

\subhead{Reciprocity for each constituent}
Each $V_i$ is continuous, absolutely irreducible of dimension
$b_i$, unramified outside a finite set and de Rham at every
place above $\ell$. These are the conditions $I(V_i)$ of
Appendix~\ref{formal}. Step~1 also supplies the finite coefficient
model required in Theorem~\ref{weak}.
The weight calculation in Step~1 verifies the remaining hypothesis
of Theorem~\ref{weak}. Applying that theorem to $V_i$ gives a
unitary cuspidal representation $\pi_i$ of $\GL_{b_i}(\A_L)$.
At any one good place away from $\ell$ the absolute value of the
determinant of Frobenius is $q_v^{a b_i/2}$. Since the central
character of $\pi_i$ is unitary, this determines the exponent of
the norm twist uniquely. The unramified comparison in
Theorem~\ref{weak} holds at \emph{every} good $v\nmid\ell$ for
this same representation. By Proposition~\ref{arch},
$\Sigma_i=\pi_i|\det|^{-a/2}$ is $L$-algebraic. Thus at every
such place we have
\[
 \iota\det(1-T\Fr_v\mid V_i)
   =\det(1-T\,\Sat(\Sigma_{i,v})).
\]
Indeed $|\varpi_v|_v=q_v^{-1}$, so the twist multiplies each unitary
Satake root by $q_v^{a/2}$. Here and throughout, $L$-algebraic
refers to the Langlands normalization, independently of the symbol
$L$ for the ground field.

If $\Sigma_i\simeq\Sigma_j$, the last equality gives equal
traces for $V_i$ and $V_j$ at every good $v\nmid\ell$. Apply
$\iota^{-1}$ to these equalities. The Frobenius conjugacy classes
at these places are dense in $G_L$ by Chebotarev, and both
$\ell$-adic trace functions are continuous. Brauer--Nesbitt gives
$V_i\simeq V_j$ and hence $i=j$. Multiplying the polynomial
identities with the prescribed multiplicities proves
\eqref{sat} away from $\ell$, with $\sum_i m_i b_i=n$.

\subhead{Tate twists}
A Tate twist by $(k)$ multiplies every geometric
eigenvalue at $v$ by $q_v^{-k}$ and changes the weight from $a$ to
$a-2k$. Thus the unitary roots are unchanged. The algebraic class
changes from $\Sigma_i$ to $\Sigma_i|\det|^k$. In particular the
one-dimensional representation $\Q_\ell(1)$ gives the adelic norm
character with value $q_v^{-1}$ at a uniformizer. This also checks
the orientation of Frobenius in the formula above.

\subhead{Independence of the coefficient prime}
Take any two lists obtained in this way, allowing different primes
and different extensions of $\jmath$. Their products agree outside
a finite set $S$ by Proposition~\ref{compatible}. Include in $S$ the
infinite places, the bad places and those over the two coefficient
primes. Let $\mathcal C$ be the set of distinct cuspidal classes
in their union. For $\Sigma\in\mathcal C$ let $c_\Sigma$ be the
difference of its multiplicities. For $v\notin S$ take the negative
logarithmic derivative multiplied by $T$ of the two polynomials.
The formal identity
\[
  -T\frac{d}{dT}\log\det(1-TA)=
               \sum_{j\ge1}\tr(A^j)T^j
\]
gives, for every $v\notin S$ and \emph{all} $j\ge1$,
\[
       \sum_{\Sigma\in\mathcal C} c_\Sigma
                  \tr(\Sat(\Sigma_v)^j)=0.
\]
Twist each $\Sigma$ by the common power $|\det|^{a/2}$.
The resulting cuspidal classes are unitary and remain distinct,
and at $(v,j)$ this multiplies the entire relation by the same
nonzero scalar $q_v^{-aj/2}$. The linear independence theorem
of Jacquet and Shalika \cite[Thm.~(4.2), pp.~806--807]{JS} now
applies to the unitary classes, allowing their ranks to vary.
Its test functions use all $j\ge1$ and a single finite exceptional
set $S$. The equality of polynomials supplies exactly these
relations. Thus $c_\Sigma=0$ for every $\Sigma$. The same argument
applies to any two lists satisfying the theorem. In fact
\cite[\S4.2, (1)--(3)]{JS} allows real norm twists of unitary
cuspidal representations, so equality of the polynomials would
give uniqueness even before imposing the common normalization.
No ordering of local roots is needed.

Now fix a good $v$ of residue characteristic $p$. Use any
$\lambda'$ over a prime $\ell'\ne p$. Its list is unramified there,
has polynomial $\jmath P_{t,v}$ and is the list just shown to be
independent of $\lambda'$. This proves the claim simultaneously at
all good places. Two distinct coefficient characteristics suffice
to cover them.

\subhead{The isobaric sum and cuspidality}
Form the Langlands sum of the finite list of cuspidal representations
over $L$, including repetitions \cite[p.~522]{Ram}. Equivalently,
form the sum of the unitary $\pi_i$ with multiplicities and twist
the result by $|\det|^{-a/2}$. Its rank is $\sum_i m_i b_i=n$.
The classification in \cite[Thm.~(4.2), pp.~806--807, \S4.3 and
Thm.~(4.4), pp.~808--809]{JS} determines the cuspidal data
from almost all places. At each place the local parameter of
the isobaric sum is the direct sum of the local parameters
\cite[(1.3.1) and the paragraph following it, p.~64]{KMSW}.
In particular, wherever all summands are spherical the sum
is spherical and its Satake class is their direct sum.
If the sum is cuspidal, the common normalization makes it unitary.
Indeed its normalized central character is the product of the
unitary central characters of the $\pi_i$ with multiplicities.
A cuspidal representation with unitary central character occurs
in the corresponding cuspidal Hilbert space by rapid decrease
\cite[p.~26]{Cog}.
At infinity the direct sum description can also be seen on
the inducing representations. Indeed the unitary blocks of
Proposition~\ref{arch} have inducing
exponents with real part zero. Normalized induction in stages
concatenates these blocks. Order the blocks for the twisted
quotient. This order is allowed before the twist as well, as we
explain in the proof of Proposition~\ref{arch}. Restriction to
$\C^\times$ therefore concatenates lists of integral exponents,
which proves $L$-algebraicity of the sum.

If the isobaric sum were cuspidal, the singleton consisting of that
sum would give the same good polynomials. The independence argument
above, which requires only cuspidality after the common unitary
normalization and equality of the polynomials, forces
$\sum_i m_i=1$. Conversely a singleton is cuspidal by construction.
For every $\lambda$ this length counts the simple factors with
multiplicity in a composition series over $\overline{\Q}_\ell$.
Length one is equivalent to absolute irreducibility, even when
semisimplicity of the initial representation is unknown.
Every $t\in\Q\setminus\{0,1\}$ belongs to $U(K)$, so taking $L=K$
gives automorphy over the row field itself.
\end{proof}

\subsection{A coefficient field for each constituent}
Each $P_{i,v}$ divides $\jmath P_{t,v}$ in $\C[T]$ and
has constant term one. Thus it is a product of factors $1-\alpha T$
with algebraic $\alpha$. Its coefficients are algebraic, but this
argument alone gives no common number field as $v$ varies. The functional equation used
in Section~\ref{trueplaces} requires a single such field.
We obtain one by varying the isomorphism $\iota$ while keeping
its restriction to $K$ fixed.

\Needspace{4\baselineskip}
\begin{proposition}\label{tracefield}
For fixed $(\lambda,\iota)$ and $i$ there is a number field $E_i$
containing the images under $\iota$ of the coefficients of all good
Frobenius polynomials of $V_i$ away from $\ell$. For $V_i(-e)$,
where $e=\dim J$, those coefficients are algebraic integers. At
all complex embeddings the roots of its monic characteristic
polynomial have absolute value $q_v^{(d+e)/2}$.
\end{proposition}
\begin{proof}
For $\gamma\in\operatorname{Aut}(\C/\jmath K)$ the
polynomial $\gamma P_{i,v}$ divides the same $\jmath P_{t,v}$.
Its reciprocal roots therefore belong to the original full
multiset, all of whose elements have modulus $q_v^{a/2}$.
This proves the weight condition for $\gamma\iota$ without
using continuity of $\gamma$. Apply Theorem~\ref{weak} anew to $V_i$
with this isomorphism. If $\pi_i'$ is the resulting unitary
cuspidal representation,
the good polynomial of $\pi_i'|\det|^{-a/2}$ is $\gamma P_{i,v}$.
Indeed both steps of normalization use the positive real square
root of $q_v$ after the new embedding. We never apply $\gamma$ to
that square root in the unitary Satake class.

Apply the construction to all the $V_i$ with $\gamma\iota$.
By uniqueness in Theorem~\ref{auto}, the resulting multiset is
unchanged. For each $i$ a single member of the original multiset
therefore accounts for the entire tuple $(\gamma P_{i,v})_v$
at the good places away from $\ell$. Let $s$ be the number of
distinct cuspidal classes in that multiset. Any finite set of
coefficients of the tuple $(P_{i,v})_v$ generates an extension of
$\jmath K$ of degree at most $s$. Indeed, every embedding of
this extension over $\jmath K$ extends to an automorphism of
$\C$, and the whole tuple has at most $s$ conjugates.
Choose a finite set for which the degree is maximal. Adjoining
any further coefficient cannot increase the degree, so the
resulting field $E_i$ already contains all the coefficients.

By \eqref{motive}, $V_i(-e)$ is a subquotient of degree $d+e$
cohomology of $X_t\times J$ after extension of scalars. Its
Euler polynomial is $P_{i,v}(q_v^eT)$, so the eigenvalues in the
monic characteristic polynomial acquire the factor $q_v^e$.
Integrality and the absolute values at all conjugates follow from
smooth projective good reduction of the product and
\cite[Thm.~(1.6), p.~276]{Del}. Indeed the roots are a submultiset
of the roots of the integral monic characteristic polynomial
of that cohomology group. Its coefficients are rational integers,
so every conjugate of a chosen root occurs there as well.
\end{proof}

\Needspace{4\baselineskip}
\begin{corollary}\label{thinall}
For each finite $L/K$ there is a thin subset of $U(L)$ outside which
all coefficient realizations are absolutely irreducible.
\end{corollary}
\begin{proof}
Apply Proposition~\ref{hilbert} at one coefficient place. Length one
with multiplicity one is independent of that place by
Theorem~\ref{auto}.
\end{proof}

\section{Finite-field functions and Hecke eigenvalues}\label{normal}

Two conventions affect the comparison with McCarthy's functions.
First, the lower Gauss sums in \eqref{dq} use $u\mapsto\psi(-u)$.
Replacing this character by $\psi$ introduces the factor
$\chi((-1)^n)$ in the Mellin expansion. Second, inversion of the
indexing character in the $p$-adic formula replaces $x$ by $x^{-1}$.
The two-row character formula requires all the characters to be
defined over the field of summation. For nonsplit rows we instead
compare the products over Frobenius orbits. The identities through
Proposition~\ref{mcgamma} are independent of reciprocity.

\subsection{Two full rows}

Let $k=\F_Q$ have characteristic $p\nmid N$ and fix $x\in k^\times$.
We assume that multiplication by $Q$ permutes each row. The finite
identities in this section allow the two rows to have entries in
common. We use the lifts of Section~\ref{results}, initially with
values in $\overline{\Q}$. Fix a nontrivial additive character
$\psi$ of $k$.
Extend every multiplicative character, including $\mathbf1$, by zero
at zero and write $\bar C=C^{-1}$ on the units. For $k_l=\F_{Q^l}$
set $\chi_l=\chi\circ\Nm_{k_l/k}$ and
\[
 g_l(C)=\sum_{u\in k_l^\times} C(u)\psi(\Tr_{k_l/k}u),\qquad g=g_1.
\]
Since $k_l/k$ is separable, the trace is surjective. Thus
$\psi\circ\Tr_{k_l/k}$ is nontrivial, and additive orthogonality
gives $g_l(\mathbf1)=-1$. For $C\ne\mathbf1$, set $u=zv$ in the
double sum for $g_l(C)g_l(\bar C)$. The inner sum over
$v\in k_l^\times$ is $Q^l-1$ for $z=-1$ and $-1$ otherwise. Hence
\[
 g_l(C)g_l(\bar C)=
 \sum_{z\in k_l^\times} C(z)\big(Q^l\mathbf1_{z=-1}-1\big)=Q^l C(-1).
\]
Every Gauss sum in the denominators below is therefore nonzero,
including those for trivial characters. For two rows of characters
on $k^\times$ put
\[
 P(\chi)=\prod_{i=1}^n g(A_i\chi)g(\overline{B_i\chi}).
\]
The full-row definition, for $Q=p$ in \cite[Def.~2.4, p.~3]{McD} and
for general $Q$ in \cite[Def.~1.1, p.~2]{MT}, is
\[
 {}_nF_n(\mathbf A;\mathbf B\mid x)_Q
 =-\frac1{Q-1}\sum_{\chi\in\widehat{k^\times}}
       \chi((-1)^n x)\frac{P(\chi)}{P(\mathbf1)}. \tag{M}\label{Mc}
\]
\Needspace{4\baselineskip}
\begin{proposition}[Comparison of the two Mellin sums]\label{mcfull}
If $N\mid Q-1$, then $H_Q(\sA,\sB;x)$ equals the value in
\eqref{Mc} for the characters \eqref{chars}. More generally, if
multiplication by $Q$ preserves both rows, \eqref{Mc} gives $H_Q$
when $P$ in the numerator and denominator is replaced by
\[
 P_{\rm orb}(\chi)=
 \prod_{O\ {\rm upper}}g_{l_O}(\theta_O\chi_{l_O})
 \prod_{O\ {\rm lower}}g_{l_O}(\theta_O\bar\chi_{l_O}).
\]
\end{proposition}
\begin{proof}
Fix a lower orbit $O$ of length $l=l_O$. Substituting $w=-u$
in its two Gauss sums, we find that its factor in $D(\chi)/D(1)$ is
\[
 \frac{\theta_O(-1)\bar\chi_l(-1)g_l(\theta_O\bar\chi_l)}
      {\theta_O(-1)g_l(\theta_O)}
 =\chi(-1)^l\,\frac{g_l(\theta_O\bar\chi_l)}{g_l(\theta_O)},
\]
since $\Nm_{k_l/k}(-1)=(-1)^l$ and $\bar\chi(-1)=\chi(-1)$.
The upper factors are unchanged. The lengths of the lower orbits,
counted with multiplicity, sum to $n$. It follows that
\[
 \frac{D(\chi)}{D(1)}
  =\chi(-1)^n\frac{P_{\rm orb}(\chi)}{P_{\rm orb}(\mathbf1)}.
\]
Substitution in \eqref{hsum} gives the asserted formula. If
$N\mid Q-1$, all orbits have length one and their characters
are $A_i$ above and $\bar B_i$ below, so $P_{\rm orb}=P$.

For $a\in k^\times$, replacing $\psi(u)$ by $\psi(au)$ multiplies
each upper ratio by $\chi(a)^{-l_O}$ and each lower ratio by
$\chi(a)^{l_O}$. These factors cancel because the rows have equal
length. We may therefore choose the additive character separately
over each extension field.
\end{proof}

\subsection{The starred function and a common shift}\label{starred}
McCarthy's original definition \cite[Def.~1.4, p.~2]{McS}
leaves one trivial lower character implicit. Replacing his index
by $n-1$ gives
\[
\begin{split}
 &{}_nF_{n-1}^{\star}(\mathbf A;B_1,\ldots,B_{n-1}\mid x)_Q\\
 &\quad=\frac1{Q-1}\sum_\chi \chi((-1)^n x)g(\bar\chi)
 \prod_{i=1}^n\frac{g(A_i\chi)}{g(A_i)}
 \prod_{i=1}^{n-1}\frac{g(\overline{B_i\chi})}{g(\bar B_i)} .
\end{split}
\]
Products over no indices are one. In particular the formula includes
the rank-one case.
\Needspace{4\baselineskip}
\begin{proposition}[Exact conversion to a starred value]\label{mcstar}
Suppose $N\mid Q-1$. Choose any lower index $h$ and put
$\eta=\bar B_h$. Then
\[
\begin{split}
 {}_nF_n(\mathbf A;\mathbf B\mid x)_Q
 &=c_h(x)\,{}_nF_{n-1}^{\star}
       ((A_i\eta)_i;(B_i\eta)_{i\ne h}\mid x)_Q,\\
 c_h(x)&=\eta((-1)^n x)\,\frac{P(\eta)}{P(\mathbf1)}.
\end{split}
\]
If $B_h=\mathbf1$ the factor is one. Under norm lift to $\F_{Q^s}$
and at the same argument $x$, the factor becomes $c_h(x)^s$.
\end{proposition}
\begin{proof}
First suppose $B_h=\mathbf1$. Its factor in \eqref{Mc} is
$g(\bar\chi)/g(\mathbf1)=-g(\bar\chi)$, so the two minus signs
cancel. For general $B_h$, write $\chi=\eta\rho$. Multiplication
by $\eta$ makes $B_h\eta$ trivial, and the Gauss product for the
translated rows is $P(\eta\rho)$ with denominator $P(\eta)$. Thus
\[
 \chi((-1)^n x)\frac{P(\chi)}{P(\mathbf1)}
  =c_h(x)\,\rho((-1)^n x)\frac{P(\eta\rho)}{P(\eta)} .
\]
As $\chi$ runs over all characters, so does $\rho$. Summing and
applying the trivial-character case proves the first assertion.
Over $\F_{Q^s}$ choose the additive character by composing $\psi$
with the trace, as permitted by Proposition~\ref{mcfull}. Then
$\Nm((-1)^n x)=((-1)^n x)^s$ and
$g_s(C\circ\Nm)=(-1)^{s-1}g(C)^s$ by the $d=1$ calculation in
Lemma~\ref{product}. The signs cancel in each ratio.
\end{proof}

\firststep{The shift factor at five}
Let $Q=5$, $\omega_5(2)=i$, $\alpha=1/4$, $\beta=1/2$ and $x=2$.
Here $A_1=\bar\omega_5$ and $\eta=\omega_5^2$, so the shifted
upper character is $\omega_5$. By Lemma~\ref{convolution} the
shifted value is $\bar\omega_5(1-2)=-1$. The terms at $z=2,3,4$
in $\sum_z\bar\omega_5(z)\omega_5^2(1-z)$ are $-i,-i,1$,
respectively. Grouping the Gauss product by the sum of its
variables gives $P(\mathbf1)=(1-2i)g(\omega_5)$.
Since $P(\eta)=-g(\omega_5)$ and $\eta(-2)=-1$, the factor
is $1/(1-2i)=(1+2i)/5$. The full value is $-(1+2i)/5$.

\subhead{Domain of the shift}
This argument reindexes characters of $k^\times$. A parameter
$\beta_h$ for which $(Q-1)\beta_h$ is nonintegral cannot define
this reindexing, even if all differences of labels happen to split
after subtraction. Corollary~\ref{splitdegree} explains the change
of trace when one enlarges the residue field instead.

\subsection{Rational subrows}

For $d\ge1$ write $\Delta_d(a)=\{z\in\Q/\Z:dz=a\}$. We use
the product identity of Lemma~\ref{product}, proved independently
in Section~\ref{powertrace}.

A quotient of polynomials cannot record which roots occur on both
sides. To compare \eqref{hsum} with \cite[(6.1)--(6.2), pp.~25--26]{MT},
we keep track of these roots before cancellation. Let $U,V$ be
submultisets of $\sA,\sB$, respectively, whose complements
$U',V'$ have all their entries in $\frac1{Q-1}\Z/\Z$. Suppose
\[
 \frac{\prod_{a\in U}(X-e^{2\pi i a})}{\prod_{a\in V}(X-e^{2\pi i a})}
 =\frac{\prod_{i=1}^u(X^{d_i}-1)}{\prod_{i=1}^w(X^{e_i}-1)} .
\]
Take the exponents $d_i,e_i$ positive, and cancel identical factors
between numerator and denominator on the right. If an exponent is
divisible by $p$, choose the largest such exponent $d$. A primitive
$d$th root then occurs on only one side of this fraction, since
every exponent divisible by $d$ is divisible by $p$. Its order
cannot divide $N$, contrary to the left side. Thus all remaining
exponents are prime to $p$.

Denote by $C_+$ the labels of the roots of the monic gcd on the
right and by $C_-=U\cap V$ the multiset intersection on the left.
Both are $Q$-stable. Indeed removing the fixed entries in $U',V'$
leaves $Q$-stable multisets, and the roots of each binomial on
the right are permuted by raising to the $Q$th power.
For a multiset $C$ put $s_C(j)=\operatorname{mult}_C(j/(Q-1))$
and define
\[
 b=|C_+|-|C_-|,\quad s(j)=s_{C_+}(j)-s_{C_-}(j),\quad
 M=\frac{\prod_i d_i^{d_i}}{\prod_i e_i^{e_i}},\quad T=\bar\omega_Q .
\]
With $M$ reduced in $k^\times$, use the remaining factors
\[
 P_0(\chi)=\prod_{a\in U'}g(T^{(Q-1)a}\chi)
                \prod_{b'\in V'}g(T^{-(Q-1)b'}\bar\chi).
\]
\Needspace{4\baselineskip}
\begin{proposition}\label{mcmixed}
The orbit value $H_Q$ is
\[
\begin{split}
 \frac{(-1)^{u+w+1}}{Q-1}\sum_{j=0}^{Q-2}
 &Q^{s(-j)-s(0)} T^j\big((-1)^{n+b}M^{-1}x\big)
 \frac{P_0(T^j)}{P_0(1)}\\[-2pt]
 &{}\times\prod_i g(T^{jd_i})\prod_i g(T^{-je_i}).
\end{split}
\]
For disjoint $U,V$ of equal length, this is the formula of
\cite[(6.2), p.~26]{MT}, with $b$ the degree of the gcd there and
$T$ chosen as above. The differences $b$ and $s(j)$ account
for common entries in all characteristics, including two.
\end{proposition}
\begin{proof}
Delete $C_-$ and append $C_+$ in both subrows. A common orbit of
length $l$ with twisted upper character $E$ contributes
$\bar E(-1)g_l(E)g_l(\bar E)$ to the signed Gauss product.
This is $Q^l$ unless $E=\mathbf1$, when it is $1$. For
$\chi=T^j$ the latter equality requires $c=-j/(Q-1)$ in $\Q/\Z$,
so $c$ is fixed by $Q$. Thus the change multiplies $D(\chi)$
by $Q^{b-s(-j)}$ and $D(1)$ by $Q^{b-s(0)}$. The new ratio
is the old one times $Q^{s(0)-s(-j)}$.

The new subrows are the unions of the $\Delta_{d_i}(0)$ and
$\Delta_{e_i}(0)$ of Section~\ref{powertrace}. Write $\chi=\omega_Q^{(Q-1)z}$. The upper
signed labels in a set of size $d$ become
$z-\Delta_d(0)=\Delta_d(dz)$, whose orbit lengths need not be one.
Lemma~\ref{product} applied to $\chi^d$ and divided by its trivial case
gives
\[
 \frac{g(\chi^d)}{g(\mathbf1)}
 \chi^d\big((-1)^{d+1}/d\big)=-g(\chi^d)\chi(d^{-d})
\]
because $d(d+1)$ is even. For a lower block of size $e$, we use
$\bar\chi$ and $\psi(-\,\cdot\,)$. The change of additive character
in $g(\bar\chi^e)$ contributes $\chi(-1)^e$, giving the factor
$-g(\bar\chi^e)\chi(e^e)\chi(-1)^e$. The remaining lower entries
contribute $\chi(-1)^{|V'|}$ to the sign. Since
$\sum_i e_i+|V'|=n+b$, the combined character factor, including
$\chi(x)$, is $\chi((-1)^{n+b}M^{-1}x)$. Undoing the change of
ratio in \eqref{hsum} now gives the stated sum.
\end{proof}

\subsection{The gamma function over an odd finite field}

\firststep{The gamma factors} For $Q=p^f$ with $p$ odd and $p\nmid N$ use the embedding
$\eta_v$ of Section~\ref{results} to view all roots in
$\overline{\Q}_p$. In this subsection $\omega_Q$ denotes the
resulting Teichm\"uller character. Write
$\langle z\rangle=z-\lfloor z\rfloor$,
$u_j=j/(Q-1)$, and for Morita's gamma function put
\[
 \mathcal B_k(a,u)=(-p)^{-\lfloor\langle p^ka\rangle+p^ku\rfloor}
 \frac{\Gamma_p(\langle p^k(a+u)\rangle)}
      {\Gamma_p(\langle p^ka\rangle)} .
\]
McCarthy's definition \cite[Def.~5.1, p.~14]{McG}, \cite[Def.~2.5, pp.~3--4]{MT} is
\begin{equation}\label{gmdef}
\begin{split}
 {}_nG_n[\sA;\sB\mid y]_Q={}&-\frac1{Q-1}\sum_{j=0}^{Q-2}
 (-1)^{jn}\bar\omega_Q^j(y)\\[-3pt]
 &{}\times\prod_{i=1}^n\prod_{k=0}^{f-1}
 \mathcal B_k(\alpha_i,-u_j)\mathcal B_k(-\beta_i,u_j).
\end{split}
\end{equation}
\Needspace{4\baselineskip}
\begin{proposition}\label{mcgamma}
For $Q$-stable rows and $x\in k^\times$,
$\iota_v H_Q(\sA,\sB;x)={}_nG_n[\sA;\sB\mid x^{-1}]_Q$.
In the split case this agrees with \cite[Lem.~2.6, p.~4]{MT}.
\end{proposition}
\begin{proof}
Take $\chi=\omega_Q^j$ in Proposition~\ref{mcfull}. Choose the
additive character by composing the absolute trace with
$z\mapsto\zeta_p^z$ for a primitive $p$th root $\zeta_p$.
For an orbit of length $l$, take $(a,u)=(\alpha,-u_j)$ in the
upper row and $(a,u)=(-\beta,u_j)$ in the lower row. Norm lift
multiplies the character exponent by $(Q^l-1)/(Q-1)$. Thus the
exponents in the numerator and denominator are $-(Q^l-1)(a+u)$
and $-(Q^l-1)a$, respectively. Both are integers by $Q^la=a$
in $\Q/\Z$ and $(Q-1)u\in\Z$. In the Gross--Koblitz formula
\cite[Thm.~3.5, p.~7]{MT} each Gauss sum has leading sign $-1$.
These signs cancel in the ratio, leaving
\[
 \varpi^{(p-1)\sum_{h=0}^{fl-1}(z'_h-z_h)}
 \prod_{h=0}^{fl-1}\frac{\Gamma_p(z'_h)}{\Gamma_p(z_h)},\quad
 z'_h=\langle p^h(a+u)\rangle,\quad z_h=\langle p^ha\rangle,
\]
where $\varpi^{p-1}=-p$ and $\varpi\equiv\zeta_p-1\bmod(\zeta_p-1)^2$.
Set $h=k+fb$ with $0\le k<f$ and $0\le b<l$. Since
$(Q-1)u\in\Z$ we have $Q^b u-u\in\Z$. Consequently
\[
 \begin{aligned}
 z_h&=\langle p^k Q^b a\rangle,\\
 z'_h&=\langle p^k Q^b a+p^ku\rangle,\\
 z'_h-z_h&=p^ku-\lfloor\langle p^kQ^ba\rangle+p^ku\rfloor .
 \end{aligned}
\]
As $b$ varies, $Q^ba$ traverses all the signed labels in this orbit.
We count each orbit with its multiplicity. For fixed $k$ the linear
terms across both rows sum to
$-np^ku_j+np^ku_j=0$. Hence the total exponent of $\varpi$ is
$p-1$ times the negative sum of the floors. This integer identity
allows the substitution $\varpi^{p-1}=-p$ after multiplication.
The remaining gamma quotients are exactly those in \eqref{gmdef}.
Finally $\chi(-1)^n=(-1)^{jn}$ and
$\chi(x)=\bar\omega_Q^j(x^{-1})$. Zero fractional parts are
allowed, since the Gauss formula includes the trivial character
and $\Gamma_p(0)=1$.
\end{proof}

\subhead{The inverse argument at five}
Take the nonsplit example of Section~\ref{nonsplitexample} with $Q=5$,
$\sA=(1/3,2/3)$, $\sB=(1/4,0)$ and $x=2$. We work modulo $5^6$,
where $\omega_5(2)\equiv14557$. For $y=3=x^{-1}$, multiply
the summands of \eqref{gmdef} by $5$ to clear the sole negative
power of $5$. Before multiplication by $-1/4$ their residues in
order are $5,4269,4940,10675$. Thus
$5\,{}_2G_2(y)\equiv14559=2+14557$, in agreement with the
finite-field trace. At $y=2$ the scaled value is instead $6406$.
To obtain these residues, represent each gamma argument by an
integer $0<b\le5^6$ and use $(-1)^b\prod_{1\le a<b,\,5\nmid a}a$.
The expression is periodic
modulo $5^6$ since the units have product $-1$. Continuity gives
the rule on $\Z_5$.

\subsection{From the normalized values to Hecke eigenvalues}
\begin{proof}[Proof of Theorem~\ref{ffmain}]
\phantomsection\label{proof:ffmain}%
Fix $L,t,\jmath$ as in the statement. We shall deduce all three
identities from the factorization \eqref{sat} at good places.
Only the existence of a common multiset of cuspidal representations
enters the argument. We shall have no occasion to use local
compatibility at ramified places.
\firststep{Residue field extensions} Fix a good $v$ of residue
characteristic $p$ and choose $\lambda\mid\ell$ with $\ell\ne p$.
Arithmetic Frobenius acts on $\mu_N$ by $q=q_v$. Since it fixes
$L$, it fixes $K$, so $q\bmod N$ belongs to $H$. The same holds
for $Q=q^j$. The $j$th power of a cycle of length $l$ has
$\gcd(l,j)$ cycles of length $l/\gcd(l,j)$. These are precisely
the orbits to use over $\F_Q$.

The specialization is unchanged by this residue extension and
geometric Frobenius there acts by $\Fr_v^j$. Repeating \eqref{orbit}
with the new orbits gives
$H_Q(\sA,\sB;x)=\tr(\Fr_v^j\mid\MM(t)_\lambda)$ in the coefficient
embedding. Proposition~\ref{compatible} places this value in $K$.
\subhead{Power traces from the Euler polynomial} For any matrix $S$, triangularization gives
$-\log\det(1-ZS)=\sum_{j\ge1}\tr(S^j)Z^j/j$ as a formal series.
Applying this identity to the good polynomial and its factorization
in Theorem~\ref{auto} gives
\[
 \sum_{j\ge1}\jmath H_{q^j}(\sA,\sB;x)\frac{Z^j}{j}
 =-\log\big(\jmath P_{t,v}(Z)\big)
 =\sum_{j\ge1}\sum_i m_i\tr(S_{i,v}^j)\frac{Z^j}{j}.
\]
Comparing the coefficients of $Z^j/j$ proves \eqref{finite}.

\subhead{McCarthy's normalizations} For $N\mid Q-1$,
Proposition~\ref{mcfull} gives the two-row formula. If also
$\beta_n=0$, the last lower character is trivial and
Proposition~\ref{mcstar} has $c_n(x)=1$. For odd $p$ use
Proposition~\ref{mcgamma}, which needs only the stability of the
rows under $Q$. The resulting $p$-adic value lies in $\iota_v(K)$.
Consequently
\[
 \jmath\!\left(\iota_v^{-1}
       ({}_nG_n[\sA;\sB\mid x^{-1}]_Q)\right)
          =\sum_i m_i\tr(S_{i,v}^j).
\]
The inverse of $\iota_v$ is taken on its image alone. Since
$\Sigma_i=\pi_i|\det|^{-(r-1)/2}$ and $|\varpi_v|_v=q^{-1}$,
passing to unitary $\pi_i$ gives
\[
 \jmath H_Q=q^{j(r-1)/2}\sum_i m_i\tr(\Sat(\pi_{i,v})^j).
\]
No such weight factor occurs in \eqref{Mc}.
\end{proof}

\Needspace{4\baselineskip}
\begin{corollary}[The first splitting degree]\label{splitdegree}
Under the hypotheses of Theorem~\ref{ffmain}, fix a good place $v$
and let $d=\ord_N(q)$, with $d=1$ for $N=1$. Form the rows of
\eqref{chars} over $\F_{q^d}$. For every $s\ge1$ denote their norm
lifts to $\F_{q^{ds}}$ by $\mathbf A_s,\mathbf B_s$. Then
\[
 \exp\!\left(\sum_{s\ge1}{}_nF_n(\mathbf A_s;\mathbf B_s\mid x)_{q^{ds}}
                         \frac{Z^s}{s}\right)
 =\prod_i\det(1-Z S_{i,v}^{d})^{-m_i}.
\]
\end{corollary}
\begin{proof}
Norm lift in \eqref{chars} multiplies each exponent by
$(q^{ds}-1)/(q^d-1)$. Use \eqref{finite} with $j=ds$ and exponentiate.
\end{proof}
When $d=1$ the right side is the full good Euler factor.
For $d>1$ the first character sum measures the $d$th power trace.
Power traces are the coefficients of the logarithmic derivative
multiplied by $Z$, and generally differ from the coefficients of
the Euler factor itself.

\subsection{Comparison with the rank-two trace formulas}\label{ranktwotraces}
Take $\sA=(h,-h)$ and $\sB=(c,-c)$ with $h,c\in\Q/\Z$ and
$h\ne\pm c$. Let $N$ be the least common denominator and put
$K_N=\Q(\zeta_N)^+$. Complex conjugation preserves each inverse
pair, so $K\subseteq K_N$ and we may take $L=K_N$ in
Theorem~\ref{ffmain}. Fix $t\in\Q\setminus\{0,1\}$, a place $v$
of $K_N$ satisfying \eqref{good}, and a place
$w$ of $\Q(\zeta_N)$ above $v$. Write $q=\#k_v$, $f=[k_w:k_v]$
and $Q=q^f$. Since the extension is of degree at most two and
$k_w$ contains $\mu_N$, we have $f\in\{1,2\}$ and $N\mid Q-1$.
Choose $\eta_v$ inducing $w$ and use $\widetilde\jmath$ on the
roots of unity as in Section~\ref{results}.

For $x\in k_w^\times$, the lift of $x^{(Q-1)/N}$ through reduction
at $w$ is $\omega_Q(x)^{(Q-1)/N}$. The sign in \eqref{chars}
inverts both characters in each row relative to the convention
of \cite[\S1.1, p.~2]{TrWild}. Since the inversion permutes
each pair and \eqref{Mc} is symmetric in each row, the effective
normalization of that paper is
\[
 F_w(h,c;t)=Q^\eta\,\jmath H_Q(\sA,\sB;\rho_v(t)),\qquad
 \eta=\begin{cases}
  1 & h\ne0\ \text{and}\ c\ne0,\\
  0 & \text{otherwise}.
 \end{cases}
\]
Here Theorem~\ref{ffmain} identifies the unscaled sum. When
both parameters are nonzero, $r=0$ and $H_Q$ has weight $-1$.
Otherwise disjointness forces exactly one row to be $(0,0)$, so
$r=2$ and the weight is $1$. In either case $r-1+2\eta=1$.
For $c=0$ and $h=m/N$ the factor $Q^\eta$ is one, as in
\cite[Prop.~2.4, p.~6]{TrPP} and \cite[Prop.~2.8, p.~9]{TrOdd}.

Under the hypotheses of the rank-two modularity results cited
below, write $X^2-a_vX+\delta_v$ for the Hecke polynomial of the
effective system at $v$, with roots $\alpha_v,\beta_v$. Passing
from $v$ to $w$ raises the roots to their $f$th powers, so
\[
 F_w(h,c;t)=\alpha_v^f+\beta_v^f=
 \begin{cases}
 a_v & f=1,\\
 a_v^2-2\delta_v & f=2.
 \end{cases}
\]
The second equality for $f=2$ follows from
$(\alpha_v+\beta_v)^2-2\alpha_v\beta_v=a_v^2-2\delta_v$.
For odd $N$ and $c=0$, \cite[Thm.~8.1, (8.3), p.~42]{TrOdd}
assumes that the effective realization is a finite-order twist
of the cohomological system of a Hilbert eigenform. At $w$ the
Frobenius trace formula must apply, and at $v$ both the twisting
character and the cohomological system must be unramified for an
auxiliary coefficient prime away from $v$. Under these hypotheses
one obtains the displayed equality by absorbing the twist into
the Hilbert eigenform. Indeed its value on $\Fr_w$ is the $f$th
power of its value on $\Fr_v$, exactly as required for the two
twisted roots.
For the effective systems in \cite[Thm.~1.1]{TG},
\cite[Thm.~1.1, (1.4)]{TrPP} and \cite[Thm.~1.1, (1.2)]{TrWild},
one has $\delta_v=q$ under the respective hypotheses. At an inert
place the formula therefore reads
$Q^\eta\jmath H_Q(\sA,\sB;\rho_v(t))=a_v^2-2q$ with $Q=q^2$.
In general, if $f=2$ and the determinant $\delta_v$ is known,
the trace over $k_w$ determines
$a_v^2=F_w(h,c;t)+2\delta_v$. For $a_v\ne0$ this identity alone
cannot distinguish $a_v$ from $-a_v$. For $a_v=0$ there is
only one possibility.

\addtocontents{toc}{\protect\contentscontinuation}

\section{Common upper and lower parameters}\label{common}

Suppose that a parameter occurs in both rows. In the Mellin
expansion the two corresponding Gauss sums have constant product
except at the character for which both multiplicative characters
become trivial. Such a character exists over the ground field if
and only if Frobenius fixes the common parameter. Thus cancellation
of a common orbit may leave the value over the ground field unchanged
and still alter the value over an extension.
We now drop \eqref{D}. Keep $K$ and $N$ for the original rows
and define $H_Q$ by the sum in \eqref{hsum}. Put
$C=\sA\cap\sB$ with multiplicities $h_c$, zero off the support.
Deleting $C$ gives disjoint rows $\sA',\sB'$ of length $k_0$.
Write $H'_Q$ for their value and
$R'_Q(\chi)=D_{\rm rem}(\chi)/D_{\rm rem}(\mathbf1)$ for their
ratio with the signed additive characters as in \eqref{hsum}.
If $k_0=0$, the empty product gives $R'_Q=1$, so orthogonality
gives $H'_Q(x)=0$ for $x\ne1$. For any label $c$ fixed by $Q$ put
$[c]_Q=\omega_Q^{(Q-1)c}$.

\Needspace{4\baselineskip}
\begin{lemma}[Cancellation with multiplicities]\label{cancel6}
For $Q$-stable rows and $x\in\F_Q^\times-\{1\}$,
\[
 H_Q(x)=Q^{h_0}\left(H'_Q(x)+
 \sum_{\substack{c\in\operatorname{supp}C\\Qc=c}}
 [c]_Q(x)R'_Q([c]_Q)\sum_{s=1}^{h_c} Q^{-s}\right).
 \tag{A}\label{overlaptrace}
\]
For $k_0>0$ let $J'$ and $J'_c$ be the projected Jacobi lines
of the remaining rows and of $(\sA'-c,\sB'-c)$, respectively.
If $Qc=c$, both pairs are $Q$-stable. The geometric Frobenius
eigenvalues of their lines satisfy
\[
 R'_Q([c]_Q)=\Fr_Q(J'_c)/\Fr_Q(J').
 \tag{J}\label{jacquot}
\]
\end{lemma}
\Needspace{4.5\baselineskip}\begin{proof}
\openingstep{The common Gauss factors} In a common orbit of length $l$ represented by $c$ the paired characters
are $E=\omega_{Q^l}^{-(Q^l-1)c}\chi_l$ and $\bar E$.
Their product of Gauss sums with opposite additive characters is
$\bar E(-1)g_l(E)g_l(\bar E)$, equal to $Q^l$ if $E\ne\mathbf1$
and one otherwise. Writing $\chi=\omega_Q^j$ shows that $E=\mathbf1$
exactly for $c=j/(Q-1)$ modulo one. Then $Qc=c$, so $l=1$.
In the denominator this occurs only for $c=0$, giving the factor
$Q^{h_0}$ after division. Since a fixed character $\chi$ singles
out at most one such label, we obtain
\[
 \frac{D(\chi)}{D(1)}
 =Q^{h_0}R'_Q(\chi)
 \left(1+\sum_{Qc=c,\ h_c>0}
       (Q^{-h_c}-1)\mathbf1_{\chi=[c]_Q}\right).
\]
Multiply by $\chi(x)/(1-Q)$ and sum, using
$(1-Q^{-h})/(Q-1)=\sum_{s=1}^hQ^{-s}$.

\subhead{Translation of the parameters} Since $Qc=c$, multiplication
by $Q$ commutes with translation by $-c$. Thus translation preserves
the orbit lengths. The norm lift of $[c]_Q$ is $[c]_{Q^l}$,
so the upper exponents $-\alpha$ become $-\alpha+c$
and the lower exponents $\beta$ become $\beta-c$ in label notation.
Thus $D_{\rm rem}([c]_Q)$ is the shifted product at $\mathbf1$.
This calculation includes the factors of any nonzero
parameter that becomes zero after translation. Since the shifted row field is fixed by $Q$,
its residue field at the chosen reduction embeds in $\F_Q$.
The Jacobi construction in Sections~\ref{descent} and~\ref{count}
therefore applies to both pairs over the same field, with the same
lift and any auxiliary prime different from $p$. Here we use the
constant Jacobi varieties alone, so no choice of an argument
different from zero and one is needed in this comparison.

\subhead{The quotient of Jacobi factors} For either disjoint pair $\mathcal D$ just considered, write
$r_{\mathcal D}$ for its number of zero labels and $e_{\mathcal D}$
for the dimension of its Jacobi variety in Section~\ref{covers}. The removal
of zero labels, Lemma~\ref{scalar} and Proposition~\ref{counting} give
\[
 D_{\mathcal D}(1)=(-1)^{r_{\mathcal D}}C_\delta B_{J,\mathcal D}
 =(-1)^{r_{\mathcal D}+e_{\mathcal D}}C_\delta
                    \Fr_Q(J_{\mathcal D}).
\]
Since the rows have equal length, translation preserves $\delta$
and therefore $C_\delta$. This includes $\delta=0$, when
$C_\delta=Q$. Although the zero counts may change,
$r_{\mathcal D}+e_{\mathcal D}=2k_0-2+\eps$ is independent of the
translation. Both the scalar and the sign cancel on taking the
quotient, which proves \eqref{jacquot}.
\end{proof}

\Needspace{4\baselineskip}
\begin{corollary}[Modularity with coincident characters]\label{ffoverlap}
For two arbitrary rows of length $n\ge1$ in $\Q/\Z$, fix a finite extension
$L/K$, $t\in U(L)$ and $\jmath:K\hookrightarrow\C$.
There is a list of $L$-algebraic cuspidal classes over $L$ of total
degree $n$, unramified at every $v$ satisfying \eqref{good}, for which
\eqref{finite} holds for all $j\ge1$. The full-row, starred and
$p$-adic identities of Theorem~\ref{ffmain} hold with the same
splitting, trivial-character and parity conditions. Different
constituents can have different weights.
\end{corollary}
\begin{proof}
If $C$ is empty, apply Theorem~\ref{ffmain}. Otherwise $H$
preserves $C$ and the two remaining rows. Thus their field is
contained in $K$, and their common denominator divides $N$.
If $k_0>0$, the remaining realization over $L$, twisted by
$(-h_0)$, contributes the term $Q^{h_0}H'_Q(x)$ of
\eqref{overlaptrace}. We construct representations for the
other terms by grouping common parameters into Galois orbits.

\firststep{The correcting characters}
The action of $G_L$ on the labels factors through
$\Gal(F/(F\cap L))\subseteq H$. Take one $c=a/m$ in lowest terms
per orbit in $\operatorname{supp} C$, using $0/1$ for zero.
An element with cyclotomic exponent $u$ fixes $c$ if and only if
$u\equiv1\bmod m$, so the stabilizer is $G_{L_c}$ for
$L_c=L(\mu_m)$. This subgroup preserves both shifted rows, whose
row field is thus contained in $L_c$. Use the common coefficient field $F$, with
$\widetilde\jmath|_F$ fixed and a completion above each $\ell$.
On $G_{L_c}$ define
\[
 \kappa_{c,t}(\sigma)=\left(\frac{\sigma(t^{1/m})}{t^{1/m}}\right)^{-a},
 \qquad
 \xi_c=\kappa_{c,t}\otimes J'_c\otimes
                    (J'|_{G_{L_c}})^\vee .
\]
Both Jacobi lines are taken over the chosen coefficient field
and restricted to $G_{L_c}$. When $k_0=0$ put $\xi_c=\kappa_{c,t}$.
Since $G_{L_c}$ fixes $\mu_m$, the Kummer character is independent
of the choice of $t^{1/m}$. For $1\le s\le h_c$ put
\[
 W_{c,s}=\left(\operatorname{Ind}_{G_{L_c}}^{G_L}\xi_c\right)(s-h_0).
 \tag{I}\label{indcorr}
\]
\subhead{Frobenius on the induced representations}
Fix $v$ satisfying \eqref{good}, take $\ell\ne p$ and let
$D_c=\Gal(L_c/L)$. This abelian extension is unramified at $v$
because $m\mid N$. The algebra of $m$th roots of $t$ is finite
\'etale over the local integers, since $t$ and $m$ are units.
Thus $\kappa_{c,t}$ is unramified above $v$. Both Jacobi lines
are unramified there by Section~\ref{frob}. In particular inertia acts
trivially on every summand of \eqref{indcorr}.

Write $\Phi$ for a geometric Frobenius lift at the place determining
$\rho_v$, and let $f$ be the least positive integer with $q^fc=c$.
It is the residue degree in $L_c/L$, since $\Phi$ acts on $\mu_m$
by $q^{-1}$. This convention gives $f=1$ for $c=0$. On the cosets
$gG_{L_c}$ the permutation by $\Phi$ has cycles of length $f$.
Let $u_g$ be the place above $v$ obtained by reduction $\rho_v\circ g$.
For the untwisted induction the local polynomial is
\[
 \prod_{u\mid v}\left(1-\xi_c(\Fr_u)Z^f\right).
 \tag{P}\label{cycle7}
\]
Indeed the cycles correspond to the places above $v$. On one
cycle the product of its scalar maps is the action of
$g^{-1}\Phi^f g$ on the line, namely $\xi_c(\Fr_{u_g})$.
Expanding the determinant of the cyclic matrix gives its factor.

Put $Q=q^j$. If $f\nmid j$, then $\Phi^j$ fixes no coset,
so its trace vanishes. If $f\mid j$, it fixes every coset and
acts on the line indexed by $gG_{L_c}$ through the $(j/f)$th
power of $\Fr_{u_g}$. Put $x=\rho_v(t)$. For arithmetic Frobenius
of degree $Q$ the ratio of
the image of a root of $t$ to that root reduces to $x^{(Q-1)/m}$.
Passing to geometric Frobenius and using the exponent $-a$ in
$\kappa_{c,t}$ gives the lift of $x^{a(Q-1)/m}$. On $\mu_N$ the
inverse lift for $\rho_v\circ g$ is $g^{-1}\circ\Tw_{\rho_v}$.
Consequently the Kummer value in our fixed coefficients is
$[g^{-1}c]_Q(x)$. In the Jacobi sums of \eqref{B} the same lift
permutes the remaining rows and replaces the shift by $g^{-1}c$.
Formula \eqref{jacquot} now applies over $\F_Q$.

Since $D_c$ is abelian, the map $gG_{L_c}\mapsto g^{-1}c$
is a bijection onto the orbit $G_Lc$. All its labels are fixed
by $Q$ if $f\mid j$, and none otherwise. Including the Tate
twist therefore gives, for every $j\ge1$,
\[
 \tr(\Phi^j\mid W_{c,s})
 =Q^{h_0-s}\sum_{\substack{b\in G_Lc\\Qb=b}}
          [b]_Q(x)R'_Q([b]_Q).
 \tag{T}\label{trcorr}
\]
A cycle fixed pointwise by $\Phi^j$ contributes all $f$ diagonal terms.
\par\Needspace{7\baselineskip}
For example, suppose that both rows consist of the single label
$c=1/4$. Then $k_0=h_0=0$ and $h_c=1$. Since $K=\Q(i)$, we have
$L_c=L$ and \eqref{indcorr} gives $W_{c,1}=\kappa_{c,t}(1)$.
Take $q=5$, $x=2$ and $\omega_5(2)=i$. Geometric Frobenius acts
by $i$ on the Kummer line and by $1/5$ on the Tate twist.
Its trace on $W_{c,1}$ is therefore $i/5$, and the trace of its
square is $-1/25$. Arithmetic Frobenius inverts both factors
and hence acts on $W_{c,1}$ by $(i/5)^{-1}=-5i$.
\subhead{The trace of the sum}
Summing \eqref{trcorr} over $s$ and the orbits, and adding the
trace $Q^{h_0}H'_Q(x)$ when $k_0>0$, gives \eqref{overlaptrace}.
The dimension is
\[
       k_0+\sum_{c\,\bmod G_L}h_c[L_c:L]
       = k_0+|C|=n .
\]
Each orbit trace lies in $F$ by \eqref{B} and \eqref{jacquot} and is
independent of the coefficient prime away from $v$, with $\rho_v$
fixed. Newton's identities therefore give compatible characteristic
polynomials for each system. Individual orbit traces need not be
fixed by $H$, which can permute the $G_L$-orbits. Their sum,
together with the remaining term, belongs to $K$ by
Proposition~\ref{compatible}.

\subhead{Weights}
For nonempty remaining rows write $r'$ and $r'_c$ for the numbers
of zero entries before and after the shift. The twisted remaining
system has weight $r'-1+2h_0$. Put $e'=e'_c=0$ when $k_0=0$.
Otherwise let $e',e'_c$ be the corresponding Jacobi dimensions.
Each $W_{c,s}$ is pure of weight
\[
             a_{c,s}=e'_c-e'+2(h_0-s).
\]
Indeed the Kummer eigenvalues have finite order, and at $u\mid v$
the absolute value of the quotient on the Jacobi lines is
$(q^f)^{(e'_c-e')/2}$ under every complex embedding.
Equation \eqref{cycle7} takes $f$th roots and the Tate twist
multiplies them by $q^{h_0-s}$.

\subhead{Reciprocity for the separate summands}
These representations are continuous, defined over a finite
extension of $\Q_\ell$ and unramified outside finitely many places.
At each $w\mid\ell$, pass to a finite Galois extension of $L_w$
over which the action on the cosets and all the finite Kummer
characters become trivial. There the induction is
a direct sum of conjugate tensor products of geometric lines
with Tate twists. These are de Rham by smooth proper comparison
and stability under tensor products and duals. Finite descent
\cite[Prop.~6.3.8, p.~80]{BC} gives the assertion over $L_w$.

Apply the argument of Section~\ref{automorphy} to each pure
system separately. A simple constituent inherits the same weight
because its good Frobenius eigenvalues occur in the full system.
It is de Rham by stability under subquotients. Theorem~\ref{weak}
and Proposition~\ref{arch} thus apply with its own weight.
For each fixed system of weight $a$, replace $T$ by $q_v^{-a/2}T$
in the common good polynomials. This gives equality for the
unitary lists at all but finitely many places.
By \cite[Thm.~(4.2), pp.~806--807]{JS} the unitary lists agree,
with multiplicities. Twisting back by $|\det|^{-a/2}$ gives
the same assertion for the original lists. This argument compares
one pure system at a time, even if two of the final lists have
common constituents. For a prescribed good place $v$,
choose a coefficient prime away from $v$. Concatenating the lists
now gives \eqref{finite}, even when the weights differ.
Changing $\widetilde\jmath$ above
$\jmath$ only permutes the correction lists. Indeed, an element
of $H$ sends the orbit in \eqref{trcorr} to an orbit of the same
weight because the cyclotomic group is abelian. Apply the same
multiplicity-one comparison to these matched systems.
Propositions~\ref{mcfull},
\ref{mcstar} and~\ref{mcgamma} give the three comparisons under
their respective hypotheses.
\end{proof}

\subsection{Examples in characteristic five}
\firststep{A common zero}
Take $x=2$ in $\F_5$ and
\[
                \sA=(1/2,0),\qquad \sB=(0,0).
\]
The remaining rows are $(1/2)$ and $(0)$ with trace
$\phi(1-x)=1$, where $\phi$ is quadratic. This is the rank-one
calculation of Lemma~\ref{convolution}, since the kernel sums to
$-1$. The common zero gives $h_0=1$ and $R'_5(1)=1$.
Consequently \eqref{overlaptrace} gives $H_5(2)=5+1=6$.

For the two full rows the rational presentation is
$(X^2-1)/(X-1)^2$. Here $C_+=C_-=\{0\}$ in
Proposition~\ref{mcmixed}, so $b=s(j)=0$ for every $j$.
If one keeps only the gcd on the right, the erroneous choice
$b=1$ and $s(j)=\mathbf1_{4\mid j}$ gives the disjoint rank-one
formula at $-x$ because the parity of the displayed sign changes
with the rank. Its value is $\phi(1+x)=-1$. Even the direct
deletion of the common pair would give just one.

\subhead{A common orbit which splits over the quadratic extension}
For $m\ge1$ add $m$ copies of $(1/3,2/3)$ to each row above.
Now $K=L=\Q$, $t=2$ and the good prime $5$ interchanges the two
cubic labels. Neither label is fixed, so the added pairs give
no correction to $H_5$. Over $\F_{25}$ put $\phi=[1/2]_{25}$
and $\chi=[c]_{25}$ for either cubic label.
All three characters $\phi,\phi\chi,\bar\chi$ are nontrivial
and trivial on $\F_5^\times$. For any such $E$ and a nonzero
trace-zero element $u$, the sum of $E$ on the zero trace fiber is
$4E(u)$. Multiplication by $\F_5^\times$ identifies the four
nonzero trace fibers and leaves $E$ unchanged. Their sums are
therefore all $-E(u)$, since the total is zero. The Gauss sum
for the additive character pulled back by trace is consequently
$4E(u)+E(u)=5E(u)$. Since $\chi(2)=\chi(-1)=1$, we obtain
\[
 R'_{25}(\chi)=\frac{g(\phi\chi)g(\bar\chi)}
                         {g(\phi)g(\mathbf1)}=-5 .
\]
The factor at $5$ in \eqref{cycle7} is $1+5Z^2$ before the twist.
Each twist replaces $Z$ by $5^{1-s}Z$. The full polynomial is
\[
      (1-5Z)(1-Z)\prod_{s=1}^m(1+5^{3-2s}Z^2).
\]
It gives $H_5=6$ and $H_{25}=26-10\sum_{s=1}^m25^{1-s}$,
in particular $16$ for $m=1$ and $78/5$ for $m=2$.
Each pair of labels of order three contributes twice the eigenvalue over $\F_{25}$.

\subhead{Direct evaluation}
In $\F_{25}=\F_5[u]/(u^2-2)$ use $z=2+u$. The equations
$z^6=2$ and $z^8=2+3u$ give order $24$. Use
$\omega_{25}(z)=\zeta_{120}^{5}$ and $\psi_5(1)=\zeta_{120}^{24}$,
with the induced lift $\omega_5(2)=\zeta_{120}^{30}$. To check
\eqref{hsum} directly, sum on $z^i$ with additive exponent
$24\Tr(z^i)$ for an upper factor and its negative below. Over
$\F_5$ use the corresponding powers of $2$. Clearing $D(1)$
and reducing modulo the cyclotomic polynomial $\Phi_{120}$ gives $H_5=6$ and respectively
$H_{25}=26,16,78/5,1948/125$ for $m=0,1,2,3$.

\subsection{Lifting a single finite-field value}
Let two rows of $n$ characters of $\F_Q^\times$ and
$x\in\F_Q\setminus\{0,1\}$ be given. Express the characters as
in \eqref{chars} using a common generator, so $N\mid Q-1$.
Choose the reduction of the roots of unity compatibly with
this generator. More precisely, its inverse on $\mu_{Q-1}$ defines
a reduction of $\Q(\zeta_{Q-1})$ at $p$, since it takes a primitive
root to a root of $\Phi_{Q-1}$ of order $Q-1$ in $\F_Q$.
The resulting place of $F$ at $p$ has residue
field $k\subseteq\F_Q$. Lift the monic minimal polynomial of
a generator of $\F_Q/k$ to a monic polynomial over $\OO_F$.
Its reduction is irreducible and separable. It therefore defines
an unramified extension of the completion with residue field
$\F_Q$. Adjoining one of its roots to $F$ gives a number field
$L$ with this completion. Choose the embedding of $L$ into
$\overline{\Q}_p$ over the fixed embedding of $F$. Equivalently,
one may take $L=\Q(\zeta_{Q-1})$ directly, since the order of
$p$ modulo $Q-1$ is $[\F_Q:\F_p]$ for $Q>2$. Indeed no smaller
positive power $p^b$ has $Q-1\mid p^b-1$.
Choose an integral lift $t$ of $x$.
The elements $t$ and $1-t$ are units at this place, so
\eqref{good} holds. Theorem~\ref{ffmain} or
Corollary~\ref{ffoverlap} identifies the given value with the
first trace for this lift. Different lifts need not give the same
global list.

\section{Power maps and cyclic automorphic induction}\label{powertrace}

Replacing each parameter by its $d$ preimages under multiplication
by $d$ has a simple effect on the trace. One sums the original
trace over the rational points of the fiber of $s\mapsto s^d$.
We prove this formula even when the field does not contain the
$d$th roots of unity. For the split case see
\cite[Thms.~2.1--2.2, pp.~2--3]{MT}. When the original rows have
length one, a condition on the permutation group of the fiber
allows us to prove weak automorphy directly by cyclic automorphic
induction.

\subsection{A product formula over Frobenius orbits}

Let $k=\F_q$ and $d\ge1$. As in Section~\ref{normal}, put
$\Delta_d(a)=\{x\in\Q/\Z:dx=a\}$. Apply $\Delta_d$ to each
entry of a row, retaining multiplicities. The new row polynomials
are obtained by substituting $T^d$ for $T$ in the old ones.
Their nonzero coefficients are unchanged, so the field $K$ is
unchanged. Disjoint rows remain disjoint. Write
$H_k(\sA,\sB;t)$ for \eqref{hsum} over $k$. We shall prove
\begin{equation}\label{rootsum}
 H_k(\Delta_d\sA,\Delta_d\sB;t)=
   \sum_{\substack{s\in k^\times\\s^d=t}} H_k(\sA,\sB;s)
\end{equation}
for $t\in k^\times\setminus\{1\}$ whenever multiplication by
$q$ permutes the original rows and $(q,dN)=1$. The formula
includes the case $d\nmid q-1$.

\Needspace{4\baselineskip}
\begin{lemma}[Product over character orbits]\label{product}
Let $k=\F_q$, $d\ge1$ with $(q,d)=1$ and $\psi$ a nontrivial
additive character of $k$. For $c\in\Q/\Z$ fixed by $q$ put
$\chi=[c]=\omega_q^{(q-1)c}$, and write $k_f=\F_{q^f}$ and
$\psi_f=\psi\circ\Tr_{k_f/k}$. Take one $x_O$
per $q$-orbit on $\Delta_d(c)$, of orbit length $f_O$. Then
\[
 \prod_O g(\psi_{f_O},[x_O])
     = C_{d,\psi}\,\chi\big((-1)^{d+1}/d\big)\,g(\psi,\chi)
\]
with $C_{d,\psi}\ne0$ independent of $\chi$. Each bracket is
interpreted over the field of the corresponding orbit.
\end{lemma}
\Needspace{4.5\baselineskip}\begin{proof}
\openingstep{Expansion over Frobenius orbits} Use a formal variable $Z$ and write
\[
 S_h=\sum_{x\in k_h^\times}\chi(\Nm_{k_h/k}x)\psi_h(x^d),\qquad
 E(Z)=\exp\left(\sum_{h\ge1} S_h Z^h/h\right).
\]
Group the nonzero geometric points into Frobenius orbits.
For an orbit of length $f$, let $a$ be a representative and
$w=\chi(\Nm_{k_f/k}a)\psi_f(a^d)$. This orbit contributes only
to $S_{fu}$, where its contribution is $fw^u$. Its contribution
to $\log E(Z)$ is therefore $\sum_{u\ge1}(wZ^f)^u/u$, and its
factor in $E(Z)$ is $(1-wZ^f)^{-1}$. Expanding these factors and
using unique factorization, we obtain the coefficient of $Z^h$ as
the sum
over monic $T^h+a_1T^{h-1}+\cdots+a_h$ with $a_h\ne0$ of
\[
       \chi((-1)^h a_h)\,\psi\left(\sum_{i=1}^h x_i^d\right),
\]
where the roots $x_i$ are counted with multiplicity. When $d=1$,
the power sum is $-a_1$, so all coefficients of degree at least two
vanish by additive orthogonality. The first coefficient is $g(\psi,\chi)$.
Taking logarithms gives the lifting identity
$g(\psi_h,\chi\circ\Nm)=(-1)^{h-1}g(\psi,\chi)^h$, also for trivial
$\chi$ and over any finite base field.

\subhead{Characters of the power map} For general $d$, group the sum defining $S_h$ by $y=x^d$. The weighted
fiber sum is $\sum_{\eta^d=\chi\circ\Nm}\eta(y)$. Indeed if the
pulled-back character is nontrivial on the kernel, both sides vanish.
Otherwise it factors through the power map, the induced character on
the image extends to the cyclic group $k_h^\times$, and orthogonality
on the quotient proves the formula. The characters $\eta$ have precisely
the labels in $\Delta_d(c)$ fixed by $q^h$. Each orbit of length $f$
dividing $h$ contributes $f$ norm lifts from $k_f$. Their Gauss
sums over $k_f$ agree by the substitution $x\mapsto x^q$, which
preserves $\psi_f$. Put $G_O=g(\psi_f,[x_O])$. By the lifting
identity the contribution to $S_{fu}$ is $f(-1)^{u-1}G_O^u$.
Summing over $u$ in the formal logarithm gives
$\log(1+G_O Z^f)$, whence
\[
             E(Z)=\prod_O\big(1+g(\psi_{f_O},[x_O])Z^{f_O}\big).
\]
\subhead{The leading coefficient} Thus the left side of the lemma is the coefficient of $Z^d$. In the
monic polynomial expression for this coefficient, Newton's identity
gives $\sum x_i^d=R(a_1,\ldots,a_{d-1})-d a_d$. Summing first over
$a_d\ne0$ and setting $u=-d a_d$ gives the stated character and Gauss
factors. The remaining sum $\sum_{a_1,\ldots,a_{d-1}}\psi(R)$ is
$C_{d,\psi}$. It is nonzero because every Gauss factor on the product
side is nonzero.
\end{proof}

\Needspace{4\baselineskip}
\begin{proposition}\label{push}
If $k=\F_q$, $(q,dN)=1$ and $q$ permutes both original rows,
then \eqref{rootsum} holds for every $t\in k^\times\setminus\{1\}$
and over every finite extension of $k$.
For disjoint original rows, $L/K$ finite and $t\in U(L)$,
the semisimplification of the realization for the new rows is
\[
 V_{\Delta,t}^{\ssm}\simeq
 \bigoplus_{s\ \mathrm{mod}\ G_L,\ s^d=t}
          \operatorname{Ind}_{G_{L(s)}}^{G_L} V_s^{\ssm},
\]
where $V_s$ denotes the original realization at $s$ and the sum takes
one representative per orbit. The same isomorphism holds with
both semisimplifications omitted.
\end{proposition}
\begin{proof}
Fix an original orbit $O$ of length $h$ and a label in this
orbit. The new $q$-orbits above $O$ correspond to the $q^h$-orbits
above this label, since $h$ is the first return time to the label.
For a character $\varphi$ of $k^\times$ let
$\nu=\varphi^{\sigma_O}\circ\Nm_{k_h/k}$. Translation by the
label of $\nu$ carries the $d$th roots of the signed label to
the $d$th roots of its translate by the label of $\nu^d$.
Apply Lemma~\ref{product} over $k_h$ to these two sets with
the same additive character $u\mapsto\psi(\sigma_O\Tr_{k_h/k}u)$.
The constants cancel in their ratio. Besides the original
Gauss ratio evaluated at $\varphi^d$, we obtain the factor
$\varphi((-1)^{d+1}/d)^{\sigma_O dh}$. Since
$\sum_O\sigma_O h=0$ with $h$ the length of $O$, all such
factors cancel. Hence
$D_\Delta(\varphi)/D_\Delta(1)=D(\varphi^d)/D(1)$.

For any character $\chi$, the fiber sum of $\chi(s)$ over
$s^d=t$ is $\sum_{\varphi^d=\chi}\varphi(t)$ by the preceding
orthogonality calculation. Substituting this equality into
\eqref{hsum} gives \eqref{rootsum}. The proof applies over every
finite extension, with its own Frobenius orbits.

For the assertion over $L$, exclude the places dividing $dN\ell$
and those where $t$ or $1-t$ fails to be a unit. The roots of
$X^d-t$ then form a finite \'etale scheme over the local integers,
and its Frobenius-fixed sheets correspond to the residue roots.
At each such sheet the original rows have good reduction, since
$s^d=t$ and $s\equiv1$ would imply $t\equiv1$. The trace of the
induction sums the traces on precisely these sheets. Thus the two
sides have equal traces at almost all places.

To see that the right side is semisimple, restrict to the normal
core of each inducing subgroup. The restriction of a simple module
to this core is semisimple, since the translates of any minimal
nonzero submodule span the original module. The induced module
restricts to a sum of such conjugate restrictions. Averaging
a splitting over the finite quotient gives a $G_L$-equivariant
splitting in characteristic zero. Chebotarev density and
Brauer--Nesbitt now give the asserted isomorphism of
semisimplifications.

To recover the full representation we compare the two families
before taking the fiber. Work over $R=\OO_K[1/(dN\ell)]$ and put
$U_R=\G_{m,R}\setminus\{1\}$. The power map
\[
 a:\G_{m,R}\setminus\mu_d\longrightarrow U_R,\qquad s\longmapsto s^d
\]
is finite \'etale. Its source lies in $U_R$. Both realizations
extend to lisse sheaves on $U_R$ by Section~\ref{frob}, since
the new denominator divides $dN$. Push forward along $a$ the
restriction of the original sheaf to the source. At any closed
point of $U_R$ the trace on the direct image is the sum over
the sheets fixed by Frobenius. The residue calculation of
Section~\ref{count} works over that point's residue field, so
\eqref{rootsum} identifies this trace with that of the new sheaf.
The base is normal and connected. For precision, one can
apply the density argument of Proposition~\ref{mono} on $U_K$.
The inclusion of the generic fiber induces a surjection on
fundamental groups, since a connected finite \'etale cover of the
normal integral base is integral and stays connected on restriction
to the generic fiber. Thus Chebotarev and Brauer--Nesbitt identify
the semisimplifications on the base.
By Proposition~\ref{mono} the new sheaf is geometrically
absolutely irreducible on the generic fiber, hence simple on
the base. Thus its direct-image counterpart also has length
one. The sheaves are isomorphic, and taking the fiber at $t$
gives the assertion without semisimplification. This last step
does not assume semisimplicity of an arbitrary specialized
representation.
\end{proof}

\subsection{Two kinds of specialization in every rank}\label{special}

The following family exhibits both reducible and absolutely
irreducible specializations in every rank $n\ge2$. It explains why
the conclusion of Theorem~\ref{auto} must allow isobaric sums.
Consider the rows
\begin{equation}\label{power}
 \sA=\left(\frac{2j+1}{2n}\right)_{0\le j<n},\qquad
 \sB=\left(\frac{j}{n}\right)_{0\le j<n}.
\end{equation}
The row polynomials are $T^n+1$ and $T^n-1$, so $K=\Q$.

\Needspace{4\baselineskip}
\begin{proposition}\label{twokinds}
For \eqref{power} the following assertions hold for all coefficient primes.
\begin{enumerate}[label=\textup{(\roman*)}]
\item At $t=b^n\in U(\Q)$ with $b\in\Q$, the realization has a
one-dimensional direct summand.
\item Let $p$ be an odd prime not dividing $n$. For every integer
$t\equiv2\bmod 4$ with $t\equiv1+p\bmod p^2$ the realization is
absolutely irreducible. These congruences give infinitely many such $t$.
\end{enumerate}
\end{proposition}
\begin{proof}
On the finite \'etale cover of $U$ given by $s^n=z$, take the quadratic
Kummer sheaf of $1-s$ and push it forward. The geometric restriction
back to the cover splits as the sum of the quadratic sheaves of
$1-\zeta_n^j s$. These characters are pairwise distinct, as their
ramification at the deleted $n$th roots of unity distinguishes them.
The cyclic deck group permutes the lines transitively, giving geometric
irreducibility. Around zero one has an $n$-cycle with product of
multipliers one. At infinity the product is $-1$ because the quadratic
sheaf ramifies at infinity. At one just one sheet has multiplier $-1$.
These are precisely the local classes in \eqref{spectra}.
Rigidity gives a geometric isomorphism. Both sheaves are defined
over $\Q$, and geometric irreducibility makes their space of
geometric intertwiners one-dimensional after extending coefficients.
The Galois action on this space therefore gives a constant twist
relating the two sheaves by evaluation. The intertwining equations
are linear over the original coefficient field, so the line and the
evaluation isomorphism descend to that field.

At $t=b^n$ the rational sheet $s=b$ gives the claimed direct summand.
In fact the fiber of a finite pushforward is the direct sum over its
geometric sheets. The rational sheet and its complement are each
Galois stable and the constant twist preserves the decomposition.
For (ii), $T^n-t$ is Eisenstein at two, so its roots are a transitive
Galois set. Over its splitting field $M$ the representation up to twist
is a sum of quadratic characters of $1-s_i$ for the roots $s_i$.
The reduction of $T^n-t$ modulo $p$ has distinct roots, since $p\nmid n$ and
$t\equiv1\bmod p$. Thus all roots lift in an unramified extension
by Hensel's lemma, so $M$ is unramified at $p$. At a chosen prime
above $p$, exactly one root reduces to one. Since
$\prod_i(1-s_i)=1-t$ has valuation one, precisely that factor has
valuation one. The other factors are units, and $p$ is odd, so only
the corresponding
quadratic character ramifies. Conjugating the prime distinguishes
each line in turn. Any invariant subspace is a sum of some of these
distinct character spaces, and transitivity gives irreducibility.
The Chinese remainder theorem completes the proof.
\end{proof}

For instance, if $5\nmid n$ then $t=6$ works in (ii) with $p=5$,
while $t=2^n$ works in (i). The local system is geometrically
irreducible in both cases. Its restriction along a specialization
section need not preserve that property. This is why the general
statement in Theorem~\ref{auto} uses a list of cuspidal classes.

\subsection{Induction from Kummer characters}\label{classical}

For $n,m\ge2$ put
\begin{equation}\label{nm}
 \sA=\left(\frac{1+mj}{mn}\right)_{0\le j<n},\qquad
 \sB=\left(\frac{j}{n}\right)_{0\le j<n}.
\end{equation}
The row polynomials are $T^n-\zeta_m$ and $T^n-1$, so
$K=\Q(\zeta_m)$. There is one zero entry and hence the weight is
zero. For a finite field $k$ of cardinality $q$ with $m\mid q-1$
and $(q,n)=1$, apply \eqref{rootsum} to the rows $(1/m),(0)$.
Their Jacobi sum is $-1$, so Lemma~\ref{convolution} gives
\begin{equation}\label{sheet}
       H_k(\sA,\sB;t)=\sum_{s^n=t,\ s\in k}[1/m](1-s).
\end{equation}
The Kummer character $\kappa_y$ over a field containing $\mu_m$ is
taken with geometric Frobenius value $[1/m](y)$ at good primes.
Explicitly it is the inverse of $g\mapsto g(y^{1/m})/y^{1/m}$ with
the chosen coefficient identification. For $L/K$ finite and
$t\in U(L)$, the rank-one sheaf in this construction is the
Kummer sheaf of $1-s$. Indeed their traces agree at every closed
point of the common open integral base by the rank-one calculation
just given, so the characters agree by Chebotarev. The full
isomorphism of Proposition~\ref{push} therefore identifies the
realization with the finite-image representation
\[
      \rho_t=\bigoplus_{s\ \mathrm{mod}\ G_L,\ s^n=t}
              \operatorname{Ind}_{G_{L(s)}}^{G_L}\kappa_{1-s}.
\]
This also fixes the arithmetic twist left by rigidity in Section~\ref{special}
without making any choice of an arithmetic lift of the
geometric intertwiner. The resulting representation is semisimple
because it factors through a finite group in characteristic zero.

\Needspace{9\baselineskip}
\begin{theorem}[Classical automorphic induction]\label{family}
Let $L/K$ be finite. If $\mu_p\subset L$ for every prime $p\mid n$,
then for every $t\in U(L)$ each irreducible constituent of $\rho_t$
is matched at almost every place by a unitary cuspidal representation
over $L$. The same conclusion holds without the roots of unity
condition if $t=b^n$ with $b\in L$. In particular $m=n$ works over
the original field $K$ in every rank and for every rational $t\ne0,1$.
For each $m,n$ satisfying the condition over $K$, infinitely many
rational integers $t$ give a single cuspidal representation of degree
$n$ over $K$.
\end{theorem}

Here weak automorphy means agreement of unramified characteristic
polynomials outside a finite set. The proof uses class field theory
and cyclic automorphic induction \cite[Ch.~III, Thms.~4.2(e) and 6.2]{AC}.
The relevant finite group has an abelian normal subgroup with
nilpotent quotient, so it also falls under
\cite[Prop.~2.3 and Thm.~2.5, pp.~129--130, and p.~133]{Wong}.
We give the argument to explain how the roots of unity in $L$
enter the proof. In rank one, class field theory applies directly.

To apply cyclic induction we use the following elementary lemma.
\Needspace{4\baselineskip}
\begin{lemma}\label{nil}
Suppose that a finite group $G$ has a normal abelian subgroup $D$
with $G/D$ nilpotent. Every irreducible complex representation is
induced from a character through a chain of normal inclusions of
prime index.
\end{lemma}
\begin{proof}
First let $B$ be finite and nilpotent. Each proper subgroup $J$
is strictly contained in its normalizer. Indeed, for the first term
$Z_i(B)$ of the upper central series not contained in $J$, we have
$[Z_i(B),J]\subseteq Z_{i-1}(B)\subseteq J$. Iterating the
normalizer construction gives a subnormal chain from $J$ to $B$.
By solvability, each quotient has a composition series with cyclic
factors of prime order, giving the required refinement.

We argue by induction on $|B|$. The assertion holds for abelian
groups. If the kernel is nontrivial, use induction on the quotient
and pull the chain back to $B$. A faithful irreducible
representation of a nonabelian $B$ has a noncentral normal abelian
subgroup to test against. Indeed choose a nonidentity element of
$Z(B/Z(B))$ and generate the subgroup by a lift and $Z(B)$. Its
weights cannot all coincide, since scalar action and faithfulness
would force centrality. The weights form a single orbit, as each
orbit sum is invariant. A weight space is irreducible under its
proper stabilizer, since a proper nonzero submodule would give a
proper nonzero sum of translates. The original module is induced
from this weight space, by its direct sum decomposition. Apply
induction to the stabilizer.

For general $G$, choose a $D$-weight $\chi$, let $I$ be its stabilizer
and $W$ its weight space in the irreducible representation. The same
orbit argument gives $\operatorname{Ind}_I^G W$. The quotient
$I/\ker\chi$ is a central extension of the nilpotent group $I/D$ by
$D/\ker\chi$, since $I$ preserves $\chi$. A central extension of a
nilpotent group is nilpotent by the lower central series. The first
part therefore applies to $W$. Append a chain from $I$ to $G$ lifted
from $G/D$ and use transitivity of induction.
\end{proof}

\Needspace{4.5\baselineskip}\begin{proof}[Proof of Theorem~\ref{family}]
\openingstep{The permutation quotient} On the geometric sheets, $\rho_t$ acts by monomial matrices with
entries in $\mu_m$ at the nonzero positions. Its image $G$ is finite.
The kernel $D$ of the permutation action is diagonal and abelian.
Number the roots $s_0\zeta_n^i$. The permutation quotient lies in
the group of maps $i\mapsto u i+a$ on $\Z/n\Z$. Under the stated
root condition $u\equiv1\bmod p$ for each $p\mid n$. Modulo each
$p^e\parallel n$, the translation group has order $p^e$ and
the multipliers congruent to $1$ modulo $p$ have order $p^{e-1}$.
Their semidirect product is a $p$-group. The Chinese remainder
theorem embeds the permutation quotient in a direct product of
these groups, so the quotient is nilpotent. If $s_0=b\in L$,
then $a=0$ and the quotient is abelian without any condition on
roots of unity. In either case Lemma~\ref{nil} applies.

\subhead{A tower of cyclic extensions} Take the finite Galois extension cut out by $\rho_t$ and apply
Lemma~\ref{nil} to one complex irreducible constituent, using a fixed
embedding of the character values. The chain of subgroups gives a
tower of cyclic extensions of prime degree. Each intermediate induced
representation is irreducible. A decomposition would remain a
nontrivial direct sum on inducing to the top group. At a normal step
$J\triangleleft J'$ the conjugates of the irreducible $J$-module
under $J'/J$ are pairwise inequivalent. Indeed the endomorphism
dimension of its induction is the sum of the intertwining dimensions
with these conjugates by restriction and Frobenius reciprocity, and
is one.

\subhead{Automorphic induction} Start with the finite-order Hecke
character corresponding by class field theory to the inducing
character. At each step, inequivalent Galois conjugates have
distinct characters. Chebotarev therefore separates them by
Frobenius traces outside any prescribed finite set. By the matching
already obtained over the upper field, the conjugate cuspidal
representations are pairwise inequivalent. The induced representation
is therefore cuspidal by
\cite[Ch.~III, Thm.~4.2(e), p.~202, and Lem.~6.4, pp.~217--218]{AC}.
At almost all places the unramified parameter is the induced
parameter by \cite[Ch.~III, Def.~6.1, Thm.~6.2 and
(6.1)--(6.2), pp.~215--217]{AC}. At a
cycle of length $f$ in the coset action the local determinant factor
is $\det(1-T^f A)$, with $A$ the product around that cycle. This
checks the induction normalization also at inert primes. At every step the determinant of the matching parameter has
absolute value one at almost all places, since the Galois image
is finite. The central character of the cuspidal representation
is therefore unitary. Indeed its absolute value factors through
the idelic norm by compactness of the norm-one class group,
and the value at a single unramified uniformizer forces the
real exponent to be zero. This verifies the unitary normalization
at each step. Iterating gives the asserted cuspidals over $L$.

\subhead{Irreducible specializations} Finally choose distinct rational primes $h,p\nmid mn$ and impose
\[
           t\equiv h\pmod{h^2},\qquad t\equiv1+p\pmod{p^2}.
\]
There are infinitely many integers in the resulting progression.
Over $K$, $T^n-t$ is Eisenstein above $h$ since $h$ is unramified.
At $p$ its reduction is separable, so the splitting field over $K$
is unramified there. At any prime above $p$ exactly one root reduces
to one. The product of the $1-s_i$ is $1-t$, of valuation one. The
corresponding Kummer character has inertia image of order $m$ by
Eisenstein and tame ramification. All others are unramified since
adjoining an $m$th root of a unit is \'etale there. Conjugating
separates every pair of character lines over the splitting field.
An invariant subspace must be a sum of lines. Transitivity forces
it to be zero or the entire representation. The realization itself is
then absolutely irreducible since its semisimplification is simple.
\end{proof}
For $m=2$ this proves the assertion over $\Q$ for all powers of two
and all rational $t\ne0,1$. For $m=n$ the base is generally larger
than $\Q$, even when the argument is rational.

\Needspace{7\baselineskip}

\subsection{Two arbitrary starting parameters}
\begin{corollary}\label{strings}
Let $a,b\in\Q/\Z$ be distinct, $M$ their common least denominator
and $n\ge1$. Take the rows $\Delta_n(a),\Delta_n(b)$ and a finite
extension $L$ of their row field $\Q(\zeta_M)$. Suppose $d$ is a positive divisor of $n$,
$t=y^d\in U(L)$ with $y\in L$, and $\mu_p\subset L$ for every
prime $p\mid n/d$. Then all constituents are weakly automorphic over
$L$. In particular, for $d=1$ the assertion applies to every $t$
over the original field whenever every prime dividing $n$ divides $M$.
\end{corollary}
\begin{proof}
The row polynomials are $T^n-\ee(a)$ and $T^n-\ee(b)$, where
$\ee(c)=\exp(2\pi i c)$. Write
\[
  J_v=\sum_{u\in k^\times,\ u\ne1}[b](u)[a-b](1-u).
\]
The rank-one trace at $s$ is $(-J_v)^{-1}[b](s)[a-b](1-s)$
by Lemma~\ref{convolution}. The numbers $-J_v$ are values of a
Hecke character. For $a,b\ne0$ take the vector
$(Mb,M(a-b))$ modulo $M$. Both entries and their sum are nonzero.
Weil's Jacobi character, with the two variables summing to $-1$
as in \cite[\S2.1, p.~112]{Watkins}, has value $-[a](-1)J_v$ over
the cyclotomic field. The factor $[a](-1)$ is the Kummer character
of the constant $-1$. Remove this factor and pull the resulting
Hecke character back by the norm from $L$ to $\Q(\zeta_M)$.
For $b=0$ one has $J_v=-1$, and for $a=0$ one has $J_v=-[b](-1)$
by the change of variable $u/(1-u)$. This also verifies both
degenerate cases directly. Over extensions the normalized sums
lift by norm. Indeed, for $a,b\ne0$, grouping a product of two
Gauss sums by the sum of their arguments gives
$J_v=g(\psi,[b])g(\psi,[a-b])/g(\psi,[a])$. The zero level cancels
since $[a]$ is nontrivial. The lifting identity in
Lemma~\ref{product} now gives $-J_{v,f}=(-J_v)^f$ over a residue
extension of degree $f$.

To identify the Galois character with values $(-J_v)^{-1}$,
evaluate the rank-one realization at $s=2$ and divide by the
two Kummer characters there. This gives the required values
away from finitely many places. The norm calculation and
Chebotarev identify its restriction to each $G_{L(s)}$ with
the analogous common factor over $L(s)$. By
Proposition~\ref{push} and the projection formula, the
semisimplified specialization is this character tensored with a
finite monomial representation. The two Kummer characters on
each sheet have values $[b](s)$ and $[a-b](1-s)$.

Write $H_0$ for the permutation group of the sheets and $T$ for
its translation subgroup. A translation fixes $\mu_n$ and hence
$s^{n/d}/y\in\mu_d$. Thus if it sends $s$ to $\zeta_n^a s$, then
$d\mid a$. In particular $|T|$ divides $n/d$. The quotient
$H_0/T$ is abelian, so $[H_0,H_0]\subseteq T$. Taking a commutator
with an affine transformation of multiplier $u$ multiplies a
translation index by $u-1$. Every prime dividing $|T|$ divides
$u-1$ by the hypothesis on roots of unity. After sufficiently
many commutators their product annihilates $T$, proving nilpotence.
Lemma~\ref{nil} and cyclic induction now apply. Twisting
the resulting cuspidals by the inverse Jacobi character gives the
claim, allowing essentially unitary classes.
\end{proof}

\Needspace{7\baselineskip}

\subsection{A limitation over the rational field}
\begin{proposition}\label{obstruct}
For every prime $n\ge5$, the datum \eqref{power} at $t=22$ gives an
absolutely irreducible representation of $G_\Q$ which cannot be
obtained by induction of a character through a tower of cyclic
extensions of $\Q$.
\end{proposition}
\begin{proof}
Use Section~\ref{special} with $p=3$, since $22\equiv 2\bmod 4$ and
$22\equiv4\bmod9$. The splitting field of $T^n-22$ contains $\mu_n$
by taking ratios. Over $\Q(\zeta_n)$ the polynomial is Eisenstein at
a prime over two, since two is unramified. Its splitting field has
degree $n(n-1)$ over $\Q$, so the permutation group is the entire
affine group of $\F_n$ by the embedding in the proof above. In that
group the commutators of dilations with translations generate every
translation. Its abelianization has order $n-1$. The kernel of the
permutation map on the image of $\rho_{22}$ is a diagonal group
of signs. Thus the image has no quotient of order $n$.

A character induction through a cyclic tower in prime dimension has
a single nontrivial step of degree $n$. Every element acting trivially
on the induced module fixes every line in its coset basis. The
permutation quotient of the image would therefore be cyclic of order
$n$, a contradiction.
\end{proof}
The obstruction concerns the use of successive cyclic inductions
over $\Q$. Enlarging the field to $\Q(\zeta_{\operatorname{rad}(n)})$,
where $\operatorname{rad}(n)$ is the product of the distinct prime
divisors of $n$, makes Theorem~\ref{family} applicable. Automorphy
over that extension alone leaves open the identification of the
prescribed descent to $\Q$.

\section{Examples in low rank}\label{examples}

The first example shows that the exceptional set for the trace
field can be infinite. The next two illustrate the use of orbits
in the trace formula, first at a nonsplit prime and then after an
extension of residue fields. We conclude with two phenomena in
rank three. The Hodge numbers may depend on the embedding of the
coefficient field, and an irreducible specialization need not be
a twisted symmetric square.

\subsection{An infinite exceptional set}\label{exception}

Take $\sA=(1/3)$ and $\sB=(0)$. Then $K=F=\Q(\zeta_3)$.
For $v\nmid3$ write $\chi=[1/3]$. The single split kernel is
$\chi(1-t)$ and its sum over nonzero $t$ is $-1$. Therefore
\[
                      H_v(t)=\chi(1-\bar t).
\]
For $t=1-b^3$ with $b\in\Q\setminus\{0,1\}$, the element $b$ is
a unit at every good place because $1-t$ is a unit. Hence
$\chi(1-\bar t)=\chi(\bar b^3)=1$. Thus $K_t=\Q$ for infinitely
many $t$, even though the row field is $K$. These parameters lie
in the image of a degree-three cover, in agreement with the thin
exceptional set. The proof in Section~\ref{automorphy} requires
no equality of $K_t$ with $K$.

\subsection{A nonsplit prime above five}\label{nonsplitexample}

Take $\sA=(1/3,2/3)$, $\sB=(1/4,0)$ and $p=5$.
Then $K=\Q(i)$, $r=1$, $\eps=1$. The two upper parameters form an orbit
of length two and the lower parameters are fixed. In $\F_{25}$ take
$g^2+g+2=0$. The discriminant is $3$ modulo $5$, a nonsquare.
Since $g^6=2$ has order four and $g^8\ne1$, the order of $g$
is $24$. Write $w=g^j$, $y=2^k$ with $0\le j<24$, $0\le k<4$.
Choose $i$ lifting $2$ and $\zeta_3$ lifting $g^8$. The character
in \eqref{B} is $\zeta_3^{-j}i^k$. For $B_t$ the second
lower coordinate is forced to be $t\,2^{j-k}$, while $B_J$ omits it.
It therefore suffices to count the solutions of
\[
    \Tr(g^j)-2^k-t\,2^{j-k}=1
\]
over $\F_5$, dropping the last term for $J$. Taking traces in
$g^{j+2}=-g^{j+1}-2g^j$ gives the recurrence
$a_{j+2}=-a_{j+1}-2a_j$ for $a_j=\Tr(g^j)$, with $a_0=2$ and
$a_1=4$. With rows indexed by $j\bmod3$ and columns by $k$,
the counts are
\[
    C_J=\begin{pmatrix}1&1&4&1\\2&2&0&2\\2&2&0&2\end{pmatrix},
    \qquad
    C_2=\begin{pmatrix}0&2&1&1\\3&2&2&0\\3&2&2&0\end{pmatrix}.
\]
Multiplying on the left by $(1,\zeta_3^{-1},\zeta_3^{-2})$ and on
the right by $(1,i,-1,-i)^t$ gives $B_J=-5$ and $B_2=-2-i$.
Consequently \eqref{rat} gives $(2+i)/5$. Its norm to $\Q$ is $1/5$.

In particular the trace is not an algebraic integer, even though
the weight is zero. An untwisted summand of smooth projective
cohomology at a prime of good reduction has integral Frobenius
eigenvalues in the sense of algebraic integers, and hence integral
trace. This rules out such an interpretation for this normalization.
Already $r=0$ would force negative weight. The Tate twist in
\eqref{motive} reconciles the projective construction with the finite
sum. It is specified without any claim of minimality.

\subsection{A change of orbit length over a quadratic extension}\label{quadexample}
Consider $\sA=(1/5,4/5)$ and $\sB=(0,0)$ in characteristic two.
Here $K=\Q(\sqrt5)$, $d=1$, $e=0$, $r=2$ and $\eps=0$.
Use $\F_{16}=\F_2[G]/(G^4+G+1)$ and let $g$ be the class of $G$. The polynomial has no linear factor and does not
vanish at a primitive cube root. We have $g^3\ne1$ and
$g^5=g^2+g\ne1$, so $g$ has order $15$. Put
\[
     u=g^5\in\F_4,\qquad h=g^3,\qquad Z=\Tw(h).
\]
Take $\bar t=u$. Such a specialization occurs over $K(\zeta_3)$
at a place over two, by choosing a primitive cube root reducing to
$u$. Over $\F_4$ the upper parameters form one orbit. Write its variable
as $w=a b$, with $a\in\F_4^\times$ and $b\in\mu_5$. For the denominator,
$\Tr(w)=0$ forces $b=1$, so $B_J=1$ after division by the three
scalars.

For the numerator set the second lower variable equal to one by
projective scaling. The first is then $u\,a^2$, since
$\Nm(w)=a^2$. The remaining equation is
\[
                    b+b^{-1}=a^{-1}+u a.
\]
For $a=1,u,u^2$ the right sides are $u^2,0,u^2$, respectively.
The zero value gives $b=1$, while $h+h^{-1}=u^2$ gives
$b=h^{\pm1}$ in the two other cases. Since $\theta(w)=\Tw(w)^{-3}$,
\[
  H_4(u)=-1-2(Z^2+Z^{-2}),\qquad H_4(u)^2=5 .
\]

Over $\F_{16}$ the upper orbit splits. We can therefore use the
convolution formula of Lemma~\ref{convolution}. Both Jacobi sums
are $-1$, and the trace is
\[
      H_{16}(u)=-
       \sum_{x\in\F_{16}^{\times}\setminus\{1,u\}}
                   \Tw\!\left(\frac{1-x}{1-u/x}\right)^3 .
\]
For $x=g^j$, $1\le j\le14$, $j\ne5$, the exponents of $Z$ in order
are $3,4,1,2,0,3,1,0,0,0,4,2,0$. They follow by reduction using
$g^4=g+1$. Thus $H_{16}(u)=-(5+2\sum_{k=1}^4 Z^k)=-3$.
For eigenvalues $\alpha,\beta$, the identity
$2\alpha\beta=(\alpha+\beta)^2-(\alpha^2+\beta^2)$ gives
$2\det(\Fr_4)=H_4(u)^2-H_{16}(u)=8$. Hence
\[
        \det(1-T\Fr_4)=1-H_4(u)T+4T^2 .
\]
The calculation uses extension orbits for the power trace. Repeating
the old orbit decomposition over the larger field would give the
wrong character sum.

Here the field extension in Corollary~\ref{extsum} can be taken
to be $K(\zeta_3,\zeta_5)/K(\zeta_3)$. At two, the residue degrees
in $\Q(\zeta_3)$ and $\Q(\zeta_5)$ are two and four respectively,
and $K$ is the quadratic subfield of $\Q(\zeta_5)$.
Thus the relative residue degree is two. Squaring the two
eigenvalues gives the Euler polynomial for the fiber over
$\F_{16}$, namely $1+3T+16T^2\in K[T]$.

We can test the ramified assertion of Corollary~\ref{extsum}
at the same place. Adjoin also $\sqrt2$ to $K(\zeta_3,\zeta_5)$.
The latter field is unramified at two, so $X^2-2$ is Eisenstein
over its completion. Relative to $K(\zeta_3)$ we now have $e=f=2$.
The first trace is still $-3$. Using the local degree $ef$ in
place of $f$ would give the fourth power trace over $\F_4$,
which is $(-3)^2-2\cdot16=-23$.

\subsection{Two Hodge types in rank three}
Take the rows $(a,1-a,1/2)$ and $(b,1-b,0)$ satisfying \eqref{D}.
Their field is $\Q(\cos(2\pi a),\cos(2\pi b))$, since after removing
one fixed entry in each row the remaining pairs are characterized by
their sums of roots of unity. No choice of representatives in a
half interval is required.

For $a=1/5$, $b=1/4$ this is $\Q(\sqrt5)$. The weight is zero.
The two real embeddings have different Hodge multiplicities.
Indeed the projected Betti local system has the monodromy of
Section~\ref{monodromy} by Betti--\'etale comparison. The algebraic
projector selects a direct summand of a polarizable variation
coming from smooth projective cohomology. Its Tate twist is again
polarizable. The two embeddings of the coefficient field give
the original rows and the
rows multiplied by $3$ modulo one. Indeed the character idempotents
are conjugated in their coefficients. Both rows are invariant under
negation, so in the notation of \cite[Props.~2.1, 2.6 and Thm.~1, pp.~2--4]{Fed} the
list at zero is $\sB$ and the second list is $\sA$. In increasing
order the lower list is $(0,1/4,3/4)$ for both embeddings.
The upper lists are $(1/5,1/2,4/5)$ and $(2/5,1/2,3/5)$.
Accordingly the three numbers $\#\{j:\beta_j<\alpha_k\}-k$ are
\[
      (0,0,0)\quad\text{and}\quad(1,0,-1)
\]
respectively. The uniqueness of the polarizable complex variation
up to a shift identifies these counts with the Hodge indices up to
translation. Since the coefficient field is totally real, complex
conjugation preserves each coefficient summand of the Betti fiber.
Within each of these summands it interchanges types $(p,-p)$ and
$(-p,p)$. Thus Hodge symmetry in weight zero centers each list at zero.
The first summand therefore has $h^{0,0}=3$. The second has
$h^{-1,1}=h^{0,0}=h^{1,-1}=1$. Theorem~\ref{auto} applies to both
embeddings, including the one with repeated Hodge indices.

\subsection{A rank-three family with no twisted symmetric square}
In the following example the lower parameter occurs three times.
At a place over $3$ the upper parameters form a single Frobenius
orbit. The computation therefore depends on the direction of the
permutation in Lemma~\ref{compensate}. Two Frobenius polynomials
will suffice to rule out a twisted symmetric square.

\Needspace{4\baselineskip}
\begin{proposition}\label{example13}
Set
\[
 \sA=(1,3,9)/13,\quad \sB=(0,0,0),\quad
 K=\Q(\zeta_{13})^{\langle3\rangle}.
\]
For every $t\in\Q$ with $v_3(t-2)>0$ (including $t=2$),
the specialization is absolutely irreducible at every coefficient
place. For each $\jmath:K\hookrightarrow\C$, Theorem~\ref{auto}
therefore gives a cuspidal representation of $\GL_3(\A_K)$.
The realization is never a
character twist of a symmetric square of a two-dimensional
representation, even with algebraically closed coefficients.
\end{proposition}
\Needspace{4.5\baselineskip}\begin{proof}
\openingstep{The Frobenius polynomials} The stabilizer is exactly $\langle3\rangle$. Since $3$ has order
three modulo $13$, the four places of $K$ above $3$ have residue
field $\F_3$. All satisfy \eqref{good}. Write $Z=\zeta_{13}$,
$P_i=Z^i+Z^{3i}+Z^{9i}$ and $A=P_7-P_1$. At one place the monic
characteristic polynomial, computed below, is
\[
             f(X)=X^3-A X^2+3\bar A X-27 .
\]
All conjugates occur by varying the place in the residue calculation.
Choose a prime of $\Q(Z)$ above $79$ by reducing $Z$ to
$18$ and let $\lambda$ be its restriction to $K$. The order of $18$ is $13$ and
$79\equiv1\bmod13$, so $K_\lambda=\Q_{79}$. For the places
corresponding to $Z$ and $Z^2$ we obtain modulo $79$
\[
\begin{split}
 f_1(X)&=X^3-25X^2-10X-27=(X+19)(X^2+35X+36),\\
 f_2(X)&=X^3-12X^2-22X-27 .
\end{split}
\]
The first has a simple root $-19$. The second is irreducible.
Indeed $X^{79}-X$ reduces modulo $f_2$ to $8X^2-18X-8$,
whose inverse modulo $f_2$ is $33X^2-22X-34$.

\subhead{The irreducibility test} The second characteristic polynomial
is monic and integral, with irreducible reduction. By Gauss's lemma
it is irreducible over $\Q_{79}$. A nonzero proper invariant
subspace would factor this polynomial, so the representation is
irreducible over $\Q_{79}$. The first Frobenius has a simple
eigenvalue in $\Q_{79}$ by Hensel's lemma.
Its eigenprojection has rank one and is a polynomial in the
operator over $\Q_{79}$. The translates of its image span the
whole space and the intersection of translates of its kernel is
zero, by irreducibility. Both facts persist under scalar extension
since finite subfamilies suffice. Any nonzero invariant subspace
over the closure therefore contains a vector outside some translated
kernel. Applying that translated projector gives the corresponding
line. Its translates span, proving absolute simplicity at $\lambda$.

\subhead{Calculation over the residue field} It remains to compute $f$. We do so over the residue field, keeping
track of the chosen reduction of the roots of unity.

Use $g^3+2g^2+1=0$ over $\F_3$. The cubic has no root there,
$g^{13}=-1$ and $g^2\ne1$, so $g$ generates $\F_{27}^\times$.
Fix the place by reducing $Z$ to $g^2$. The four choices up to
Frobenius give the four conjugate evaluations. On the upper deck
exponents the action used in Section~\ref{count} is
$(a,b,c)\mapsto 3(b,c,a)$ modulo $13$. This fixes the linear form
$-a-3b-9c$. The opposite cycle multiplies it by $9$.

\Needspace{23\baselineskip}
For $q=3^j$ with $j=1,2,3$, express the counts in \eqref{B} as vectors
in the ordered list $(1,P_1,P_2,P_4,P_7)$, retaining the original
counts before using $1+P_1+P_2+P_4+P_7=0$.
\begin{center}\small
\begin{tabular}{@{}cll@{}}
\toprule
$j$ & $B_2$ & $B_J$\\
\midrule
1 & $(1,1,0,0,3)$ & $(1,1,0,0,0)$\\
2 & $(25,39,55,60,50)$ & $(1,0,1,0,2)$\\
3 & $(1360,1267,1314,1359,1239)$ & $(4,1,3,3,0)$\\
\bottomrule
\end{tabular}
\end{center}
To reproduce the table, work in $\F_{27}[i]/(i^2+1)$, a field
since $27\equiv3\bmod4$, and use the subfields fixed by the
appropriate powers of Frobenius. Let $C_l(s,b)$ count ordered
$l$-tuples of nonzero lower coordinates with sum $s$ and product
$b$. The empty tuple gives $C_0(s,b)=\mathbf1_{(s,b)=(0,1)}$.
Separating the last coordinate yields
\[
 C_{l+1}(s,b)=\sum_{y\in\F_q^\times}C_l(s-y,b/y).
\]
For $j<3$ take each $x\in\F_{q^3}^\times$ once and put
$(s,b)=(\Tr x,\Nm x)$ over $\F_q$, $g^{2h}=x^{-(q^3-1)/13}$.
For $j=3$ take all triples in $(\F_{27}^\times)^3$, putting
$s=\sum x_i$, $b=\prod x_i$ and
$g^{2h}=(x_1 x_2^3 x_3^9)^{-2}$. Add $C_3(s,2b)$ and
$\mathbf1_{s=0}$ to the respective bins $h\bmod13$, then divide
both arrays by $q-1$. This counts the three lower coordinates and the
projective scaling exactly. The sign is positive since $r=3$.
Reduction modulo $\Phi_{13}$ gives the three ratios
$A$, $A^2-6\bar A$, $A^3-9A\bar A+81$. Newton's identities give $f$.

We have proved absolute irreducibility at $\lambda\mid79$.
Theorem~\ref{auto} now gives cuspidality and hence absolute
irreducibility at every coefficient place. We give a second
proof of the latter assertion below, independent of the general
automorphy theorem.

\subhead{Exclusion of twisted symmetric squares} If $u,v$ are the
eigenvalues of a two-dimensional matrix, triangularization shows
that its symmetric square, multiplied by a scalar $c$, has
eigenvalues $cu^2,cuv,cv^2$.
In particular $(cuv)^3$ is the determinant. Thus every matrix $M$
in the image of such a representation satisfies
\[
 \operatorname{Res}_X\bigl(\det(XI-M),X^3-\det M\bigr)=0.
\]
Suppose this identity held at some coefficient place $\lambda'$.
For all good primes away from the residue characteristics of
$\lambda'$ and $\lambda$, the resultant at Frobenius belongs to $K$
by Proposition~\ref{compatible}. Its vanishing in $K_{\lambda'}$
implies its vanishing in $K_\lambda$. This is a continuous class
function on $G_K$ at $\lambda$, so Chebotarev gives vanishing
everywhere, including at the second Frobenius above $3$. Its
characteristic polynomial reduces to $f_2$ and is irreducible
over $\Q_{79}$. On the other hand $X^3-27$ splits over $\Q_{79}$
since $79\equiv1\pmod3$. The two polynomials have no common root,
a contradiction.

\subhead{Irreducibility at the other primes}
Suppose there is a reducible realization over
$\overline{\Q}_{\ell'}$ at a place $\lambda'\mid\ell'$.
Since its dimension is three, it has a character $\theta$ as a
composition factor. This factor is defined over a finite extension
of $\Q_{\ell'}$, since a basis adapted to the composition series
uses only finitely many coefficients. It is de Rham at all places
above $\ell'$ by Section~\ref{automorphy}, and unramified outside
a finite set. We first explain why its Frobenius values can be
transferred to $\overline{\Q}_{79}$.

Write $\Theta$ for the character of $\A_K^\times$ obtained from
$\theta$ by class field theory, with uniformizers mapping to
geometric Frobenius. Fix embeddings of $\overline{\Q}$ into both
coefficient closures extending the two coefficient embeddings
of $K$. The restrictions of $\theta$ above $\ell'$ are
Hodge--Tate, and their restrictions to inertia are semisimple,
also on restriction of scalars. Indeed multiplication by elements
of a finite coefficient extension is simultaneously diagonalizable
over the algebraic closure. Tate's theorem
\cite[Ch.~III, \S1.2, p.~III-7]{SerreAb} gives integers $e_\tau$,
indexed by the embeddings $\tau:K\to\overline{\Q}$, such that on
an open subgroup of the product of the local units above $\ell'$,
$\Theta$ agrees with the algebraic character
\[
 B_{\ell'}(x)=
 \prod_{\tau:K\to\overline{\Q}}
   \tau_{\ell'}(x_{w(\tau,\ell')})^{e_\tau}.
\]
Here $\tau_{\ell'}$ is the induced embedding of the completion at
the place $w(\tau,\ell')$ selected by $\tau$. The formula follows
by splitting the restriction of scalars torus into its embedding
factors and taking the chosen coefficient component. Let $B_{79}$
denote the character defined by the same integers at $79$, using
the other embedding even if $\ell'=79$.

The quotient $\Psi=\Theta/B_{\ell'}$ is locally constant.
At places of residue characteristic different from $\ell'$ the
unit image is finite, since an open pro-$p$ subgroup has trivial
image in a pro-$\ell'$ subgroup for $p\ne\ell'$. At infinity
$\Theta$ kills the identity component. Moreover the values of
$\Psi$ are algebraic and belong to a single number field. On
principal ideles $u\in K^\times$ they are
$\prod_\tau\tau(u)^{-e_\tau}$, and modulo principal ideles and
an open subgroup of the kernel of $\Psi$ there are only finitely
many classes by finiteness of ray class groups. A positive power
of the value on each representative is therefore algebraic.
Transfer these values via the two chosen embeddings. The product
of the transferred $\Psi$ with $B_{79}$ is continuous and trivial
on principal ideles and the connected archimedean subgroup.
By global class field theory it defines a character $\theta_{79}$
of $G_K$. Away from the exceptional places and both coefficient
primes, the factors $B_{\ell'}$ and $B_{79}$ are trivial on local
uniformizers. More precisely, their values on these uniformizers
are the two images of one algebraic number. The chosen
embeddings of $\overline{\Q}$ agree with the prescribed
embeddings of $K$ on the coefficients of $P_{t,v}$.

Let $W$ be the absolutely irreducible realization at our chosen
place above $79$, over $\overline{\Q}_{79}$. At almost every
good place $v$ the transferred value $\theta_{79}(\Fr_v)$
is an eigenvalue of $W(\Fr_v)$ by Proposition~\ref{compatible}.
Indeed the monic polynomial $X^3P_{t,v}(X^{-1})$ is defined
over $K$ and has $\theta(\Fr_v)$ as a root under the first
coefficient embedding. Hence every element
of $G_K$ acts on $V=W\otimes\theta_{79}^{-1}$ with eigenvalue
one, by Chebotarev and continuity of $\det(1-V(g))$.
Expanding this determinant in dimension three gives
\[
   1+\tr(\wedge^2 V(g))=\tr(V(g))+\det V(g)
                 \qquad(g\in G_K).
\]
Both $V$ and $\wedge^2 V\simeq V^\vee\otimes\det V$ are simple
of dimension three. Brauer--Nesbitt therefore identifies the
one-dimensional terms, so $\det V=\mathbf1$. It follows that
$\theta_{79}(g)$ is an eigenvalue of $W(g)$ whose cube equals
$\det W(g)$ for every $g$. The preceding resultant calculation
excludes this possibility. This proves absolute irreducibility
at every coefficient place using only the geometric system,
the rank-one comparison and the calculation at $79$.
\end{proof}

\par\Needspace{19\baselineskip}

\appendix

\section{The reciprocity theorem in classical terms}\label{formal}

The algebraic cuspidal reciprocity theorem
\cite[Thm.~18.1]{ATVIII} gives local parameters at every place.
In that statement the arithmetic weight $w$ enters the unitary
normalization as $\pi=\Sigma|\det|^{-w/2}$. In our notation
$w=-a$, so the normalizing twist multiplies an unramified
Satake root by $q_v^{-a/2}$. We recover this sign from a
determinant in Section~A.5.

We take reciprocity as an external theorem. For
Theorem~\ref{weak} and Proposition~\ref{arch} it suffices to
use the assertions specified below, documented in
\cite[\S2]{Supp}. In this formulation a condition on periods
describes the Galois representations and an embedding into a
Hilbert space describes the cuspidal representations.
In particular, we shall need no identification of ramified
parameters in this appendix. We identify the
period condition with the de Rham condition, recover the
usual cuspidal spectrum and compute the normalization of the
Hecke operators and of the parameters at infinity.

Throughout the argument we use the \emph{same} pair $(\pi,h)$
associated to a given Galois representation $W$. Here $\pi$ is
unitary and $h$ is an integer. The mere nonemptiness of the
cuspidal spectrum would give no information about $W$. We use
existence in the reciprocity theorem for $W$ itself. We then
apply the unramified comparison, the integrality assertion and
the formulas for the labelled periods and the real signs to
this pair.

\subsection{The order of the choices}

Write $b=\dim W$ and, in the discussion of period rings, put
$p=\ell$. When a specialization is reducible, $b$ may be
strictly less than the length of a row.

In the reciprocity theorem the algebraic closures are chosen
first. For each prime $p$ the theorem supplies period rings and
their actions, independently of the number field and the
dimension. For a given number field $L$ it supplies local
fields, maps of Galois groups and local period constructions,
together with a Weil element $\phi_v$ of degree one at each
finite place $v$. For each $b>0$ the theorem
provides the adelic group with its measures and a set
$\mathcal P_b$ of representatives of the unitary cuspidal
classes in the Hilbert space description below.

With these choices fixed, reciprocity holds for \emph{every}
field isomorphism $\iota:\overline{\Q}_\ell\to\C$. This order
allows us both to prescribe $\jmath$ and to replace $\iota$
by $\gamma\iota$ in Proposition~\ref{tracefield}. Existence of a
single isomorphism would not suffice. Indeed, let $u$ identify
the chosen coefficient closure with $\overline{\Q}_\ell$ over
$\Q_\ell$. Transport the matrices of $W$ by $u^{-1}$ and take
$\iota\circ u$ as the isomorphism with $\C$. On every
characteristic root $\alpha$ the result is
$(\iota\circ u)(u^{-1}\alpha)=\iota(\alpha)$.

For a representation $X$ over $\overline{\Q}_p$ write $I(X)$
for the conjunction of irreducibility, the equality $\dim X=b$
and the geometric conditions described below. We apply this
criterion only to representations with a finite coefficient
model, as required in \cite[\S18]{ATVIII}. The conditions impose no
restriction on the residual representation or the Hodge
multiplicities. They require neither a polarization nor the
solvability of $L/K$.

\subsection{Galois representations and de Rham periods}

Choose an $L$-isomorphism of the given algebraic closure with
$\bar L$. It induces a homeomorphism of the Galois groups for
the Krull topologies, since it identifies the subgroups fixing
finite subextensions. The corresponding identification of the
coefficient fields over $\Q_p$ is isometric by uniqueness of
the extension of the absolute value. We may therefore transport
$W$ by these two isomorphisms. As $W\ne0$, irreducibility means
precisely that its only stable subspaces are $0$ and $W$.
Continuity of all matrix coefficients is equivalent to continuity
of the representation. A basis and its dual give the matrix
entries, and every other coefficient is a finite linear
combination of these entries.

\firststep{The local restriction}
Let $v$ be a finite place of $L$, viewed as a nonzero prime
ideal of $\OO_L$. Write $q_v$ and $p_0$ for the cardinality
and characteristic of the residue field, respectively. In
the Galois construction, $L$ is dense in a complete
nonarchimedean field in which $\|p_0\|=p_0^{-1}$, and the
elements of $\OO_L$ of norm less than one form the ideal $v$.
Every algebraic integer has norm at most one by its monic
equation over $\Z$. Thus elements of $\OO_L\setminus v$ have
norm one. In $\OO_{L,v}$ write $p_0=u\varpi^{e_v}$ with $u$
a unit and $\varpi$ a uniformizer. It follows that
\[
   \|x\|=p_0^{-\ord_v(x)/e_v}\qquad(x\in L^\times).
\]
By uniqueness of completion the field is canonically isomorphic
to $L_v$ over $L$.

Fix the given embedding $\bar L\hookrightarrow\overline{L_v}$
over $L$. Its image is the relative algebraic closure of $L$,
since it is algebraic over $L$ and contains all roots of every
polynomial over $L$. Equivariance of the embedding thus
identifies the map $G_{L_v}\to G_L$ with restriction. This map
is continuous, and changing the embedding conjugates it. We
use only the pullback of representations along this map.

The local construction supplies a group with an additive
integer degree and an injective homomorphism to $G_{L_v}$.
This map identifies its degree-zero subgroup with the automorphisms
$g$ satisfying
\[
       \|g(x)-x\|<1 \qquad
       (x\in\overline{L_v},\ \|x\|\le1).
\]
These are exactly the elements of inertia $I_v$, since the
condition tests the action on the entire algebraic residue field.
A representation is therefore unramified at $v$ precisely
when it is trivial on this subgroup. Requiring this at almost
all $v$ gives the finite ramification condition. The
distinguished lift of $x\mapsto x^{q_v}$ and the chosen
$\phi_v$ both have degree one. Their quotient has degree zero.
Every degree $m$ element is an inertia element times $\phi_v^m$,
and every local Galois element inducing the $m$th power of
arithmetic Frobenius has this form. Thus the image is the
usual Weil group and $\phi_v^{-1}$ acts on an unramified
representation as geometric Frobenius. We write $X(\phi_v^{-1})$
for the action after applying both the local inclusion and the
restriction homomorphism to $G_L$.
\subhead{Identifying the period field}
We recall the properties of the period construction used here.
The complete field $C$ containing the coefficient closure as a
dense isometric subfield identifies with $\C_p$. An element
$x$ of the auxiliary ring $T$ is determined by its sequence
$(x_n)_{n\ge0}$ in $C$. The sequences which occur are precisely
those with $\|x_0\|\le1$ and $x_{n+1}^p=x_n$ for all $n$.
In particular all terms belong to $\OO_C$. Multiplication is
coordinatewise, and addition is given by
\[
    (x+y)_n=\lim_{i\to\infty}(x_{n+i}+y_{n+i})^{p^i}.
\]
Thus $T$ is the ring of integers of the tilt of $C$
\cite[Prop.~4.3.1 and Rem.~4.3.2, p.~52]{BC}.

For the moment let $A=W(T)$ be the ring of Witt vectors and
put $Q=A[1/p]$. Write
$w:Q\to D$ for the map to the given complete ring and
$\theta:D\to C$ for the surjective reduction map. The map $\theta w$ takes
$[x]$ to $x^\sharp=x_0$ and $A$ into $\OO_C$. Consequently
its restriction to $A$ is $p$-adically continuous. Expansion
modulo $p^j$ in Teichm\"uller digits determines it uniquely,
so it is Fontaine's map. Write $(\xi)$ for its prescribed
kernel on $A$. On $Q$ the kernel is therefore $\xi Q$.
The scalar map $\Z_p\to D$ factors through a
homomorphism $f:\Z_p\to A$ compatible with $w$. This
homomorphism is unique, since $z\equiv m\bmod p^j$ for
$m\in\Z$ implies $f(z)-m\in p^jA$ and $A$ is $p$-adically
separated. Inverting $p$ fixes the $\Q_p$-structure.

Let $t$ generate the kernel of $\theta$. For each $j\ge1$ the
construction requires $w^{-1}(t^j D)=\xi^j Q$ and
$D=w(Q)+t^jD$. These two properties give, respectively, the
injectivity and surjectivity of the induced homomorphism
\[
                Q/(\xi^j)\longrightarrow D/(t^j).
\]
In particular $\theta w$ is onto $C$ by the case $j=1$,
whereas we use only density of $w(Q)$ in $D$.
The isomorphisms commute with reduction. If $a_j\in D$
represent a compatible family, then $a_m-a_j\in t^jD$ for
$m\ge j$. Completeness and separatedness give a unique lift
to $D$. Hence
\[
    D\simeq\varprojlim_j Q/(\xi^j)= B_{\rm dR}^+
\]
by \cite[(4.4.1), Prop.~4.4.6 and Def.~4.4.7, pp.~59--60]{BC}.
Reduction now identifies $D/(t)$ with $\C_p$.
An element with nonzero reduction is a unit, since an inverse
modulo $t$ lifts by a geometric series in this complete ring.
Thus $(t)$ is the unique maximal ideal. The ring $D$
embeds in the given period field as its positive subring.
Every element of the latter field is a quotient of two elements
of $D$ with nonzero denominator. This identifies the field with
$B_{\rm dR}$.

The positive subring is stable under every $g\in G_{\Q_p}$
and its inverse. Thus each $g$ acts on it by an automorphism
preserving the maximal ideal and its powers. In particular
each automorphism is continuous in the ideal-adic topology.
Its action on $C$ is the unique continuous extension of its
action on $\overline{\Q}_p$ by density. It acts on the tilt
coordinatewise and on Witt vectors by functoriality. This
determines the action on the dense image of $Q$, hence on
the completion and its fraction field. Uniqueness here uses
only continuity of the individual automorphisms. It does not
require identifying the ideal-adic topology with the topology
used for joint continuity of the Galois action.

For $v\mid p$ the local construction gives an isomorphism
$c:\overline{L_v}\to\overline{\Q}_p$ whose restriction to
$L_v$ is isometric. Its restriction fixes $\Q_p$ by density of $\Q$.
Uniqueness of the extension of the norm makes $c$ an isometry
on the algebraic closures. The homomorphism on Galois groups
intertwines the actions through $c$ and thus sends $g$ to
$c g c^{-1}$. Since $c$ is onto, the image is the full
subgroup fixing $c(L_v)$. In particular the invariant field
in $B_{\rm dR}$ is $c(L_v)$
\cite[Thm.~4.4.13]{BC}.

\subhead{The de Rham condition}
Fix $v\mid p$ and use the isomorphism $c$ just described.
Write $G_v=G_{L_v}$ and $\Omega=\overline{\Q}_p$. The
geometric condition in reciprocity is expressed by a spanning
property over $\Omega$. We compare it with the de Rham
condition on a finite coefficient model.
Choose such a model $X_E$ for the restriction of $W$ to $G_v$,
where $E/\Q_p$ is finite, and put $X=\Omega\otimes_E X_E$.
For this calculation let $B=B_{\rm dR}$ with the action just
described. The period spaces and their invariants are
\[
 \begin{aligned}
 M&=X_E\otimes_{\Q_p}B,\qquad D=M^{G_v},\\
 T&=X\otimes_{\Q_p}B=\Omega\otimes_E M,\qquad
 T^{G_v}=\Omega\otimes_E D.
 \end{aligned}
\]
In the second expression for $T$ the coefficient factor $\Omega$
has trivial action. Indeed the action on $X$ is $\Omega$-linear.
Write an element of $T$ as a finite sum $\sum u_i\otimes y_i$
with $u_i$ independent over $E$. It is fixed if and only if
$g y_i=y_i$ for every $i$ and every $g\in G_v$. This proves
the last equality, and proves the same assertion for any family
of simultaneous linear kernel conditions over $E$.

The span required in the geometric condition is therefore
\[
  \operatorname{span}_{\Omega}
      \{(1\otimes z)y : z\in B,\ y\in T^{G_v}\}
       =\Omega\otimes_E (B\cdot D)\ \subseteq\ T,
\]
where $1\otimes z$ acts on the period factor of
$X\otimes_{\Q_p} B$. The space $B\cdot D$ is stable under $E$.
By faithful flatness the displayed span is $T$ exactly when
$B\cdot D=M$. This is the de Rham criterion on the underlying
$\Q_p$-space \cite[Example~5.1.3, Thm.~5.2.1(1) and Rem.~5.2.3, pp.~67--69]{BC}. In particular
the invariant basis produced by comparison in
Section~\ref{automorphy} gives the required spanning after passage
to de Rham subquotients. The same argument with a larger finite
field $E'$ in place of $\Omega$ shows that the criterion is
unchanged by replacing $E$ by $E'$. Only algebraic tensor
products occur.

\subhead{The geometric hypothesis}
We have verified $I(X)$ for the representation $X$ obtained
from $W$ by transport of scalars. Indeed, $W$ is irreducible of
dimension $b$ by hypothesis. It is continuous and unramified
outside a finite set. At each $v\mid p$ its restriction is
continuous by continuity of $G_{L_v}\to G_L$, and satisfies
the spanning condition by the preceding calculation. These
are precisely the geometric hypotheses of reciprocity. They
hold in particular for each constituent $V_i$. The local
construction then gives a Weil--Deligne pair $(r_v,N_v)$ at
every finite place, with nilpotent monodromy, smooth inertia
action and the relation
\[
 r_v(g)N_v r_v(g)^{-1}=q_v^{\deg(g)}N_v.
\]
In particular conjugation by geometric Frobenius multiplies
$N_v$ by $q_v^{-1}$.

We spell out the part of the correspondence used below.
Given $\pi\in\mathcal P_b$ and $h\in\Z$, form the multiset
\[
   R_v(X,h)=q_v^{-h/2}\,
          \iota\operatorname{Eig}\bigl(X(\phi_v^{-1})\bigr).
\]
The lift in this definition is fixed even at ramified places.
Write $P_v(X,\pi,h)$ for the following assertion. There is
an irreducible unitary representation of $\GL_b(L_v)$
admitting an isometric equivariant embedding into the
restriction of $\pi$, with a nonzero $\GL_b(\OO_v)$-fixed
vector. On its fixed space the operator indexed by the
codimension-$j$ subspaces of the residue space, described
in Section~A.5, acts by
\[
                 q_v^{j(b-j)/2}e_j(R_v(X,h))
                   \qquad(0\le j\le b),
\]
where $e_j$ denotes the $j$th elementary symmetric polynomial.
Let $M(X,\pi,h)$ mean that $P_v(X,\pi,h)$ holds at all but
finitely many finite places. Thus $M$ concerns one global
pair, although the local representations in the definition
may be chosen separately. The hypotheses $I(X)$ already
exclude ramification outside a finite set. Consequently the
possible dependence of $R_v$ on the lift at a ramified place
does not affect $M$.

Whenever $I(X)$ holds, the reciprocity theorem gives
\[
        \exists!\,(\pi,h)\in\mathcal P_b\times\Z
                     \quad M(X,\pi,h).
\]
For this pair the theorem further asserts that every angular
and radial pair $(m,s)$ before twisting satisfies
$s-h/2+m/2\in\Z$, as used in Section~A.9. It also asserts that
\[
   v\nmid p,\quad X^{I_v}=X
          \quad\Longrightarrow\quad P_v(X,\pi,h).
\]
The latter assertion is essential. The definition of $M$ alone
would leave an unspecified finite exceptional set. Each class
in $\mathcal P_b$ comes with a Hilbert space representation,
its finite local components and its inducing data at infinity.
To interpret $P_v$ we first place that global representation
in the classical cuspidal spectrum. We then identify the
local representation with its factor at $v$ and compute the
operators on the spherical line.

\subhead{The polynomial convention}
At an unramified place $v$ put $A_v=X(\Fr_v)$ and write $\det(Z-A_v)=\prod_{k=1}^b(Z-\alpha_k)$.
Then
\[
 T^b\det(T^{-1}-A_v)=\prod_{k=1}^b(1-\alpha_k T).
\]
Thus the eigenvalues in the unitary Satake normalization are
$q_v^{-h/2}\iota(\alpha_k)$, with the factor $q_v^{-h/2}$
removed on passing to the corresponding algebraic normalization.
Replacing the $\alpha_k$ by their reciprocals would replace
geometric Frobenius by arithmetic Frobenius. This
calculation requires neither diagonalizability nor distinct
roots.

\subsection{The quotient and the measures}
To pass from the Hilbert space description to the classical
cuspidal spectrum, we must identify both the topology on the
adelic group and the invariant measure on the quotient. We
first divide by the positive real part of the center.

For a topological ring $R$ give $M_b(R)$ the product topology
on the entries, and its group of units $\GL_b(R)$ the topology
induced by $g\mapsto(g,g^{-1})$ in $M_b(R)^2$. When $R=\A_L$,
the adeles integral outside a fixed finite set $S$ containing
all infinite places form an open subring with its product
topology. Requiring every entry of $g$ and of $g^{-1}$ to lie
in this subring cuts out the open subgroup
\[
 \prod_{v\in S}\GL_b(L_v)\ \times
 \prod_{v\notin S}\GL_b(\OO_v).
\]
The coordinates of the two matrices give exactly the product topology
there. These subgroups exhaust the group, proving agreement with the
usual restricted product. The inverse condition is essential already
in degree one. The inner product, quotient measure and constant-term
argument below therefore use the classical locally compact group.

\firststep{Two local norms}
Let $v$ be a place of $L$. In the adelic construction we are
given a complete valued field $F_v$ and a dense embedding
$\iota_v:L\hookrightarrow F_v$. For finite $v$ there exists
$b_v>1$ such that
\[
        \|\iota_v(x)\|_v=b_v^{-\ord_v(x)}
                       \qquad(x\in L^\times).
\]
This norm induces the $v$-adic topology on $L$. By uniqueness
of completion, $F_v$ is canonically isomorphic to $L_v$ as a
topological field over $L$. In particular its valuation ring
is $\OO_v$, even if $b_v$ differs from the base used in the
Galois construction.

The adelic normalization specifies a positive integer $d_v$
such that the largest norm strictly less than one, raised to
the power $d_v$, equals $q_v^{-1}$. By discreteness of the
valuation this largest norm is attained at every uniformizer
$\varpi_v$. Hence $\|\varpi_v\|_v^{d_v}=q_v^{-1}$. Since units have norm one,
writing $x=u\varpi_v^{\ord_v(x)}$ gives
\[
      \|x\|_v^{d_v}=q_v^{-\ord_v(x)}
                     \qquad(x\in L_v^\times).
\]
In particular the local factor for $g\in\GL_b(L_v)$ is
$q_v^{-\ord_v(\det g)}$.

At infinity let $\tau:L\hookrightarrow\C$ represent the given
place and let $\sigma$ be the composite of $\iota_v$ with
the chosen isometric embedding $F_v\hookrightarrow\C$.
The norm condition gives $|\sigma(x)|=|\tau(x)|$ for $x\in L$.
Thus $\tau(x)\mapsto\sigma(x)$ extends by density to an isometric
field map on $\R$ or $\C$. It fixes $\Q$ and hence $\R$.
In the complex case its value at $i$ leaves just the two choices
of identity and conjugation. The degree specified by the image
of $F_v$ in $\C$ is consequently one at real places and two at
complex places. The product of these local factors is
$|\det g|_{\A_L}>0$, since almost all are one.
The diagonal embedding is induced by the maps $\iota_v$.
The inclusion at a single place sends a matrix to the adele
having that matrix at the given place and the identity elsewhere.
At a finite place a matrix belongs to the specified compact
subgroup exactly when both it and its inverse are integral,
so this subgroup is $\GL_b(\OO_v)$. At infinity, preservation of the
Euclidean norm of row vectors gives the orthogonal or unitary
group by polarization.

\subhead{The quotient action}
Let $G=\GL_b(\A_L)$ and $H_0=\GL_b(L)Z^+$, where $Z^+$ consists
of common positive real scalars at infinity and identity elsewhere.
By definition the subgroup used to form the quotient consists
of products $\gamma z$ with $\gamma\in\GL_b(L)$ and $z\in Z^+$.
It is therefore the closed subgroup $H_0$. The
determinant norm on $Z^+$ is $x\mapsto x^{b[L:\Q]}$, whereas it
is one on $\GL_b(L)$ by the product formula. This splits off
$Z^+$ continuously, leaving the discrete subgroup $\GL_b(L)$.
Thus $H_0$ is unimodular. The group $G$ is also unimodular, as is
seen locally from the two-sided invariant density
$|\det g|_v^{-b}\,dg$ for additive measure $dg$ on matrices.

The Hilbert space description uses the quotient $G/H_0$ and
the projection $g\mapsto g^{-1}H_0$. Pullback under
$H_0g\mapsto g^{-1}H_0$ gives functions on $H_0\backslash G$.
Since $h^{-1}g^{-1}H_0=(gh)^{-1}H_0$, the action on functions
becomes right translation. The given finite nonzero invariant
measure thus becomes a right invariant measure $\mu$. It is
Radon on the second countable locally compact Hausdorff
quotient. Its support is the
whole quotient by transitivity.

For $\Phi\in C_c(G)$ the integral $\int_{H_0}\Phi(hg)\,dh$ is
continuous, by local uniform domination, and supported on the
compact projection of $\operatorname{supp}\Phi$. Integrating this
function against $\mu$ gives a nonzero right invariant positive
functional on $C_c(G)$. By uniqueness of Haar measure we may
normalize $dh$ so that
\[
  \int_G\Phi(g)\,dg
   =\int_{H_0\backslash G}\int_{H_0}\Phi(hg)\,dh\,d\mu(H_0g).
\]
The inner integral is measurable for nonnegative Borel
functions. For instance, $G\to H_0\backslash G$ has local
continuous sections by the splitting above and discreteness
of the rational group. A countable family of such sections
suffices. Tonelli's theorem on each section proves measurability.
The formula extends to these functions by the monotone class
theorem, using a compact exhaustion of $G$.

\subhead{Constant terms along maximal parabolic subgroups}
Let $U_0$ be the unipotent radical of the maximal standard
parabolic of type $(l,b-l)$, with $0<l<b$. In the integral
defining the constant term, the matrices agree with the identity
outside the upper right $l\times(b-l)$ rectangle. They form the
additive group $U_0(\A_L)$, whose intersection with the rational
group is $U_0(L)$. The quotient
$[U_0]=U_0(L)\backslash U_0(\A_L)$ is a finite product of
$L\backslash\A_L$, hence compact. Its quotient map admits
local sections since the lattice is discrete. An invariant
Borel function descends measurably by a countable cover by such
sections.

The measure given on $U_0(\A_L)$ is a probability measure.
The integrals of nonnegative Borel functions invariant under
$U_0(L)$ are unchanged by translation. Applying this to the
pullbacks of indicators of Borel subsets of $[U_0]$ shows that
the pushforward is translation invariant, hence Haar probability
on $[U_0]$. For a Borel representative of an $L^2$ class the
constant term after inversion is therefore
\[
                 \int_{[U_0]} f(H_0ug)\,du .
\]
The hypotheses on the quotient integrals give integrability
for almost every $g$ and make the almost everywhere vanishing
condition independent of the representative. Integrability is
needed here, since a convention assigning zero to an undefined
integral would not imply cuspidality. In degree one
there are no proper parabolics to test.

\subsection{Vanishing of constant terms}
Write $Z$ for the center of $G=\GL_b(\A_L)$. For
$\pi\in\mathcal P_b$ the spectral condition gives a complex
linear isometry $T$ from its Hilbert space to
$L^2(H_0\backslash G)$ with image $\mathcal V$. The maximal
constant terms of every element of $\mathcal V$ vanish
almost everywhere. The representation $\pi$ is nonzero,
irreducible and unitary, and the isometry satisfies
\[
 R(g)T(v)=|\det g|^{it_0}T(\pi(g)v)
\]
for some $t_0\in\R$. The image of $T$ is closed because its
domain is complete. Since the scalar has modulus one, it does
not change the invariant subspaces. Unitarity and continuity of
the orbit maps imply joint continuity by the inequality
\[
 \|\pi(g)x-\pi(g_0)x_0\|
 \leq \|x-x_0\|+\|\pi(g)x_0-\pi(g_0)x_0\|.
\]

\firststep{Removing null sets}
For $f\in\mathcal V$ and $\xi\in C_c(G)$ the right convolution
\[
       f_\xi(g)=\int_G \xi(x)f(gx)\,dx
               =\int_G \xi(g^{-1}y)f(y)\,dy
\]
belongs to $\mathcal V$ and has a continuous representative.
To see local integrability of the lift, let $D\subset G$ be
compact. The inner integral of $\mathbf1_D(hg)$ over $H_0$
is bounded by $\operatorname{vol}_{H_0}(H_0\cap DD^{-1})$.
Indeed, if $h_0g\in D$, then $hg\in D$ implies
$hh_0^{-1}\in DD^{-1}$. Apply quotient integration to
$\mathbf1_D|f|$ and use $\|f\|_1\le\mu(H_0\backslash G)^{1/2}
\|f\|_2$. Now on compact sets of $g$ the last integral defining
$f_\xi$ uses a fixed compact set of $y$. Continuity follows by
uniform continuity of translates of $\xi$ there.

Strong continuity gives a Hilbert-space integral of
$\xi(x)R(x)f$ in the closed space $\mathcal V$. Its image in
$L^1$ is the displayed function by Fubini, since
\[
 \int_G|\xi(x)|\int_{H_0\backslash G}|f(gx)|\,d\mu(g)\,dx
        =\|\xi\|_1\|f\|_1<\infty .
\]
As $L^2$ embeds in $L^1$ here, this identifies its $L^2$ class.
Approximate identities give density of these continuous vectors.

We may use the continuous representative of $f_\xi$ in the
vanishing condition. Its maximal constant terms
are continuous functions of $g$ by compactness of the unipotent
quotient. Vanishing almost everywhere now implies vanishing everywhere
since Haar measure has full support. For a standard proper parabolic,
choose a maximal one containing it. The radical $N$ of the smaller
parabolic is $U_0\rtimes N'$ with $U_0$ the maximal parabolic's
radical. Integration over $N(L)\backslash N(\A_L)$ first integrates
over $[U_0]$ at $n'g$, then over $[N']$, with brackets denoting the
corresponding arithmetic quotients. This follows by taking successive
fundamental domains, since conjugation by $N'$ is unipotent of
determinant one. Rational conjugation gives every proper parabolic.
In particular the subspace of continuous functions in
$\mathcal V$ obtained by taking linear combinations and translates
of the $f_\xi$ is dense, invariant, and satisfies all the
constant-term identities pointwise.

\subhead{Central character and untwisting}
Schur's lemma makes $Z$ act on $\mathcal V$ by a continuous
unitary character $\omega$, trivial on $L^\times Z^+$. For each
fixed $z\in Z$, equality of the continuous representatives
$f(gz)$ and $\omega(z)f(g)$ almost everywhere implies equality
everywhere by full support. Thus on this dense subspace there is
no need to intersect exceptional sets indexed by $z$.

The central quotient $C_0=Z/(L^\times Z^+)$ is compact.
Scale an id\`ele to norm one by $Z^+$. Finiteness of the ideal
class group allows finitely many choices for its finite valuations
modulo $L^\times$, leaving a compact product of local units.
Dirichlet's unit theorem puts the archimedean logarithms in a
compact parallelepiped in each prescribed norm hyperplane, and
the phase factors are compact. This proves compactness.
The quotient of $H_0\backslash G$ by $C_0$ is
$Z\GL_b(L)\backslash G$. Pushing $\mu$ forward gives an invariant
measure there. Since $|f|^2$ is $C_0$-invariant, its integral
for this measure equals the original squared norm.

On the dense subspace just described put
$Uf(x)=|\det x|^{-it_0} f(x)$. The product formula preserves
left $\GL_b(L)$-invariance. The central character becomes
$\omega(z)|\det z|^{-it_0}$, still unitary. We have an isometry
into the space with this fixed central character, even though the
new functions need not be invariant under $Z^+$. It extends to
the closure. The intertwining identity is
\[
 R(g)UT(v)(x)=|\det x|^{-it_0}|\det g|^{-it_0}R(g)T(v)(x)
             =UT(\pi(g)v)(x)
\]
as an equality of classes. The multiplier is trivial on every
unipotent group, so the continuous vectors above still have all
constant terms zero.

For completeness, vanishing of the constant terms passes to
the closure. For a unipotent radical $N$ as above choose a
compact set $C_N\subset N(\A_L)$ mapping onto $[N]$. Such a set
exists by compactness of $[N]$ and openness of the projection.
Normalize the quotient measure to mass one. For a compact
$D\subset G$, Cauchy--Schwarz and left invariance give
\[
 \int_D\left|\int_{[N]}f(ng)\,dn\right|^2dg
 \ \le\int_{[N]}\int_D|f(ng)|^2dg\,dn
 \ \le\int_{C_N D}|f(y)|^2dy .
\]
For the second inequality take each representative $n$ in
$C_N$. Applying Step~1 to $|f|^2$ on $C_N D$ bounds the
last integral by
$\operatorname{vol}_{H_0}(H_0\cap (C_ND)(C_ND)^{-1})\|f\|_2^2$.
The same estimate applies after untwisting, which preserves
absolute values. Exhausting $G$ by compact sets proves the
assertion. We have thus embedded $\pi$ itself as a closed
irreducible unitary subrepresentation in the cuspidal space
of one fixed central character.

By the discrete decomposition for this unitary central
character \cite[Thms.~3.6--3.7, pp.~25--26]{Cog}, some orthogonal
projection onto a cuspidal summand is nonzero on our image.
Its restriction $P$ intertwines the actions. Schur's lemma gives
$P^*P=c\,\id$ with $c>0$. Hence $c^{-1/2}P$ is an isometry with
closed image, onto by irreducibility of the summand.
This identifies $\pi$ with a classical cuspidal representation.
We use its restricted Hilbert tensor product decomposition.
For the classical module we take smooth vectors that are finite
under a maximal compact subgroup $K_\infty$ at infinity and
fixed by a compact open subgroup at the finite places \cite[Defs.~3.5--3.6, pp.~25--26]{Cog}.
They are dense by finite-place averaging, smooth convolution
at infinity and projection onto finite sums of compact types.

\subsection{Spherical Hecke operators}
\firststep{Identifying the local representation}
Let $v$ be any place. We claim that every irreducible unitary
representation $\sigma$ of $\GL_b(L_v)$ admitting an isometric
equivariant embedding
\[
              T:\mathcal H_\sigma\longrightarrow\mathcal H_\pi
\]
is isomorphic to $\pi_v$. Here $\GL_b(L_v)$ acts on
$\mathcal H_\pi$ through its inclusion at the place $v$.
Under the Hilbert space factorization
\[
      \mathcal H_\pi\simeq
            \mathcal H_{\pi_v}\widehat\otimes\mathcal H^{v},
\]
the group acts on the first factor alone. For a bounded linear
functional $\lambda$ on $\mathcal H^v$ the map
$S=(\id\otimes\lambda)T$ therefore intertwines $\sigma$
and $\pi_v$. Some such $S$ is nonzero. Otherwise every vector
in the image of $T$ would be orthogonal to every elementary
tensor, contradicting density of their span.

By Schur's lemma, $S^*S=c\,\id$ with $c>0$. The map
$c^{-1/2}S$ is an isometry, and its image is a nonzero closed
invariant subspace. Irreducibility of $\pi_v$ makes this map
surjective. Thus $\sigma\simeq\pi_v$. In particular, the local
representation in $P_v(X,\pi,h)$ agrees up to isomorphism with
the local component chosen for $\pi$, even when the two are
given on different spaces. The same argument applies at infinity.

At a finite $v$ satisfying $P_v(X,\pi,h)$ we consequently have
a nonzero vector of $\pi_v$ fixed by $K_v=\GL_b(\OO_v)$.
Such a vector is smooth because $K_v$ is open.
Tensor it with a nonzero elementary vector away from $v$, smooth
and $K_\infty$-finite at infinity and fixed by a compact open
subgroup at the remaining finite places. This gives a vector in
the classical module. In its restricted tensor product a linear
functional on the factors away from $v$ can be chosen to give
a nonzero slice. It has the same $K_v$-invariance and the same
Hecke eigenvalues, since those operators act at $v$ alone.
The smooth local factor of the cuspidal representation is irreducible and admissible
by \cite[Thm.~3.4 and Def.~3.6]{Cog}.
For $b>1$ it is generic by \cite[Cor.~4.1.2, p.~33]{Cog}. Thus the
unramified description in \cite[Lecture~7, \S1, pp.~54--55]{Cog}
applies. It is the full normalized induction from unramified
characters $\chi_1,\ldots,\chi_b$ of the diagonal torus, with a
one-dimensional spherical space. For $b=1$ this is the statement
that a character trivial on $\OO_v^\times$ is unramified.
Write $q=q_v$ and $\varpi=\varpi_v$.

\subhead{The double coset}
The operator of index $j$ in $P_v$ is a sum over codimension-$j$
subspaces of $(\OO_v/\varpi\OO_v)^b$. To each subspace the
construction assigns a matrix whose column lattice is its
inverse image in $\OO_v^b$. By elementary divisors these are
exactly the lattices of elementary divisors $(\varpi^j,1^{b-j})$,
where the superscripts indicate repetitions. Two matrices give the
same column lattice exactly when they differ on the right by
$K_v$. Thus the sum runs once over the sets $gK_v$ in the double
coset of $\operatorname{diag}(\varpi I_j,I_{b-j})$.
With $\operatorname{vol}(K_v)=1$ it acts on $K_v$-fixed vectors
as convolution by the characteristic function of the double coset.
Each required lattice has a basis, so representatives with
the prescribed column lattices always exist. We compute the
eigenvalue to fix the normalization.

Take upper triangular representatives for the lattices used above.
For a fixed set $J$ of $j$ uniformizer positions on the diagonal put
$c_J=\#\{(i,k):i\in J,\ k\notin J,\ i<k\}$. Column elimination from
the last row upwards leaves one free residue at precisely these
positions. Indeed the columns with a unit pivot give a basis of the
residue subspace in echelon form, and the others can be taken to be
$\varpi e_i$. There are $q^{c_J}$ representatives. In normalized
upper triangular induction from unramified $\chi_i$, the spherical
section of value one at the identity takes there the value
\[
 q^{j(b-j)/2-c_J}\prod_{i\in J}\chi_i(\varpi).
\]
Indeed the square root of the upper triangular modulus gives
the exponent $\frac12\sum_{i\in J}(2i-b-1)$ when positions are
numbered from one. This is $j(b-j)/2-c_J$ since
$c_J=\sum_{i\in J}(b-i)-\binom j2$.
Summation gives $q^{j(b-j)/2}e_j(S)$ for
$S=(\chi_i(\varpi))_i$, in agreement with
\cite[Lem.~7.1 and Prop.~7.2, p.~55]{Cog}. On the other hand,
$R=R_v(X,h)$ has cardinality $b$ and $P_v(X,\pi,h)$ prescribes
the action of this same operator on every fixed vector. Taking
a nonzero fixed vector $x$, we obtain
\[
   q^{j(b-j)/2}e_j(S)x
       =(\sqrt q)^{j(b-j)}e_j(R)x,\qquad 1\le j\le b .
\]
Cancel the positive scalar and the nonzero vector. All elementary
symmetric polynomials agree, so $\prod_{s\in S}(Z-s)=
\prod_{u\in R}(Z-u)$. This recovers $S=R$ with multiplicity.

For example, if $b=2$ and $j=1$, take the $q$ representatives
$\left(\begin{smallmatrix}\varpi&u\\0&1\end{smallmatrix}\right)$
with $u$ running through residue lifts and the single representative
$\operatorname{diag}(1,\varpi)$. Their spherical values sum to
$q\,q^{-1/2}\chi_1(\varpi)+q^{1/2}\chi_2(\varpi)$. At $j=2$ the
scalar is $\chi_1(\varpi)\chi_2(\varpi)$, with no power of $q$.

\Needspace{4.5\baselineskip}\begin{proof}[Proof of Theorem~\ref{weak}]
\openingstep{The unramified correspondence}
Take $p=\ell$ and apply the reciprocity theorem in the form
of Section~A.2 with ground field $L$, dimension $b$ and the
prescribed $\iota$. The preceding argument establishes $I(W)$.
We obtain a pair $(\pi,h)$ with $M(W,\pi,h)$. Let $v\nmid\ell$
be \emph{any} place at which $W$ is unramified. The additional
unramified assertion of reciprocity gives $P_v(W,\pi,h)$
for this same pair. Thus $\pi_v$ is spherical and its Satake
multiset is $R_v(W,h)$. The inverse $\phi_v^{-1}$ represents
geometric Frobenius modulo inertia. Its characteristic
polynomial splits over $\overline{\Q}_p$ and has $b$ roots
counted with multiplicity. Since $q_v>0$, the power
$q_v^{-h/2}$ uses the real logarithm. The multiset of
eigenvalues of $\Sat(\pi_v)$ is consequently
\[
    q_v^{-h/2}\,\iota\operatorname{Eig}(\Fr_v\mid W).
\]
Here and below a product over a Satake class runs through its
eigenvalues with multiplicities.

\subhead{Determination of the weight}
Among these places choose one at which the weight hypothesis
holds. This is possible because we have excluded only finitely
many places. It suffices to use the last Hecke operator.
For $j=b$ there is only one lattice, $\varpi_v\OO_v^b$, and a
representative has the form $\varpi_v k$ with $k\in K_v$.
On the spherical line this representative acts by the central
character at $\varpi_v$, which has modulus one by unitarity.
Since $j(b-j)=0$, we obtain
\[
   1=\left|\prod_{s\in\Sat(\pi_v)}s\right|
     =q_v^{-bh/2}\bigl|\iota\det(\Fr_v\mid W)\bigr|
     =q_v^{b(a-h)/2}.
\]
Since $q_v>1$ and $b>0$, this forces $h=a$, including in rank one
and for negative $a$. The pair is global. At every required $v$
we may now substitute this value of $h$ and multiply the factors
$1-Tq_v^{a/2}s$ over the Satake multiset. This proves the theorem.
\end{proof}
Only the determinant modulus at one unramified $v\nmid\ell$ was
needed to fix $h$. For two matched pairs of the same weight the
reciprocity theorem also relates isomorphism of their local
components to isomorphism of their Weil--Deligne pairs. This
relative assertion alone does not identify the parameter of a
given ramified representation.

\subsection{Induction at infinity}

At an infinite place $v$ the inducing data for $\pi_v$ divide
the coordinates into consecutive blocks of sizes $b_i$ with
$\sum_i b_i=b$. Vanishing of the entries strictly above the
block diagonal defines the lower block parabolic $P$. If $g_i$
are the diagonal blocks, the action on the $(j,i)$ block of
the unipotent radical for $i<j$ is $x\mapsto g_jxg_i^{-1}$.
Its determinant gives the modulus
\[
 \delta_P(g)=\prod_{i<j}
         |\det g_j|_v^{b_i}|\det g_i|_v^{-b_j}.
\]
The factor prescribed in the induction is the reciprocal
square root of $\prod_{i<j}|\det g_i|_v^{b_j}|\det g_j|_v^{-b_i}$,
hence $\delta_P(g)^{1/2}$.
Reversing the order of blocks by a permutation matrix conjugates
this parabolic to the upper one, preserving the normalized induction
with the inducing blocks in reversed order.
The construction gives a unitary representation of the product
of the block groups and an equivariant assignment of vectors
to tuples of block vectors. Their span is dense, and the inner
product of two such vectors is the product of the block inner
products. The Gram matrices thus agree with those of the pure
tensors in the Hilbert tensor product. Every linear combination
of norm zero maps to one of norm zero. Extension by linearity
and completion therefore gives a unitary intertwiner. In
particular the original assignment is multilinear.

Write $K_\infty$ for the maximal compact at the place under
consideration and $H=P\cap K_\infty$. Inflate the external product
$\tau$ to $P$. The prescribed covariance is
$f(pg)=\delta_P(p)^{1/2}\tau(p)f(g)$. On $H$ the modulus is one.
Restriction to $K_\infty$ therefore gives continuous functions $F$
with $F(hk)=\tau(h)F(k)$. Conversely extend by the displayed law
using $\GL_b(L_v)=PK_\infty$. Two decompositions differ by $H$, so the
extension is well defined. Applying Gram--Schmidt to the rows
gives a continuous choice $g=l(g)k(g)$ with $l(g)$ lower triangular
with positive diagonal, proving continuity of the extension.

The inner product of continuous sections is integrated against
Haar probability on $K_\infty$. Compactness ensures that the
integral exists. For normalized Haar measure on $H$ the operator
\[
       F(k)\longmapsto\int_H \tau(h)^{-1}F(hk)\,dh
\]
is a contraction on $L^2(K_\infty,\mathcal H_\tau)$ and projects
onto the equivariant subspace. This follows by right invariance
of $dh$ and unitarity. It preserves continuous functions, which
are dense by approximation by finite sums of scalar continuous
functions times vectors. Consequently the continuous sections
are dense in the compact model. By the description of induction
in the reciprocity theorem there is a local representation
$\sigma$ embedding isometrically and equivariantly in $\pi$,
together with a map from the continuous sections to
$\mathcal H_\sigma$ preserving inner products and having
dense range. A continuous section of norm zero vanishes on
$K_\infty$ by full support, hence everywhere by covariance.
Consequently this map extends to a unitary isomorphism onto
$\sigma$.
Right translation preserves the transformation law and the
map intertwines right translation on continuous sections.
Density extends this identity to the entire Hilbert space.
By Section~A.5, $\sigma\simeq\pi_v$, so the entire normalized
induction is irreducible.

\subsection{The discrete series block}
For an irreducible unitary representation a diagonal coefficient equal
to one at the identity determines its class. The vector is cyclic and
the coefficient determines the Gram matrices of its translates.
We use $\langle x,\pi(g)x\rangle$, linear in the second
variable. Each prescribed block coefficient takes the value
one at the identity, so its vector is a unit vector.
The degree of the place permits lines and planes at real
places and only lines at complex places. The line coefficients
are characters and hence give the representations
$\operatorname{sgn}^e|\cdot|^s$ and $(z/|z|)^m|z|^{2s}$,
respectively, with $e\in\{0,1\}$ and $m\in\Z$. All blocks
have $\Re s=0$. For a real plane of index $k\ge1$, we first
remove the factor $|\det g|^s$. We identify the remaining
coefficient and check the index shift explicitly.

Put $l=k+1\ge2$. For $g=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)$
of positive determinant put
\[
 A=\frac{a+d+i(c-b)}{2\sqrt{\det g}},\qquad
 B=\frac{a-d+i(c+b)}{2\sqrt{\det g}}.
\]
The real linear action on $\C$ after determinant normalization is
$z\mapsto Az+B\bar z$. Thus $|A|^2-|B|^2=1$ and the corresponding
matrix with rows $(A,B),(\bar B,\bar A)$ belongs to $\mathrm{SU}(1,1)$.
On holomorphic functions in the unit disk with measure
$(l-1)(1-|z|^2)^{l-2}dx\,dy/\pi$ use the action
\[
 f(z)\longmapsto (A-\bar Bz)^{-l}
       f\left(\frac{\bar A z-B}{A-\bar B z}\right).
\]
The transformation is the inverse disk action. The Jacobian is
$|A-\bar Bz|^{-4}$ and $1-|z|^2$ transforms by the factor
$|A-\bar Bz|^{-2}$. The product of the denominator factors for
successive inverse transformations is the denominator for their
composition, by matrix multiplication. This gives a representation,
and the two change-of-variable identities prove unitarity. On
a compact set of group elements the denominator has modulus at
least $|A|-|B|$, uniformly positive. For each monomial the transformed
argument has modulus less than one. Dominated convergence for the
finite disk measure gives strong continuity on polynomials and
then on the whole space by unitarity and density.
Rotations give distinct weights $-l-2j$ on the monomials.
A nonzero closed invariant subspace contains a monomial by
circle projection. Translating with $B\ne0$
and projecting gives the constant, and translating the constant
gives every monomial by projection. They span densely by the power
series norm formula. This proves irreducibility.

Reflection exchanges the two inequivalent rotation spectra.
Induction to the two components is irreducible, since a closed
invariant subspace has an orthogonal projection commuting with both
components and reflection swaps the two summands. The constant
unit vector in the first copy has diagonal coefficient $A^{-l}$ by
evaluation at zero. On the other component the translate lies
in the orthogonal summand, giving zero. These values agree on
both components with the prescribed coefficient. Indeed, for
$\det g>0$ the latter is
\[
 \left(\frac{2\sqrt{\det g}}{a+d+i(c-b)}\right)^{k+1},
\]
and for $\det g<0$ it is defined to be zero, including when
the denominator vanishes, as at $\operatorname{diag}(1,-1)$.
In this last case the convention in \cite[\S2]{Supp} assigns
zero to the numerator and to the quotient, and $k+1>0$.

\subsection{Identifying the parameter at infinity}

\firststep{The discrete series index} The preceding computation treats the full real group. To identify
the index in the correspondence, put $C(z)=(z+i)/(z-i)$ on the
lower half-plane. Direct substitution gives
\[
 C(gz)=\frac{A C(z)+B}{\bar B C(z)+\bar A}
       \quad(\det g>0).
\]
For $g\in\mathrm{SL}_2(\R)$ the change of variables
$f\mapsto(z-i)^{-l}f(C(z))$ intertwines our action with the
weight-$l$ action by inverse fractional linear transformations.
Indeed if $g^{-1}z=(\alpha z+\beta)/(\gamma z+\delta)$ then
\[
 A-\bar B C(z)=(\gamma z+\delta)
                   \frac{g^{-1}z-i}{z-i}.
\]
The identities $1-|C(z)|^2=-4\Im z/|z-i|^2$ and
$|C'(z)|=2/|z-i|^2$ give the usual half-plane norm with density
$|\Im z|^{l-2}$ up to a constant. For a second check, the modulus of the
coefficient on $\operatorname{diag}(e^u,e^{-u})$ is
$\cosh(u)^{-l}$ and the Cartan integral is finite,
\[
 \int_0^\infty\cosh(u)^{-2l}\sinh(2u)\,du=\frac{1}{l-1}.
\]
Knapp uses the upper half-plane in \cite[(2.1b), p.~399]{Knapp}.
His fractional linear transformation uses the transpose of
the acting matrix. To compare conventions let
$g=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)
\in\mathrm{SL}_2(\R)$. Pullback by $z\mapsto-z$ carries our
lower half-plane action to
\[
 f(z)\longmapsto(cz+a)^{-l}\,
 f\left(\frac{dz+b}{cz+a}\right).
\]
Put $R=\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$.
Since $(RgR^{-1})^t=
\left(\begin{smallmatrix}d&b\\c&a\end{smallmatrix}\right)$, this
is Knapp's action at $RgR^{-1}$. The matrix $R$ has determinant
$-1$ and exchanges the two summands on restriction to
$\mathrm{SL}_2(\R)$. Induction to the determinant-$\pm1$ group
therefore gives the same representation.

Extend trivially over the positive scalar center. The index of
Knapp's $D_k$ is $l-1=k$, since the absolute extreme weight is
$l$. Equations (3.3)--(3.5) of \cite[pp.~402--403]{Knapp}
therefore give angular weights $\pm k$. Restoring the
determinant twist $|\det|^s$ adds $s$ to the radial exponent.

\subhead{Normalization}
At a complex place the normalized modulus is $z\bar z$. At a real
place the reciprocity map $W_\R^{\rm ab}\to\R^\times$ takes $z$ to
$z\bar z$ and $j$ to $-1$. Indeed the commutators $jzj^{-1}z^{-1}$
fill the unit circle, and the displayed map has precisely that
kernel on $W_\R$. Its restriction to $\C^\times$ is the norm
from $\C$ to $\R$. Thus the parameter of a real line
$\operatorname{sgn}^{e}|\cdot|^s$ has values $r^{2s}$ at
$z=re^{i\theta}$ and $(-1)^e$ at $j$. This distinction matters
when reading \cite[(3.2) and (3.4), pp.~402--403]{Knapp}.
The printed power of $r$ in (3.2) is $t$, whereas the exponent
of the real norm in (3.4) is also denoted by $t$. For the latter
exponent $s$ we use the power $2s$ of $r$, as forced by the
norm map. The plane formula \cite[(3.3), p.~402]{Knapp}
already uses $r^{2s}$.
Thus an angular and radial pair $(m,s)$ contributes
$(z/|z|)^m|z|^{2s}$ in all three cases. The twist by $|\det|^{-a/2}$ has the same exponent on every block.
For $\GL_b$ the cocharacter lattice of the diagonal dual torus is
$\Z^b$, so the Langlands integrality test uses these exponents
directly \cite[Defs.~2.3.1 and 3.1.1, pp.~12, 16]{BG}.

\Needspace{7\baselineskip}
\subsection{Algebraicity and labelled periods}
\begin{proposition}\label{arch}
Let $W$ satisfy Theorem~\ref{weak}, with weight $a$, and let
$\pi$ be the representation obtained in its proof. Then
$\pi|\det|^{-a/2}$ is $L$-algebraic. For $W=V_i$ in Section~\ref{automorphy}
and $\tau:L\hookrightarrow\C$ the parameter of
$\pi|\det|^{-a/2}$ restricts on $\C^\times$ to the sum of
the characters $z^h\bar z^{-a-h}$, where $h$ runs
through the negatives of the filtration jumps of $V_i$ at
$\iota^{-1}\tau$, with multiplicity.
\end{proposition}
\Needspace{4.5\baselineskip}\begin{proof}
\openingstep{Algebraicity of the archimedean parameter} We first check that the preceding Hilbert induction gives the
irreducible representation used in archimedean classification.
Here $H$ is the product of the block compact groups. Each character
has finite compact multiplicities, as does the real plane block
by its two rotation spectra. Their finite external product
$\tau|_H$ has this property. For every irreducible $K_\infty$-type $U$
compact Frobenius reciprocity gives
\[
 \operatorname{Hom}_{K_\infty}
       (U,\operatorname{Ind}_{H}^{K_\infty}\tau)
       \simeq\operatorname{Hom}_H(U|_H,\tau).
\]
The right side is finite dimensional. Thus the unitary model is
admissible, and topological irreducibility gives irreducibility
of its Harish-Chandra module \cite[p.~399]{Knapp}.

All real parts of the inducing exponents are zero. This satisfies
the weak ordering, including ties, in \cite[Thms.~1, 4 and
(2.4), (4.2), pp.~400, 405]{Knapp}. The normalized induction is already
irreducible, hence coincides with its Langlands quotient.
The direct sum rule in \cite[Thms.~2 and 5, (3.3)--(3.5) and
(4.4)--(4.5), pp.~402--403, 405--406]{Knapp} gives the
sum of the block parameters, with the one-dimensional
normalization just checked. Choose an ordering satisfying
the weak inequalities after the twist. This order is also allowed
before twisting, since all the original real parts vanish. The
untwisted quotient is independent of the order by
\cite[Thms.~1(c) and 4(c)]{Knapp}. On induced functions the
map $f(g)\mapsto|\det g|_v^{-a/2}f(g)$ identifies the twist of
normalized induction with normalized induction of the twisted
blocks. Twisting the quotient map therefore gives the unique
irreducible quotient for the chosen order. Each angular and
radial pair $(m,s)$ therefore contributes exponents
\[
          s-a/2+m/2,\qquad s-a/2-m/2.
\]
For the pair $(\pi,a)$ already obtained from $W$, the
integrality assertion of reciprocity gives
$s-a/2+m/2\in\Z$ for every such pair $(m,s)$. Since $\Re s=0$,
this forces $s=0$ and $m\equiv a\bmod 2$. The second exponent
differs by the integer $m$. This proves $L$-algebraicity for
each $W$, including the simple factors of \eqref{indcorr}.
This proves the archimedean assertion needed for Theorem~\ref{auto}.

\subhead{The filtration indices}
We now apply the relation between angular weights and labelled
periods for this same pair, taking $W=V_i$.
Fix $\tau:L\hookrightarrow\C$.
Its extension to the infinite completion is isometric and
equals the chosen embedding into $\C$ or its conjugate.
Put $\eta=\iota^{-1}\tau$. The period assertion of reciprocity
gives a finite place $w\mid p$, an isometric extension
$\eta_w:L_w\to\overline{\Q}_p$ of $\eta$ and an isomorphism
$c:\overline{L_w}\to\overline{\Q}_p$ isometric on $L_w$.
The absolute value pulled back by $\eta$ determines $w$, and
density determines $\eta_w$.

The isomorphism $c$ may differ from that used to establish
the de Rham condition in Section~A.2. Given two such maps
$c,c'$, put $g=c'\circ c^{-1}$. Both fix $\Q_p$ by isometry
and density of $\Q$, so $g\in G_{\Q_p}$. The corresponding
homomorphisms on Galois groups differ by conjugation, since
$c'\gamma(c')^{-1}=g(c\gamma c^{-1})g^{-1}$ for $\gamma\in G_{L_w}$.

The period construction embeds the algebraic constants over
$\Q_p$ into the positive subring with their prescribed
reductions. For $z\in\overline{\Q}_p$ the reduction is a
simple root of its minimal polynomial over $\Q_p$, since the
residue field has characteristic zero. Uniqueness in Hensel's
lemma gives the canonical lift \cite[Lemma~4.4.10]{BC}.
Together with the Galois action described in Section~A.2
this proves equivariance of the constants. Hence $1\otimes g$
on the tensor product with $B_{\rm dR}$
transports invariant periods for $c$ to those for $c'$ and
transports the two embeddings of $L_w$ in the period field.
It preserves every $t^jB_{\rm dR}^+$, also for negative $j$,
since $g(t)/t$ is a unit. It fixes the coefficient scalars
$\eta_w(x)$ because it acts only on the period factor. In particular
$c|_{L_w}$ need not coincide with $\eta_w$.

Enlarge the finite coefficient model $E$ to contain all conjugate
images of $L_w$. The space of periods in degree $j$ in the
reciprocity theorem is defined by three conditions. The
period vector $y$ must be invariant under $G_{L_w}$, lie in the
image of the tensor product with $t^j B_{\rm dR}^+$, and
satisfy $xy=\eta_w(x)y$ for all $x\in L_w$, where $x$ acts
on the period factor through $c$ and $\eta_w(x)$ on the
coefficient factor. The first two conditions give the
filtration, since tensoring over $\Q_p$ preserves injections.
The algebra $L_w\otimes_{\Q_p}E=\prod_{\nu:L_w\hookrightarrow E}E$
acts on the periods. The last condition selects precisely the
summand for the idempotent $e_{\eta_w}$, since every other
$\nu$ differs from $\eta_w$ on some $x$. The argument with
linearly independent coefficients in Section~A.2 now
identifies the space with
\[
 \overline{\Q}_p\otimes_E
 e_{\eta_w}\operatorname{Fil}^j D_{\rm dR}((V_i)_E).
\]
Its dimension $d_j$ is the $E$-dimension before extension.
Changing the embedding $\bar L\hookrightarrow\overline{L_w}$
conjugates the local restriction by a single coefficient-linear
isomorphism. Tensoring that isomorphism with the identity on
the period field preserves the filtration and each summand,
so this choice also leaves $d_j$ unchanged.
The period assertion gives a multiset of integers in which
$d_j$ counts the labels at most $-j$ for every $j\in\Z$.
Thus $h$ occurs $d_{-h}-d_{1-h}$ times. The corresponding
angular and radial pair after twisting, in the orientation
of $\tau$, is $(a+2h,-a/2)$. Substitution gives the exponents
$h$ and $-a-h$.
For the other complex orientation the angular coordinate changes
sign, exchanging these exponents.
\end{proof}

Finally, for $W=V_i$, let $v$ be a real place and let $c_v\in G_L$ be
the complex conjugation determined by an extension of the
corresponding embedding to $\bar L$. Changing this extension
only conjugates $c_v$. Choose $j\in W_\R\setminus\C^\times$
with $j^2=-1$. At $j$ each plane block has trace zero and
each real line contributes $(-1)^e$. The real sign identity of reciprocity gives
\[
        \sum_{\text{real lines}}(-1)^e
                =\mathrm{i}^{-a}\iota\tr V_i(c_v),
                 \qquad \mathrm{i}=\sqrt{-1}.
\]
If $a$ is odd, the parity condition excludes real lines and
both traces vanish. If $a$ is even, the factor is
$(-1)^{a/2}$. No regularity assumption occurs.

\par\Needspace{17\baselineskip}

\section{Local compatibility at all finite places}\label{local}
At a finite place $v$ the Euler polynomial determines the action
of Frobenius on $(\ker N)^{I_v}$ up to semisimplification.
At a ramified place this space can have dimension strictly less
than the rank of the representation. We shall recover the Weil
action on $\ker N$ by varying an auxiliary Artin representation.
The weights of the monodromy filtration will then determine the
entire pair. The semisimplification in Theorem~\ref{full} is
taken on the \emph{global} representation before restriction to
a decomposition group. In Section~\ref{atell} we first compute
traces on the original representation and then justify passage
to its global semisimplification.

Keep $L,t,\lambda\mid\ell,\jmath$ and $\iota$ as in
Section~\ref{automorphy}. Write $V=\vrep\otimes_{K_\lambda}
\overline{\Q}_\ell$ and $a=r-1$. We use Deligne's functor
away from $\ell$ and potentially semistable periods above $\ell$.
In both cases we retain the full action of Frobenius.
In the classical local Langlands correspondence $\rec_v$ we
normalize reciprocity so that a uniformizer maps to geometric
Frobenius on the unramified quotient.

\Needspace{12\baselineskip}
\begin{theorem}[Local matching of the sum]\label{full}
For disjoint rows of any length $n\ge1$, every finite extension
$L/K$ and every $t\in U(L)$, use the decomposition
$V^{\ssm}=\bigoplus_i V_i^{\oplus m_i}$ and the classes $\Sigma_i$
of Section~\ref{automorphy}. At every finite place $v$ of $L$,
including $v\mid\ell$, there is an isomorphism of Weil--Deligne pairs
\[
       \iota\WD_v(V^{\ssm})\ \simeq\
       \bigoplus_i \rec_v(\Sigma_{i,v})^{\oplus m_i}.
\]
It intertwines the monodromy operators and requires no further
Frobenius semisimplification. For $v\nmid\ell$ there is an
isomorphism $\iota\WD_v(V_i)\simeq\rec_v(\Sigma_{i,v})$ for each $i$.
At infinity the labels and real signs are those
of Proposition~\ref{arch} and the paragraph following it.
\end{theorem}

\firststep{Scope of the comparison}
If $V$ is simple, Theorem~\ref{full} identifies the local parameter
of a single cuspidal representation at every place. In the
reducible case Proposition~\ref{away} gives the same conclusion
for each constituent at $v\nmid\ell$. At $v\mid\ell$ the proof
below identifies the direct sum. A local isomorphism between
two direct sums need not determine which summands correspond
to the same global constituent. We settle this question in
Appendix~\ref{changes}. Neither comparison detects extension
classes in $V$.
\subhead{The local assertions of reciprocity}
We recall two finite-place assertions of the reciprocity
theorem \cite{Rec} discussed in Appendix~\ref{formal}. For a simple geometric
representation matched with a unitary cuspidal representation
$\pi$ and an integer $a$, the representation $\pi_v$ is spherical
if and only if the local pair is unramified. In that case the
Satake roots are the images under $\iota$ of the geometric
Frobenius eigenvalues multiplied by $q_v^{-a/2}$. For the
comparison of two matches, fix the number field,
the coefficient prime, the isomorphism $\iota$, the rank and
the local choices in the same reciprocity theorem. If the two
matches have the same weight $a$, their local components at $v$
are isomorphic if and only if the corresponding Weil--Deligne
pairs at $v$ are isomorphic. This equivalence compares
isomorphism classes. Identifying the map on those classes
with $\rec_v$ requires a further argument.

Here the comparison of local components is initially unitary.
A unitary intertwiner restricts to the smooth vectors.
Conversely an isomorphism of irreducible admissible smooth
representations transports one invariant Hermitian inner product
to another. To compare them, choose a compact open subgroup
$J$ with nonzero fixed space and let $e_J$ be its averaging
operator. On this finite-dimensional space the operators
$e_J\pi_v(g)e_J$ act irreducibly, since the translates of a
nonzero fixed vector span the smooth representation. Their
adjoints for either form are $e_J\pi_v(g^{-1})e_J$. Schur's
lemma makes the forms proportional on the fixed space.
Pairing translates of fixed vectors and inserting $e_J$
shows the same proportionality everywhere. Rescaling the
isomorphism and completing gives a unitary equivalence.

We shall use two further results. The weight--monodromy theorem
\cite{WM} determines the weights of the monodromy filtration
and, for semisimple global representations, gives semisimplicity
of Frobenius. The functional equation of \cite{GLN}, in the form
of \cite{SuthBridge}, includes the Euler factors on inertia
invariants at all finite places away from $\ell$. We specify
the precise statements below. For the correspondence with the
original sources see \cite[\S3]{Supp}. Neither result enters
the proofs of Theorems~\ref{main}--\ref{ffmain}.

First we use the local converse theorem to determine the local
parameters of auxiliary Artin representations. Next, at
$v\nmid\ell$, twists by these representations determine the
Weil module on $\ker N$. Purity gives the lengths of the
monodromy strings. Finally, at $v\mid\ell$, we construct twists
of the two smooth affine varieties defining the motive and
apply Ochiai's trace comparison to pass to an auxiliary
coefficient prime.

\subsection{Finite-image representations}\label{artin}

By an Artin representation we mean a continuous representation
of a Galois group with finite image. Its kernel is open and
the representation factors through a finite Galois quotient.
We shall use Artin representations over arbitrary number
fields to distinguish the irreducible representations of
nonabelian inertia groups. For related arguments over totally
real and CM fields see \cite[\S6.1, Lemma~6.1, pp.~22--24]{Goel}.

Fix a finite place $v$ and put $k=L_v$, $q=\#k_v$. Write
$W_k$ for the Weil group, $I$ for inertia and $\Phi$ for a
geometric Frobenius lift, so $|\Phi|=q^{-1}$. Our complex Weil
representations are smooth and have finite inertia image.
We use the classical local Langlands correspondence of
Harris and Taylor \cite[Thms.~A and 12.20, pp.~1--2 and
176--179 of the IMJ preprint]{HT} and Henniart \cite{Hen}.
We need the bijection between supercuspidal representations and
irreducible Weil representations, compatibility with twists,
determinants and duals, and the comparison of factors for pairs
in \cite[(0.1)--(0.4) and (0.7)--(0.8), p.~19]{Harris}.
For the geometric Frobenius convention and the extension to
arbitrary pairs, see also \cite[\S1.1, p.~588, Thm.~1.5(iii),
p.~590, and \S2.9, p.~596]{Hen2}.
For supercuspidal pairs see also
\cite[Thms.~1.2(c)--(d) and 14.1(i)--(v), pp.~3, 35]{SchLL}.
We keep the distinction in footnote~9 of the latter reference
between the factors of a representation and those of its
supercuspidal support.
For a Frobenius-semisimple pair $D=(r,N)$ we put
\[
 L(s,D)^{-1}=\det(1-q^{-s}r(\Phi)\mid(\ker N)^I),\qquad
 \gamma(s,D,\psi)=\epsilon(s,D,\psi)
                  \frac{L(1-s,D^\vee)}{L(s,D)} .
\]
Writing $T=q^{-s}$, we see that a Frobenius eigenvalue $\alpha$
on $(\ker N)^I$ gives a pole of the local $L$-factor at
$T=\alpha^{-1}$. The parameter of a list is the direct sum of
the parameters of its members. We take measures self-dual
with respect to the nontrivial additive character $\psi$ of $k$.
On a tensor product the monodromy operator is
$N_1\otimes1+1\otimes N_2$.

\Needspace{4\baselineskip}
\begin{lemma}\label{divgamma}
For a Frobenius-semisimple pair $D=(r,N)$ one has
$\gamma(s,D,\psi)=\gamma(s,(r,0),\psi)$. The divisor of this
function determines the eigenvalues of $\Phi$ on $r^I$, with
multiplicities.
\end{lemma}
\begin{proof}
Set $T=q^{-s}$ and $F=r(\Phi)$. Write $J=r^I$,
$X=\ker(N|_J)$ and $Y=J/NJ$. Averaging over the finite inertia
image identifies $(\ker N^\vee)^I$ with $Y^\vee$.
Since $FN=q^{-1}NF$, the isomorphism $N:J/X\to NJ$ sends
the eigenvalue $\beta$ to $\beta/q$. Consequently, on replacing
$D$ by $(r,0)$, the quotient $L(1-s,D^\vee)/L(s,D)$ is multiplied by
\[
   \prod_{\beta\ {\rm on}\ J/X}
      \frac{1-\beta T}{1-\beta^{-1}T^{-1}}
       =\det(-TF\mid J/X).
\]
For the epsilon factor, apply
\cite[(5.1), (5.5), p.~548, and (8.12.3)--(8.12.4), p.~572]{DelEp}
to $D|\cdot|^s$ and $r|\cdot|^s$, evaluating the polynomial
parameter there at one. The twist gives geometric Frobenius
$TF$. The two $\epsilon_0$ factors agree, since the underlying
Weil representations agree. Dividing the determinants on $J$
and $X$ therefore gives
\[
 \frac{\epsilon(s,D,\psi)}{\epsilon(s,r,\psi)}
      =\frac{\det(-TF\mid J)}{\det(-TF\mid X)}
      =\det(-TF\mid J/X).
\]
The two changes cancel exactly. The calculation takes place
in $\C(T)^\times$, so cancellation is valid even at a common
zero of a numerator and a denominator.

The epsilon factor is a nonzero Laurent monomial. Hence the divisor
on $\C^\times$ is that of
\[
     \prod_{\alpha\ {\rm on}\ J}
             \frac{1-\alpha T}{1-q^{-1}\alpha^{-1}T^{-1}} .
\]
Write $m(\alpha)$ for the multiplicity of $\alpha$ on $J$,
with value zero off the spectrum. The order at $T=\alpha^{-1}$
is $m(\alpha)-m(\alpha/q)$. Apply this equality successively to
$\alpha q^{-j}$, $j\ge0$. The sum of the orders telescopes to
$m(\alpha)$ because the spectrum is finite and $q>1$. Finally,
$s\mapsto q^{-s}$ is surjective onto $\C^\times$ and locally
biholomorphic, so its pullback determines these orders.
\end{proof}

\firststep{The pair factors used below}
For two irreducible generic representations of general linear
groups over $k$, the Rankin--Selberg gamma factor equals the gamma
factor of the tensor product of their parameters. Indeed,
$k=L_v$ is a finite extension of $\Q_p$ for the residue
characteristic $p$, and both representations are smooth. Apply
\cite[Thm.~12.20, p.~177, and properties~2 and~5, p.~2]{HT}
to the pair and its contragredient, with the same additive
character on the two sides. This identifies both $L$-factors
in the quotient and the epsilon factor. See also
\cite[Thm.~1.5(iii), p.~590, and \S2.9, p.~596]{Hen2}.

We also need to compute gamma factors from the supercuspidal
supports. On the Weil side Lemma~\ref{divgamma} shows that the
gamma factor is independent of $N$, although the two $L$-factors
can depend on $N$. On the automorphic side we use
multiplicativity in both supercuspidal supports
\cite[Prop.~2.3, pp.~386--387, Thm.~2.7(ii)--(iii), pp.~390--391,
\S2.12, p.~403, and Thm.~3.1(i), pp.~404--405]{RS}.
To justify passage from a normalized induction $D$ to its generic
constituent, write the latter as $D'/D''$ with
$D''\subset D'\subseteq D$. For a fixed nondegenerate character write
$M^\#$ for the space of Whittaker functionals on $M$.
Exactness \cite[\S2.1, p.~385]{RS} gives the maps
\[
       D^\#\twoheadrightarrow (D')^\#
               \hookleftarrow (D'/D'')^\# .
\]
The second map is injective. The outer spaces have dimension
one by \cite[Prop.~2.3, pp.~386--387]{RS} and genericity.
Both maps are therefore isomorphisms. In particular a nonzero
Whittaker functional on $D$ restricts nontrivially to $D'$
and vanishes on $D''$.
This realizes the Whittaker functions of the constituent among
those of the induction. Restricting
the functional equation gives the same gamma factor, since at
least one zeta integral is nonzero. In the local functional
equation for ranks $r_1\ge r_2$ the extra sign is
$\omega_2(-1)^{r_1-1}$, where $\omega_2$ is the central
character of the second representation. It remains the same
on passing to the subquotient, so the restriction compares
the gamma factors in the convention above. Apply \cite[Thm.~3.1(i), pp.~404--405]{RS}
to the induction in the second variable and use symmetry for the
first. The underlying Weil modules are sums of the parameters of
these supports, with the inducing twists included. This is
the assertion about $\sigma(\pi)$ in \cite[Thm.~1.2(b)]{SchLL}.
Apply \cite[Thm.~14.1(v)]{SchLL} to each supercuspidal pair and
Lemma~\ref{divgamma} to the tensor product.

We also record why the underlying Weil modules are semisimple.
If $\Phi$ acts semisimply, a power $\Phi^d$ centralizes the finite
image of inertia. Each eigenspace of $\Phi^d$ is Weil stable.
Twist it by an unramified character making $\Phi^d$ the identity.
The image is then finite, so Maschke's theorem proves the assertion
after untwisting. This applies to tensor products and duals as well.
For two such modules $r_1,r_2$, the multiplicity of $1$ on
$(r_1\otimes r_2^\vee)^I$ equals
$\dim\operatorname{Hom}_{W_k}(r_2,r_1)$, since $I$ and $\Phi$
generate $W_k$.

\subhead{Isolating a place by two functional equations}
Let $U$ be a complex Artin representation of $G_L$. Transport
its matrices by $\iota^{-1}$. There are only finitely many
matrices, so their entries lie in a common finite extension
of $\Q_\ell$. The kernel remains open. The representation
becomes trivial over a finite extension of $L$ and is therefore
de Rham by finite descent \cite[Prop.~6.3.8, p.~80]{BC},
applied to the underlying $\Q_\ell$-space of this model.
It is unramified outside the primes ramifying in the fixed
field of its kernel. At all unramified primes the Frobenius
eigenvalues are roots of unity. Thus Theorem~\ref{weak}
applies to every simple factor with weight zero.
Denote the resulting list of unitary cuspidal representations by $\Pi(U)$.
Direct sums concatenate lists and duals give contragredients by
multiplicity one. For a finite place $v$, let $A_v(U)$ be the
direct sum of the classical local parameters of this list, and
write $U_v$ for the restriction of $U$ to $W_{L_v}$. When we use this
representation as a Weil--Deligne pair we give it zero monodromy.
The equality
$\det A_v(U)=\det U_v$ follows from class field theory and strong
multiplicity one in degree one, since the central characters agree
at almost all places.
Here determinants on the Weil side are read via local
reciprocity, and the determinant of a direct sum is the
product of the central characters of the list.
A finite-order Hecke twist $\chi$ corresponds to the same
Galois character by class field theory. Thus $\Pi(U\otimes\chi)=
\Pi(U)\otimes\chi$ by comparison at almost all places and
\cite[Thm.~(4.2), pp.~806--807]{JS}. Indeed, equality of the
unramified polynomials gives equality of the traces of every
positive power. After grouping isomorphic cuspidal representations the coefficients
in this linear relation are the differences of their
multiplicities. The cited independence theorem makes each
coefficient zero.

\Needspace{4\baselineskip}
\begin{lemma}\label{gammapair}
For finite-image $U,U'$ and any finite $v$, with a nontrivial
local additive character $\psi_v$ coming from a global one,
\[
 \gamma(s,A_v(U)\otimes A_v(U')^\vee,\psi_v)
       =\gamma(s,U_v\otimes U_v'{}^\vee,\psi_v).
\]
\end{lemma}
\Needspace{4.5\baselineskip}\begin{proof}
\nestedsteps\openingstep{Comparison of the functional equations}
Choose a nontrivial global additive character inducing $\psi_v$.
Let $S$ be a finite set containing $v$, the infinite places,
all places above $\ell$, all exceptions to the unramified
comparisons and all places of ramification of the representations
and the additive character. We compare the partial functional
equations for the product of the cuspidal pairs, with the second
list dualized, and for the Artin tensor product
\cite[Thm.~2.3(1),(3), p.~18]{CPS},
\cite[\S5.11, (5.11.1)--(5.11.3), p.~551]{DelEp}.
All cuspidal representations here are unitary, with generic finite components
\cite[Cor.~4.1.2, p.~33]{Cog}. For the Artin equation apply
(5.11.3) to the tensor twisted by the $s$th power of the norm.
The product of the local self-dual measures is the additive
Tamagawa measure. Indeed $L$ is its own annihilator for the
global character, so Poisson summation gives covolume one.
Removing the factors in $S$ gives
\[
 L^S(s)=\left(\prod_{u\in S}\gamma_u(s)\right)
                 L^{S,\vee}(1-s).
\]
Here $L^{S,\vee}$ denotes the partial product for the dual data.
For the Artin side, meromorphic continuation follows from Brauer
induction applied to the tensor and the continuation of Hecke
$L$-functions. One obtains the displayed equation by dividing
each completed functional equation by the product of its local
$L$-factors in $S$. Outside $S$ the representations are unramified, the local
additive character has conductor zero and the epsilon factor
equals one.
The two partial products agree in a right half-plane by the
unramified comparison, and the same holds for their duals.
Meromorphic continuation gives both equalities everywhere.
Since the partial product for the dual data is not identically
zero, division gives equality of the two products of gamma
factors as meromorphic functions.

\subhead{Character twists}
Replace $U$ by $U\otimes\chi$ for a finite-order Hecke character
$\chi$. At any newly ramified $u\notin S$ the original pairs
are unramified with zero monodromy. Their semisimple Frobenius
operators have the same characteristic polynomial, so the pairs
are isomorphic. Compatibility with character twists
\cite[property~3, p.~2]{HT} preserves this identification.
The dual parameters remain isomorphic as well. Thus the
extra factors cancel on comparing the two functional equations
with the enlarged exceptional set. Write $C_u(\chi_u)$ for
the ratio of the automorphic gamma factor to the Artin gamma
factor at $u$ after this twist. We obtain
$\prod_{u\in S}C_u(\chi_u)=1$ for each such $\chi$.

At finite $u$ the untwisted tensor parameters have equal ranks
and determinants by the determinant formula for tensor products.
For $\chi_u$ of sufficiently large conductor, the Weil modules
and their duals have no inertia invariants after twisting.
Indeed the character is then nontrivial on a common open
subgroup of inertia on which both untwisted Weil actions are
trivial. It follows that all $L$-factors and both monodromy
corrections are one. For either underlying Weil module $M$,
Deligne's stability formula \cite[Lemma~4.16, pp.~545--547]{DelEp},
in the form given in \cite[\S3.3, p.~10]{CST}, reads
\[
 \epsilon(s,M\otimes\chi_u,\psi_u)
  =\det(M)(y)^{-1}\epsilon(s,\chi_u,\psi_u)^{\dim M}.
\]
Here $\det(M)$ is viewed as a character of $L_u^\times$.
Take the larger of the two conductor thresholds. The same
$y=y(\chi_u,\psi_u)$ works for both modules, so $C_u(\chi_u)=1$.

\subhead{Isolation of the chosen place}
Choose two sets of local characters. At the finite places in
$S\setminus\{v\}$ take the same sufficiently ramified character
in each set, and take trivial characters at infinity. At $v$
take the trivial character in the first set and a sufficiently
ramified character in the second. Characters of arbitrarily
large conductor exist. Indeed, choose a character of
$\OO_u^\times/(1+\varpi_u^{d+1}\OO_u)$ nontrivial
on the last nonzero unit layer and extend trivially on a
uniformizer. Take $d$ large enough that the image of the layer
under reciprocity comes from the common inertia kernel. This
is possible because inertia surjects onto the units in the
abelianization, and a quotient map of compact groups carries
open subgroups to open subgroups.
Take $m$ to be a common multiple of the orders in both sets
of prescriptions. By the Grunwald--Wang theorem
\cite[Thm.~2.2, p.~7]{Wang} each set is realized exactly by
a global character of order dividing $2m$, including in the
exceptional case. Write $H$ for the product of the common
ratios at the places of $S\setminus\{v\}$. In the group of
nonzero meromorphic functions we have
\[
        H C_v(1)=1,\qquad H C_v(\chi_v)=1.
\]
By stability $C_v(\chi_v)=1$, hence $C_v(1)=1$. Thus stability
at $v$ suffices, and the argument requires no identification
of the archimedean factors.
\end{proof}

\Needspace{12\baselineskip}\subhead{Virtual tests and the local converse theorem}
\Needspace{12\baselineskip}
\begin{theorem}\label{finiteart}
Let $U$ be a complex Artin representation of $G_L$. At every
finite place $v$ of $L$ one has $A_v(U)\simeq(U_v,0)$.
\end{theorem}
\begin{proof}
Write $r_U$ for the underlying semisimple Weil representation of
$A_v(U)$. Apply Lemma~\ref{divgamma} to the identity of
Lemma~\ref{gammapair} and compare the multiplicities of the
eigenvalue $1$ on inertia invariants. This gives
\[
 \dim\operatorname{Hom}_{W_k}(r_{U'},r_U)
        =\dim\operatorname{Hom}_{W_k}(U'_v,U_v).
\]
\nestedsteps\firststep{Realizing virtual tests}
Every finite-image local Weil representation extends to $G_k$.
Indeed the map $\Z\to G_k$ sending $1$ to an arithmetic
Frobenius lift extends to $\widehat\Z$ by the universal property of
profinite completion. Its composite with $G_k\to\widehat\Z$ is
the identity by density. Powers of the Frobenius matrix likewise
extend by periodicity. The conjugation relation on inertia extends
by continuity, so the two actions define the required finite-image
representation of $G_k$.

By Brauer induction in a finite Galois quotient the local class
is an integral linear combination of inductions from finite
characters of $G_{k'}$ for finite extensions $k'/k$.
Approximate the monic minimal polynomial of a primitive element
of $k'/k$ by a monic polynomial of the same degree over $L$.
Hensel's lemma gives a root in $k'$ arbitrarily close to the
chosen element. By Krasner's lemma the root still generates $k'$.
Thus the polynomial is irreducible over $k$ and over $L$,
and the resulting field $L'/L$ satisfies $L'\otimes_L k\simeq k'$.
There is one place over $v$. Globalize the character there by
\cite[Thm.~2.2, p.~7]{Wang} and class field theory, allowing
the order to double if required. Then induce from
$G_{L'}$ to $G_L$. To see the restriction explicitly, fix
a decomposition group at $v$. Its orbits on $G_L/G_{L'}$
correspond to the places of $L'$ above $v$. There is one
orbit, and the stabilizer of the chosen embedding is $G_{k'}$
in $G_k$. Mackey restriction thus gives the prescribed local
induction. Restriction to $W_k$ gives the same representation
as induction from $W_{k'}$, since $W_k$ is dense in $G_k$,
the coset set is finite and $W_k\cap G_{k'}=W_{k'}$. This proves surjectivity
of restriction on virtual finite-image classes without invoking
automorphic induction.

\subhead{The isometry}
On the free abelian group generated by simple Weil modules,
extend the pairing $\dim\operatorname{Hom}_{W_k}(-,-)$ by
bilinearity. Schur's lemma makes the simple classes an
orthonormal basis. If an integral linear combination of the
$[U_v]$ vanishes, the equality of pairings at the start of the proof gives
squared norm zero for the same combination of the $[r_U]$.
Consequently
\[
       T\left(\sum_j n_j[U_{j,v}]\right)=\sum_j n_j[r_{U_j}],
       \qquad n_j\in\Z ,
\]
is a well-defined isometry from the virtual finite-image
classes into the group of all virtual semisimple Weil classes.
We need no description of the image of $T$. The map preserves
dimension and determinant by additivity and multiplicativity,
respectively. If $D$ is an irreducible finite-image class, the sum
of the squares of the integral coefficients of $T(D)$ is one.
Thus exactly one coefficient is nonzero, and it is $1$ or
$-1$. Since $T(D)$ has positive dimension, it is $1$.
This gives a simple Weil class $T(D)$ of the same dimension
and determinant as $D$.

\subhead{The converse argument}
Lemma~\ref{divgamma} allows us to remove the monodromy operator
from the tensor product in Lemma~\ref{gammapair} without first
proving that it vanishes. Choose integral virtual lifts of two
irreducible finite-image classes $D$ and $E$. For each pair of
summands raise the identity of Lemma~\ref{gammapair} to the
product of the two coefficients, then multiply the resulting
identities. Multiplicativity for direct sums makes the two sides
depend only on the virtual Weil classes. This gives
\[
 \gamma(s,T(D)\otimes T(E)^\vee,\psi_v)
     =\gamma(s,D\otimes E^\vee,\psi_v).
\]
We prove $T(D)=D$ by induction on $b=\dim D$. Equality of
determinants settles the case $b=1$. Suppose $b>1$. Duality
permutes the irreducible finite-image classes of each smaller
rank. Hence the induction hypothesis gives equality of the
gamma factors of $D$ and $T(D)$ twisted by each of these
classes. For an arbitrary irreducible Weil representation $J$
of smaller rank, choose $d>0$ such that $\Phi^d$ centralizes
the finite inertia image
on $J$. It commutes with $\Phi$ as well, so Schur's lemma
gives $\Phi^d=c\,\id$ for $c\ne0$. Choose an unramified
character $\nu$ with $\nu(\Phi)^d=c$. In $J\otimes\nu^{-1}$
the image is a union of at most $d$ cosets of the finite
inertia image. Thus $J$ is an unramified twist of an irreducible
finite-image representation. Write $\nu=|\cdot|^z$ with
$z\in\C$ chosen so that $q^{-z}=\nu(\Phi)$. Twisting by $\nu$
replaces $s$ by $s+z$ in the
gamma factor.
We have thus compared the gamma factors of the irreducible
Weil representations $D$ and $T(D)$ against every irreducible
Weil test of rank $1,\ldots,b-1$, for the same nontrivial
$\psi_v$. Since $b\ge2$, Henniart's corollary to \S1.4
\cite[p.~590]{Hen2} gives $T(D)=D$ directly.

One may also complete the induction using fewer twists. Pass
to the corresponding supercuspidals. By multiplicativity the
equality includes every irreducible generic
test of rank $1\le j\le\lfloor b/2\rfloor$, since all members
of its supercuspidal support have rank at most $j$.
The two supercuspidals corresponding to $D$ and $T(D)$ are
generic and have equal central character, since $T$ preserves
determinants. Thus the fixed nontrivial $\psi_v$ suffices in
the local converse theorem. Apply
\cite[Conjecture~1.1 and Theorem~1.3, pp.~1--3]{JL} to these
two supercuspidals. They are isomorphic, hence $T(D)=D$ by
injectivity of local Langlands. This completes the induction.

\subhead{The underlying Weil module and the operator}
For every irreducible finite-image representation $D$, the
isometry now gives $\langle D,r_U\rangle=\langle D,U_v\rangle$.
Since $U_v$ is a sum of such representations, we obtain
\[
   \langle U_v,r_U\rangle=\langle U_v,U_v\rangle
                          =\langle r_U,r_U\rangle .
\]
Thus $[r_U]-[U_v]$ has squared norm zero, even in the larger
group of all virtual semisimple Weil modules. It follows that
$r_U\simeq U_v$, including equality of every multiplicity.
In particular $F=r_U(\Phi)$ has finite order, say $d$.
Iterating $NF=qFN$ gives $N=NF^d=q^dF^dN=q^dN$.
Since $q>1$ and the coefficient field has characteristic zero,
$N=0$. This proves the assertion about the entire pair.
\end{proof}

\subsection{Purity and the local period constructions}\label{monotest}

We use two conclusions of the weight--monodromy theorem
\cite{WM}. Let $X$ be a continuous representation of $G_L$
over $\overline{\Q}_\ell$, unramified outside a finite set and
de Rham at all places over $\ell$. We give the comparison for
representations admitting a model over a finite extension of
$\Q_\ell$, as do all representations to which we apply it.
Suppose that for an integer
$m$ the geometric Frobenius eigenvalues have absolute value
$q_v^{m/2}$ under $\iota$ at almost all $v$. At every finite
place $v$, the eigenvalues of geometric Frobenius on the $j$th
graded piece of the centered monodromy filtration are algebraic
of weight $m+j$. If $X$ is semisimple, each Weil operator
is semisimple. The first assertion will allow us to reconstruct
the monodromy operator, and the second to recover the action
of Frobenius itself. The proofs of these assertions draw on
the same purity and semisimplicity results as reciprocity.

The algebraic closures and period rings in the two theorems
may be chosen independently. We verify that both constructions
give the classical local pair up to isomorphism. We shall also
need the behavior of these pairs under maps of representations.

\firststep{The Weil group}
Both theorems use the same local construction. Let $p_0$ be the
residue characteristic at $v$ and put $k=L_v$ and $q=q_v$.
As in Appendix~\ref{formal}, the absolute value of an algebraic
integer is at most one by its monic equation and is one outside
the prime ideal $v$. Localizing at $v$ and imposing
$\|p_0\|=p_0^{-1}$ determines the absolute value, hence the
completion.

The local construction uses an injective homomorphism into
$G_k$ and an integer-valued degree homomorphism. The image of
the subgroup of degree zero consists precisely of the elements
acting trivially on the algebraic residue field, hence is $I$.
The distinguished element of degree one has image $F$ inducing
$x\mapsto x^q$ on that field. The elements of degree $d$ thus
map bijectively onto $I F^d$. The union of these cosets is $W_k$.
In particular $\deg$ is arithmetic, $|g|=q^{\deg g}$ and
$\Phi=F^{-1}$ is a geometric Frobenius lift with $|\Phi|=q^{-1}$.
For a global $X$ satisfying the geometric hypotheses above,
the local assertions of \cite{Rec,WM} supply a nilpotent $N$,
the relation $r(g)Nr(g)^{-1}=|g|N$, and a Weil action trivial on
the intersection of $I$ with a neighborhood of the identity in
$G_k$. Its inertia kernel is therefore open, and compactness
of $I$ gives finite inertia image.

\subhead{Away from the coefficient prime}
Suppose $v\nmid\ell$ and let $\rho$ be the restriction of
such an $X$ to $G_k$. Choose compatible
$\ell$-power roots $\varpi_n$ of a uniformizer and compatible
primitive $\ell^n$th roots of unity $\zeta_n$. The identities
$g(\varpi_n)/\varpi_n=\zeta_n^{c(g)\bmod \ell^n}$ define the
Kummer cocycle $c:W_k\to\Z_\ell$. Thus
$c(gh)=c(g)+|g|c(h)$, and its restriction to inertia gives a
coordinate on the $\ell$-primary part of tame inertia.
Indeed $k^{\rm ur}$ contains $\mu_{\ell^n}$ and
$Z^{\ell^n}-\varpi_0$ remains Eisenstein over each finite
unramified extension. The image of $I$ under $c$ therefore
surjects modulo every $\ell^n$ and equals $\Z_\ell$ by
compactness. For the coordinate supplied by the local
construction we have an identification of the space of the
pair $(r,N)$ with that of $\rho$ under which
\[
      \rho(g)=\exp(c(g)N)\,r(g),\qquad
      r(g)Nr(g)^{-1}=|g|N.
\]
The exponential is a finite polynomial because $N$ is nilpotent.
We may arrange that the cocycle vanish at $F$ by replacing it with
$c'(g)=c(g)+u(|g|-1)$, where $u=-c(F)/(q-1)$. This replaces $r$ by
$\exp(uN)r\exp(-uN)$ and leaves $N$ fixed. This change is
made over $\Q_\ell$. The shifted cocycle need not be integral
and has the same restriction to $I$.
The image under $c$ of any open subgroup of $I$ has finite
index in $\Z_\ell$. Hence on an open subgroup of $I$ killing
$r$ we can choose $x$ with $c(x)\ne0$. Then
$N=c(x)^{-1}\log\rho(x)$, with the logarithm again a finite
polynomial. Passing to a common open subgroup proves uniqueness
of $N$ for a fixed coordinate. The formula for $\rho$ now
determines $r$. To compare with Deligne's convention, use $c'$
and write $g=\Phi^m\sigma$ with $\sigma\in I$. Then
$c'(g)=q^{-m}c(\sigma)$ and moving the exponential to the right
gives
\[
 r'(g)=\rho(g)\exp(-c(\sigma)N).
\]
This is the classical construction before Frobenius
semisimplification \cite[Thm.~8.2 and \S\S8.4.2--8.4.3,
pp.~566, 569]{DelEp}. It applies to every continuous local
representation over a finite coefficient field. Two choices
of tame coordinate differ by scaling on inertia. After scaling,
their difference is a cocycle on $W_k/I\simeq\Z$, hence has
the shift form just considered, as its value on $F$ determines it.

Scaling the coordinate by $d^{-1}$ replaces $N$ by $dN$.
To see that this preserves the isomorphism class, use $\iota$ to
group the generalized
eigenspaces of geometric Frobenius by the absolute value $R$ of
the eigenvalue. Some positive power of Frobenius centralizes the
finite inertia image. Grouping the generalized eigenspaces of
this power by modulus gives the same decomposition, since
$R\mapsto R^m$ is injective on $\R_{>0}$ for $m>0$. Thus each
summand is Weil stable. The relation for $N$ sends the summand
of modulus $R$ into that of modulus $R/q$.
For each orbit under multiplication by $q$ choose a representative
$R_0$. Acting by $d^i$ on the space for $R_0q^{-i}$ commutes with
$r$ and conjugates $N$ to $dN$ for any $d\ne0$. This argument does
not require Frobenius semisimplicity.

\subhead{Unramified representations}
The same logarithm shows that $\rho$ is unramified if and only
if $N=0$ and $r$ kills inertia. More generally
\[
         \rho^I=(\ker N)^I
\]
as subspaces, where inertia acts through $r$ on the right.
A vector fixed by $\rho(I)$ is killed by the logarithm and
then fixed by $r(I)$. Conversely the exponential acts trivially
on $\ker N$, a Weil-stable space. On this space $\rho(\Phi)$
and $r(\Phi)$ coincide. This identifies the unramified condition
in the reciprocity theorem away from $\ell$ and justifies
the factors on inertia invariants in Section~\ref{trueplaces}.

The construction is exact and commutes with tensor products
and duals. Indeed, for an intertwiner choose a common tame
coordinate and an open inertia subgroup on which both Weil
actions are trivial. Taking logarithms shows that the map
intertwines the two monodromy operators, hence also the Weil
actions by the exponential formula. Exactness follows since
the underlying vector spaces are unchanged. On a tensor product
the two logarithms act on different factors and commute, so
their sum is the logarithm of the tensor action. On the dual
the logarithm is the negative transpose.

\subhead{At the coefficient prime}
Set $p=\ell$. We continue the comparison of period rings in
Appendix~\ref{formal}. We first identify the completed
divided-power ring and then the component of the semistable
periods on which the local pair acts. In the next paragraphs
we write $A=W(\OO_{\C_p}^{\flat})$ and reserve $t$ for
Fontaine's period. For the compatible primitive roots of unity
$\varepsilon=(\varepsilon_n)_{n\ge0}$ of orders $p^n$ in the
period construction, its defining congruences are
\[
 t\equiv -\sum_{i=1}^{m}\frac{(1-[\varepsilon])^i}{i}
                 \pmod {t^m B_{\rm dR}^+}\qquad(m\ge1).
\]
Since $[\varepsilon]$ reduces to $1$, separatedness gives
$t=\log [\varepsilon]$. Put $Q=A[1/p]$ and let $\xi$ generate
$\ker(\theta:A\to\OO_{\C_p})$.
The divided-power ring $P$ is characterized by the condition
that for every subring $R\subseteq Q$, one has $P\subseteq R$
if and only if $R$ contains $A$ and all $\xi^j/j!$ for $j\ge1$.
Taking in turn $R=P$ and $R$ equal to the subring generated by
these elements gives
\[
           P=A[\xi^j/j!\mid j\ge1]\ \subset Q .
\]
Changing $\xi$ by a unit does not change $P$. A sequence
$a_n\in P$ with $a_m-a_n\in p^nP$ for $m\ge n$ represents
an element of $\widehat P=\varprojlim_n P/p^nP$. Conversely,
any lifts of a compatible family of residue classes satisfy
these congruences.
Modulo $\xi^d$, $P$ lies in
$p^{-v_p((d-1)!)}(A/\xi^d)$ for $d\ge1$, since terms of total
divided-power degree at least $d$ vanish and multinomial coefficients
are integral. Each $A/\xi^d$ is $p$-torsion-free, separated and
$p$-complete by induction on $d$, using the graded pieces
$A/\xi=\OO_{\C_p}$ and exactness modulo $p^n$ for these torsion-free
quotients. More explicitly, multiplication by $\xi^{d-1}$
identifies the first term of
\[
  0\longrightarrow A/(\xi)\longrightarrow A/(\xi^d)
        \longrightarrow A/(\xi^{d-1})\longrightarrow0
\]
for $d\ge2$ with the kernel, since $A$ is a domain. Reduction
modulo $p^n$ remains exact, and the transition maps on the left
are onto. Taking inverse limits proves completeness and
separatedness by comparison with the original sequence.

The images of $p^hA$ in $Q/(\xi^d)$ define a separated lattice
topology. For $m\ge n$ the difference $a_m-a_n$ belongs there to
$p^{n-v_p((d-1)!)}(A/\xi^d)$. The required convergence of
$a_n$ to $x\in B_{\rm dR}^+$ means that for every $d,h\ge1$,
the difference $x-a_n$ modulo $t^d$ eventually belongs to the
image of $p^hA$. Under the isomorphism
$B_{\rm dR}^+/(t^d)\simeq Q/(\xi^d)$ of Appendix~\ref{formal},
this is exactly convergence in the preceding lattice topology.
The estimates show that the limits in these quotients are
independent of representatives and respect addition and
multiplication.

The period construction provides a unique limit in $B_{\rm dR}^+$
for each such sequence, with limit zero precisely when
$a_n\in p^nP$ for every $n$. Thus the resulting map on the
completion is injective and identifies $\widehat P$ with
$A_{\rm cris}$ inside $B_{\rm dR}^+$. A power of $p$ times $t$
belongs to $A_{\rm cris}$. The smallest $\Q_p$-subalgebra
containing these limits and $t^{-1}$ is consequently
$B_{\rm cris}=A_{\rm cris}[1/p,1/t]$.

The semistable ring is the polynomial algebra
$B_{\rm st}=B_{\rm cris}[X]$ embedded in $B_{\rm dR}$ as follows.
Choose a compatible system $p^\flat$ of $p$-power roots of $p$.
The image of $X$ is $\log([p^\flat]/p)$, with the convention
$\log p=0$. Its truncations determine it uniquely since the
argument reduces to one modulo $t$.
Witt Frobenius preserves $P$. Indeed $\varphi(\xi)$ belongs to
$\xi^p+pA$, so in the divided power $\varphi(\xi)^j/j!$
each term is a product of an element of $A$, a divided power
$\xi^{pi}/i!$ of $\xi^p$, and $p^{j-i}/(j-i)!$ for some
$0\le i\le j$. Here $\xi^{pi}/i!\in P$ and
$v_p((j-i)!)\le j-i$. Frobenius therefore extends by continuity
to $\widehat P$ by taking the limit of the images of the
approximating sequences. By \cite[Prop.~9.1.3 and the
calculation on pp.~132--133]{BC}, $t\in A_{\rm cris}$ and
$\varphi(t)=pt$. This determines the extension to $B_{\rm cris}$.
No extension of Frobenius to $B_{\rm dR}^+$ is used.

The choices of roots leave these rings and operators unchanged.
Indeed $u\mapsto\log[\varepsilon^u]$ is additive on $\Z_p$ by
the formal logarithm identity. Modulo $\xi^d$ its values lie
in $p^{-v_p((d-1)!)}(A/\xi^d)$, since only terms of degree
less than $d$ occur. Additivity thus gives continuity in the
lattice topology on each quotient. The identity
$\log[\varepsilon^u]=ut$ for integers extends to all
$u\in\Z_p$ by density and separatedness
\cite[pp.~61--62]{BC}. Replacing $\varepsilon$ multiplies $t$
by a $p$-adic unit. Replacing $p^\flat$ by
$p^\flat\varepsilon^u$ replaces $X$ by $X+ut$, with
$\varphi(X+ut)=p(X+ut)$ and unchanged differentiation over
$B_{\rm cris}$.

On $B_{\rm st}$ the conventions in \cite{Rec,WM} are
$\varphi X=pX$ and $N_{\rm st}=-d/dX$. Equivariance of the
injection into $B_{\rm dR}$ determines the Galois action.
For this choice of variable, Brinon and Conrad
\cite[pp.~138--139]{BC} use $+d/dX$ because their valuation
assigns value one to $p^\flat$. Both signs preserve
$N_{\rm st}\varphi=p\varphi N_{\rm st}$ and the derivation
rule. On each resulting pair the preceding rescaling argument
with $d=-1$ intertwines the two conventions. We use the minus
sign throughout, including on all objects of an exact sequence.

\subhead{The component of the semistable periods}
Let $k=L_v$, write $q=p^f$ and fix a de Rham representation
of $G_k$ with a model $X_E$ over a finite extension $E/\Q_p$.
For each open subgroup of $G_k$ the local construction provides
an open normal subgroup contained in it over which the dimension
condition on semistable periods holds, and continues to hold
on every smaller open subgroup. Starting with $G_k$ itself we
obtain a finite Galois extension $M/k$ for which the condition
holds over $M$ and every finite extension of $M$. Fix an
embedding of $\bar k$ into $\overline{\Q}_p$. The intersection
of the fixed field of $G_M$ with the field generated over
$\Q_p$ by all roots of unity of order prime to $p$ is
$M\cap\Q_p^{\rm ur}=M_0$, the maximal unramified subfield of $M$.

Put $D_M=(X_E\otimes_{\Q_p}B_{\rm st})^{G_M}$. All tensor
products here are algebraic. The natural map
\[
 \overline{\Q}_p\otimes_E D_M
   \longrightarrow
   \big((\overline{\Q}_p\otimes_E X_E)
                \otimes_{\Q_p} B_{\rm st}\big)^{G_M}
\]
is an isomorphism. In fact an element on the right is a finite sum
$\sum_i c_i\otimes d_i$ with the $c_i$ linearly independent over $E$.
The action is trivial on this coefficient factor. For each $g\in G_M$,
linear independence gives $g d_i=d_i$ for every $i$.
This proves surjectivity, and injectivity follows by flatness.
The hypotheses on the period spaces give finite dimension of
the right side over $\overline{\Q}_p$. Hence $D_M$ is finite
dimensional over $E$, and the dimension condition gives
\[
 \dim_E D_M=[M_0:\Q_p]\dim_E X_E,
 \qquad \dim_{M_0}D_M=\dim_{\Q_p}X_E.
\]
The second equality follows by computing the rational dimension
in two ways. This is precisely semistability over $M$. The
comparison isomorphism is
\[
  B_{\rm st}\otimes_{M_0}D_M
       \ \simeq\ B_{\rm st}\otimes_{\Q_p} X_E .
\]
Here we use \cite[Thms.~5.2.1 and 9.2.10, Prop.~9.2.11,
pp.~68--69 and 143--145]{BC}. For any finite extension $M'/M$,
taking $G_{M'}$-invariants of this isomorphism gives
$D_{M'}=M'_0\otimes_{M_0}D_M$, since
$B_{\rm st}^{G_{M'}}=M'_0$. Thus semistability persists
over $M'$. This scalar extension argument needs no normality
assumption on either field over $k$.

Enlarge $E$ to contain the images of all embeddings of $M_0$.
The inclusion $M_0\hookrightarrow B_{\rm st}$ is uniquely
determined by its composite with $B_{\rm st}\hookrightarrow
B_{\rm dR}$, the distinguished embedding of $M_0$.
Indeed each element of $M_0$ is algebraic over $\Q_p$ and
the required lift to $B_{\rm dR}^+$ has prescribed residue.
Its minimal polynomial has simple roots, so this lift is unique.
The idempotents of
$M_0\otimes_{\Q_p}E=\prod_{\tau:M_0\hookrightarrow E}E$
decompose $D_M$ into the simultaneous eigenspaces
\[
 e_\tau D_M=\{x\in D_M:\; ax=\tau(a)x\text{ for all }a\in M_0\}.
\]
Here $a$ acts on the period factor and $\tau(a)$ on the
coefficient factor. Frobenius acts bijectively on $D_M$.
Indeed, in an $M_0$-basis of $D_M$ and a $\Q_p$-basis of $X_E$,
let $U$ be the invertible matrix of the comparison isomorphism.
The matrix of the semilinear Frobenius is $U^{-1}\varphi(U)$.
It has entries in $M_0$ and is invertible over $B_{\rm st}$,
hence over $M_0$. This proves bijectivity since Witt Frobenius
on $M_0$ is an automorphism. As Frobenius commutes with $E$,
it sends $e_\tau D_M$ onto $e_{\tau\circ\sigma^{-1}}D_M$,
where $\sigma$ denotes Witt Frobenius on $M_0$. These embeddings
form a single orbit, so each component has dimension $\dim_E X_E$.

For each $\tau$ the local construction supplies an injective
linear map from the space of the pair onto this entire
eigenspace after extension of coefficients to
$\overline{\Q}_p$. Under this map the operators are
\[
       r(g)=g\,\varphi^{-f\deg g},\qquad N=1\otimes N_{\rm st}.
\]
On inertia $r$ kills $I\cap G_M$. The derivation $N_{\rm st}$
is locally nilpotent on the polynomial algebra, so its induced
operator on the finite-dimensional $D_M$ is nilpotent.
On $M_0$ the two factors of $r(g)$ induce opposite powers of
residue Frobenius, so the product preserves $e_\tau D_M$.
The two actions commute, and $N\varphi=p\varphi N$ gives
$r(g)Nr(g)^{-1}=q^{\deg g}N$. A power of $\varphi$ carries
any component to any other, intertwines $r$ and rescales $N$
by a nonzero scalar. The preceding argument with generalized
eigenspaces absorbs this scalar. A change of the embedding of
$\bar k$ transports the period action by Galois conjugation,
by equivariance in $B_{\rm dR}$ and Appendix~\ref{formal}.

The choice of $M$ also leaves the pair unchanged. For a larger
finite Galois extension $M'/k$, take $E$ large enough to split
$M'_0$ and extend $\tau$ to $\tau':M'_0\hookrightarrow E$.
The map $x\mapsto e_{\tau'}(1\otimes x)$ identifies $e_\tau D_M$
with $e_{\tau'}D_{M'}$ by the scalar extension formula. On the
added scalars $g\varphi^{-f\deg g}$ acts trivially and $N_{\rm st}$
vanishes. The map therefore intertwines both operators. Passing
to a common compositum compares any two choices of $M$. This
identifies the pair, up to isomorphism, with the classical
potentially semistable pair.

This identification in \cite{WM} applies to each representation
separately. In Section~\ref{atell} we need to compare maps
and exact sequences. For this purpose we now work with the
classical period functor over a common field of semistability
and project to one fixed component.

\subhead{Maps and exact sequences on one component}%
\phantomsection\label{periodmaps}%
Consider a finite diagram of de Rham representations with
finite coefficient models. Choose one finite extension
$E/\Q_p$ containing the coefficient fields and the entries of
the matrices of all the maps. The $p$-adic monodromy theorem
\cite[Thm.~5.19, p.~56]{Ber}, applied to the underlying
$\Q_p$-representations, gives a finite extension for each
object over which it becomes semistable. By the scalar extension
formula above, all the objects are semistable over the Galois
closure $M/k$ of the compositum of these fields.
Enlarge $E$ to contain all images of $M_0$. Put
$A=M_0\otimes_{\Q_p}E$ and fix the idempotent $e_\tau$ of
one embedding $\tau:M_0\hookrightarrow E$.

For an $E$-linear $G_k$-map $u:X\to Y$ the map
$(u\otimes 1)^{G_M}:D_M(X)\to D_M(Y)$ is $A$-linear and
commutes with descent, $\varphi$ and $N$. Hence on $e_\tau$
it intertwines $g\varphi^{-f\deg g}$ and the monodromy
operators. For a short exact sequence the functor $D_M$ is
left exact by flatness over $\Q_p$ and left exactness of
invariants. For each of its three terms $X$ we have
$\dim_{M_0}D_M(X)=\dim_{\Q_p}X$. The dimension formula
forces surjectivity at the last term. Projection by $e_\tau$
is exact since it takes a direct summand. This proves exactness
for the classical pairs and dispenses with any choice of
compatible identifications for individual representations.

For tensor products with coefficients the comparison map is
\[
 D_M(X)\otimes_A D_M(Y)
       \longrightarrow D_M(X\otimes_E Y).
\]
Multiplication of periods gives the map. The target representation
is semistable by the tensor and quotient assertions of
\cite[Thm.~5.2.1(2)--(3) and p.~145]{BC}, applied over $\Q_p$.
After the faithfully flat extension $M_0\to B_{\rm st}$, the
comparison isomorphisms identify this map with the canonical
tensor isomorphism over $B_{\rm st}\otimes_{\Q_p}E$.
It is therefore an isomorphism. Projection by $e_\tau$
turns the tensor over $A$ into a tensor over $E$. The product
rule for $N_{\rm st}$ gives the sum of the two monodromy
operators. Composition with $\Tr_{E/\Q_p}$ identifies the
underlying rational representation of $\operatorname{Hom}_E(X,E)$
with $\operatorname{Hom}_{\Q_p}(X,\Q_p)$ by nondegeneracy of
the trace pairing. Thus the $E$-linear dual is semistable over
$M$ as well. The tensor comparison applied to evaluation and
coevaluation gives the dual pair. These constructions commute
with finite extension of coefficients by the invariant
calculation above.

\Needspace{4\baselineskip}
\begin{lemma}[Purity at every finite place]\label{purity}
For the realization $V$ of Section~\ref{automorphy} and each
finite place $v$, the pair $\WD_v(V^{\ssm})$ is Frobenius
semisimple and pure of geometric weight $a=r-1$. The same
conclusion holds for $\WD_v(V_i)$ for every $i$.
\end{lemma}
\begin{proof}
Apply the weight--monodromy theorem \cite{WM} with prime $\ell$
and field $L$. Fix the algebraic closures, period rings and
local data before taking $X=V^{\ssm}$ or $V_i$. The preceding
identifications and those of Appendix~\ref{formal} apply to
these choices. By Section~\ref{automorphy}, $X$ is continuous,
unramified outside a finite set and de Rham at every place
above $\ell$. These properties hold for finite direct sums of
the simple constituents. Moreover, each subrepresentation of
$X$ has a stable complement.

At each good place $v\nmid\ell$ the inverse of the chosen
degree-one lift acts as geometric Frobenius. Its eigenvalues
on $X$ have absolute value $q_v^{a/2}$ under $\iota$. Only
finitely many places lie above $\ell$ or fail \eqref{good}.
Thus the weight hypothesis holds with $m=a$, including when
$a=-1$ since the theorem allows any integral $m$. The resulting
arithmetic weight is $-a$.

We make the sign in the passage to geometric weights explicit.
The filtration $M_\bullet$ of \cite{WM} is increasing, exhaustive,
separated and Weil stable. Since $N M_d\subseteq M_{d-2}$, one has
$N^jM_j\subseteq M_{-j}$ and $N^jM_{j-1}\subseteq M_{-j-1}$
for $j\ge0$. The filtration satisfies
\[
 \{x\in M_j:N^jx\in M_{-j-1}\}=M_{j-1},
 \qquad M_{-j}=N^j M_j+M_{-j-1}.
\]
These equalities give injectivity and surjectivity, respectively,
of $N^j:\operatorname{gr}_j^M\to\operatorname{gr}_{-j}^M$.
Hence $M_\bullet$ is the centered monodromy filtration.

For $g$ of positive arithmetic degree $d$, an eigenvector of
$r(g)$ of eigenvalue $\alpha$ in grade $j$ has a representative
$x\in M_j\setminus M_{j-1}$ with $r(g)x-\alpha x\in M_{j-1}$.
The weight assertion gives algebraicity of $\alpha$ and
$|\gamma(\alpha)|=q_v^{d(-a-j)/2}$ for every embedding
$\gamma:\Q(\alpha)\hookrightarrow\C$. Taking $d=1$ and
$\gamma=\iota|_{\Q(\alpha)}$, then inverting $g$, gives absolute
value $q_v^{(a+j)/2}$ for geometric Frobenius. Finally the
semisimplicity of the global representation $X$ implies, by
the separate semisimplicity assertion of \cite{WM}, that each
Weil operator is diagonalizable over $\overline{\Q}_\ell$.
No splitting of an extension in the original $V$ is required.
\end{proof}

\subhead{Recovery of monodromy}
After applying $\iota$, twist the Weil action by $|\cdot|^{a/2}$.
The resulting pure pair of weight zero with semisimple Frobenius
is a direct sum of strings of the form
\[
 U|\cdot|^{-j/2},\ U|\cdot|^{1-j/2},\ \ldots,\ U|\cdot|^{j/2},
 \qquad j\ge0,
\]
with $U$ irreducible unitary and $N$ sending each term to the next.
We give the decomposition argument. By the finite-inertia
argument of Section~\ref{artin}, the Weil representation splits
as a direct sum of irreducibles. An irreducible representation
cannot be isomorphic to a nonzero integral norm twist of itself,
as one sees by comparing determinants. Label one orbit under
these twists by $U_0|\cdot|^i$, $i\in\Z$. The relation for $N$
and Schur's lemma identify $N$ with a sequence of maps from
the multiplicity space at $i$ to that at $i+1$. This finite
chain splits into intervals, as follows.
Choose a nonzero vector $x$ in the leftmost nonzero space.
Let $N^jx$ be its last nonzero iterate and choose a functional
there with value one on $N^jx$. Pull the functional back along
the chain to obtain functionals $\lambda_i$ with
$\lambda_i(N^ix)=1$ for $0\le i\le j$. At the $i$th vertex,
measured from the starting space, send $y$ to
$\lambda_i(y)N^ix$, and take the zero map elsewhere. The maps
commute with the arrows within the interval by construction.
There is no incoming arrow from a nonzero space at the start,
and $N^{j+1}x=0$ at the end. They therefore give a retraction
onto the interval. Splitting off its image and inducting on
dimension proves the decomposition.

On an interval of length $j+1$ put the successive terms in
grades $j,j-2,\ldots,-j$. To see that these grades recover
the given filtration, put
\[
 C_h=\sum_{i\ge\max(0,-h)}
       \left(\operatorname{im} N^i\cap\ker N^{h+i+1}\right).
\]
On the interval the term at position $s$, starting at $0$,
belongs to the summand indexed by $i$ precisely when $i\le s$
and $j-s\le h+i$. Such an $i$ exists exactly when $j-2s\le h$.
Thus $C_h$ is the sum of terms of grades at most $h$.

For any centered monodromy filtration $M_\bullet$ one has
$\ker N^{d+1}\subseteq M_d$ for $d\ge0$. Indeed, if
$x\in M_b\setminus M_{b-1}$ with $b>d$, injectivity on
grade $b$ gives $N^b x\ne0$. For each index $i$ in the sum,
$N^ix\in\ker N^{h+i+1}$ implies $N^{h+2i+1}x=0$. Thus
$x\in M_{h+2i}$ and $N^ix\in M_h$, giving $C_h\subseteq M_h$.
Both $\dim C_h+\dim C_{-h-1}$ and $\dim M_h+\dim M_{-h-1}$
equal the total dimension, by symmetry of the interval grades
and the graded isomorphisms for $N$, respectively. Consequently
$C_h=M_h$. Purity now centers the exponents as displayed.
The center $U$ is unitary. Indeed, some power of Frobenius
acts by a scalar of modulus one. An unramified unitary twist
makes that power trivial, and averaging a Hermitian form over
the resulting finite image proves the assertion.

The last term $U|\cdot|^{j/2}$ belongs to $\ker N$. Its Frobenius
modulus $q^{-j/2}$ determines $j$, hence $U$ and the entire
interval. Alternatively, given just the full underlying normalized
Weil module, let $c(U,j)$ be the multiplicity of
$U|\cdot|^{j/2}$ for $j\ge0$. Each string with the same center
and top grade $j+2h$, $h\ge0$, contributes once. Thus
$c(U,j)-c(U,j+2)$ counts strings of length $j+1$. We will use
both recovery procedures.

\subsection{Euler factors away from the coefficient prime}\label{trueplaces}

We require a functional equation in which the Euler factor at
\emph{every} finite place $v\nmid\ell$ is computed on the full
space of inertia invariants. This includes the ramified places.
We use the Hasse--Weil assertion of \cite{GLN} in the formulation
of Sutherland \cite{SuthBridge}. We give the hypotheses and the
part of the conclusion that we need, paying particular attention
to the choice of Frobenius and to the factors above $\ell$.
Section~\ref{spectralroute} gives a proof of the constituent
comparison without this theorem.

\firststep{The hypotheses of the functional equation}
Let $\rho_Y:G_L\to\GL_R(\overline{\Q}_\ell)$ be a continuous
representation on a space $Y$ of dimension $R$. Suppose that
there exist a finite set $S_0$ of finite places, a number
field $E$, an embedding $j:E\hookrightarrow\overline{\Q}_\ell$,
an integer $w\ge0$ and polynomials $P_v\in E[Z]$ with the
following properties. For each $v\notin S_0$, the representation
is unramified and
\[
    \det(Z-\rho_Y(\Fr_v))=jP_v(Z).
\]
All coefficients of $P_v$ are integral over $\Z$. Under every
embedding $E\hookrightarrow\C$, all roots of $P_v$ have absolute
value $q_v^{w/2}$. These conditions concern only $v\notin S_0$.

The algebraic closure of the coefficient field carries the
unique extension of the $\ell$-adic absolute value. Thus we may
identify any two such closures isometrically over $\Q_\ell$.
Continuity is with respect to the Krull topology on $G_L$ and
the induced topology on the group of invertible matrices. In a
fixed basis, continuity of the matrix and its inverse suffices.
The field embeddings $j$ and $\iota$ need satisfy no continuity
condition.

The theorem requires the Frobenius identity at \emph{every}
prolongation of $v\notin S_0$ and for every Frobenius lift there.
To see why this follows from the usual local condition, fix a
prime $\mathcal P$ above $v$ in the integral closure of $\OO_L$
in $\bar L$. By transitivity of integrality this is also the
integral closure of $\Z$ in $\bar L$. The inertia condition on
$\tau\in G_L$ is that $\tau x-x\in\mathcal P$ for every $x$ in
that ring. The absolute norm of $\mathcal P\cap\OO_L$ is $q_v$.
The restrictions of $\mathcal P$ to finite Galois extensions
determine it. Its stabilizer and inertia are the inverse
limits of the finite decomposition and inertia groups.
To relate these groups to the chosen local restriction, embed
$\bar L$ in $\overline{L_v}$ so as to induce $\mathcal P$.
For each finite Galois $D/L$ in $\bar L$, its completion at the
induced prime is the compositum $D L_v$ in $\overline{L_v}$.
The decomposition group identifies with $\Gal(D L_v/L_v)$,
and its inertia subgroup is the kernel on the residue field.
The maps from $G_{L_v}$ and $I_{L_v}$ to these respective
groups are surjective. For inertia this follows by correcting
a lift with trivial action on the finite residue field by an
element of $G_{D L_v}$ having the same action on the algebraic
residue field. Compactness gives surjectivity onto the inverse
limits. Thus the inertia invariants are exactly those computed
using the restriction to $G_{L_v}$.

The residue field at $\mathcal P$ is algebraic over $k_v$ and
algebraically closed, since a monic polynomial lifts to a monic
polynomial whose roots are integral. The congruences
$\sigma x\equiv x^{q_v}\pmod{\mathcal P}$ for all integral $x$
imply $\sigma\mathcal P\subseteq\mathcal P$, hence equality by
maximality, and specify arithmetic Frobenius on this residue
field. Such lifts exist by the description of the decomposition
group. They form a coset $\sigma I_{\mathcal P}$. At a conjugate
prime $\tau\mathcal P$ the coset is
$\tau(\sigma I_{\mathcal P})\tau^{-1}$. Finite-level transitivity
and compactness show that all prolongations arise this way.

Every lift normalizes inertia, hence preserves the full fixed
space $Y^{I_{\mathcal P}}$. The inverses of all lifts at a
given prolongation act identically on this space, and changing
the prolongation conjugates the restricted action. This proves
the required independence and also applies at ramified places
when taking the characteristic polynomial on inertia invariants.

\subhead{From characteristic polynomials to Euler factors}
Under these hypotheses the result of \cite{GLN,SuthBridge} gives an entire
function $\Xi$ and a product formula on $\Re s>1$. We shall
use the Euler product sufficiently far to the right, where
all denominators are nonzero. There the formula reads
\[
 \Xi(s)=[s(s-1)]^m C^{s/2}
     \prod_j\Gamma_\R(s+k_j/2)
     \prod_{\beta}(1-\beta\ell^{-s})^{-1}
     \prod_{v\nmid\ell\infty}
     \det(1-q_v^{-s-w/2}\Fr_v\mid Y^{I_v})^{-1}.
\]
Here $\iota$ transports the coefficients to $\C$, $C$ is a
positive integer, $m$ is a nonnegative integer and
$\Gamma_\R(s)=\pi^{-s/2}\Gamma(s/2)$. The product over $j$
has $R[L:\Q]$ factors, with $0\le k_j\le w+2$ and
$k_j\equiv w\pmod 2$. The multiset of $\beta$ has at most
$R[L:\Q]$ elements, each of absolute value at most one.

Indeed, the theorem assigns to every finite $v$, even in $S_0$,
the monic characteristic polynomial $Q_v$ of the restriction
of geometric Frobenius to $Y^{I_v}$. If $d_v=\dim Y^{I_v}$,
then
\[
   T^{d_v}(\iota Q_v)(T^{-1})
    =\iota\det(1-T\Fr_v\mid Y^{I_v})
    =\prod_{\alpha\in\operatorname{Roots}(\iota Q_v)}(1-\alpha T).
\]
The roots are counted with multiplicity. This follows by
triangularization and includes the empty product for $d_v=0$.
For $v\nmid\ell$ put $T=q_v^{-s-w/2}$. In the geometric
applications below we have $Y^{I_v}=(\ker N)^I$ with
the same Frobenius action by Section~\ref{monotest}. The
indexing condition $\ell\notin v$
on the prime ideals of $\OO_L$ excludes \emph{every}
$v\mid\ell$ from this substitution. The multiset of $\beta$
is a single list for the rational prime $\ell$. The theorem
does not assign its entries to the individual places above $\ell$.

The functional equation is
\[
 \Xi(s)=\epsilon\overline{\Xi(1-\bar s)},\qquad |\epsilon|=1.
\]
We shall use this symmetry and the bound on $|\beta|$.
The location of the zeros and the value of $m$ play no role.

\Needspace{4\baselineskip}
\begin{lemma}[Comparison of divisors]\label{ratio}
Let $S$ be a finite set of distinct rational primes and set
\[
              D(s)=\prod_{p\in S} R_p(p^{-s}),
       \qquad R_p\in\C(T),\quad R_p(0)=1 .
\]
Suppose all zeros and poles of the functions $R_p(p^{-s})$
lie in $\Re s<1/2$, and $\ord_s D=0$ there except possibly on
finitely many horizontal lines. Then $R_p=1$ for all $p\in S$.
\end{lemma}
\begin{proof}
Any nonconstant reduced $R_p$ has a zero or pole in $\C^\times$,
since it is regular and nonzero at zero. This yields a vertical
progression in the left half-plane with step $2\pi/\log p$ in
imaginary parts. A progression from a distinct rational prime
meets it at most once, since two intersections would give an
equality between positive powers of distinct primes. Distinct
zeros or poles of the same $R_p$ give disjoint progressions.
Each exceptional horizontal line meets the chosen progression
at most once. After deleting these finitely many points and the
intersections with progressions from other primes, there remain
infinitely many points at which $\ord_sD\ne0$, a contradiction.
Thus each $R_p$ is constant, with value $R_p(0)=1$.
\end{proof}

\Needspace{10\baselineskip}
\begin{proposition}\label{away}
Fix $\lambda\mid\ell$, $\iota$ and a simple class $V_i$ as in
Theorem~\ref{auto}. For every finite $v\nmid\ell$ there is an
isomorphism $\iota\WD_v(V_i)\simeq\rec_v(\Sigma_{i,v})$ of
Weil--Deligne pairs, including monodromy.
\end{proposition}
\begin{proof}
\openingstep{Application to a constituent}
Let $B$ be any nonzero complex Artin representation of $G_L$.
For the next formula transport the matrices of $B$ by
$\iota^{-1}$ and take the tensor product over
$\overline{\Q}_\ell$. Put
\[
    Y=V_i(-e)\otimes B,\qquad R=b_i\dim B,\qquad
    w=d+e=a+2e .
\]
Here $d$ and $e$ are the dimensions of $X_t$ and $J$. In particular
$w\ge0$, even if $a=-1$. The matrices of $V_i$ and $B$ lie in a
common finite extension of $\Q_\ell$, and continuity holds entry by
entry, including for the inverses. The Artin factor is de Rham
by finite descent, so $Y$ is de Rham above $\ell$ by tensor
compatibility. This verifies the additional local hypothesis
used in Section~\ref{monotest}. Take $S_0$ to be the union of
the places above $\ell$, the places failing \eqref{good} and
the ramification set of $B$. This set suffices because $V_i$
is unramified at every good place away from $\ell$ and a Tate
twist is unramified there as well. For $v\notin S_0$ put
\[
    P_v(Z)= Z^R\,\iota\det(1-Z^{-1}\Fr_v\mid Y),
\]
and take, for example, $P_v=1$ on $S_0$. Use the field of
Proposition~\ref{tracefield} enlarged by the roots of unity of
order dividing the exponent of the finite image of $B$.
The roots of $P_v$ are products of the eigenvalues for
$V_i(-e)$ with these roots of unity, with multiplicities.
The coefficients belong to this one field $E$. Indeed, for
each eigenvalue $\zeta$ of $B(\Fr_v)$ the product over
eigenvalues $\alpha$ of $V_i(-e)(\Fr_v)$ of the factors
$Z-\zeta\alpha$ is symmetric in the $\alpha$'s. To check purity,
extend any embedding of $E$ into $\C$ to a splitting field of
this polynomial. By Proposition~\ref{tracefield} all conjugates
of $\alpha$ have modulus $q_v^{w/2}$ and are algebraic integers.
Every conjugate of $\zeta$ is a root of unity. This proves both
the integrality of each coefficient and the modulus assertion
for every root. With $j=\iota^{-1}|_E$ every inverse of an
arithmetic Frobenius lift has characteristic polynomial $jP_v$.
The field $E$ and the exceptional set $S_0$ may vary with $B$.
We apply the functional equation separately to each such twist.

\subhead{Normalization and convergence}
At every $v\nmid\ell$, the Tate twist is unramified. It leaves
the invariant space unchanged up to tensoring by a line and
multiplies geometric Frobenius by $q_v^e$. Since $N_B=0$,
the kernel on the tensor before taking inertia invariants is
$\ker N_{V_i}\otimes B_v$, with the Tate twist understood.
Consequently the scalar in the determinant is
$q_v^e q_v^{-s-w/2}=q_v^{-s-a/2}$, also at ramified places.
We take invariants of the tensor product itself. In general
$(\ker N_{V_i}\otimes B_v)^{I_v}$ can be larger than
$(\ker N_{V_i})^{I_v}\otimes B_v^{I_v}$.

For $\sigma=\Re s>1$ the good normalized roots have modulus
one and
\[
   \sum_{v\notin S_0} R q_v^{-\sigma}
       \le R[L:\Q]\sum_{p\ {\rm prime}} p^{-\sigma}<\infty .
\]
The series of logarithms obtained by expanding $-\log(1-z)$
therefore converges absolutely and locally uniformly. For $\Re s$ sufficiently large, all the remaining
denominators, of which there are only finitely many, are nonzero.
Thus every inverse in the product formula is an ordinary
reciprocal. The product in \cite{SuthBridge} is the limit of
the partial products over finite subsets ordered by inclusion.
The convergence just proved identifies this limit with the
nonzero Euler product on that half-plane.

\subhead{The two partial functional equations}
Put $G_v=\iota\WD_v(V_i)|\cdot|^{a/2}$ and
$A_v=\rec_v(\pi_{i,v})$. Choose a finite set $T$ of places of
$L$ containing $S_0$, infinity, and all remaining ramification of
the automorphic data and a fixed global additive character.
Outside $T$, Theorems~\ref{auto} and~\ref{finiteart} identify
the normalized Euler product with the Rankin--Selberg product of
$\pi_i$ with the list of unitary cuspidal representations $\Pi(B)$. Denote this common
partial product by $R(s)$ and write
$H^*(s)=\overline{H(1-\bar s)}$ for any meromorphic $H$.
The partial product of the contragredients at $1-s$ agrees
with $R^*(s)$ first in a left half-plane, since all normalized
roots off $T$ have modulus one. This equality continues
meromorphically by \cite[Thm.~2.3(1), p.~18]{CPS}, applied
to each pair in the list. Absolute convergence on the right
shows that $R$ is a nonzero meromorphic function. Hence
division by $R$ or $R^*$ below is legitimate in the field of
meromorphic functions, even if the two have a common zero.

Define the finite products
\[
 \begin{aligned}
 D_G(s)&=\prod_{\beta}(1-\beta\ell^{-s})^{-1}
      \prod_{\substack{v\in T,\ v\ {\rm finite}\\v\nmid\ell}}
                   L(s,G_v\otimes B_v),\\
 D_A(s)&=\prod_{v\in T,\ v\ {\rm finite}}L(s,A_v\otimes B_v).
 \end{aligned}
\]
Here $B_v$ denotes the local Weil representation of $B$,
with zero monodromy. Theorem~\ref{finiteart} identifies it
with the parameter of the full auxiliary list at $v$.

We now bound the real parts of the poles of these two products.
For $v\nmid\ell$, Lemma~\ref{purity} and the decomposition of
Section~\ref{monotest} show that the last term of each normalized
Galois string of length $j+1$ has Frobenius eigenvalues of
absolute value $q_v^{-j/2}\le1$.
Tensoring by $B_v$ preserves the bound, since its Frobenius
eigenvalues are roots of unity and its monodromy is zero.
On the automorphic side the local component of a unitary
cuspidal representation is generic. Its real Langlands exponents $b$ satisfy
$|b|<1/2$ by \cite[Prop.~3.3, p.~17]{MS} in rank at least
two, and $b=0$ in rank one. Under the normalized classification
a tempered block has bounded Weil center, so its strings after
the real twist end in $U|\cdot|^{b+j/2}$, $U$ unitary.
In the dual the corresponding ends have exponent $-b+j/2$.
Thus for the pair with $B_v$ and for its dual every factor
$1-\alpha q_v^{-s}$ has $|\alpha|<q_v^{1/2}$.
This applies at $v\mid\ell$ as well. A pole of
$(1-\alpha q_v^{-s})^{-1}$ has real part
$\log|\alpha|/\log q_v$. Thus all poles of $D_A,D_G$ lie
strictly to the left of the line $\Re s=1/2$. For the product
over $\beta$ this follows from $|\beta|\le1$, with $\beta=0$
contributing the constant one.

Write $\Xi(s)=H_G(s)D_G(s)R(s)$, where $H_G$ contains the
polynomial, exponential and gamma factors. The equality first
holds on the right and continues meromorphically. The reflection
equation gives
\[
           \frac{R}{R^*}=\epsilon\frac{H_G^*}{H_G}
                                      \frac{D_G^*}{D_G}.
\]
The polynomial in $H_G$ has zeros only at $0$ and $1$,
the exponential has no divisor, and a gamma shift $k_j/2$
can contribute poles only at $-k_j/2-2n$, $n\ge0$.
All these points and their reflections are real. On
$\Re s<1/2$ the function $D_G^*$ has neither zeros nor poles.
Off the real axis in this half-plane the order of $R/R^*$
is therefore $-\ord_s D_G$.

On the same region use the partial Rankin--Selberg equation
\cite[Thm.~2.3(1),(3), p.~18]{CPS} for each cuspidal pair, as in
Lemma~\ref{gammapair}. The finite factors of $R/R^*$ are
\[
    \gamma(s,A_v\otimes B_v,\psi_v)
      =\epsilon_v(s)
       \frac{L(1-s,(A_v\otimes B_v)^\vee)}
            {L(s,A_v\otimes B_v)}.
\]
For a list this formula is the product over its entries.
It follows from the comparison for pairs in Section~\ref{artin}
and Theorem~\ref{finiteart}. This step uses only the local
Langlands parameters on the automorphic side. The dual bound
makes the numerator holomorphic and nonzero in this half-plane.
Each epsilon factor is a nonzero exponential. The archimedean
factors are quotients of shifted gamma functions times nonvanishing
exponentials \cite[\S3, pp.~13--15]{MS}, so their divisors lie
on finitely many horizontal lines.
Excluding these heights as well, we obtain
\[
       -\ord_s D_G=\ord_s(R/R^*)=-\ord_s D_A
                         \qquad(\Re s<1/2).
\]
The equality follows from the two functional equations before
any identification of the ramified $L$-factors. The conductors
contribute only nonvanishing exponentials.

\subhead{Separating the places and the inertia types}
Group $D_G/D_A$ by rational primes. At $v\mid p$, the variable
$q_v^{-s}$ equals $(p^{-s})^{[k_v:\F_p]}$. The quotient for each
$p$ is thus rational in $p^{-s}$ with value one at zero.
Its zeros and poles lie in $\Re s<1/2$ by the bounds on the two
finite products. The equality of orders just proved verifies
the remaining hypothesis of Lemma~\ref{ratio}. Hence the
products agree for each rational prime separately. At $\ell$
this proves only the identity
\[
 \prod_{\beta}(1-\beta\ell^{-s})^{-1}
    =\prod_{u\mid\ell} L(s,A_u\otimes B_u).
\]
The multiset on the left may change with $B$. We make no
inference from this identity about an individual Galois
factor above $\ell$.

Fix $v\mid p$ with $p\ne\ell$. Enlarge $T$ at the outset to
contain every place above $p$. At each other $u\mid p$ the Weil
parts of $G_u\otimes B_u$ and $A_u\otimes B_u$ have a common
open inertia kernel. Prescribe a finite character nontrivial on
that subgroup, using the unit filtration as in
Lemma~\ref{gammapair}. Prescribe the trivial character at $v$.
If $v$ is the only place over $p$, take $\chi=1$. Otherwise
\cite[Thm.~2.2, p.~7]{Wang} realizes these prescriptions,
allowing twice their common exponent. Repeat the comparison
with $B\otimes\chi$ and the enlarged exceptional set. Since
$p\ne\ell$, the resulting equality at $p$ involves the Euler
factors on inertia invariants. At each other $u\mid p$ an inertia
element now acts by a nonidentity scalar on the entire Weil
module, so both invariant spaces vanish and the factors are one.
Extra ramification away from $p$ is immaterial to the grouped
equality at $p$. Substitution $Z\mapsto Z^{[k_v:\F_p]}$ is
injective on rational functions. We conclude that
\[
              L(s,G_v\otimes B_v)=L(s,A_v\otimes B_v).
\]
Let $C$ be any finite-image local test. By the restriction
argument of Theorem~\ref{finiteart} there are global Artin
representations $B^+,B^-$ with
$C\oplus B_v^-\simeq B_v^+$. Indeed the virtual identity
gives this actual isomorphism by semisimplicity over a common
finite quotient. The factor for the zero test is one.
Taking the quotient of the identities for $B^+$ and $B^-$
in $\C(q_v^{-s})^\times$ proves the identity for $C$.

\subhead{The kernel and its monodromy strings}
Let $D$ denote the Weil module on $\ker N$ for either $G_v$
or $A_v$. Each is semisimple by Lemma~\ref{purity} or the
definition of $\rec_v$, followed by the finite-inertia argument.
Write an irreducible Weil type $U=U_0\otimes\nu$ with $U_0$
finite and $\nu$ unramified. The Euler polynomial for the test
$U_0^\vee$ is the characteristic determinant on
\[
       (D\otimes U_0^\vee)^I=\operatorname{Hom}_I(U_0,D).
\]
Here $k=L_v$ and $\Phi$ acts by
$f\mapsto\Phi_D f\Phi_{U_0}^{-1}$. This operator is
diagonalizable on the full Hom space, since both Frobenius
operators are diagonalizable. The inertia-equivariant maps
form a stable subspace because $\Phi$ normalizes $I$.
The $\nu(\Phi)$-eigencondition is precisely
$\Phi_D f=\nu(\Phi)f\Phi_{U_0}$, so the eigenspace consists
of the $W_k$-maps from $U$ to $D$. Thus the pole order at
$q_v^{-s}=\nu(\Phi)^{-1}$, counted positively, is
$\dim\operatorname{Hom}_{W_k}(U,D)$. As $U$ varies these are
all the simple multiplicities in $D$. This identifies the
two kernel modules, with their Weil actions.

Consider an automorphic string of length $j+1$ with real
Langlands exponent $b$. Its last term has Frobenius modulus
$q_v^{-b-j/2}$. Since the kernel modules agree, this modulus
equals $q_v^{-h/2}$ for a Galois string of length $h+1$.
Thus $2b=h-j$ is an integer, and the strict bound $|b|<1/2$
forces $b=0$ and $h=j$. For a simple endpoint $W$ the
terms are $W|\cdot|^{-k}$ for $0\le k\le h$, and $N$ sends
term $k$ to term $k-1$ by the identity for $k>0$.
This recovers every string with its multiplicity, even if $W$
occurs more than once. Taking the direct sum gives
$G_v\simeq A_v$. By Lemma~\ref{purity} the Frobenius action on
$G_v$ is already semisimple, so this is an isomorphism of the
original normalized pairs. Twist by $|\cdot|^{-a/2}$ and use
$\Sigma_i=\pi_i|\det|^{-a/2}$ and \cite[property~3, p.~2]{HT}.
\end{proof}

\subsection{Comparison at the coefficient prime}\label{atell}

At $v\mid\ell$ we compare the projected realization with the
corresponding realization at another coefficient prime. On each
of the two affine opens the projector is a linear combination
of geometric automorphisms. We incorporate each automorphism
into a descent datum and apply Ochiai's comparison of
alternating traces to the resulting twist.

Fix a finite extension $k/\Q_p$ of residue degree $f$. For
$g\in W_k$ write $h=-\deg(g)$ for its geometric degree. We first
compare the completed period space in Ochiai's theorem with the
single component used in Section~\ref{monotest}.

\firststep{The period space in Ochiai's theorem}
For a potentially semistable $\Q_p$-representation $H$ of $G_k$,
choose a finite Galois extension $M/k$ over which $H$ is
semistable and put
\[
 P_0=W(\overline{\F}_p)[1/p],\qquad
 D_M(H)=(B_{\rm st}\otimes_{\Q_p}H)^{G_M}.
\]
Here $P_0$ is the completion of the maximal unramified extension
of $\Q_p$. We claim that the module in \cite[p.~10]{Och} is
\[
  \varinjlim_{J\ {\rm open\ in}\ I_k}
             (B_{\rm st}\otimes_{\Q_p}H)^J
       \simeq P_0\otimes_{M_0}D_M(H).
\]
Indeed the open $J\subseteq I_M$ are cofinal. The group $I_M$
identifies with the absolute Galois group of the completion of
$M^{\rm ur}$, with the same completed algebraic closure
\cite[Ex.~1.4.4(3), p.~10]{BC}. Each such $J$ corresponds to
a finite extension of this complete field, still with residue
field $\overline{\F}_p$. The invariant-field assertion of
\cite[Thm.~9.2.10, p.~143]{BC} gives $B_{\rm st}^J=P_0$.
Taking $J$-invariants of the semistable comparison isomorphism
gives the claim, since $J$ fixes $D_M(H)$ pointwise. These
identifications are induced by the same multiplication map,
so they commute with passage to smaller subgroups, Frobenius
and the descent action.

Let $\sigma$ be Witt Frobenius on $P_0$. The absolute geometric
degree of $g$ is $u=fh$. On the algebraic residue field the
geometric Frobenius of the prime field is $x\mapsto x^{1/p}$.
Hence $g$ acts on $P_0$ by $\sigma^{-u}$. The operator in
\cite[p.~10]{Och} is $\varphi^u g$, as in the displayed
definition there. With our geometric convention the preceding
semilinearity formula on that page must use the inverse power.
The two actions commute, and on the above scalar extension their
product is $1\otimes(g\varphi^{fh})$. We thus obtain exactly
the operator of Section~\ref{monotest}. Its trace is the scalar
extension of the $M_0$-linear trace. Passing to one component
amounts to applying the chosen embedding of $M_0$ to the latter
trace. This avoids any choice of an embedding of the completed
field $P_0$ into $\overline{\Q}_p$.
For example, on $\Q_p(1)$ the generator $t^{-1}\otimes e$ has
Frobenius eigenvalue $p^{-1}$ and is fixed by the descent action,
giving $q^{-h}$ as required.

\Needspace{4\baselineskip}
\begin{lemma}\label{equiv}
Let $k/\Q_p$ be finite and let $Z/k$ be a smooth affine
variety of pure dimension. Suppose that a finite group $B$ acts
by $\bar k$-automorphisms on $Z_{\bar k}$ and that $G_k$
acts continuously on $B$ by group automorphisms so that
$\gamma(bx)=\gamma(b)\gamma(x)$ for $\gamma\in G_k$, $b\in B$
and $x\in Z(\bar k)$.
Write $R(b)=(b^{-1})^*$ on compactly supported cohomology.
For $g\in W_k$ of positive geometric degree and $b\in B$ one has
\[
 \sum_j(-1)^j\tr\bigl(R(b)\rho_{\ell',j}(g)\bigr)
    =\sum_j(-1)^j\tr\bigl(R(b)r_{p,j}(g)\bigr)
          \quad\text{in }\Z,\qquad \ell'\ne p.
\]
Here $\rho_{\ell',j}$ acts on $H_c^j(Z_{\bar k},\Q_{\ell'})$,
and $r_{p,j}$ is the Weil action on the semistable periods of
$H_c^j(Z_{\bar k},\Q_p)$, taken over a common field of
semistability and definition of the automorphisms.
\end{lemma}
\Needspace{4.5\baselineskip}\begin{proof}
\nestedsteps\openingstep{Construction of the twist}
Put $h=-\deg(g)>0$. We realize the prescribed operator as the
action of $g$ on a twist of $Z$. Let $\alpha:G_k\to
\operatorname{Aut}(B)$ be the action, set
$m=|B\rtimes\operatorname{im}\alpha|$ and let
$\delta:G_k\to\widehat{\Z}$ be the unramified homomorphism
sending geometric Frobenius to $1$. In the finite image of
$(\alpha,\delta\bmod hm)$, the element $\bar g$ induced by $g$
has order divisible by $m$. Indeed, its second coordinate is
the class of $h$ in $\Z/hm\Z$, of order $m$.
Let $G_{k'}$ be the inverse image of $\langle\bar g\rangle$.
The element $(b,\alpha(g))$ has order dividing $m$.
Consequently $\bar g\mapsto(b,\alpha(g))$ defines a homomorphism
on this cyclic subgroup whose projection to $\operatorname{im}\alpha$
is the original one. Its first coordinate gives a continuous
cocycle $z$ on $G_{k'}$ with
\[
    z(g)=b,\qquad z(\gamma\eta)=z(\gamma)\alpha(\gamma)(z(\eta)).
\]
The new descent maps on points are $z(\gamma)\gamma$. The cocycle
identity proves their composition law. All automorphisms and the
cocycle are defined over a common finite Galois extension. Descent
of the affine coordinate algebra therefore gives a smooth affine
$k'$-form $Z^z$. With the left action on cohomology given by
pullback along the inverse, the new action is
$R(z(\gamma))\rho(\gamma)$. In particular its value at $g$ on
the $\ell'$-adic side is the operator on the left.

\subhead{Descent on periods}
In each degree, compactly supported $p$-adic cohomology is
potentially semistable. Apply \cite[Thm.~3.6, (3.6.1)]{Bei}
to ordinary cohomology. Smooth duality gives
$H_c^j\simeq(H^{2d_Z-j})^\vee(-d_Z)$ for $d_Z=\dim Z$, and
the $p$-adic monodromy theorem \cite[Thm.~5.19, p.~56]{Ber}
gives the assertion. This applies to $Z^z$ as well. The
degree-by-degree conclusion is essential here, since
\cite[Thm.~3.5(1)]{Och} gives only an identity in a
Grothendieck group.

Choose a finite Galois extension $M/k$ containing $k'$ and
the fields of definition of the automorphisms, such that the
cocycle is trivial on $G_M$ and all cohomology representations
are semistable over $M$. The isomorphism over $M$ between the
two varieties identifies the cohomology groups as $G_M$-modules,
hence also their semistable periods with Frobenius and monodromy.
Each $R(b)$ commutes with $G_M$ and acts on the cohomology factor.
It therefore acts on $D_M$ and commutes with period Frobenius
and monodromy. It need not commute with descent from $M$ to $k$.
At $g$ the new descent on $D_M$ is the original one followed
by $R(b)$. Moreover $g\in G_{k'}$ implies that
$f(k'/k)$ divides $h$. Its geometric degree over $k'$ is
$h/f(k'/k)>0$ and its absolute geometric degree is unchanged.
Thus the new linear Weil operator is $R(b)r_{p,j}(g)$.

Apply \cite[Thm.~3.5(2), p.~14]{Och} to $Z^z$ over $k'$ at
this element of $W_{k'}$. One may work component by component
over $k'$ since smooth connected components are integral.
Since the cohomology groups themselves are potentially
semistable, their classes in Ochiai's formula can be evaluated
on the actual period spaces. The exactness proved in
Section~\ref{monotest} and extension of scalars to $P_0$ make
the alternating trace additive on these classes.
The preceding period comparison proves the stated equality of
rational integers. In particular it is independent of any
embedding of $M_0$.
\end{proof}

\subhead{Applying the trace comparison to the two opens}
\Needspace{4\baselineskip}
\begin{proposition}\label{independent}
Fix an embedding $\jmath:K\hookrightarrow\C$. At every finite
place $v$ the isomorphism class of $\iota\WD_v(V^{\ssm})$
is independent of $\lambda$ and of the isomorphism
$\iota:\overline{\Q}_\ell\to\C$ inducing $\jmath$.
\end{proposition}
\Needspace{4.5\baselineskip}\begin{proof}
\nestedsteps\openingstep{The two coefficient places}
Let $p$ be the residue characteristic of $k=L_v$. Compare a
coefficient place over $p$ with one over $\ell'\ne p$, choosing
both complex isomorphisms to induce $\jmath$ on $K$. For
$Y=X_t,J$ take the smooth affine open $V_Y$ of
Section~\ref{ranks}. For each such open let $B$ be the
semidirect product of its deck group by the permutation group
of Section~\ref{avgsec}. The action of $G_k$
on deck labels is cyclotomic and the permutations are defined
over $k$. These actions are compatible since the permutations
normalize the deck group. On the open the operator is
\[
       Q_Y=P\left(\frac1{|H|}\sum_{u\in H}R_u^*\right)
             =\sum_{b\in B}c_b R(b).
\]
Here $R$ denotes inverse pullback as in Lemma~\ref{equiv}.
In particular a pullback by an automorphism $b$ contributes
to the coefficient of $R(b^{-1})$. The coefficient of a
deck transformation in $P$ is an orbit
sum in $K$ by Section~\ref{descent}, so $c_b\in K$. The two
averages commute. Their product is a Galois-invariant idempotent
with coefficients fixed in the representation. This calculation
takes place on the open and needs no extension of a permutation
to the resolution.

\subhead{Traces in positive geometric degree}
For $g$ of positive geometric degree let $A_b(g)\in\Z$ denote
the common alternating trace in Lemma~\ref{equiv}. If $Q$ is
a $G_k$-equivariant idempotent on a representation $D$, then
tensoring with $B_{\rm st}$ and taking $G_M$-invariants preserves
the splitting $D=QD\oplus(1-Q)D$. Thus the periods of the image
coincide with the image on periods, with the descent action on
both sides. After extending coefficients, $Q_Y$ acts there by the
same linear combination of the geometric operators over the
common field of definition. One can thus sum the identities
with coefficients $\jmath(c_b)$, although the individual
$R(b)$ need not commute with $G_k$.

By Lemma~\ref{kill} the $P$-part of compactly supported cohomology
is concentrated in degree $a_Y=\dim Y$ and agrees there with
the projected projective cohomology. The comparison respects the
averages on this space by Section~\ref{frob}. As the trace of a
commuting projector times an operator is its trace on the image,
we obtain the common trace
\[
       x_Y(g)=(-1)^{a_Y}\sum_{b\in B}\jmath(c_b)A_b(g).
\]
On the $\ell'$-adic side this is initially the trace of the
original Galois action. On the descended image the Weil action
preserves the filtration by $\ker N^j$ and $\exp(c(g)N)$ acts
trivially on the successive quotients. The Galois and Weil traces
therefore coincide. This last step is made only after projection.

The $J$-image is a line. Since $g$ acts invertibly, $x_J(g)$
is nonzero and the trace on the dual line is $x_J(g)^{-1}$.
The tensor description in \eqref{motive} therefore gives the
trace $x_X(g)/x_J(g)$ on the whole realization. To pass to the
global semisimplification, restrict a global composition series
to $G_k$. For coefficients at $\ell'\ne p$, exactness follows
from the logarithm calculation in Section~\ref{monotest}.
For coefficients at $p$, all terms and quotients are de Rham
by Section~\ref{automorphy}. Fix one
coefficient field for the series and its maps, one Galois
extension over which all terms and quotients are semistable
and one component for the entire series. By the
\hyperref[periodmaps]{exactness argument} of Section~\ref{monotest}
the classical pairs form a short exact sequence at each
successive quotient. Additivity of traces gives the same trace
on the global semisimplification.

\subhead{Extension to the entire Weil group}
For arbitrary $g\in W_k$ the traces at $g\Phi^j$ agree for all
sufficiently large $j$. Let $\sum_{i=0}^m c_i Z^i$ be the
product of the two characteristic polynomials at $\Phi$, and
let $d_j$ denote the difference of the traces at $g\Phi^j$.
Multiplying the two Cayley--Hamilton identities for this
polynomial on the left by the respective operators at
$g\Phi^j$ and taking traces gives
\[
             \sum_{i=0}^m c_i d_{i+j}=0\qquad (j\ge0).
\]
This requires no commutation of $g$ with $\Phi$. Since $c_0\ne0$,
backward recurrence gives $d_0=0$.

The Weil modules are semisimple by Lemma~\ref{purity} and the
finite-inertia argument. Equality of their characters gives an
isomorphism by Brauer--Nesbitt. They are pure of the same weight,
so the multiplicity difference of Section~\ref{monotest} restores
$N$ as well. Two choices of coefficient place over $p$ can be
compared through the same auxiliary place away from $p$, and
two choices away from $p$ through a single place over $p$.
This proves independence for the fixed embedding $\jmath$.
\end{proof}

\Needspace{4.5\baselineskip}\begin{proof}[Proof of Theorem~\ref{full}]
\openingstep{Places away from the coefficient prime}
Fix $v$ of residue characteristic $p$. If $\ell\ne p$,
Proposition~\ref{away} applies to each $V_i$. Taking their
direct sum with multiplicities gives the required isomorphism.
\subhead{Places above the coefficient prime}
If $\ell=p$, take $\lambda'\mid\ell'$ with $\ell'\ne p$ and
choose $\iota'$ inducing the same $\jmath$ on $K$. We have
\[
 \begin{aligned}
 \iota\WD_v(V^{\ssm})
 &\simeq \iota'\WD_v\!\left(
   (V_{t,\lambda'}\otimes_{K_{\lambda'}}\overline{\Q}_{\ell'})^{\ssm}
                  \right)\\
 &\simeq \bigoplus_i\rec_v(\Sigma_{i,v})^{\oplus m_i}.
 \end{aligned}
\]
The first isomorphism is Proposition~\ref{independent}. The second
uses the case just proved and the uniqueness of the global list
in Theorem~\ref{auto}. Both maps are isomorphisms of pairs.
The argument requires no matching of individual Galois summands
across coefficient primes. The assertion at infinity follows
from Proposition~\ref{arch} and the sign computation following it.
\end{proof}

\par\Needspace{15\baselineskip}

\section{Individual constituents and base change}\label{changes}

At a place above the coefficient prime the local parameter
comes from periods. To compare it with the automorphic parameter
of a given constituent, one must first identify that constituent
globally. In the first proof of Theorem~\ref{labeled} we use its
unramified Hecke polynomials to recognize it at a second
coefficient prime. In Section~\ref{spectralroute} we keep one
coefficient realization and distinguish the places above the
prime by twisting.

The same distinction occurs in base change. The first proof of
Theorem~\ref{basefield} in Section~\ref{restrictlist} determines
the multiplicities in \eqref{resclasses} before applying
Proposition~\ref{away} and is independent of Theorem~\ref{labeled}.
The second applies Section~\ref{spectralroute} over both fields
and compares periods directly at $w\mid v\mid\ell$. It dispenses
with Proposition~\ref{away}.

\subsection{A comparison at two coefficient primes}

Throughout this appendix a geometric representation of $G_L$
at $\ell$ is a continuous representation admitting a model
over a finite extension of $\Q_\ell$, unramified outside a
finite set and de Rham at every place above $\ell$. We take
simplicity and semisimplicity over algebraically closed
coefficients. For $u\nmid\ell$ unramified for $X$, put
\[
       P_u(X,\iota;T)=\iota\det(1-T\Fr_u\mid X),
       \qquad \iota:\overline{\Q}_\ell\xrightarrow{\sim}\C .
\]
For a second realization at a prime $\ell'$, possibly equal to
$\ell$, fix $\kappa:\overline{\Q}_{\ell'}\xrightarrow{\sim}\C$.
A place of absolute degree one is a finite place whose residue
field has prime order.

\Needspace{13\baselineskip}
\begin{lemma}\label{pairtransfer}
Let $X,Y$ be semisimple geometric representations of $G_L$ of
the same dimension $b>0$, at $\ell,\ell'$ respectively. Suppose
one of the following holds.
\begin{enumerate}[label=\textup{(\roman*)}]
\item At all but finitely many absolute degree-one places $u$,
the two polynomials $P_u(X,\iota;T)$ and $P_u(Y,\kappa;T)$
are equal and have algebraic coefficients.
\item Both representations are irreducible and their polynomials
are equal at all but finitely many places.
\end{enumerate}
Then at every finite place $v$ of $L$,
\begin{equation}\label{commonwd}
          \iota\WD_v(X)\simeq\kappa\WD_v(Y).
\end{equation}
\end{lemma}

\begin{proof}
Only part~\textup{(i)} will be needed for Theorem~\ref{labeled}.
It follows from the exact comparison theorem for Galois
representations \cite{Exact}. In part~\textup{(ii)} we give
a second argument, using the normalized reciprocity theorem
\cite{Core} to dispense with the hypothesis on algebraicity.
First we identify the local objects that occur in both theorems.
The precise references for these comparisons are collected
in \cite[\S4]{Supp}.

\firststep{Fields and local groups}
Identify the algebraic closure of $L$ in the comparison theorems
with $\bar L$ over $L$. Fix a prolongation of $v$ to $\bar L$
for both coefficient primes. A change of prolongation conjugates
the map $G_{L_v}\to G_L$ and leaves the isomorphism class of
each restriction unchanged. The completion $L_v$, the local
Galois group and this map are independent of the coefficient
prime. The same holds for the Weil group. Indeed, as in
Section~\ref{monotest}, its closed embedding into
$G_{L_v}\times\Z$, with $\Z$ discrete, has image
\[
 \{(g,d):g|_{\bar k_v}=(x\mapsto x^{q_v})^d\}.
\]
For negative $d$ the indicated map is the corresponding power of
the inverse of arithmetic Frobenius. This gives the usual Weil
topology, with inertia open, on both sides of \eqref{commonwd}.

For each coefficient prime let $u_\ell$ be an isometric
isomorphism from the chosen algebraic closure of $\Q_\ell$
to $\overline{\Q}_\ell$ over $\Q_\ell$. Transport the matrices
of $X$ by $u_\ell^{-1}$ and replace $\iota$ by $\iota u_\ell$.
These operations cancel on the characteristic polynomials.
They also cancel on the local pair by the scalar extension
argument below. Make the corresponding choices for $Y$ and
$\kappa$. The isomorphisms with $\C$ act only on coefficients
of the resulting representations. No such isomorphism is
applied to a topological period ring.

We use the comparison and reciprocity theorems with the
period rings and local constructions used in the proof of
the weight--monodromy theorem \cite{WM}. In particular the geometric conditions agree with
those of Appendix~\ref{formal}. Continuity, finite ramification
and the de Rham condition at each place above the coefficient
prime are precisely what is required. An isomorphism of
coefficient fields carries stable subspaces and their stable
complements to stable subspaces and complements. Thus it
preserves semisimplicity and, in case \textup{(ii)}, simplicity.

\subhead{The pair before scalar extension}
Both results form the local pair on the restriction to
$G_{L_v}$ just described and retain the Weil action $R$ and
monodromy $N$. Here one must verify that the local construction
applies at \emph{every} finite place. Its general definition
assigns the zero pair when the auxiliary local data do not
satisfy the conditions of the construction. We use two
properties of this very construction
\cite[\S4.1]{Supp}. First, every restriction of a geometric
representation satisfies the local hypotheses. These are
continuity away from the coefficient prime and continuity
together with the de Rham condition above that prime. Second,
on this domain the assigned pair is valid and its Weil
space has the dimension of the restricted representation.
In particular its dimension is $b>0$, which excludes the
exceptional assignment. Here it matters that the dimension assertion concerns the
pair used by the comparison theorem itself.

We can now use the identifications of Section~\ref{monotest}.
Away from $\ell$, if $\rho$ denotes the local representation
and $c$ the tame cocycle, then $\rho(g)=\exp(c(g)N)R(g)$.
Above $\ell$ one can choose a finite Galois extension over
which $\rho$ becomes semistable. On any one component of
the semistable periods over this extension one has
\[
     R(g)=g\varphi^{-f\deg g},\qquad
     N=1\otimes N_{\rm st},\qquad q_v=\ell^f .
\]
The logarithm on open inertia in the first construction is a
finite polynomial. In the second, after enlarging a finite
coefficient field to split the maximal unramified subfield of
a semistability field, the component is cut out by an idempotent.
The invariant-space calculation in Section~\ref{monotest}
commutes with this scalar extension. As shown there, changing
the component gives an isomorphic pair by conjugation and
rescaling. Both constructions therefore commute with the
transport of coefficients in Step~1. In particular extension of
scalars acts on both $R$ and $N$, and an isomorphism of the
extended pairs must intertwine both operators.

\subhead{Algebraic traces in case \textup{(i)}}
Choose $z:\overline{\Q}\hookrightarrow\C$ and put
$j_1=\iota^{-1}z$, $j_2=\kappa^{-1}z$. The image of $z$ is
the field of all algebraic numbers in $\C$, since it is
algebraically closed and algebraic over $\Q$. At each of the
places in \textup{(i)} where the equality holds, write
\[
      P_u(T)=\prod_{k=1}^b(1-\alpha_{u,k}T)
            =\sum_{d=0}^b p_{u,d}T^d .
\]
Each $\alpha_{u,k}$ is a nonzero algebraic number. Since
$\Fr_u$ denotes geometric Frobenius, arithmetic Frobenius acts
by its inverse at these unramified places. Its trace is
therefore the image of
\begin{equation}\label{arithmetictrace}
    t_u=z^{-1}\left(\sum_k\alpha_{u,k}^{-1}\right)
       =z^{-1}\left(-\frac{p_{u,b-1}}{p_{u,b}}\right)
       \ \in\overline{\Q}.
\end{equation}
Indeed $p_{u,b}=(-1)^b\prod_k\alpha_{u,k}$ is nonzero, and
the coefficient of $T^{b-1}$ is the sum of the products obtained
by omitting one factor, with sign $(-1)^{b-1}$. Their ratio
therefore gives the stated sum of reciprocals with a minus sign.
Triangularizing Frobenius proves the trace formula even in the
presence of nontrivial Jordan blocks. The arithmetic traces of
$X$ and $Y$ are $j_1(t_u)$ and $j_2(t_u)$, respectively.

The trace hypothesis of \cite{Exact} allows a finite set of
exceptions among the places of absolute degree one. We may
therefore omit all ramified places of either representation
and those above $\ell\ell'$. The element $t_u$ may vary with
$u$, whereas the embeddings $j_1,j_2$ are fixed.

For completeness, let
$h:\mathcal Q\xrightarrow{\sim}\overline{\Q}$ identify the
algebraic closure of $\Q$ in the comparison theorem with ours.
In the coefficient fields of Step~1 the embeddings and the
common trace are
\[
   \widehat j_1=u_\ell^{-1}j_1h,\qquad
   \widehat j_2=u_{\ell'}^{-1}j_2h,\qquad
   \widehat t_u=h^{-1}(t_u).
\]
For instance, the first arithmetic trace after transport is
$u_\ell^{-1}(j_1(t_u))=\widehat j_1(\widehat t_u)$.
Likewise the second trace is
$u_{\ell'}^{-1}(j_2(t_u))=\widehat j_2(\widehat t_u)$.
Both traces thus arise from a single algebraic number.
The composites of the two embeddings with $\iota u_\ell$
and $\kappa u_{\ell'}$ both equal $zh$.

We can now apply the exact comparison theorem \cite{Exact} to
$X,Y$ over $L$. It requires geometricity, semisimplicity and
the agreement of arithmetic traces just verified. It allows
$\ell=\ell'$ and imposes neither effectivity nor a common
number field of definition for the traces. Transporting its
conclusion by $h,u_\ell,u_{\ell'}$ and using associativity
of scalar extension, we obtain for each finite $v$ one
Weil--Deligne pair $D_v$ over
$\overline{\Q}$ such that
\[
    D_v\otimes_{j_1}\overline{\Q}_\ell\simeq\WD_v(X),
    \qquad
    D_v\otimes_{j_2}\overline{\Q}_{\ell'}\simeq\WD_v(Y).
\]
This includes the places omitted from the trace hypothesis.
Both isomorphisms become identifications with
$D_v\otimes_z\C$ because $\iota j_1=\kappa j_2=z$.
This proves \eqref{commonwd} in case \textup{(i)}.

\subhead{The reciprocity argument in case \textup{(ii)}}
The comparison between local components in the statement
of Galois reciprocity concerns two matches for a fixed
coefficient prime and a fixed isomorphism with $\C$. A
comparison at two primes requires the stronger assertion
used in its proof. We recall this assertion in the unitary
normalization of \cite{Core}.

Fix $L,\iota$ and $b$. In this step we use the unitary
cuspidal classes of $\GL_b(\A_L)$ and the complex local
parameters assigned to them in \cite{Core}. This assignment
is fixed before the coefficient prime or the isomorphism
with $\C$ is chosen. For $X$ simple and geometric of dimension
$b>0$, the theorem gives a unitary cuspidal class $\pi$ and
an integer $d$ such that, for $D=(\pi,d)$ and
$\sigma=\pi|\det|^{-d/2}$,
\begin{equation}\label{auxmatch}
          A_u(D;T)=P_u(X,\iota;T)
                 \qquad\text{for almost all }u.
\end{equation}
Here $A_u(D;T)$ is the reciprocal characteristic polynomial
of the parameter assigned to $\sigma$ by \cite{Core}, evaluated
at $(F_u^{-1},1)$, where $F_u$ has arithmetic degree one.
The parameter acts on the full space. Formula~\eqref{auxmatch}
requires no description of a ramified Euler factor.

To check the convention on the Galois side, take a Weil lift
$\phi_u$ inducing arithmetic Frobenius in the local Galois
group. Its inverse induces the geometric Frobenius used in
$P_u(X,\iota;T)$. The two lifts $\phi_u$ and $F_u$ may
differ by inertia. At the places under consideration inertia
acts trivially on $X$, so the choice makes no difference on
the Galois side. On the parameter side we keep the lift
specified in \eqref{auxmatch}. Reversing the characteristic polynomial of
an invertible operator with eigenvalues $\alpha_k$ gives
$\prod_k(1-\alpha_k T)$. Thus \eqref{auxmatch} uses the
normalization fixed above, with the same twist of $\pi$
at every place.

The further assertion of normalized reciprocity is that for
\emph{every} $D$ satisfying \eqref{auxmatch} one has
\begin{equation}\label{auxclass}
      [\,\iota\WD_v(X)\,]=C_v(D)\qquad(v\ \text{finite}),
\end{equation}
where $C_v(D)$ denotes the class of the Weil--Deligne pair
of the parameter of $\sigma$ in that correspondence. The
brackets denote the isomorphism class of the entire pair
before Frobenius semisimplification.

Both $A_u(D;T)$ and $C_v(D)$ are defined over $\C$ independently
of the coefficient prime and the comparison map. Intersecting
the cofinite sets of \eqref{auxmatch} and \textup{(ii)} gives
\[
        A_u(D;T)=P_u(X,\iota;T)=P_u(Y,\kappa;T).
\]
Since $Y$ is also simple and geometric of dimension $b$,
this verifies the hypothesis of \eqref{auxclass} for $Y$
and $\kappa$ with the same $D$. Hence
\[
        [\,\iota\WD_v(X)\,]=C_v(D)=[\,\kappa\WD_v(Y)\,].
\]
Here $C_v(D)$ serves only as a common isomorphism class.
The argument does not require its identification with
the parameter of a prescribed classical local Langlands
correspondence.
\end{proof}

\Needspace{4.5\baselineskip}\begin{proof}[Proof of Theorem~\ref{labeled} using \textup{\cite{GLN}}]
\phantomsection\label{proof:labeled}%
\openingstep{The global label}
Fix $L,t,\jmath,\lambda,\iota$ and $i$ as in the statement.
Theorem~\ref{auto} gives the same list of cuspidal classes with
the same multiplicities for every coefficient choice inducing
$\jmath$. Outside the exceptional places it also determines
the unramified polynomials of each class. This assertion follows
from Theorem~\ref{weak} on the individual simple factors and
the independence of cuspidal power traces proved in
Section~\ref{automorphy}. It uses no local comparison at
ramified places.

The polynomials of $\Sigma_i$ determine a unique simple
isomorphism class among the factors at this coefficient prime. Indeed,
if two simple representations have these polynomials, applying
$\iota^{-1}$ to their coefficients gives equality of traces on
Frobenius classes outside a finite set. These classes are dense
by Chebotarev. The trace functions are continuous for the
$\ell$-adic topology, hence equal on $G_L$. Brauer--Nesbitt
identifies the representations. When $m_i>1$, the label
determines the common isomorphism class of the copies.

\subhead{An auxiliary coefficient prime}
Fix a finite place $v$ and write $p$ for its residue characteristic.
If $p\ne\ell$, Proposition~\ref{away} gives \eqref{labelpair}.
Suppose now that $p=\ell$. The factor at the rational prime
$\ell$ in Section~\ref{trueplaces} need not separate the places
above $\ell$. Choose a prime $\ell'\ne p$, a place
$\lambda'\mid\ell'$ and an embedding
$K_{\lambda'}\hookrightarrow\overline{\Q}_{\ell'}$.
Choose $\kappa:\overline{\Q}_{\ell'}\xrightarrow{\sim}\C$
inducing the same $\jmath$ by Section~\ref{automorphy}.
Let $X=V_{i,\lambda}$ and $Y=V_{i,\lambda'}$ be the simple
representations indexed by the same class $\Sigma_i$. Both
have dimension $b_i$. The adapted bases of
Section~\ref{automorphy} give models over finite extensions
of the coefficient fields with continuous action. Each is
unramified at good places away from its coefficient prime.
Smooth proper comparison and stability under subquotients
give the de Rham condition at every place above that prime.
Simplicity implies semisimplicity in each case.

\subhead{Comparison of the local pairs}
For good $u\nmid\ell\ell'$ both polynomials equal
$\det(1-T\Sat(\Sigma_{i,u}))$. This polynomial divides
$\jmath P_{t,u}$ in $\C[T]$. Its constant term is one, and
its reciprocal roots are algebraic because those of
$\jmath P_{t,u}$ are. Thus all its coefficients are algebraic.
The exceptions lie in
\[
     S_{N,t}(L)\ \cup\ \{u:u\mid\ell\ell'\}.
\]
Since $v\mid\ell$, this set contains $v$. At each absolute degree-one
place outside it, formula~\eqref{arithmetictrace} provides
the common algebraic trace of the arithmetic Frobenius.
Lemma~\ref{pairtransfer}\textup{(i)} thus compares the pairs
of $X$ and $Y$ even at the excluded place $v$. For $Y$, Proposition~\ref{tracefield} at $(\lambda',\kappa)$
gives the arithmetic input used in Proposition~\ref{away}.
The only unspecified factor in the functional equation of
that proof lies over $\ell'$. As $p\ne\ell'$, we obtain
at $v$, including in the ramified case,
\[
     \iota\WD_v(V_{i,\lambda})
       \simeq\kappa\WD_v(V_{i,\lambda'})
       \simeq\rec_v(\Sigma_{i,v}).
\]
The first isomorphism comes from a common algebraic pair.
The second follows by recovering the Weil module on $\ker N$
and the lengths of the strings at $\lambda'$. Both preserve
the Weil action and the monodromy operator. Their composite
gives \eqref{labelpair} for the prescribed class without
cancelling local summands, even if $m_i>1$.

\subhead{A common algebraic model}
Fix any finite $v$ and an embedding
$z:\overline{\Q}\hookrightarrow\C$ extending $\jmath$.
Take one reference coefficient choice. First compare it
with itself in the proof of Lemma~\ref{pairtransfer}\textup{(i)}.
This gives a pair $D_v^0$ over $\overline{\Q}$. Compare every
other choice inducing $\jmath$ with this reference using the
same $z$. The resulting algebraic pairs are all isomorphic to
$D_v^0$ after extension by $z$, since each realizes the pair
of the reference representation. In bases over $\overline{\Q}$
the conditions on an intertwiner for the Weil action
and monodromy are linear.
Their span in the dual matrix space has a finite basis, so the
solution space commutes with scalar extension. The determinant
on it is nonzero at some complex point. As $\overline{\Q}$ is
infinite, it is nonzero at some $\overline{\Q}$-point.
Consequently $D_v^0$ works for every coefficient choice via
$\iota^{-1}z$. This gives a common isomorphism class, without
selecting a preferred isomorphism between copies.
\end{proof}

\subsection{A functional equation with a factor at every finite place}\label{spectralroute}

Fix $\lambda\mid\ell$ and a simple factor $V_i=V_{i,\lambda}$.
An equation that determines only the product of the missing
factors above $\ell$ need not determine any one of them.
We shall use a functional equation containing every finite
factor and vary a finite-image twist. For any chosen place
above $\ell$, one can arrange that all other factors above
$\ell$ become trivial.

The proof uses three results from the construction of
reciprocity in \emph{The arithmetic tensor curve}
\cite{Core,ATVIII}. Normalized reciprocity attaches local
parameters to a single unitary cuspidal representation and a norm twist.
The global parameter theorem realizes the untwisted parameters
by restriction of one finite-dimensional unitary representation.
The spectral theorem then supplies a functional equation for
the tensor product of this representation with the pullback
of any finite-image representation of $G_L$. This last assertion
must hold even for reducible tensor products. We specify the
groups, maps and normalizations below. For the sources of the
three assertions, see \cite[\S4]{Supp}. We also check the
Frobenius convention in the written spectral theorem
\cite[Thm.~1.1]{ATIV}.

On the classical side we use Theorem~\ref{auto} at good places
and the finite-image comparison of Section~\ref{artin}.
The argument uses neither the functional equation of
\cite{GLN,SuthBridge} nor its consequences in
Appendix~\ref{local}. Although $\lambda$ remains fixed here,
the proof of normalized reciprocity itself involves a change
of coefficient prime, as explained in Section~\ref{commoninput}.

\Needspace{10\baselineskip}
\begin{lemma}[Functional equation for finite twists]\label{spectralfe}
With the notation and hypotheses of Theorem~\ref{labeled}, put
$a=r-1$ and $G_v=\iota\WD_v(V_i)|\cdot|^{a/2}$ for finite $v$.
Each $G_v$ is a direct sum of centered strings with unitary Weil
centers. A string of length $h+1$ with center $U$ has successive
terms $U|\cdot|^{-h/2+j}$ for $0\le j\le h$, with $N$ the
identity to the next term and zero on the last.

Let $B$ be a nonzero finite-dimensional continuous complex
representation of $G_L$ with finite image, and let $B_v$ be
its restriction to $W_{L_v}$.
There are $C>0$, a multiset $M$ of $[L:\Q]\,b_i\dim B$ complex
numbers of nonnegative real part and a constant
$\epsilon\in\C^\times$ of modulus one such that
\[
 \Lambda_B(s)=C^{s/2}\prod_{\mu\in M}\Gamma_\R(s+\mu)
                 \prod_{v\nmid\infty}L(s,G_v\otimes B_v)
\]
extends from $\Re s>1$ to a nonzero meromorphic function on
$\C$ satisfying
$\Lambda_B(s)=\epsilon\overline{\Lambda_B(1-\bar s)}$.
The finite factors use geometric Frobenius on $(\ker N)^I$.
\end{lemma}

\begin{proof}
\openingstep{A unitary representation}
Put $X=V_i$. By Section~\ref{automorphy}, $X$ is simple of
dimension $b_i>0$, has a continuous model over a finite
extension of $\Q_\ell$, is unramified outside a finite set
and is de Rham above $\ell$. Thus normalized reciprocity
\cite{Core} applies over $L$ with the given $\iota$.
Choose $D=(\pi^\circ,d)$ satisfying \eqref{auxmatch}.
Equation~\eqref{auxclass} then holds with this same $D$
at every finite place. As in Lemma~\ref{pairtransfer}, the
local constructions in Section~\ref{monotest} identify
the Galois pair with $\iota\WD_v(X)$. At $v\mid\ell$ we
form the periods and select a component over a finite
coefficient extension before applying $\iota$.

Let $P_v$ denote the parameter of $\pi^\circ$ before twisting.
A parameter here is specified by its character.
The unitarity assertion of \cite{Core} gives a continuous
representative, also denoted $P_v$, with a positive definite
Hermitian form invariant under $W_{L_v}\times\mathrm{SU}(2)$. For $w\in W_{L_v}$
of arithmetic degree $\deg w$, a twist by $s$ multiplies
the operator at $(w,u)$ by
\[
                  \exp(s\,\deg(w)\log q_v).
\]
The scalar twist of this representative is semisimple and
has the prescribed twisted character. It therefore realizes
the twisted parameter. At a geometric lift the twist multiplies
each eigenvalue, with its multiplicity, by $q_v^{-s}$. In \eqref{auxmatch} we
evaluate on the full space at $(F_u^{-1},1)$ and take
$s=-d/2$. The untwisted eigenvalues have modulus one by
unitarity. At a good $u\nmid\ell$ in this cofinite set, each
eigenvalue on $X$ has modulus $q_u^{a/2}$, since its
characteristic polynomial divides that of the full pure
representation. Thus $q_u^{d/2}=q_u^{a/2}$ and $d=a$.
This uses $b_i>0$. We have made no identification of
$\pi^\circ$ with the classical cuspidal representation $\pi_i$.

\subhead{The global representation and its local restrictions}
The assertion of normalized reciprocity does not mention a
tower. The global parameter theorem and the spectral theorem
both require one. Choose an admissible base and an admissible
tower over it, using the existence assertions in the construction
of reciprocity \cite[\S4.2]{Supp}. Fix also a lift $e$ of
$\Q\hookrightarrow L$ to the algebraic closures. We use
this tower and this $e$ throughout the proof. We recall the
description in \cite[\S1]{ATVIII}. The tower supplies a
compact group $K_0$ mapping onto $G_\Q$. The embedding $e$
identifies $G_L$ with an open subgroup of $G_\Q$. Write
$K_L$ for its inverse image in $K_0$ and put
$Z=\R\times K_L$. Let
\[
          j_v:W_{L_v}\times\mathrm{SU}(2)\longrightarrow Z
\]
be the local homomorphism attached to a prolongation of $v$.

The global parameter theorem associates a unitary representation
of $Z$ to a list of unitary cuspidal representations and identifies the characters
of its restrictions with the corresponding local characters.
Both parameters are additive in the list. Apply this theorem
to the singleton $(\pi^\circ)$, whose rank $b_i$ is positive.
Write $E$ for the resulting global parameter, in the
convention of \cite[Thms.~1.1--1.2]{ATVIII}. It is the dual of
the coefficient defined using arithmetic Frobenius. We use
$E$ itself throughout the restriction. At each finite $v$ we obtain
\[
           \tr E(j_v(w,u))=\tr P_v(w,u).
\]
The dimension of the local parameter family of the singleton
is $b_i$. Restriction preserves dimension, so the equality
of parameter families gives $\dim E=b_i$. The
representations on both sides are unitary and finite
dimensional, hence completely reducible. Brauer--Nesbitt
therefore gives $E\circ j_v\simeq P_v$.

\subhead{The finite twist}
The projection $K_L\to G_L$ induces a continuous homomorphism
$c:Z\to G_L$ trivial on the real factor. Extend the prescribed
embedding $L\hookrightarrow L_v$ to the algebraic closures
and write $\lambda_v:W_{L_v}\to G_L$ for the resulting map.
By compatibility of the local homomorphism with the Galois
projection there is one $g_v\in G_L$ such that
\[
       c(j_v(w,u))=g_v\lambda_v(w)g_v^{-1}
       \qquad\text{for every }(w,u).
\]
Consequently $B(g_v)^{-1}$ intertwines the pullback of $B$
with $B_v=B\circ\lambda_v$, trivial on $\mathrm{SU}(2)$.
Averaging a positive definite Hermitian form over the finite
image of $B$ makes $B$ unitary. Thus
\[
                       E_B=E\otimes(B\circ c)
\]
is a continuous unitary representation of $Z$ of dimension
$b_i\dim B$. Its restriction at $v$ is $P_v\otimes B_v$,
with $\mathrm{SU}(2)$ acting trivially on the second factor.

\subhead{The two local groups}
The Euler factors in the spectral theorem are defined using
an extended Weil group $\widetilde W_v$. We explain why
the preceding restriction computes these same factors.
The theorem on the distribution of primes provides a
labelling of the stabilizers by places. Use the fixed choice
of this labelling and the local presentations constructed
from the chosen tower. In the definition of the finite Euler
factor, the local map is the one attached to the distinguished
prolongation determined by $K_0,e,v$. The global parameter
theorem uses the same labelling, the same tower presentation
and the same rule for choosing this prolongation
\cite[\S4.2]{Supp}. Equality of abstract stabilizers alone
would not identify the two maps.

The local presentation gives a continuous proper surjection
$\rho_v:\widetilde W_v\to W_{L_v}$ preserving the degree
and the residue cardinality $q_v$. The identification of
the local groups in the global parameter theorem gives
injectivity. Since a proper map between these locally compact
Hausdorff groups is closed, $\rho_v$ is a topological
isomorphism. Let $\widetilde j_v$ be the homomorphism from
$\widetilde W_v\times\mathrm{SU}(2)$ to $Z$. The map
$j_v$ is defined by composing $\widetilde j_v$ with
$\rho_v^{-1}$ on the Weil factor. Hence
\[
  \widetilde j_v(\widetilde w,u)=j_v(\rho_v\widetilde w,u),
  \qquad E_B\circ\widetilde j_v\simeq
       (P_v\otimes B_v)\circ(\rho_v\times\id).
\]
The degree-zero subgroups correspond under $\rho_v$, as do
the sets of degree $-1$ lifts. Any two such lifts act alike on
inertia invariants. This identifies the operators used in the
Euler factors even when the chosen lifts differ.

\subhead{The endpoint of a string}
Write $S_h=\operatorname{Sym}^h(\C^2)$ for the $h$th
symmetric power of the standard representation of $\mathrm{SU}(2)$
and put $U_h=\operatorname{Hom}_{\mathrm{SU}(2)}(S_h,P_v)$.
Compactness and the classification of the irreducibles give
\[
           P_v\simeq\bigoplus_{0\le h<b_i}U_h\boxtimes S_h
\]
by evaluation. Indeed the irreducible representations of
$\mathrm{SU}(2)$ are the $S_h$ for $h\ge0$, and
$\dim S_h=h+1$ bounds the indices occurring here.
The Weil action on $U_h$ preserves the Hilbert--Schmidt form.
Its inertia image is finite. A small neighbourhood of the
identity in a unitary group contains no nontrivial subgroup,
as is seen by taking powers of an eigenvalue different from
one. The inverse image of this neighbourhood in profinite
inertia contains an open subgroup, which must act trivially.

To identify the multiplicity spaces in the local Euler
formula, we recover each $U_h$ from the character of $P_v$. For fixed $w$, restrict
the character of $P_v$ to $(w,\operatorname{diag}(z,z^{-1}))$,
where $|z|=1$. The character of $S_h$ on this torus is
$z^h+z^{h-2}+\cdots+z^{-h}$. Starting with the highest
power of $z$ recovers the coefficient $\tr U_h(w)$ of each
irreducible character.
More explicitly, if $c_k(w)$ is the coefficient of $z^k$ in
the entire character, then
\[
       c_k(w)-c_{k+2}(w)=\tr U_k(w)\qquad(k\ge0).
\]
Indeed a type of highest weight $h$ contributes to $c_k$
exactly when $h\ge k$ and $h\equiv k\pmod 2$.
Since $B_v$ is trivial on $\mathrm{SU}(2)$, tensoring by $B_v$
replaces $U_h$ by $U_h\otimes B_v$. A norm twist acts only
on the Weil factor. Replacing $w$ by $\rho_v(\widetilde w)$
in the character formula shows that the multiplicity module
on the extended group is $(U_h\otimes B_v)\circ\rho_v$.
It vanishes for $h\ge b_i$ even when $\dim B>1$.

In the passage from a parameter to its Weil--Deligne pair,
$U_h\boxtimes S_h$ gives the centered string with terms
\[
        U_h|\cdot|^{-h/2+j},\qquad 0\le j\le h .
\]
Indeed the norm diagonal in \cite[(65.1)]{ATVI} acts
on the standard basis $e_1,e_2$ by $|w|^{1/2}$ and
$|w|^{-1/2}$, respectively. In the algebraic extension of
$S_h$ to $\mathrm{SL}_2(\C)$ take the basis
\[
      s_j=\frac{h!}{(h-j)!}\,e_1^j e_2^{h-j}
                \qquad(0\le j\le h).
\]
The upper nilpotent sends $e_2$ to $e_1$ and $e_1$ to zero.
By the product rule $Ns_j=s_{j+1}$ for $j<h$ and $Ns_h=0$.
Thus the arrows in the string are identities on $U_h$ and
the kernel is the last term.

To check the direction of the twist, let $\mathcal W(P)$
denote the resulting class of pairs and $P(s)$ the twist
of the parameter by $|\cdot|^s$. The Weil group is totally
disconnected, since inertia is profinite and open. The
preceding description applies also after twisting. Each
term acquires the same factor $|\cdot|^s$ and $N$ is unchanged,
so $\mathcal W(P(s))=\mathcal W(P)|\cdot|^s$. By
\eqref{auxclass} for $X$, with $d=a$, we obtain
\[
   [G_v]=\mathcal W(P_v(-a/2))\,|\cdot|^{a/2}
        =\mathcal W(P_v).
\]
This is an equality of isomorphism classes of pairs even
at places where the Galois pair is defined by periods.
The direction of the construction matters. Passing from
an arbitrary pair to its semisimple parameter and back
recovers only its Frobenius semisimplification.

Here the $U_h$ are unitary, hence semisimple, and their
norm twists are again semisimple. In forming the pair,
one takes a semisimple representative of each multiplicity
character whenever one exists. The modules $U_h$ provide
such representatives, unique up to isomorphism by
Brauer--Nesbitt. The character calculation above gives the
same conclusion for $U_h\otimes B_v$ and its pullback to
the extended Weil group.
Thus the displayed equality identifies the strings with
$G_v$, preserving its original Frobenius action.

The Euler formula for the parameter of $E_B$ evaluates
the inverse of arithmetic Frobenius on the inertia invariants
of the sum of the last terms, namely on
\[
     \bigoplus_h\bigl(U_h\otimes B_v\bigr)^{I_v}
                                    |\cdot|^{h/2}
         \simeq\bigl((\ker N_{G_v})\otimes B_v\bigr)^{I_v}.
\]
Invariants must be taken \emph{after} tensoring. The last
term contributes the multiplier $q_v^{-h/2}$ on geometric
Frobenius. The remaining operators are unitary, so every
reciprocal root of the Euler polynomial has modulus at most
one. The topological isomorphism in Step~4 transports the
total disconnectedness and the inertia groups used in
this calculation to $\widetilde W_v$. More explicitly, if
$\Phi_v$ has degree $-1$ and $X=q_v^{-s}$, the reciprocal
of the local factor is
\[
  \prod_{0\le h<b_i}
  \det\!\left(1-Xq_v^{-h/2}(U_h\otimes B_v)(\Phi_v)
           \,\middle|\,(U_h\otimes B_v)^{I_v}\right).
\]
Here $N$ on the tensor product is $N_{G_v}\otimes 1$, since
the second factor has zero monodromy.

\subhead{Continuation and reflection}
We recall the analytic assertion of the spectral theorem
used in the construction of reciprocity
\cite{Core} (see also \cite[\S4]{Supp}). It applies to
every finite-dimensional continuous unitary representation
of $Z$, including reducible ones. For $E_B$ let $\mathcal D$
consist of the finite Euler polynomials, the archimedean
shifts $M$ and the conductor $C$. The conductor is positive. The local
bounds give $\Re\mu\ge0$ for all $\mu\in M$ and
\[
                \#M=[L:\Q]\dim E_B=[L:\Q]\,b_i\dim B,
\]
with multiplicity. The finite reciprocal roots have
modulus at most one, as we also proved directly.

In addition to these bounds the analytic continuation
theorem requires the spectral trace formula for $\mathcal D$
with its counting bound. The spectral theorem supplies
these for a multiplicity function $m:\R\to\mathbb N$
and the multiplicities in $E_B$ of the one-dimensional
characters of $Z$ trivial on $K_L$.
The function $m$ may depend on $B$. The measure giving
$m$ is formed using $E_B^\vee$, since the trace formula
pairs the test function with the dual character. The Euler
polynomials in the resulting formula are those of $E_B$
as computed above. Taking another dual would invert the
eigenvalues at unramified places.

The two hypotheses of the analytic theorem, namely the local
bounds and the spectral formula with its counting bound, are
thus satisfied for the same $\mathcal D$. It supplies both a
meromorphic continuation of the finite product and reflection
for its completion. The existence assertion is essential here.
Reflection alone for a function assigned to $\mathcal D$
would give no identification with an Euler product.
The continuation agrees sufficiently far to the right with
the product over \emph{all} nonzero prime ideals of $\OO_L$,
with $q_v$ their absolute norms. In particular no residue
characteristic is omitted, and the existence of this
continuation determines the meromorphic function uniquely.
The archimedean factors are written in terms of
$\Gamma_\R(s)=\pi^{-s/2}\Gamma(s/2)$, with a complex gamma
factor expressed as a product of two shifted real ones.
The conductor factor is $\exp(s\log C/2)=C^{s/2}$.

Each local Euler polynomial has degree at most $b_i\dim B$.
For any $\sigma_0>1$, summing over the reciprocal roots with
multiplicity gives
\[
 \sum_{v\nmid\infty}\sum_{\alpha}\sum_{k\ge1}
 \frac{|\alpha|^k q_v^{-k\sigma_0}}{k}
 \le \frac{b_i\dim B}{1-2^{-\sigma_0}}
                  \sum_{v\nmid\infty}q_v^{-\sigma_0}
 \le \frac{[L:\Q]\,b_i\dim B}{1-2^{-\sigma_0}}\sum_p p^{-\sigma_0}.
\]
The last series converges. Exponentiating the locally normally
convergent sum of logarithms gives a nonvanishing holomorphic
product on $\Re s>1$. Absolute convergence identifies
it there with the unordered Euler product of $\mathcal D$.
The identity theorem extends the agreement from a sufficiently
far right half-plane to the whole of $\Re s>1$.

The reflection formula for this completion has a constant
$\epsilon$ of modulus one. In the convention of that formula
a meromorphic function is assigned the value zero at each
pole. On a punctured neighbourhood multiplication still
agrees with multiplication of meromorphic germs.
For a meromorphic function $H$ let
$H^*(s)=\overline{H(1-\bar s)}$. A Laurent coefficient $c_j$
at $s_0$ becomes $(-1)^j\overline{c_j}$ at $1-\bar s_0$.
Thus the pointwise identity away from the poles of the
factors and their reflections gives
$\Lambda_B=\epsilon\Lambda_B^*$ as meromorphic functions.
In particular the assigned value at a pole contributes no
zero to a divisor.

\subhead{Arithmetic Frobenius in the written spectral theorem}
We check the convention against
\cite[Thm.~1.1, \S\S2.2--2.3 and 6.1]{ATIV}. That theorem
assumes an admissible Euclidean price on rational tensors
in the sense of \cite[\S2.1 and Def.~2.1]{ATI} and the simultaneous
markings discussed in Section~\ref{commoninput}. Its input is evaluated
at arithmetic Frobenius. To read geometric Euler factors for
any continuous finite-dimensional unitary representation $H$
on such an $L$-cover, one must take $V=H^\vee$ in the
theorem. This is again a unitary coefficient, with no
irreducibility assumption.

To see this, let $D_h$ be the multiplicity space of $S_h$ in
the restriction of $H$ at $v$. The invariant determinant
pairing on $\C^2$ induces a self-duality of $S_h$. Hence the
corresponding multiplicity space for $V$ is $D_h^\vee$.
Averaging over the finite inertia image identifies
$(D_h^\vee)^{I_v}$ with $(D_h^{I_v})^\vee$, equivariantly for
Frobenius, since Frobenius normalizes inertia. For the geometric
lift $\Phi_v$, the arithmetic operator on the dual is thus
\[
      D_h^\vee(\Phi_v^{-1})\big|_{(D_h^\vee)^{I_v}}
             =\bigl(D_h(\Phi_v)\big|_{D_h^{I_v}}\bigr)^{\rm t}
\]
in dual bases. The scalar $q_v^{-h/2}$ in the Euler formula
of \cite[\S2.2]{ATIV} is unchanged. For the local data of
Step~3, $D_h=U_h\otimes B_v$, this gives exactly the
determinant in Step~5. The dualization concerns the
multiplicity space. In each string the kernel of monodromy
is still the highest weight space.

The shifts in \cite[\S2.3]{ATIV} have nonnegative real parts,
with $\dim V$ shifts at each real place and $2\dim V$
at each complex place. Unitarity
makes duality conjugate the reciprocal roots and the shifts.
It preserves the conductor, since the dimensions of inertia
invariants of the highest terms and of the higher ramification
invariants of the full spaces are unchanged. Consequently the
completion in \cite{ATIV} satisfies
\[
     \Lambda(V^\vee,z)=\overline{\Lambda(V,\bar z)}
\]
first for $\Re z>1$ and then by meromorphic continuation.
Taking $z=1-s$ gives the reflection convention of the lemma.
This check of conventions uses only the local data and does
not require an identification of two choices of marked curve.
\end{proof}

\Needspace{5\baselineskip}
\begin{proof}[Alternative proof of Theorem~\ref{labeled} without \textup{\cite{GLN}}]
\phantomsection\label{proof:labeledalt}%
\openingstep{Comparison of the two equations}
Fix $V_i=V_{i,\lambda}$ and use $G_v$ as in
Lemma~\ref{spectralfe}. Write $a=r-1$,
$\pi_i=\Sigma_i|\det|^{a/2}$ and $A_v=\rec_v(\pi_{i,v})$.
By Theorem~\ref{auto}, $\pi_i$ is unitary. Fix a nontrivial
additive character $\psi$ of $\A_L/L$ and the corresponding
self-dual local measures.

For each $B$ in Lemma~\ref{spectralfe} choose a finite set $T$
containing infinity, the places over $\ell$, the places failing
\eqref{good} and all ramification of $B$, $\pi_i$, $\Pi(B)$
and $\psi$. Write $T_f$ for the finite places in $T$. For
a meromorphic function $H$ put $H^*(s)=\overline{H(1-\bar s)}$.
Define
\[
 D_G(s)=\prod_{\substack{v\in T\\v\nmid\infty}}L(s,G_v\otimes B_v),
 \qquad
 D_A(s)=\prod_{\substack{v\in T\\v\nmid\infty}}L(s,A_v\otimes B_v).
\]
Outside $T$ the product for $G_u\otimes B_u$ agrees with
the partial Rankin--Selberg product $R(s)$ for $\pi_i$ and
the list $\Pi(B)$ by Theorems~\ref{auto} and~\ref{finiteart}.
Indeed the polynomials for the chosen $i$ give the same
multiset of normalized eigenvalues on both sides. Tensoring
multiplies each by all the eigenvalues
of $B_u(\Phi_u)$. Here every parameter is unramified and has
zero monodromy.
All the common reciprocal roots have modulus one. Thus the
dual partial product evaluated at $1-s$ is $R^*(s)$, first for
$\Re s<0$ by absolute convergence and then by continuation.
Indeed, at these places passage to the dual replaces each
eigenvalue $\alpha$ by $\alpha^{-1}=\bar\alpha$.

With $H_G(s)=C^{s/2}\prod_{\mu\in M}\Gamma_\R(s+\mu)$,
Lemma~\ref{spectralfe} gives $\Lambda_B=H_G D_G R$ and hence
\[
 \frac{R}{R^*}=\epsilon\frac{H_G^*D_G^*}{H_G D_G}.
\]
This quotient is defined in the field of meromorphic functions,
since the product defining $R$ is nonzero on $\Re s>1$.

On the classical side, $\Pi(B)$ is the list of unitary cuspidal representations
obtained by applying Theorem~\ref{weak} to the simple factors
of the Artin representation $B$ in Section~\ref{artin}.
Apply \cite[Thm.~2.3(1),(3), p.~18]{CPS} to $\pi_i$
paired with each member of this list, including multiplicities.
We may interchange the two entries to put the larger rank
first. The finite local components are generic
by \cite[Cor.~4.1.2, p.~33]{Cog}. Outside $T$ the additive
character has conductor zero, so the unramified epsilon
factors are one. On dividing the completed equations by
the local factors at the places in $T$, we obtain a partial
functional equation for each pair, as in
Lemma~\ref{gammapair}. The division takes place in the field
of meromorphic functions, including for pairs giving poles.
By the local gamma comparison of Section~\ref{artin} and
Theorem~\ref{finiteart}, their product gives
\[
 \frac{R}{R^*}=H_A(s)
 \prod_{u\in T_f}\left(
 \epsilon_u(s)\frac{L(1-s,(A_u\otimes B_u)^\vee)}
                        {L(s,A_u\otimes B_u)}\right).
\]
Here $H_A$ is the product of the archimedean gamma factors,
and $\epsilon_u(s)$ is the epsilon factor of $A_u\otimes B_u$
for $\psi_u$. For a list, tensor product distributes over
direct sum and the local gamma factors multiply. The finite
epsilon factors are nonzero constants times exponentials in $s$. At $u\in T_f$ it is the \emph{gamma}
factor that has been compared. Its expression as a quotient
uses the $L$-factors of the tensor product of the classical
parameters. This argument assumes no local compatibility for
$V_i$ at these places. We compare divisors in a half-plane
where $D_G^*$ and the dual factors in the second equation
are holomorphic and nonvanishing.

\subhead{Bounds for the local factors}
By Lemma~\ref{spectralfe} a string in $G_u$ of
length $h+1$ ends in a unitary Weil module twisted by
$|\cdot|^{h/2}$. On the automorphic side use the normalized local
correspondence of Section~\ref{artin}. A tempered block has
bounded Weil center. Decomposing its $\mathrm{SU}(2)$ action
and twisting by the real inducing exponent $b$ gives strings
of length $j+1$ ending in $U|\cdot|^{b+j/2}$ with $U$ unitary.
The corresponding dual endpoint has exponent $-b+j/2$. By
\cite[Prop.~3.3, p.~17]{MS} one has $|b|<1/2$ in rank at
least two, and $b=0$ in rank one. Tensoring with $B_u$ or
$B_u^\vee$ preserves the respective moduli because these
representations have finite image and zero monodromy.
Passing to inertia invariants can only remove eigenvalues.
The three bounds for the reciprocal roots are therefore
\[
    q_u^{-h/2}\le 1,\qquad
    q_u^{-b-j/2}<q_u^{1/2},\qquad q_u^{b-j/2}<q_u^{1/2}.
\]
A pole of $(1-\alpha q_u^{-s})^{-1}$ has real part
$\log|\alpha|/\log q_u$. Thus every pole of $D_G,D_A$ lies
in $\Re s<1/2$. On this half-plane neither $D_G^*$ nor any
dual numerator in the second equation has zeros or poles.

Since $\Gamma$ has simple poles at the nonpositive integers,
the poles contributed by a shift $\mu$ of $H_G$ occur at
$-\mu-2k$ for $k\ge0$.
Reflection preserves imaginary parts. The archimedean
Rankin--Selberg gamma factors are products and quotients of
finitely many shifted real gamma functions at $s$ or $1-s$
times nonvanishing exponentials, as in \cite[\S3, pp.~13--15]{MS}.
Thus the divisors of
$H_G,H_G^*,H_A$ lie on finitely many horizontal lines. Off these lines
in $\Re s<1/2$ we obtain
\[
             -\ord_s D_G=\ord_s(R/R^*)=-\ord_s D_A .
\]

\subhead{Separation of rational primes}
Group the factors above a common rational prime $p$ to write
$D_G/D_A=\prod_p R_p(p^{-s})$. Each $R_p$ is rational
with $R_p(0)=1$, since $q_u=p^{[k_u:\F_p]}$. Suppose
$z\in\C^\times$ were a zero or pole of $R_p$. The solutions
of $p^{-s}=z$ form a vertical progression of period
$2\pi i/\log p$, all in $\Re s<1/2$ by the bounds just proved.
Each solution has the same nonzero order, since the derivative
of $p^{-s}$ there is $-z\log p$.

Only finitely many solutions meet the excluded horizontal
lines. A progression from another prime $p'$ meets this one
at most once, since two intersections would give
$\log p/\log p'\in\Q$, contradicting unique factorization.
There are only finitely many other progressions. Hence some
solution contradicts the equality of orders. Thus $R_p$ has
no zero or pole in $\C^\times$, and $R_p(0)=1$ implies
$R_p=1$. This proves equality prime by prime.

\subhead{Separation at the coefficient prime}
Fix $v\mid p$, allowing $p=\ell$, and include all places over
$p$ in $T$. At each other $u\mid p$ take a common open inertia
kernel of the Weil parts of $G_u\otimes B_u$ and $A_u\otimes B_u$.
Under $W_{L_u}^{\rm ab}\simeq L_u^\times$ the image of this
subgroup is open in $\OO_u^\times$. Indeed, it is compact of
finite index, since inertia maps onto the units. For a
uniformizer $\varpi_u$ put $J_d=1+\varpi_u^d\OO_u$ for $d\ge1$.
Choose $d$ so large that $J_d$ lies in the image. The characters
of the finite abelian group $\OO_u^\times/J_{d+1}$ separate
points. Take one nontrivial on the nonzero group $J_d/J_{d+1}$
and extend it by sending $\varpi_u$ to one. At $v$ prescribe
the trivial character on all of $L_v^\times$.

If $v$ is the only place over $p$, the prime comparison
already gives the desired equality. In general take a common
multiple $m\ge1$ of the prescribed character orders. By
\cite[Thm.~2.2, p.~7]{Wang} and class field theory there is
a finite global character $\chi$ with these local restrictions,
of order dividing $2m$ even in the exceptional case.
Repeat the comparison for $B\otimes\chi$, enlarging $T$ to
contain all new ramification. At each $u\ne v$ over $p$ an
inertia element now acts by a nonidentity scalar on both
tensors. Their invariant spaces vanish, so both factors are one.
At $v$ nothing has changed. The argument includes $p=\ell$
because Lemma~\ref{spectralfe} specifies each factor above
$\ell$ for every such twist. The substitution
$X\mapsto X^{[k_v:\F_p]}$ is injective on rational functions,
whence
\[
             L(s,G_v\otimes B_v)=L(s,A_v\otimes B_v).
\]
For fixed $v$ each side is multiplicative in direct sums of
$B$ and takes value one on the zero representation. The
identity therefore extends by quotients in $\C(q_v^{-s})^\times$
to virtual representations. By the proof of Theorem~\ref{finiteart}
every finite-image local test occurs as such a virtual
restriction. In that argument Brauer induction reduces to
characters of finite extensions of $L_v$. Krasner's lemma
gives a number field extension with just one place over
$v$ and the prescribed completion there. Globalizing the character
and inducing then gives the required local induction upon
restriction.

\subhead{Recovery of Frobenius and monodromy}
Let $D$ denote the Weil module on $\ker N$ for either pair.
The string descriptions give semisimple Weil modules with
diagonalizable Frobenius, including on the Galois side before
any semisimplification. Let $W$ be an irreducible Weil module
with finite inertia image, and let $\Phi$ be a geometric
Frobenius lift. Conjugation by $\Phi$ permutes the finite
inertia image, so some $\Phi^d$, $d>0$, centralizes it.
Since inertia and $\Phi$ generate $W_{L_v}$, Schur's lemma
shows that $\Phi^d$ acts on $W$ by a scalar $c\ne0$. Choose
an unramified character $\nu$ with $\nu(\Phi)^d=c$, using
$W_{L_v}/I_v\simeq\Z$. Then $U_0=W\otimes\nu^{-1}$ has
finite image, since $\Phi^d$ acts trivially on it.
Thus $W=U_0\otimes\nu$. For $X=q_v^{-s}$ the reciprocal Euler
factor for the test $U_0^\vee$ is
\[
       \det(1-X\Phi\mid\operatorname{Hom}_{I_v}(U_0,D)),
       \qquad \Phi f=\Phi_D f\Phi_{U_0}^{-1}.
\]
Indeed $(D\otimes U_0^\vee)^{I_v}$ is this Hom space.
The indicated operator is diagonalizable on the full Hom
space, since both Frobenius matrices are diagonalizable, and
the invariant subspace is stable because $\Phi$ normalizes
$I_v$. The exponent of
$1-\nu(\Phi)X$ equals the dimension of its eigenspace,
namely $\dim\operatorname{Hom}_{W_{L_v}}(W,D)$, since inertia
and $\Phi$ generate the Weil group. All simple multiplicities
therefore agree. This identifies the two kernels as Weil
modules.

In particular, the signed order of the local $L$-factor
at a nonzero value $X=z$ for a simple finite-image test $J$ is
\[
  -\dim\operatorname{Hom}_{W_{L_v}}(J^\vee\otimes\nu_z,D),
          \qquad \nu_z(\Phi)=z^{-1},\quad \nu_z|_{I_v}=1 .
\]
This is the preceding calculation with $U_0=J^\vee$. The
minus sign comes from the reciprocal determinant in the local
$L$-factor. It is this order that extends additively to signed
integral combinations of tests.

\subhead{Lengths and multiplicities of the strings}
For a common simple endpoint $W$, the Galois modulus $q_v^{-h/2}$
determines $h$. An automorphic occurrence gives
$q_v^{-b-j/2}=q_v^{-h/2}$, so $2b=h-j$ is an integer of absolute
value less than one. Hence $b=0$ and $j=h$. Each occurrence
therefore contributes the same string on both sides, with terms
$W|\cdot|^{-k}$ for $0\le k\le h$ and $N$ the identity from
$k$ to $k-1$ for $k>0$ and zero at $k=0$. Taking the direct sum
with the recovered multiplicities gives $G_v\simeq A_v$.
Twisting by $|\cdot|^{-a/2}$ gives \eqref{labelpair}. This
last step uses compatibility of $\rec_v$ with norm twists.
It applies to the entire pair for the chosen $i$, including
when that simple class has multiplicity greater than one.
\end{proof}

\Needspace{7\baselineskip}
\noindent\textbf{Why the strict bound matters.}
Consider the two one-dimensional endpoints $X=\mathbf{1}$
and $Y=|\cdot|^{1/2}$. For a Weil module $D$ let $[D,h]$
denote the string of length $h+1$ ending in $D$. The pairs
\[
             [X,0]\oplus[Y,1],\qquad [X,1]\oplus[Y,0]
\]
have rank three and the same kernel of monodromy. Their local
$L$-factors agree after every finite-image twist, since the
twisting representation has zero monodromy. Yet the image of
monodromy is $Y$ in the first pair and $X$ in the second.
The first pair is centered. The centers of the second pair
have real exponents $-1/2$ and $1/2$. Thus, for the problem of
reconstructing a pair from its twisted factors and an exponent
bound, weak inequalities would not suffice, even in rank
three. No assertion that the second pair occurs in the
cuspidal spectrum is needed.

\medskip
\noindent\textbf{Scope of the comparison.}
The argument determines the lengths of the strings from
their endpoints only after the strict bound has been proved.
It also requires separate descriptions of the two given
pairs by strings. Knowing such descriptions only after
Frobenius semisimplification would leave open the possible
unipotent part of Frobenius. Once the multiplicities agree,
an isomorphism of corresponding endpoints defines inverse
maps along the two strings by using the same linear maps in
every degree. Taking their direct sum yields inverse linear
maps commuting with the Weil action and $N$. These maps
remain equivariant after a common twist.

The arithmetic hypotheses enter twice. In Section~\ref{artin}
the two product identities and the determinant correction
give cancellation, inversion of the divisor and the isometry
on virtual classes. The local converse theorem for simple
classes allows induction on dimension to recover all
multiplicities. Periodicity of Frobenius then forces the
auxiliary monodromy to vanish. Here the two functional
equations and bounds on their divisors separate the rational
primes. Globalization of characters separates the places
within each prime, and the local tests recover the endpoints.
In particular the two comparisons use the local Langlands
correspondence, the local converse theorem, the required
globalization results and the analytic functional equations.
The abstract implications are isolated in \cite[\S4]{Supp}.

\subsection{Reciprocity, companions and the comparison theorem}\label{commoninput}

\firststep{The comparison at a coefficient prime}
We explain which parts of the preceding arguments depend on
the same comparison theorem. In \cite{Exact} one fixes the
number field, the two primes, the embeddings of
$\overline{\Q}$ into the coefficient fields and two geometric
semisimple representations. One assumes agreement of their
arithmetic traces in the sense of Step~3 of
Lemma~\ref{pairtransfer}. The conclusion concerns every finite
place, including places over either coefficient prime. The
primes may coincide.

The order of the proof explains the precise hypotheses of
part~\textup{(i)} of that lemma. At $v\mid\ell$ the comparison
in \cite{Exact} first reduces to simple constituents and makes a
common Tate twist to render both representations effective.
An integral bound at good places for an effective representation
then gives the comparisons of dimensions and weights. The
comparison of the ranks of periods, together with purity,
allows reconstruction of the local pairs. Removing the twist
gives the assertion for the original representations. At
$v\mid\ell'$ with $v\nmid\ell$ one interchanges the two
representations. Only when $v\nmid\ell\ell'$ does one use
the comparison away from the coefficient primes. Hence
effectivity and integrality are needed only after the auxiliary
twist. Requiring integral roots for the original weight $r-1$
would exclude the example in Section~\ref{nonsplitexample}.

\subhead{The occurrence in reciprocity}
The same theorem enters the proof of normalized reciprocity
\cite{Core}. For simple geometric representations with equal
complex arithmetic traces at almost all places, the good-prime
theorem gives algebraic values for these traces outside a
finite set. Choosing a common embedding of $\overline{\Q}$
into $\C$ and pulling back along the two comparison maps
gives the algebraic trace condition. Exact comparison then
yields a common pair at every finite place. Extending both
realizations to $\C$ gives the required isomorphism.

More precisely, fix a finite $v$ of residue characteristic
$p$. In the proof of reciprocity one chooses an auxiliary
prime $q>p$. Thus $q\ne\ell$ if $v\mid\ell$, whereas at
other places $q$ may equal $\ell$. The condition at infinity
gives algebraicity of the matched parameter. The inverse
correspondence at $q$ supplies a simple geometric representation
with the same parameter. Its arithmetic traces agree with
the original ones at almost all places. The preceding argument
compares the two pairs at $v$, where the representation at
$q$ is now covered by the comparison away from the coefficient
prime in \cite{Core}. Additivity and invariance under isomorphism
extend this result from simple to semisimple representations.

The passage to unitary normalization leaves this equality
intact. Indeed, in the formulation with a real norm exponent
$x$ the weight identity gives $x=-d/2$ for an integer $d$.
Conversely, if $D=(\pi,d)$ is already given, the same identity
forces the integer supplied by that formulation to equal $d$.
Both formulations therefore give the same finite-place comparison.
In particular the reciprocity argument for
Lemma~\ref{pairtransfer}\textup{(ii)} already uses the Galois
comparison of part~\textup{(i)}.

\subhead{The local assertion in reciprocity}
Two consequences of \eqref{auxclass} should be distinguished
from the equality itself. At $v\nmid\ell$ where $X$ is
unramified, the corresponding pair has trivial inertia and
$N=0$. Hence the parameter has trivial inertia and trivial
$\mathrm{SU}(2)$ action. The spherical comparison of
Appendix~\ref{formal} now gives the polynomial identity of
Theorem~\ref{weak}, including the norm twist.

For two matches of the same rank at the same coefficient
prime, with the same comparison map and twist, the local
representations are isomorphic if and only if the corresponding
Weil--Deligne pairs are isomorphic. To see the converse, cancel
the twist. For a unitary parameter its pair recovers the
multiplicity spaces $U_h$ of Lemma~\ref{spectralfe}. Indeed,
on the kernel of monodromy the part of Frobenius modulus
$q_v^{-h/2}$ is precisely $U_h|\cdot|^{h/2}$. Untwisting
recovers $U_h$, and taking the sum of $U_h\boxtimes S_h$
recovers the parameter. Local reciprocity in this correspondence
is injective on isomorphism classes. The forward implication
follows by applying the parameter construction and restoring
the common twist.

Both deductions start with the equality of the full pairs.
In the unnormalized formulation this equality already holds
for the matched global parameter by the finite comparison
proved above. Each simple global constituent satisfies the
semisimplicity hypothesis of that comparison. This explains why the argument applies
separately to the Jordan--H\"older factors, and why the full assertion is needed in
Lemma~\ref{spectralfe}. The relation among the statements
is documented in \cite[\S4]{Supp}.

\subhead{The companion criterion}
For comparison, let us verify the hypotheses of the companion
theorem \cite{Comp}. This result uses the eigenvalues of
arithmetic Frobenius. Retain $X,Y$ from the first proof of
Theorem~\ref{labeled}. Choose $z=\widetilde\jmath$ and
$j_1=\iota^{-1}z$, $j_2=\kappa^{-1}z$ as in
\eqref{arithmetictrace}. At each common good $u\nmid\ell\ell'$,
put
\[
      B_u=\{\,z^{-1}(\alpha_{u,k}^{-1}):1\le k\le b_i\,\}
                      \quad\text{with multiplicities}.
\]
Since arithmetic Frobenius is inverse to geometric Frobenius,
its eigenvalue multisets for $X,Y$ are $j_1(B_u)$ and
$j_2(B_u)$. Thus for almost all $u$ the two multisets come
from a single algebraic multiset. Together with geometricity
and semisimplicity this is the companion condition of
\cite{Comp}. It requires neither an ordering of $B_u$ nor a
common number field of definition for all the $B_u$.

The finite-place assertion of the companion theorem holds
for any $\iota,\kappa$ satisfying
\[
          \iota(j_1(x))=\kappa(j_2(x))
                    \qquad(x\in\overline{\Q}).
\]
Both sides equal $z(x)$, so the theorem gives \eqref{commonwd}
for our prescribed comparisons and every finite $v$. In
particular the preliminary choice of comparisons used for the
infinite places in the companion theorem puts no restriction
on the pair used for this finite assertion. The proof transports
the matched global parameter and applies the finite comparison
of Step~2 twice. The companion and reciprocity arguments
therefore share that comparison. Our first proof of
Theorem~\ref{labeled} applies \cite{Exact} directly.

\subhead{Comparison on a common marked curve}
The change of coefficient prime in \cite{ATVI} requires a
common marked curve. Fix a rational Euclidean price in the sense
of \cite[\S2.1]{ATI}. On a set $S$ of at least two distinct
sites, its value on a nonzero placed tensor $T$ is of the form
$w(S)\log\phi_S(T)$, where $w(S)>0$ is the width and $\phi_S$
is a spectral point. We require the admissibility condition on
reduction modulo powers of two in \cite[Def.~2.1]{ATI}. Such a choice exists
by \cite[Thm.~2.2 and \S2.3]{ATI}. Choose one curve with
its markings as in \cite[Thm.~1.1]{ATVI}. Let $R_{L,\alpha}$
denote the correspondence there at a coefficient position
$\alpha$. For $\alpha=(\ell,\iota)$ and $\beta=(\ell',\kappa)$
put
\[
           X'=R_{L,\beta}^{-1}\bigl(R_{L,\alpha}(X)\bigr).
\]
Theorem~1.1 of \cite{ATVI} gives the bijections on semisimple
geometric classes. Its part~(i) treats a class of one weight,
and Theorem~65.1 there gives the full pairs for an arbitrary
semisimple geometric representation. Thus $X$ and $X'$ have
isomorphic pairs at every finite place after transport to $\C$.
In either case of Lemma~\ref{pairtransfer} we may compare at
absolute degree-one places alone. Exclude the ramification of
$X,X',Y$, the places over $\ell\ell'$ and the finitely many
exceptions among those degree-one places. Evaluation at
geometric Frobenius gives
\[
    P_u(X',\kappa;T)=P_u(X,\iota;T)=P_u(Y,\kappa;T).
\]
Applying $\kappa^{-1}$ and comparing the coefficients of $T$
gives equal traces of $X'$ and $Y$ in $\overline{\Q}_{\ell'}$
at all remaining degree-one places.

These Frobenius classes are dense. Indeed the sum of
$q_u^{-s}$ over the places of larger absolute residue degree
is bounded by $[L:\Q]\sum_p p^{-2s}$ for real $s>1$.
It stays bounded as $s$ decreases to one. Every conjugacy class
in a finite Galois quotient has positive Chebotarev density
and hence still occurs after the exclusions. By continuity
and Brauer--Nesbitt we obtain $X'\simeq Y$. In particular
the pair for $Y$ agrees with that for $X$ at \emph{every}
finite place, including the exclusions. This is the
companion construction of \cite[\S113.1]{ATVI}, with the
density argument restricted to degree-one places. It requires
no simultaneous descent of tensor constructions as in
Theorem~1.3 of that paper.

Alternatively, Theorem~18.1(i) of \cite{ATVIII} gives the pair
directly for each simple geometric representation. Its proof
fixes the same marked arithmetic for the two correspondences,
takes the unitary cuspidal representation of the compact coefficient and restores
the real norm twist. With geometric weight $a=r-1$, its arithmetic
weight is $-a$, so the twist there is $|\det|^{-a/2}$. For example
the cyclotomic character gives $q_v^{-1}$ on geometric Frobenius.
The construction of the pair in \cite[(65.1)]{ATVI} has
$R(g)NR(g)^{-1}=q_v^{\deg g}N$ with arithmetic degree.
Thus the convention agrees with Section~\ref{monotest}.
For $V_{i,\lambda}$ the cuspidal representation given by that theorem has the good
polynomials of $\Sigma_i$, so the uniqueness argument of
Section~\ref{automorphy} identifies it with $\Sigma_i$.
Our first proof of Theorem~\ref{labeled} uses only the Galois
comparison in Lemma~\ref{pairtransfer}\textup{(i)} in addition
to Theorem~\ref{auto} and Proposition~\ref{away}.

The general field operation of \cite[Thm.~16.2]{ATVIII}
restricts a parameter to the stabilizer of a sheet of the
field cover. Lemma~16.1 there identifies the stabilizer at
$w\mid v$ with the local subgroup, retaining the Deligne
factor. The last paragraph of Theorem~18.1 there makes this
operation compatible with the correspondence on semisimple
classes. The field operation first applies to unitary parameters
and then to their real norm twists. As $q_w=q_v^{[k_w:k_v]}$
at finite places, $|\,\cdot\,|_v$ restricts to $|\,\cdot\,|_w$
on the Weil group. The same identity at infinity uses the
squared modulus at a complex place. This gives \eqref{bcloc}.
We now prove the assertion for this family using only the
earlier results of the present paper.

\subsection{Restriction of the cuspidal list}\label{restrictlist}

We first fix the coefficients. The three assertions below use
Theorem~\ref{auto}, the description at infinity in
Appendix~\ref{formal} and the classical local constructions.
They do not require comparison with an automorphic parameter
at any ramified finite place.

\Needspace{10\baselineskip}
\begin{lemma}[Restriction at fixed coefficients]\label{restrictionfacts}
Let $L,t,\jmath$ be as in Theorem~\ref{auto} and $E/L$ finite.
Apply that theorem separately over $L$ and $E$ with the same
$\lambda\mid\ell$, coefficient embedding and $\iota$. Denote
the resulting classes by $\Sigma_i,V_{i,\lambda}$ over $L$
and $\Theta_j,W_{j,\lambda}$ over $E$, as in
Theorem~\ref{basefield}.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The restriction of each $V_{i,\lambda}$ to $G_E$ is
semisimple and satisfies \eqref{resclasses} for uniquely
determined integers $c_{ij}\ge0$ at this choice of coefficients.
The multiplicity of $W_{j,\lambda}$ over $E$ is $\sum_i m_i c_{ij}$.
\item At $w\mid v\nmid\ell$ with $v$ finite, and for
$Z=V_{i,\lambda}$, one has
\begin{equation}\label{wdrestr}
       \WD_w(Z|_{G_E})\simeq
               \operatorname{Res}_{w/v}\WD_v(Z).
\end{equation}
\item At every infinite place, \eqref{bcloc} holds with the
integers in \textup{(i)}.
\end{enumerate}
\end{lemma}
\Needspace{5\baselineskip}
\begin{proof}
\openingstep{The specialization over the larger field}
Choose an embedding $E\hookrightarrow\bar L$ over $L$. Another
choice conjugates $G_E$ in $G_L$, giving isomorphic restrictions
under the induced identification. Apply Theorem~\ref{auto} over
both $L$ and $E$ with the same coefficient place, embedding
and comparison map. Over $E$ the varieties, correspondences
and Tate twists in \eqref{motive} arise by extension of scalars.
Hence the geometric fibers and the induced maps on cohomology
are unchanged. The Galois action restricts to $G_E$.

\subhead{Restriction of a simple representation}
Put $G=G_L$ and $H=G_E$. Let $H_0$ be the intersection of the
conjugates of $H$ in $G$. This is a normal subgroup of finite
index, since $H_0$ is the kernel of the action of $G$ on the
finite set $G/H$. Choose a minimal nonzero $H_0$-stable subspace
of $V_{i,\lambda}$. Since $H_0$ is normal, its translates by
$G$ are simple $H_0$-modules. They span $V_{i,\lambda}$ by
$G$-irreducibility. To see that this sum is semisimple, observe
that any one of the translates meets a partial sum either
trivially or in the entire translate. Adjoining only translates
outside the partial sum thus gives a direct sum exhausting
the space. If $D$ is $H$-stable, choose an
$H_0$-equivariant retraction onto $D$. Averaging its conjugates
over $H/H_0$ gives an $H$-equivariant retraction, since the
coefficients have characteristic zero. Thus restriction to $H$
is semisimple.

Take a composition series of
$\vrep\otimes_{K_\lambda}\overline{\Q}_\ell$ over $L$.
Restriction is exact. On refining the restricted series we
obtain every simple constituent over $E$ with its multiplicity.
In particular each simple summand of $V_{i,\lambda}|_H$ belongs
to the list $W_{j,\lambda}$ of Theorem~\ref{auto} over $E$.
By semisimplicity and Schur's lemma its multiplicity is
\[
    c_{ij}=\dim_{\overline{\Q}_\ell}
      \operatorname{Hom}_{H}(W_{j,\lambda},V_{i,\lambda}|_H).
\]
This proves \eqref{resclasses} for the chosen coefficients.
On summing over the original composition series we find that
$W_{j,\lambda}$ occurs $\sum_i m_i c_{ij}$ times, regardless
of whether that series splits.

\subhead{Restriction away from the coefficient prime}
Let $v\nmid\ell$ be finite and fix $w\mid v$. Put
$e=e(w/v)$ and $f=[k_w:k_v]$.
To verify the normalization, choose the same compatible
primitive $\ell$-power roots of unity for both tame coordinates.
On $W_{E_w}$ put $|g|=q_w^{\deg_w g}=q_v^{\deg_v g}$, since
$\deg_v g=f\deg_w g$ in arithmetic degrees. For uniformizers
write $\varpi_v=b\varpi_w^e$ with $b$ a unit of $E_w$.
Compatible $\ell$-power roots of $b$ can be chosen in the
maximal unramified extension by successive application of
Hensel's lemma, since $\ell$ is invertible in the residue
field. The ratios between the chosen $\ell$-power roots of
$\varpi_v$ and the $e$th powers of the corresponding roots
of $\varpi_w$ are roots of $b$. All such roots lie in the
maximal unramified extension, as do the $\ell$-power roots
of unity. Thus the Kummer cocycle $c_v-e c_w$ vanishes on
$I_w$. Its two terms use the same action on the coefficients,
since the degrees give the same norm. It therefore descends
to the infinite cyclic quotient of $W_{E_w}$.
Writing its value on an arithmetic lift as $u(q_w-1)$ with
$u\in\Q_\ell$ gives
\[
               c_v(g)=e c_w(g)+u(|g|-1).
\]
The formula follows on every power of the lift by the cocycle
identity. We need no integrality of $u$. In the identity
$\rho(g)=\exp(c_v(g)N)R_v(g)$, use
$R_v(g)NR_v(g)^{-1}=|g|N$ to write
\[
 \rho(g)=\exp\bigl(c_w(g)eN\bigr)
         \exp(-uN)R_v(g)\exp(uN).
\]
The conjugated Weil action still has finite inertia image.
Uniqueness for the coordinate $c_w$ in
Section~\ref{monotest} therefore gives
\[
       N_w=eN,\qquad
       R_w(g)=\exp(-uN)R_v(g)\exp(uN).
\]
Conjugation by $\exp(uN)$ restores $R_v$ and fixes $eN$.
Group the generalized eigenspaces of geometric Frobenius
according to the moduli of their eigenvalues, as in
Section~\ref{monotest}. On each orbit of moduli under
multiplication by $q_w$, choose a representative $R_0$. The
sum of spaces of modulus $R_0q_w^{-j}$ is Weil stable and
$N$ sends it to the sum indexed by $j+1$. Multiplication by
$e^{-j}$ on the $j$th sum therefore commutes with the Weil
action and conjugates $eN$ to $N$, since
$e^{-(j+1)}e\,e^j=1$. This change of basis is invertible
even when $\ell\mid e$. Thus \eqref{wdrestr} holds for
arbitrarily ramified $E_w/L_v$ before Frobenius
semisimplification.

\subhead{Infinite places}
Let $\tau':E\hookrightarrow\C$ represent $w$ and let
$\tau=\tau'|_L$ represent $v$. Put $\eta'=\iota^{-1}\tau'$
and $\eta=\iota^{-1}\tau$ and denote the induced places above
$\ell$ by $s'\mid s$. Choose one finite extension $D/\Q_\ell$
over which the finitely many models and the isomorphism
\eqref{resclasses} are defined, enlarging it to contain the
images of all embeddings of $E_{s'}$. This is possible by
adjoining the entries of an intertwiner and its inverse to
the compositum of the finite fields of definition.

Let $Z$ be the model of $V_{i,\lambda}$. By filtered de Rham
base change \cite[Prop.~6.3.8, p.~80]{BC} on the underlying
$\Q_\ell$-space we have
\[
 D_{{\rm dR},E_{s'}}(Z|_{G_{E_{s'}}})
     \simeq E_{s'}\otimes_{L_s} D_{{\rm dR},L_s}(Z).
\]
The fields here are finite extensions of $\Q_\ell$, realized
inside the same completed algebraic closure via $\eta'$,
and the underlying representation is finite dimensional and
continuous. The map from right to left multiplies invariant
periods by scalars, so it commutes with $D$. The homomorphism
$E_{s'}\otimes_{\Q_\ell}D\to D$ induced by $\eta'$ restricts
to the homomorphism $L_s\otimes_{\Q_\ell}D\to D$ induced by
$\eta$. Taking the corresponding component in each filtered
piece gives
\[
 e_{\eta'}\operatorname{Fil}^d D_{{\rm dR},E_{s'}}(Z|_{G_{E_{s'}}})
    \simeq e_\eta\operatorname{Fil}^d D_{{\rm dR},L_s}(Z).
\]
As in Proposition~\ref{arch}, the difference of the dimensions
for $d=-h$ and $d=1-h$ is the multiplicity of the label $h$.
Additivity on the direct sum in \eqref{resclasses} proves
equality of the label multisets.

Put $a=r-1$. Proposition~\ref{arch} gives the characters
$z^h\bar z^{-a-h}$ with precisely these multiplicities on
$\C^\times$. The choice $\tau=\tau'|_L$ fixes their orientation.
This gives \eqref{bcloc} for complex $w$, also over a real $v$
where restriction simply forgets the action of a lift of
conjugation.

If both places are real, take $j\in W_\R$ with $j^2=-1$
lifting conjugation. A complex conjugation for $\tau'$ maps
to a conjugate of one for $\tau$. By the sign formula following
Proposition~\ref{arch} the trace at $j$ on the left is
\[
             T=\mathrm{i}^{-a}\iota\tr V_{i,\lambda}(c_v),
\]
where $\mathrm{i}^2=-1$. Additivity in \eqref{resclasses} gives
the same trace on the right. A pair of unequal exponents and
its reverse determine a two-dimensional induced block, with
trace zero at $j$. Equal exponents occur only for even $a$,
at $(-a/2,-a/2)$. On their common space of dimension $m$ the
element $-1\in\C^\times$ acts trivially. Hence $j$ has
eigenvalues among $1,-1$, with respective multiplicities
$(m+T)/2$ and $(m-T)/2$. These agree on both sides. This
proves \eqref{bcloc} at infinity.
\end{proof}

We give two proofs of Theorem~\ref{basefield}. The first uses
the functional equation of \cite{GLN,SuthBridge} through
Proposition~\ref{away}. The second applies the comparison
of Section~\ref{spectralroute} at every finite place. In
both proofs we first fix a global cuspidal class $\Sigma_i$.
Even if two such classes share a local constituent, their
base changes must be determined separately.

\Needspace{5\baselineskip}
\begin{proof}[Proof of Theorem~\ref{basefield} using \textup{\cite{GLN}}]
\phantomsection\label{proof:basefield}%
\openingstep{Independence of the integers}
Fix $i$. For each choice of coefficients define $c_{ij}$
by Lemma~\ref{restrictionfacts}\textup{(i)}, initially for
that choice alone. Let $w\mid v$ with $v$ good and $v\nmid\ell$.
Write $e=e(w/v)$
and $f=[k_w:k_v]$. The three valuations in \eqref{good} are
multiplied by $e$, so $w$ is good. Under compatible choices of
decomposition groups, $I_w\subset I_v$, which acts trivially.
On residue fields the $q_w$-power map is the $f$th iterate
of the $q_v$-power map. Inverting both gives
$\Fr_w\equiv\Fr_v^f$ modulo $I_v$, even at a ramified $w/v$.
Triangularizing the Frobenius matrix shows that its $f$th
power has the $f$th powers of its eigenvalues with multiplicity.
Theorem~\ref{auto} over both fields and \eqref{resclasses} give
\begin{equation}\label{rowpower}
 \det(1-T S_{i,v}^{f})
       =\prod_j \det(1-T\Sat(\Theta_{j,w}))^{c_{ij}} .
\end{equation}

Compare the row for $i$ at two coefficient choices inducing
$\jmath$. Remove from the places of $E$ a finite set containing
the infinite places, the places over both coefficient primes,
those over bad places of $L$ and the ramification of all cuspidal representations
in the comparison. For every remaining $w$ the left side
of \eqref{rowpower} is independent of the choice. Let $\rho$
range over the distinct cuspidal classes in the two competing
lists and let $d_\rho$ be the difference of the multiplicities
of $\rho$. Applying $-T\,d/dT$ to the formal logarithms of
the two products and
comparing coefficients gives
\[
       \sum_\rho d_\rho\,\tr(\Sat(\rho_w)^k)=0
             \qquad(k\ge1)
\]
at each such $w$. In our normalization a twist by
$|\det|^t$ multiplies the eigenvalues by $q_w^{-t}$. These
are precisely the relations of
\cite[Thm.~(4.2), (1)--(3), pp.~806--807]{JS} over the
number field $E$. The classes are distinct after collecting
repetitions.
The theorem allows varying ranks and real norm twists of
unitary cuspidal representations. It gives $d_\rho=0$ for each $\rho$.
Thus every entry $c_{ij}$ is independent of the coefficient
choice. The same argument proves uniqueness for any two
cuspidal lists with the prescribed restrictions, for a
single row as well as for the sum of all rows. It remains
to prove the asserted local identities at every place.

\subhead{All finite places}
Fix any $w\mid v$ with $v$ finite, possibly of bad reduction.
Choose a rational prime $\ell$ different from the residue
characteristic at $v$, a place $\lambda\mid\ell$ and an
isomorphism $\iota$ inducing $\jmath$. By Step~1 the integers
for these coefficients are the same as for the original ones.
The rows are disjoint over both fields and $t$ lies in $U(L)$,
hence in $U(E)$. Theorem~\ref{auto} supplies the simple
classes over both fields, and neither $v$ nor $w$ divides
$\ell$. These are the hypotheses of Proposition~\ref{away}.
Apply this proposition over $L$ to $V_{i,\lambda}$ and over
$E$ to each $W_{j,\lambda}$. Additivity of the classical
Weil--Deligne construction, \eqref{wdrestr} and
\eqref{resclasses} give
\[
 \begin{aligned}
  \operatorname{Res}_{w/v}\rec_v(\Sigma_{i,v})
     &\simeq \iota\WD_w(V_{i,\lambda}|_{G_E})\\
     &\simeq\bigoplus_j\rec_w(\Theta_{j,w})^{\oplus c_{ij}} .
 \end{aligned}
\]
As the integers in this identity are independent of $\ell$,
we may make the choice of $\ell$ separately for each $w\mid v$.
Thus the identity holds in every residue characteristic.

\subhead{Infinite places}
Lemma~\ref{restrictionfacts}\textup{(iii)} gives \eqref{bcloc}
at all infinite places with the same integers. Thus the list
with $\Theta_j$ repeated $c_{ij}$ times realizes the required
restriction of $\Sigma_i$ at every place. Uniqueness follows
from Step~1. This proves the local assertion without appealing
to Theorem~\ref{labeled}.

\subhead{Conclusion}
Summing the rows with weights $m_i$ proves the assertion for
$\Pi_{t,L}$. A row gives a single cuspidal representation with multiplicity one if
and only if $\sum_j c_{ij}=1$, which by \eqref{resclasses}
is precisely irreducibility of the restriction. The assertion
for the whole list follows likewise from its composition length.
If $L\subset E\subset M$, restrict \eqref{resclasses} once more
and collect the multiplicities of the simple $G_M$-modules.
The result is the matrix product for the two successive
extensions. In particular
\[
           c_{ik}(M/L)=\sum_j c_{ij}(E/L)c_{jk}(M/E).
\]
This proves transitivity of the base changes.
\end{proof}

\Needspace{6\baselineskip}
\begin{proof}[Alternative proof of Theorem~\ref{basefield} without \textup{\cite{GLN}}]
\phantomsection\label{proof:basefieldalt}%
\openingstep{A list for one coefficient choice}
Fix $\lambda\mid\ell$, a coefficient embedding and $\iota$
inducing $\jmath$. Write $\xi$ for these choices. By
Lemma~\ref{restrictionfacts}\textup{(i)} we have a direct sum
decomposition
\[
 V_{i,\lambda}|_{G_E}\simeq
       \bigoplus_j W_{j,\lambda}^{\oplus c_{ij}(\xi)} .
\]
Let $\mathcal P_i(\xi)$ be the list in which $\Theta_j$ occurs
$c_{ij}(\xi)$ times. We will prove the local characterization
of this list before comparing different $\xi$.

\subhead{Restriction of periods above $\ell$}
Fix $w\mid v\mid\ell$ and realize $E_w$ inside an algebraic
closure of $L_v$ using the chosen prolongations. Choose a finite
coefficient field $D/\Q_\ell$ for all the representations in
the display and for an intertwiner and its inverse. This is
possible by adjoining their finitely many matrix entries to
the fields of definition in Section~\ref{automorphy}. Write
$Z$ for the resulting model of $V_{i,\lambda}$.

All these representations are de Rham at the places under
consideration by Section~\ref{automorphy}. By
\cite[Thm.~5.19, p.~56]{Ber} and the scalar extension formula
in Section~\ref{monotest}, choose a finite Galois extension
$M/L_v$ containing $E_w$ over which they are all semistable.
Indeed one may take the normal closure over $L_v$ of the
compositum of $E_w$ and their semistability fields. Then $M/E_w$
is Galois as well. Let $M_0$ be the maximal unramified subfield
of $M$ over $\Q_\ell$. Enlarge $D$ to split
$M_0\otimes_{\Q_\ell}D$ and fix a single component $e_\tau$
corresponding to $\tau:M_0\hookrightarrow D$.

The action of $G_M$ on $Z$ is unchanged by first restricting
to $G_{E_w}$. Hence on both sides of \eqref{wdrestr} we may
use the single period space
\[
           e_\tau\bigl(Z\otimes_{\Q_\ell}B_{\rm st}\bigr)^{G_M}.
\]
For $x=v,w$ put $f_x=[k_x:\F_\ell]$. For $g\in W_{E_w}$ the
two arithmetic degrees satisfy
\[
 \deg_v(g)=[k_w:k_v]\deg_w(g),\qquad
 f_v\deg_v(g)=f_w\deg_w(g).
\]
Indeed a lift of arithmetic Frobenius at $w$ acts by the
$[k_w:k_v]$th power of arithmetic Frobenius at $v$ on the
residue closure. Use the same embedding of the algebraic closure and the
same period ring for both fields. Since $G_M$ is normal in
both local Galois groups, $g$ acts on the common invariant
space before projection, in each case by the same descent
operator. On $M_0$ this action is Witt Frobenius to the
power $f_w\deg_w(g)$. Its product with the inverse power of
$\varphi$ thus fixes $M_0$ and preserves $e_\tau$. Consequently
the two linear Weil operators on the chosen component agree,
\[
       g\varphi^{-f_v\deg_v(g)}
          =g\varphi^{-f_w\deg_w(g)}.
\]
Both monodromy operators are induced by $1\otimes N_{\rm st}$.
The identification is natural for the intertwiner of Step~1,
since tensoring it with the identity on the period ring
commutes with descent, Frobenius, the idempotent and monodromy.
There is no choice of a tame coordinate here. This proves
\eqref{wdrestr} also at $v\mid\ell$, including for ramified
$E_w/L_v$, before Frobenius semisimplification.

\subhead{All finite places with the same coefficients}
For $v\nmid\ell$ finite, Lemma~\ref{restrictionfacts}\textup{(ii)}
gives \eqref{wdrestr}. For $v\mid\ell$ we have just proved it.
The same coefficient choice thus works at every finite place.
The direct sum in Step~1 is carried to a direct sum of pairs
by the logarithm construction away from $\ell$ and by the
\hyperref[periodmaps]{classical period construction} at $\ell$.

Apply the \hyperref[proof:labeledalt]{second proof of
Theorem~\ref*{labeled}} to $V_{i,\lambda}$ over $L$ and to
each $W_{j,\lambda}$ over $E$. Indeed $L/K$ and $E/K$ are
finite, the rows are disjoint, $t$ avoids $0,1$ in both
fields, and the simple classes are those of
Theorem~\ref{auto} for the same $\jmath$ and $\iota$.
For the finite-place comparison this proof uses
Section~\ref{artin} and Lemma~\ref{spectralfe}. Thus we
need neither Proposition~\ref{away} nor a change of coefficient
prime in the present argument. Section~\ref{commoninput}
specifies where such a change occurs in the proof of
reciprocity itself. At every finite $w\mid v$ we obtain
\[
\begin{aligned}
 \operatorname{Res}_{w/v}\rec_v(\Sigma_{i,v})
 &\simeq \operatorname{Res}_{w/v}\bigl(\iota\WD_v(V_{i,\lambda})\bigr)\\
 &\simeq \iota\WD_w(V_{i,\lambda}|_{G_E})\\
 &\simeq \bigoplus_j
      \bigl(\iota\WD_w(W_{j,\lambda})\bigr)^{\oplus c_{ij}(\xi)}\\
 &\simeq \bigoplus_j\rec_w(\Theta_{j,w})^{\oplus c_{ij}(\xi)} .
\end{aligned}
\]
Lemma~\ref{restrictionfacts}\textup{(iii)} gives the same
identity at infinity. Hence $\mathcal P_i(\xi)$ realizes all
the prescribed local parameters for the single class $\Sigma_i$.

\subhead{Uniqueness and independence}
Let $\mathcal P$ be any cuspidal list with these local
parameters. Outside one finite set of places of $E$ containing
infinity and the ramification of both lists, the unramified
polynomials of $\mathcal P$ and $\mathcal P_i(\xi)$ agree.
Let $d_\rho$ denote the difference of the multiplicities of
$\rho$ as $\rho$ ranges over the distinct classes in these
lists. Equality of the multisets of roots gives
\[
        \sum_\rho d_\rho\,\tr\bigl(\Sat(\rho_w)^k\bigr)=0
                   \qquad(k\ge1)
\]
at every $w$ outside that same set. These are the power traces
of \cite[Thm.~(4.2), pp.~806--807]{JS}, including its real
norm twists. The classes are distinct and unramified off the
specified set. Thus every $d_\rho$ vanishes. In particular,
taking $\mathcal P=\mathcal P_i(\xi')$ for any other choice
inducing $\jmath$ proves $c_{ij}(\xi')=c_{ij}(\xi)$ for each
$j$, since the $\Theta_j$ are distinct over $E$. We have
therefore identified each row separately even when two
rows share a constituent.

\subhead{The whole list and towers}
Taking $m_i$ copies of $\mathcal P_i(\xi)$ for each $i$ gives
the local restrictions of $\Pi_{t,L}$, with $\Theta_j$
occurring $\sum_i m_ic_{ij}$ times. Lemma~\ref{restrictionfacts}
identifies this list with $\Pi_{t,E}$, and the preceding
uniqueness argument applies to the whole list. By semisimplicity
in Lemma~\ref{restrictionfacts}, the restriction is irreducible
if and only if $\sum_j c_{ij}=1$, which is exactly the
condition for the base change of $\Sigma_i$ to be cuspidal.
For the whole list the length is $\sum_{i,j}m_i c_{ij}$,
which is the composition length over $\overline{\Q}_\ell$ of
the restricted realization, even if it is not semisimple.
A composition length of one is equivalent to absolute
irreducibility. For a further finite extension
$E'/E$, use the same coefficients in all three fields and
restrict the direct sum in Step~1 to $G_{E'}$. The multiplicity
of its $k$th simple class is $\sum_j c_{ij}(E/L)c_{jk}(E'/E)$.
By uniqueness of simple multiplicities this is $c_{ik}(E'/L)$.
\end{proof}

\Needspace{4.5\baselineskip}\begin{proof}[Proof of Corollary~\ref{extsum}]
\phantomsection\label{proof:extsum}%
\openingstep{Compatible reductions}
Fix $w$ and an embedding
$\overline{\Q}\hookrightarrow\overline{\Q}_p$ inducing it.
Its restriction determines the reduction over $L$ as well.
The two reductions of $t$ agree under $k_v\subset k_w$,
and $w$ is good by \eqref{good}. Since $q_w^h=q^{fh}$,
the applications of Theorem~\ref{ffmain} over $L$ and $E$
with indices $fh$ and $h$, respectively, involve the same
sum. Indeed, in each calculation the orbit decomposition
in \eqref{dq} is formed using $q^{fh}$, and the Teichm\"uller
lifts and the coefficient embedding $\jmath$ agree. We may
use the same nontrivial additive character of $\F_{q^{fh}}$
in both evaluations. Comparing the two right sides of
\eqref{finite} gives the formula, since $\Theta_j$ occurs
$\sum_i m_i c_{ij}$ times.

\subhead{The Frobenius exponent}
Alternatively, choose an auxiliary $\ell\nmid q$ in
\eqref{rowpower} and sum the $h$th power traces with weights
$m_i$. Only the residue degree occurs in
the Frobenius exponent. Thus the proof uses the multiplicities
from good places, independently of the comparison at bad places
or above the coefficient prime.
\end{proof}

\subsection{A nonnormal cubic extension and a ramified place}\label{cubicexample}

\firststep{Restriction to the cubic and splitting fields}
For $n=3$ and $t=6$, \eqref{power} has rows
$(1/6,1/2,5/6)$ and $(0,1/3,2/3)$ over $K=\Q$.
Since $5\nmid3$, $6\equiv2\bmod4$ and $6\equiv1+5\bmod25$,
Proposition~\ref{twokinds}\textup{(ii)} at $p=5$ gives absolute
irreducibility at every coefficient place. Theorem~\ref{auto}
gives one cuspidal representation on $\GL_3(\A_\Q)$. Let $s=\sqrt[3]{6}\in\R$,
$E=\Q(s)$ and $M=E(\zeta_3)$. The polynomial $X^3-6$ is
Eisenstein at $2$ and has two nonreal roots. Thus $E/\Q$ is
a nonnormal cubic extension. Over $M$, Section~\ref{classical}
gives the characters
\[
       \kappa_{1-s},\qquad \kappa_{1-\zeta_3 s},
                         \qquad \kappa_{1-\zeta_3^2 s}.
\]
They are distinct by the inertia calculation in
Proposition~\ref{twokinds}. The group $G_E$ preserves the
first line and permutes the other two transitively. The sum
of the latter two is irreducible over $G_E$, since these are
its only $G_M$-stable lines. More explicitly, applying
Section~\ref{classical} over $E$ itself gives
\[
  \kappa_{1-s}\ \oplus\
         \operatorname{Ind}_{G_M}^{G_E}\kappa_{1-\zeta_3s}.
\]
Thus the character on the first line is determined already
over $E$, including its arithmetic normalization. With this ordering the matrices
of Theorem~\ref{basefield} are
\[
 C_{E/\Q}=\begin{pmatrix}1&1\end{pmatrix},\qquad
 C_{M/E}=\begin{pmatrix}1&0&0\\0&1&1\end{pmatrix},\qquad
 C_{M/\Q}=\begin{pmatrix}1&1&1\end{pmatrix}.
\]
Thus the successive base changes have ranks $3$, then $1+2$,
then $1+1+1$.

\Needspace{8\baselineskip}\subhead{The two local parameters at five}
Consider the prime $w$ of $E$ above $5$ with $s\equiv1$.
The root is simple modulo $5$ and lifts to $11$ modulo $25$,
so $E_w=\Q_5$. As $X^2+X+1$ is irreducible modulo $5$, the
completion of $M$ above $w$ is the unramified quadratic
extension. In $(1-s)(1+s+s^2)=-5$ the second factor is a
unit. Thus $w(1-s)=1$ when $w(5)=1$, and $X^2-(1-s)$
is Eisenstein. This quadratic extension is tame since $5\ne2$.
The first line has zero inertia invariants and Swan conductor
zero, hence conductor exponent one.

Over the completion of $M$ above $w$, the other two
characters are unramified, since their defining elements are
units in odd residue characteristic. The completion is
unramified over $E_w$, so inertia acts trivially on their sum. Geometric Frobenius $\Phi$
at $w$ interchanges the two lines. Its square acts on either
by the quadratic character of $1-\bar\zeta_3$ or its conjugate
in $\F_{25}$. The norm of $1-\bar\zeta_3$ to $\F_5$ is
$(1-\bar\zeta_3)(1-\bar\zeta_3^2)=3$, a nonsquare.
For $x\in\F_{25}^\times$ we have $x^{12}=(x^6)^2$, so
the quadratic character of $x$ equals the quadratic character
of its norm. Thus both values are $-1$. Choose $b\ne0$ in
the character space
indexed by $1-\zeta_3s$. Then $\Phi b$ spans the other character
space and $\Phi^2 b=-b$. In the ordered basis $(b,\Phi b)$ the
matrix of $\Phi$ is
$\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$.
Thus the degree-two block has polynomial $1+T^2$ and the
ramified line has polynomial $1$.

For $\ell=5$ one obtains the same calculation from periods.
The Galois action permutes the sheets and acts through quadratic
characters on their stabilizers, hence has finite image.
For a finite coefficient model $Z$ of either summand take
a finite Galois extension $B/\Q_5$ trivializing its action.
Since $G_B$ fixes $Z$ and
$B_{\rm st}^{G_B}=B_0$, the maximal unramified subfield of $B$,
\[
          D_{{\rm st},B}(Z)=B_0\otimes_{\Q_5} Z .
\]
Here $N$ vanishes on $B_0$ and $\varphi$ acts by Witt Frobenius.
In $g\varphi^{-\deg g}$ the actions on $B_0$ cancel, leaving
the original action on $Z$. Theorem~\ref{labeled} identifies both
pairs with their automorphic parameters. At this bad place
($1-t=-5$) the sum has rank three and conductor exponent one.
Its Euler polynomial $1+T^2$ omits the ramified line.

\vspace{0.5cm}

{\bf{Data availability.}}
No datasets were generated during the present study.

{\bf{Declaration of AI use.}}
The author used ChatGPT for assistance with mathematical arguments,
computations, references, and exposition, and takes full responsibility
for the paper.

\clearpage
\begingroup\fontsize{9.2pt}{10.55pt}\selectfont\raggedright
\phantomsection
\endgroup
\par\Needspace{4\baselineskip}
\begingroup
\small\raggedright
\noindent Department of Mathematics and Statistics, Texas Tech University, Lubbock, TX 79409-1042, USA\\[2pt]
\textit{Email:}\enspace\href{mailto:mohit.tripathi@ttu.edu}{\texttt{mohit.tripathi@ttu.edu}}\par
\textit{Email:}\enspace\href{mailto:mohittripathi411@gmail.com}{\texttt{mohittripathi411@gmail.com}}\par
\endgroup
\end{document}